\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,linktoc=all,citecolor=blue,filecolor=blue,menucolor=blue,anchorcolor=blue,pagebackref]{hyperref}
\renewcommand*{\backrefalt}[4]{\ifcase#1\or Cited on p.~#2.\else Cited on pp.~#2.\fi}

\usepackage{needspace}
\hypersetup{pdfauthor={Baiying Liu},pdftitle={Theorem (1+1.638) on the Goldbach Conjecture in Logarithmic Intervals}}
\makeatletter
\newcommand{\ps@goldbach}{
  \def\@oddhead{\hfil\normalfont\fontsize{9.5}{11}\selectfont\scshape
    \ifodd\value{page}Theorem (1+1.638) on the Goldbach Conjecture in Logarithmic Intervals\else Baiying Liu\fi\hfil}
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot}
\renewcommand*{\@pnumwidth}{2.4em}
\renewcommand*{\@tocrmarg}{3.2em}
\let\goldbachparttoc\l@part
\renewcommand*{\l@part}[2]{\Needspace{7\baselineskip}\goldbachparttoc{#1}{#2}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{1.5em}{3.8em}}
\renewcommand*{\l@section}[2]{\ifnum\c@tocdepth>\z@
    \addpenalty{-\@highpenalty}\vskip 1em plus 1pt
    \begingroup\bfseries\@dottedtocline{1}{0em}{2.7em}{#1}{#2}\endgroup
  \fi}
\makeatother
\newcommand{\paperpart}[1]{\par\Needspace{11\baselineskip}\addvspace{2.5ex}\refstepcounter{part}\expandafter\def\csname @currentlabelname\endcsname{#1}\addcontentsline{toc}{part}{\thepart\hspace{1em}#1}{\raggedright\Large\bfseries Part~\thepart\quad #1\par}\nobreak}
\newcommand{\sectionopening}[1]{#1\par\smallskip}
\newcommand{\proofstep}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\numberwithin{equation}{section}

\title{Theorem $(1+1.638)$ on the Goldbach Conjecture\\in Logarithmic Intervals}
\author{Baiying Liu}
\date{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\usepackage{booktabs}

\newcommand{\PP}{\mathbb P}

\begin{document}
\maketitle

\begin{abstract}
Let $A>0$ be fixed. For every sufficiently large even integer $N$
and every interval $I\subset[0,1]$ of length at least $(\log N)^{-A}$,
we obtain $\gg |I|N/(\log N)^2$ distinct primes $p$ with $p/N\in I$
and $N-p=rq$, where $q>N^{.055}$ is prime and either $r=1$ or
$r$ is prime with $N^{.055}<r\le q^{.638}$.

We apply the distribution estimates of Dai and Li to products
of prime factors. We vary the levels in the upper sieve and
the coefficients of the signed sum. For the original family of signed sums
we express the infimum of the exponent of $q$ in terms of
a recurrence and a finite linear program. We then allow additional
lists of marked prime factors and improve the upper sieve at
the fourth and fifth positions.
\end{abstract}
\tableofcontents

\section{Introduction}\label{sec:intro}
\sectionopening{In this section, we state the main theorem and
recall the earlier bounds. Sections~\ref{sec:notation}
and~\ref{intro:scope} give the notation and the reduction to
three estimates. We complete the proof in Section~\ref{v2:complete}.}

For an even integer $N$, put $L_N=\log N$ and
\[
 C_N=\prod_{\ell>2}\left(1-\frac1{(\ell-1)^2}\right)
     \prod_{\substack{\ell\mid N\\\ell>2}}\frac{\ell-1}{\ell-2},
 \qquad H_N=\frac{C_N N}{L_N^2}.
\]
Both products are over primes.
For $0<a<b<1$ let $D_{b,a}(N,I)$ count the primes $p$ with
$p/N\in I$ for which $m=N-p$ belongs to
\[
 \{q\in\PP:q>N^a\}\ \cup\
 \{rq:r,q\in\PP,\ N^a<r<q,\ r\le q^b\},
\]
where $\PP$ denotes the set of primes.

\begin{theorem}\label{alt:target}
For every fixed $A>0$, every sufficiently large even integer $N$
and every interval $I\subseteq[0,1]$ of length $\delta\ge L_N^{-A}$,
\[
 \boxed{\begin{aligned}
  D_{.638,.055}(N,I)&>.000039\,\delta H_N,\\
  D_{.64,.055}(N,I)&>.02019\,\delta H_N .
 \end{aligned}}
\]
\end{theorem}

The second inequality gives more than $H_N/50$ distinct primes
for $I=[0,1]$. Both estimates allow two prime factors in $N-p$.

The first version of this paper proved the following estimates
with $2574$ terms in the signed sum. In the present version we
retain their proof and add $3688$ nonzero terms in
Section~\ref{v2:complete}. Together with the improved upper sieve
of Proposition~\ref{k2:result}, this gives Theorem~\ref{alt:target}.

\begin{theorem}\label{sy:stronger}
For each fixed $A>0$, all sufficiently large even integers $N$
and every interval $I\subset[0,1]$ of length $\delta\ge L_N^{-A}$,
we have
\[
 \begin{aligned}
 D_{.641782,.055}(N,I)&>.000004\,\delta H_N,\\
 D_{.64181,.055}(N,I)&>.00028\,\delta H_N .
 \end{aligned}
\]
\end{theorem}

\subsection{Earlier bounds for the smaller prime factor}\label{sec:history}
\sectionopening{In this subsection, we compare Theorems~\ref{alt:target} and~\ref{sy:stronger}
with the bounds reviewed in \cite[Section~1.2]{L}. The integral in
Section~\ref{intro:scalar} measures the contribution of the pairs
removed when $b$ decreases.}

Chen~\cite{Chen73} proved that every sufficiently large even integer
is the sum of a prime and an integer with at most two prime factors.
In the notation of Li and Liu~\cite{LL}, write $1+a$ for the
assertion with $a=1+b$. For primes $r\le q$ and $m=rq$,
\[
 r\le q^b
 \quad\Longleftrightarrow\quad
 r\le m^{b/(1+b)}
 \quad\Longleftrightarrow\quad
 \frac{\log r}{\log m}\le1-\frac1a .
\]
For $0<b\le1$ let $D_b(N)$ count primes $p$ with $N-p=rq$,
$q$ prime and either $r=1$ or $r$ prime with $r\le q^b$.
At $b=1$ we include $r=q$. Thus
\[
 D_b(N)=D_1(N)-
 \#\{p\in\PP:N-p=rq,\ r,q\in\PP,\ q^b<r\le q\}.
\]
Li and Liu~\cite[Theorem~1.1 and (1.6)]{LL} obtain
$D_{.9}(N)>.0004H_N$. For \cite{L,C,G} we take $I=[0,1]$.

\begin{center}
\small
\renewcommand{\arraystretch}{.91}
\begin{tabular}{@{}ll@{}}
\toprule
Reference & $a=1+b$\\
\midrule
Li and Liu~\cite[Theorem~1.1]{LL} & $1.9$ ($1.894$ in the subsequent remark)\\
Goldbach-lean project~\cite{WuProject} & $1.8938$\\
keqing~\cite{Keq} & $1.88$\\
Zhang~\cite[Theorem~1]{Zhang8}, \cite[Theorem~1]{Zhang75} & $1.8,\ 1.75$\\
Arzeno~\cite{Arz} & $1.790,\ 1.788$\\
Chan~\cite{ChanOct,Chan} & $1.74816964,\ 1.74816865$\\
Wang, Zhu and Song~\cite{WZS} & $1.745928$\\
Su and ChatGPT~\cite{Su} & $1.74695,\ 1.74495,\ 1.74184,\ 1.7395,$\\
 & $1.738173,\ 1.73808,\ 1.738,\ 1.73789$\\
W. Zhu~\cite{Zhu1}, \cite[Theorem~1.3]{Zhu} & $1.73307428661835795213,\ 1.70845$\\
Guo, Li, Luo, Shen and Yan~\cite{GLLSY} & $1.699998$\\
K. W. Zhu~\cite[Theorems~1.1--1.2]{Zhu2} (announcement) & $1.69977,\ 1.69428$\\
Liu~\cite[Theorem~1.1]{L} & $1.664$\\
Liu~\cite[Theorem~1.1]{C} & $1.66043653$\\
Liu~\cite[Theorem~1.1]{G} & $1.64628$\\
Song and Yue~\cite[Theorem~8.134]{SY} & $1.6428$\\
\bottomrule
\end{tabular}
\end{center}

Chan~\cite[Theorem~1.1]{Chan} gives $a=1.75$.
Corollary~1.4 of the same paper gives
$D_{.74816964}(N)\ge10^{-5}H_N$ and
$D_{.74816865}(N)\ge10^{-6}H_N$. Theorem~1.2 gives
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\frac{D_b(N)}{H_N}
 \ge1.96176252-6.7617368\log(1/b)\qquad(1/2<b<1).
\]
For explicit ranges put $E_1(t)=10^t$, $E_{j+1}(t)=10^{E_j(t)}$.
Guo et al.~\cite[Theorems~3.12 and~4.1]{GLLSY} give
\[
 D_{.699998}(N)>\frac{3439258}{10^{12}}H_N\quad(N\ge E_7(14000)),
 \qquad D_{.9996}(N)>0\quad(N\ge4).
\]
Wang, Zhu and Song~\cite{WZS} and Song and Yue~\cite[Theorem~8.134]{SY}
give, respectively, for sufficiently large even $N$,
\[
 D_{.745928}(N)\ge H_N/400000,\qquad D_{.6428}(N)\ge H_N/4000 .
\]

\proofstep{Conditional estimates}
Shi~\cite[Proposition~1.1 and Section~5]{Shi} gives a conditional
comparison at $b=.69979759$. Li and Liu~\cite[Theorem~1.3]{LL}
obtain $a=1.4$ under $\mathrm{WEH}(.999)$. Under Elliott--Halberstam,
Vahedi~\cite{Vah} reports $a=1.2676$ and, with an additional switching
assumption, $a=1.2271$. Under unweighted Elliott--Halberstam,
keqing~\cite{Keq} reports $a=1+\epsilon$ for every fixed $\epsilon>0$.
For the case $r=1$ alone, Li and Liu~\cite[Theorem~1.1]{LLcond}
assume $\mathrm{GRH}(N)$ and their Hypothesis~S. None of these
hypotheses enters Theorem~\ref{alt:target} or Theorem~\ref{sy:stronger}.

\Needspace{15\baselineskip}
\proofstep{Logarithmic intervals}
For $\delta\ge L_N^{-A}$ the following bounds have the common form
$D_{b,.055}(N,I)>c\,\delta H_N$.
\[
\begin{array}{lcc}
 \text{Reference}& b & c\\ \hline
 \text{Liu }\cite[Theorem~1.1]{L}&2/3&.02230637\\
 \text{Liu }\cite[Theorem~1.1]{L}&.664&.00020207\\
 \text{Liu }\cite[Theorem~1.1]{C}&.66043653&9.53\cdot10^{-7}\\
 \text{Liu }\cite[Theorem~1.1]{G}&.64628&.0002\\
 \text{First version (see Theorem~\ref{sy:stronger})}&.64181&.00028\\
 \text{First version (see Theorem~\ref{sy:stronger})}&.641782&.000004\\
 \text{Present version, Theorem~\ref{alt:target}}&.64&.02019\\
 \text{Present version, Theorem~\ref{alt:target}}&.638&.000039
\end{array}
\]
We retain the five supports of \cite[Appendix~A]{G} and change
both the signed weights and the upper sieve. The proof is
independent of the numerical estimates in \cite{SY}.

\noindent\textbf{Acknowledgments.} OpenAI Codex and Anthropic Claude
assisted with drafting, checking references, reasoning, and auditing.

\section{Notation and preliminaries}\label{sec:notation}
\sectionopening{In this section, we normalize the sum over primes
and determine the values of the weight on primes and products
of two primes. Section~\ref{intro:scalar} uses these values to
separate the representations counted by $D_{b,.055}(N,I)$.}

We write L, C and G for \cite{L}, \cite{C} and \cite{G}, respectively.
The computational supplement \texttt{Goldbach\_limits\_checks.zip}
contains the coefficient vectors, numerical tables and verification
programs. File paths below are relative to
\texttt{research/limit\_20261229/} in that archive.
Throughout, $A>0$ is fixed, $2\mid N$ and
$\delta=|I|\ge L_N^{-A}$. All error terms in the representation
estimates are uniform in $I$ for fixed sieve parameters.

\subsection{The sum over primes}\label{pre:sum}
\sectionopening{In this subsection, we choose the smooth weight of
\cite[Section~4]{L} and normalize the sum as in \cite[Section~10]{G}.
The same normalization applies to the individual estimates in
Section~\ref{amp:data}.}

Put $\log_N d=(\log d)/L_N$, $[x]_+=\max(x,0)$ and
$\tau=L_N^{-A-6}$. Choose $w\in C_c^\infty(\mathbb R)$ as in \cite[Section~4]{L},
with $\|w^{(j)}\|_\infty\ll_j\tau^{-j}$ for $j\ge0$ and
\[
 0\le w\le\mathbf1_I,\qquad
 \operatorname{supp}w\subset[\tau,1-\tau],\qquad
 \int_0^1 w(u)\,du=\delta+O(\tau).
\]
For $m=N-p$ and $w(p/N)\ne0$ we have
\[
 N\tau\le\min(p,m)\le\max(p,m)\le N,\qquad
 1-(A+6)\frac{\log L_N}{L_N}\le\log_N m\le1 .
\]
Write $P^-(m)$ for the least prime factor of $m>1$ and
$\Omega(m)$ for the number of prime factors with multiplicity.
For a function $F$ on squarefree integers define
\begin{equation}\label{pre:sigma}
 \Sigma(F)=\frac1{\delta H_N}
 \sum_{\substack{p\in\PP,\ m=N-p>1\\
                  \mu^2(m)=1,\ P^-(m)>N^{.055}}}w(p/N)F(m),
 \qquad
 \Sigma_k(F)=\Sigma(F\mathbf1_{\Omega=k}),
\end{equation}
where $\mu$ is the M\"obius function. For any bounded extension of $F$ to all $m>1$,
the contribution from nonsquarefree $m$ with $P^-(m)>N^{.055}$
is bounded in absolute value by
\[
 \frac{\|F\|_\infty}{\delta H_N}
 \sum_{N^{.055}<d\le\sqrt N}\frac{N}{d^2}
 \ll \|F\|_\infty L_N^{A+2}N^{-.055}=o(1).
\]

\subsection{The signed weights and the angular integrals}\label{pre:weights}
\sectionopening{In this subsection, we define the weights of
Section~\ref{amp:full}. The distinction between the exponents
$\log_N p_\nu$ and the proportions $\log_m p_\nu$ enters the
proof of Proposition~\ref{intro:comparison}.}

For $m=p_1\cdots p_k$ with $p_1<\cdots<p_k$ put
\[
 t_\nu=\log_N p_\nu,\qquad
 u_\nu=\frac{t_\nu}{\log_N m},\qquad \sum_{\nu=1}^k u_\nu=1.
\]
Index the $2560$ lists of \cite[Appendix~A]{G} and the fourteen
additions of \cite[Section~8]{G} by $1\le i\le2574$. Keep the
regions in that paper, including the retained portions in $H$
and the complete rectangles in $J$. In particular,
$\mathtt{9E}$ on supports two and five gives two terms.
The transfer in \cite{G} sets the latter coefficient to zero
and adds that value to the coefficient on support two.

Write $a_i$ for the cutoff, $j_i$ for the number of marks and
$m_i(\mathbf t)$ for the number of choices of the prescribed
marks among the exponents $\mathbf t=(t_1,\ldots,t_k)$.
Put
\[
 \phi_i(\mathbf t)=(-1)^{j_i}m_i(\mathbf t)
             \mathbf1_{\min_\nu t_\nu>a_i},\qquad
 e_i=\mathbf1_{j_i=0}.
\]
The four empty lists have total coefficient one. More precisely,
\[
 \mathcal Y=\{y\in\mathbb R_{\ge0}^{2574}:e\cdot y=1\},\qquad
 Y_y(\mathbf t)=\sum_i y_i\phi_i(\mathbf t),\qquad
 Y_y(m)=Y_y(\mathbf t).
\]
For the five supports the cutoffs are
$.055,.060,.064,.070,100/1149$. All marked exponents are below
$.36$ by \cite[Sections~6--8 and Appendix~A]{G}.

\begin{lemma}\label{amp:pointwise}
Fix $y\in\mathcal Y$ and $b>9/16$. On the support of $w(p/N)$,
for all sufficiently large $N$,
\[
 \begin{aligned}
 P^-(m)\le N^{.055}&\ \Longrightarrow\ Y_y(m)=0,\\
 m\in\PP&\ \Longrightarrow\ Y_y(m)=1,\\
 m=rq,\quad r,q\in\PP,\quad r<q&\ \Longrightarrow\ Y_y(m)\le1.
 \end{aligned}
\]
In the last case $Y_y(m)=1$ if $r>q^b$.
\end{lemma}
\begin{proof}
The first assertion follows from $\min_i a_i=.055$.
A prime $m$ contributes only the empty lists. For $m=rq$,
\[
 \log_N q\ge\tfrac12\log_N m>.36 .
\]
Thus each nonempty contribution has one mark and sign $-1$.
If $r>q^b$, then
\[
 \log_N r>\frac b{1+b}\log_N m>.36,\qquad
 \frac b{1+b}>\frac9{25}.
\]
Only the empty lists remain.
\end{proof}

On the simplex we use $t_\nu$ for the limiting coordinates
$u_\nu$. For $k\ge2$ define
\[
 d\mu_k=\frac{dt_1\cdots dt_{k-1}}{\prod_{\nu=1}^k t_\nu},
 \qquad .055<t_1<\cdots<t_k,\qquad \sum_{\nu=1}^k t_\nu=1 .
\]
For $k=1$ use the unit mass at $t_1=1$.
Since $19\cdot.055>1$, the angular integral is
\[
 U(y)=\sum_{k=3}^{18}\int [Y_y]_+\,d\mu_k .
\]

\section{Outlines of proofs}\label{intro:scope}
\sectionopening{In this section, we reduce Theorems~\ref{alt:target} and~\ref{sy:stronger}
to a strict inequality for $S,U,K$. We then describe how
Section~\ref{sec:joint} determines the infimum for the prescribed
family of sieves.}

\subsection{The comparison of coefficients}\label{intro:scalar}
\sectionopening{In this subsection, we use Lemma~\ref{amp:pointwise}
to separate the excluded prime pairs. Section~\ref{sy:best}
evaluates the resulting lower bound.}

Fix $y\in\mathcal Y$ and put $Y=Y_y$. For $m=rq$ with primes $r<q$
write $E_b(m)=\mathbf1_{r>q^b}$, and put $E_b(m)=0$ otherwise.
Set
\[
 B(b)=\int_{b/(1+b)}^{1/2}\frac{du}{u(1-u)}
     =\left[\log\frac u{1-u}\right]_{b/(1+b)}^{1/2}
     =\log(1/b).
\]

\begin{proposition}\label{intro:comparison}
Let $0<b<1$, $b/(1+b)>.365$ and $K>0$. Suppose
\begin{equation}\label{pre:bounds}
 \begin{aligned}
 \Sigma(Y)&\ge S-o(1),&
 \Sigma_2(E_b)&\le K B(b)+o(1),\\
 \sum_{k=3}^{18}\Sigma_k([Y]_+)&\le K U+o(1),&
 U&\ge U(y).
 \end{aligned}
\end{equation}
If $\eta>0$ and
\begin{equation}\label{eq:principal}
 S-K\left(U+\log\frac1b\right)>\eta,
\end{equation}
then $D_{b,.055}(N,I)>\eta\delta H_N$ in the range of
Theorem~\ref{sy:stronger}.
\end{proposition}
\begin{proof}
For $m=rq$ the excluded pairs satisfy
\[
 r>q^b\quad\Longleftrightarrow\quad
 \frac b{1+b}<\frac{\log r}{\log m}<\frac12 .
\]
By Lemma~\ref{amp:pointwise} and $0\le w\le\mathbf1_I$,
\[
 \begin{aligned}
 \frac{D_{b,.055}(N,I)}{\delta H_N}
 &\ge\Sigma_1(Y)+\Sigma_2(Y-E_b)\\
 &\ge\Sigma(Y)-\Sigma_2(E_b)-\sum_{k=3}^{18}\Sigma_k([Y]_+)\\
 &\ge S-K\{U+B(b)\}-o(1).
 \end{aligned}
\]
Now apply \eqref{eq:principal} with the sieve parameters fixed.
\end{proof}

For fixed $S>0$ and $U\ge0$, let $K_{\min}>0$ be the infimum of
admissible upper coefficients. Then
\begin{equation}\label{eq:bsharp}
 S>K_{\min}\{U+B(b)\}
 \quad\Longleftrightarrow\quad
 b>b_{\min}:=\exp(U-S/K_{\min}).
\end{equation}

\subsection{Proof of the representation bounds}\label{outline:bounds}
\sectionopening{In this subsection, we describe the three estimates
in \eqref{pre:bounds}. We use the upper estimates of
\cite[Sections~4, 7 and~10]{G} with the changes of
Section~\ref{res:changes}.}

\proofstep{The upper sieve}
Sections~\ref{dl:complete}--\ref{univ:section} apply
Dai and Li~\cite[Proposition~7.1]{DL} to the products of primes.
For the eight choices of \cite[Section~4]{G}, the two recurrences
of \cite[Proposition~16.3]{L} have the same limit $K_{\rm act}$
by Theorem~\ref{thm:actual}. Proposition~\ref{res:act} gives
\[
 6.437347063503820641<K_{\rm act}<6.453688150736546786.
\]
Theorems~\ref{opt:answer} and~\ref{bell:limit} treat increasing
levels and arbitrary omissions at odd indices, respectively.
Varying the first cutoff as in Theorem~\ref{part:sharp} and
Section~\ref{refcut:slice}, we obtain
\[
 \mathcal K<K_1=6.442406630176069033
 \qquad\text{by \eqref{res:K}} .
\]

\proofstep{The signed sum}
For the three smooth factors in the principal sum we use
Maynard~\cite[Proposition~5.4]{MaynardIII} as in \cite[Section~6]{G}.
Lemma~\ref{verify:principal} treats the principal medium variables.
For the excess terms we use the estimates below in place of
\cite[Proposition~5.3]{MaynardIII}.
The two estimates of \cite[Proposition~7.1]{DL} give the common
level $35/58$ in Proposition~\ref{mixed29:sharpness}.
Separating the products with nearly equal input lengths
in Section~\ref{rn:exceptional} permits passage to $14/23$.
We apply the resulting estimates to the $362$ terms of
Section~\ref{rn:integrate}.

\proofstep{The marked coefficients}
Theorem~\ref{amp:theorem} reduces the choice of $2574$ coefficients
to a finite linear program. We bound the integrals on the
corresponding simplices in Section~\ref{d3:mass}.
For the coefficients of Section~\ref{sy:best} we obtain
\[
 S>4.59261048951083,\qquad U<.26936462736122 .
\]
Section~\ref{sy:best} uses the more precise bounds of Proposition~\ref{best:weights} to give
\[
 S-K_1\{U+B(b)\}>
 \begin{cases}
 .00000418838,&b=.641782,\\
 .00028525493,&b=.64181 .
 \end{cases}
\]
Proposition~\ref{intro:comparison} then gives both assertions.

\subsection{The infimum for the prescribed family}\label{outline:limit}
\sectionopening{In this subsection, we explain how the optimization
in Section~\ref{amp:poly} enters the proof of Theorem~\ref{joint:thm}.}

The partition into cells $C$ gives
\[
 U(y)=\sum_C m_C[a_C\cdot y]_+
     =\min_{\substack{z_C\ge0\\z_C\ge a_C\cdot y}}\sum_C m_Cz_C .
\]
Here $m_C$ is the measure of $C$ and $a_C$ is the vector
of the values of the $\phi_i$ on $C$. By Lemma~\ref{joint:passage}
the limiting signed coefficient $S_1(y)$ is linear in $y$.
Thus \eqref{eq:bsharp} leads to the linear program
\[
 \log(1/b_{\rm joint})=
 \max_{\substack{y\in\mathcal Y,\ z\ge0\\z_C\ge a_C\cdot y\ \forall C}}
 \left(\frac{S_1(y)}{\mathcal K}-\sum_C m_Cz_C\right).
\]
For each of the three partition conditions,
Theorem~\ref{joint:thm} reduces the maximum to the vertices in
\eqref{joint:b}. Proposition~\ref{best:weights} gives
\[
 .639591368875864589<b_{\rm joint}<.641781582760155757 .
\]
This interval concerns the specified choices of levels,
supports and signed estimates. The optimizing coefficients
are unknown.

\subsection{The enlarged family}\label{v2:overview}
\sectionopening{In this subsection, we explain how the two changes
in Section~\ref{v2:complete} enter Proposition~\ref{intro:comparison}.}
Proposition~\ref{k2:result} gives an upper coefficient
$K_2=6.439606252062497$. We add $3688$ nonzero terms on the
same five supports and obtain
\[
 S>4.57989505522,\qquad U<.26178415142 .
\]
Hence
\[
 S-K_2\{U+B(b)\}>
 \begin{cases}
 .0000397,&b=.638,\\
 .0201949,&b=.64 .
 \end{cases}
\]
The lower bound on $b_{\rm joint}$ above refers to the original
$2574$ terms. The enlarged family has a different linear program.

\paperpart{Distribution of products of primes}
\section{Distribution of complete products}\label{dl:complete}
\sectionopening{In this section, we apply Dai and Li's bilinear
estimate~\cite[Proposition~7.1]{DL} to the products in
Section~\ref{sec:actual}. The argument applies to the original
terms of \cite[Section~16]{L} and \cite[Proposition~18.2]{C}
as well as the changes in \cite[Section~4]{G}.}

For complete products this argument dispenses with the higher
spectral moments of~\cite{L}. We treat the signed sums separately
in Section~\ref{sec:mixed_recovery29}.

\subsection{The bilinear estimate}\label{dl:bilin}
\sectionopening{In this subsection, we reduce the hypotheses of
\cite[(78)--(83), pp.~45--46]{DL} to four inequalities on the
lengths. In Section~\ref{dl:place} we verify these inequalities
by grouping the prime factors of the modulus.}

Write $X\asymp MN_1$, $N_1=X^\nu$, with $\kappa_0\le\nu\le
1/3+\epsilon_0$ for fixed $\kappa_0>0$ and $0<\epsilon_0<10^{-4}$.
Let $N=X^{1+o(1)}$ be the even target, and put
\[
 \Delta_N(v;l)={\bf1}_{v\equiv N\bmod l}
          -{\bf1}_{(v,l)=1}/\varphi(l),\qquad (l,N)=1 .
\]
The coefficients $\alpha_n,\beta_m$, on $n\asymp N_1,m\asymp M$,
are independent of the modulus and bounded by a fixed divisor power
after removal of fixed logarithmic factors. On the support of $\alpha$
require $P^-(n)\ge z_0=X^{1/(\log\log X)^3}$. For all fixed $A,B>0$
require
\begin{equation}\label{dl:sw}
 \sum_n\alpha_n\chi(n)\ll_{A,B}N_1(\log X)^{-A}
\end{equation}
for primitive nonprincipal characters of conductor at most $(\log X)^B$.

Let $\lambda_Q,\lambda_R,\lambda_U,\lambda_D$ be bounded
coefficients on four dyadic intervals of lengths $Q,R,U,D\ge1$.
Suppose that
\[
 \lambda_l=(\lambda_Q*\lambda_R*\lambda_U*\lambda_D)(l),
 \qquad
 \sum_{\substack{qrud=l\\
 q\asymp Q,\ r\asymp R,\ u\asymp U,\ d\asymp D\\
 \lambda_Q(q)\lambda_R(r)\lambda_U(u)\lambda_D(d)\ne0}}1\ll1,
\]
and that $P^-(rud)>z_0$ on this support. Put
\[
 \begin{gathered}
 V=RUD,\quad I=UD,\quad J=D,\quad p=\log_X(IJ),\\
 t=\log_X(QV),\quad f=\nu-\log_X Q,\quad
 C_0=t+f=\nu+\log_X V .
 \end{gathered}
\]

\begin{lemma}\label{dl:criterion}
For some fixed $0<\mu<\min(10^{-4},\kappa_0)$ suppose
\begin{equation}\label{dl:four}
 f\ge\mu,\quad p\le 2/7-\mu,\quad
 2C_0-1-p\le-\mu,\quad C_0+3p/2-1\le-\mu .
\end{equation}
Then for every fixed $A>0$,
\[
 \sum_{(l,N)=1}\lambda_l\sum_{m,n}
      \alpha_n\beta_m\Delta_N(mn;l)\ll_A X(\log X)^{-A}
\]
uniformly for the coefficients above with the indicated bounds.
\end{lemma}

\begin{proof}
\proofstep{Small moduli}
Suppose $t<1/2-\mu/8$. For $(l,N)=1$ we have
\[
 \Delta_N(mn;l)=\frac{1}{\varphi(l)}
 \sum_{\substack{\chi\bmod l\\\chi\ne\chi_0}}
 \overline{\chi(N)}\chi(m)\chi(n).
\]
Write $l=rj$, where $r>1$ is the conductor. For a primitive
character $\chi^*\bmod r$ put
\[
 A_j(\chi^*)=\sum_{(n,j)=1}\alpha_n\chi^*(n),\qquad
 B_j(\chi^*)=\sum_{(m,j)=1}\beta_m\chi^*(m).
\]
Since $\varphi(rj)\ge\varphi(r)\varphi(j)$, Cauchy's inequality
and the multiplicative large sieve give, for some fixed $C$,
\[
\begin{aligned}
 &\sum_{r\asymp Y}\frac1{\varphi(rj)}
  \sum_{\chi^*\bmod r}^{*}|A_j(\chi^*)B_j(\chi^*)|\\
 &\quad\ll
 \frac{\sqrt{X(N_1+Y^2)(M+Y^2)}}{Y\varphi(j)}(\log X)^C\\
 &\quad\ll\frac{X/Y+X^{1-\kappa_0/2}+Y\sqrt X}{\varphi(j)}
             (\log X)^C .
\end{aligned}
\]
Here the star restricts summation to primitive characters.
Indeed the two squared norms are $\ll N_1(\log X)^C$
and $\ll M(\log X)^C$ by the divisor bounds. For
$(\log X)^B<Y\ll X^{1/2-\mu/8}$ sum over $j$ using
$\sum_{j\ll X}1/\varphi(j)\ll\log X$ and take $B>A+C+3$.

For $Y\le(\log X)^B$ the omitted integers in $A_j$ number at most
\[
 \sum_{\substack{p\mid j\\p\ge z_0}}
 \sum_{\substack{n\asymp N_1\\p\mid n}}1
 \ll N_1(\log X)/z_0 .
\]
By Cauchy's inequality and \eqref{dl:sw} with $B+1$ we have
$A_j(\chi^*)\ll_{A',B}N_1(\log X)^{-A'}$ for every $A'>0$.
Use $B_j(\chi^*)\ll M(\log X)^C$ and sum over
$r\ll(\log X)^B$ with $A'>A+B+C+3$.

\proofstep{Large moduli}
For $t\ge1/2-\mu/8$, apply~\cite[Proposition~7.1]{DL}
with $d=1$, $a_1=N$ and the $Q$ coefficient in $\gamma_{1,q}$.
With one copy of $d$ the two factorizations in \cite[(81)]{DL}
are the identity of sequences
\[
 \lambda_R*(\lambda_U*\lambda_D)
       =(\lambda_R*\lambda_U)*\lambda_D.
\]
Separate the four dyadic factors before convolution. There is
no further restriction on the product $w\asymp V$ or on $l$.
Coprimality to $N$ may be imposed separately on each factor.
Thus each coefficient matrix in (81) is an outer product and
has rank at most one. Its entries satisfy the required divisor
bounds. An empty last group gives $J=1$, and
$1\le N\le X^{1+\kappa}$ for every fixed $\kappa>0$ and all
sufficiently large $X$.

Since $J\le I$, \eqref{dl:four} gives
\[
 2\log_X I\ge p\ge 2C_0-1+\mu
       =2t+2f-1+\mu\ge 11\mu/4 .
\]
Hence \cite[(78)]{DL} holds with $\eta=\mu/20$. Write
$a_0=\max(1/4,p)$. The third inequality of \eqref{dl:four}
is the first of \cite[(79)]{DL} with $\mu$ in place of $\eta$.
For the second we have
\[
 C_0+p/2+a_0\le
 \begin{cases}
 3/4+p-\mu/2,&p\le1/4,\\
 1-\mu,&p>1/4.
 \end{cases}
\]
For the last two put $B_0=7[C_0+t-4a_0]_+/64$ and
\[
 E_3=3p/4+a_0-t+B_0,\qquad
 E_4=5p/8+a_0+f/2-1/2+B_0 .
\]

When $p\le1/4$, $f\le p/2$ and $[C_0+t-1]_+\le p$ give
\[
 E_3\le-9/256+\mu/8,\qquad E_4\le 63p/64-1/4\le-1/256.
\]
When $p>1/4$ we have $f\le1/2-3p/2-7\mu/8$ and
$[C_0+t-4p]_+\le 2-7p$. Thus
\[
 E_3\le63p/64-9/32+\mu/8\le-55\mu/64,\qquad
 E_4\le 7p/64-1/32-7\mu/16\le-35\mu/64.
\]
Choose $\delta,\kappa>0$ sufficiently small in terms of
$\eta=\mu/20$. Since the inner convolution is independent of $q$,
the first case of \cite[Proposition~7.1, (83)]{DL} applies without
a restriction on $EV/M$.
\end{proof}

\subsection{Placement of all retained terms}\label{dl:place}

\sectionopening{In this subsection, we assign the factors of
each retained term of Section~\ref{sub:actual-data} to the
four groups of Lemma~\ref{dl:criterion}. The assignment may
depend on $\nu$. The sieve coefficient is unchanged.}

Use the notation and rules of~\cite[Section~4]{G} with
$e=1/480000$, $\Theta=.61795$, $\rho=.19998$. Fix a contraction
$\lambda\in(1-10^{-10},1)$ sufficiently close to one for the density
comparison. Choose
\[
 0<\xi<\min\{\kappa_0/20,(1-\lambda)/100\},\qquad A_1=\nu-\xi.
\]
In this subsection $q,v,p_0$ denote \emph{nominal} exponents
of $Q,V,IJ$. Thus before the small-prime contribution, mesh and
dyadic errors the actual exponents satisfy
\[
 f=\nu-\lambda q,\qquad C_0=\nu+\lambda v,\qquad p=\lambda p_0 .
\]

\begin{lemma}\label{dl:placement}
For every retained term with at least three rough factors and
every $\kappa_0\le\nu\le1/3+\epsilon_0$, the four groups can
be chosen so that \eqref{dl:four} holds before support errors,
with $\mu>0$ independent of the term and $\nu$.
\end{lemma}

\begin{proof}
Write $x=t_1\ge y=t_2\ge z=t_3\ge\cdots$ for the nominal sizes.
Use the last choice attaining the level $T$ of the term, and
let $b$ be the sum of the sizes of the marked factors, each
counted once. Write $p_*$ for the corresponding sum with
multiplicity. We first treat the subset and ternary choices.

Suppose $A_1\le T-b$. Place the singly marked factors in $U$
and the doubly marked factors in $D$. Thus $p_0=p_*$ and
each marked prime divides the modulus only once.
For each unmarked position $i$, let $q_i,r_i$ be the sums
already assigned to $Q,R$. By the complement square,
\[
 (A_1-q_i)+(T-b-A_1-r_i)
 =T-b-\sum_{\substack{k<i\\ k\ {\rm unmarked}}}t_k
 \ge 2t_i .
\]
Assign $t_i$ to $Q$ if $q_i+t_i\le A_1$, and to $R$ otherwise.
Beyond the last mark the complement square is the full square.
At an odd position $i$ the cube gives both full squares, since
\[
 S_{i-1}+2t_i<S_i+2t_i<T,\qquad
 S_i+2t_{i+1}\le S_i+2t_i<T,\qquad S_i=\sum_{k\le i}t_k .
\]
The second bound is used when $i+1$ occurs.
Hence
\[
 q\le A_1,\quad v\le T-A_1,\quad C_0\le T+\xi,\quad f\ge\xi,
\]
and
\begin{equation}\label{dl:diag}
 2C_0-1-p\le(1-\lambda)(2\nu-1)
                 +\lambda(2T-p_0-1+2\xi).
\end{equation}
When $A_1>T-b$, put the full list in $Q,U$ with exponent bounds
$A_1,T-A_1$ by the full squares. Here $R=D=1$ and $p_0=v<b$.
The same bounds on $q,v,C_0,f$ hold and directly
\[
 2C_0-1-p=2\nu+\lambda v-1\le\nu+T+\xi-1<-.04.
\]
It thus suffices to verify
\[
 2T-1\le p_*,\qquad p_*\le.2857<2/7,\qquad
 T+3p_*/2\le 1-e.
\]
Indeed in the first case \eqref{dl:diag} yields
\[
 2C_0-1-p\le-.33(1-\lambda)+2\xi .
\]
In the second case
$p_0<b\le p_*$. In either case
\[
 C_0+3p/2\le 1-e+\xi .
\]

\proofstep{The original subsets}
For a subset of mass $b$ we have $p_*=b$. An attaining $L(b)$
at rank $j\le8$ is at least the available singleton level
$(1+x)/2-e$. Since $x\ge b/8$ and
$L(b)\le(121/64-3b)/2-e$,
\[
  1+b/8\le121/64-3b,\qquad b\le.285,\qquad
  L(b)+3b/2\le121/128-e .
\]
For $L_+(b)$ use $b\le.2468$ and
\[
 L_+(b)+3b/2\le\Theta+3(.2468)/2=.98815 .
\]

Both levels are at most $(1+b)/2-e$.

\proofstep{The ternary choices and the additional third level}
For a high choice $p_*=\sum a_it_i$, the inequalities
\[
 1/1.618710<T\le\min\{(1+p_*)/2,1-3p_*/2\}-e
\]
give $p_*<.254815$. At the additional low choice,
\[
 p_*=b=y+z\in[.236220,.266600],\quad
 T\le.617770<(1+p_*)/2-e,\quad T+3p_*/2\le.999997<1-e .
\]

\proofstep{Widths}
For $T=W_j$ put $v_0=2T-1$. Recall from \cite[Section~4]{G} that
\[
 \begin{aligned}
 E_j&=\max\bigl(\{2y\}\cup\{
 \textstyle\sum_{2\le k<i}t_k+2t_i:4\le i<j\}\bigr),\\
 W_j&=\min\{\Theta,(32.742-23t_j)/53,.6234-t_j/2,1-E_j\}.
 \end{aligned}
\]
If $v_0\le x$, take the singleton of mass $x$ and use the full
squares. Otherwise put $x$ in $U$ and take $D=1$.
For positions $2,\ldots,j-1$ impose the bounds $A_1,T-v_0-A_1$
on $Q,R$. They sum to $1-T\ge E_j$, so only position three
requires verification. For $j>3$ the third cube and $T\le\Theta$
give
\[
 y+2z\le
 \begin{cases}
 T-x-z\le 1-T,&x+z\ge v_0,\\
 x+2z<3v_0/2<1-T,&x+z<v_0 .
 \end{cases}
\]
In the second case $2z\le x+z<v_0$.

For the remaining positions use also $U$, with bound $v_0$.
If the three bounds hold throughout, let $s$ be the final sum
in $U$ and put $\widetilde T=T-v_0+s$. Then
\[
 s\le v_0,\qquad v\le\widetilde T-A_1,\qquad
 2\widetilde T-s=1-v_0+s\le1.
\]
Otherwise let $t$ be the first size exceeding all three
remaining bounds. Put it in $U$ and denote the resulting sum
by $s$. For the preceding sums $q,r$ in $Q,R$ the full square gives
\[
 q+t>A_1,\qquad q+r+s+t\le T,\qquad r<T-A_1-s.
\]
Assign all further factors to $Q,R$ with bounds $A_1,T-A_1-s$
by the full squares.

Here $\widetilde T=T$ and
\[
 v_0<s\le v_0+t_j\le .2468
\]
by the width ceiling $.6234-t_j/2$. In either case use
\eqref{dl:diag} with $\widetilde T$ and $p_0=s$. The last
two upper bounds follow as for $L_+$. This also proves the
width assertion at rank eight.
\end{proof}

\subsection{Passage to integer coefficients}\label{dl:transfer}

\sectionopening{In this subsection, we pass from the exponents
in Section~\ref{dl:place} to the integer moduli of
\cite[Section~16]{L}. The distribution argument is independent
of the angular weight in Section~\ref{amp:data}.}

\begin{proposition}\label{dl:products}
For each fixed smooth majorant in \cite[Sections~5--6 and~16]{L},
the discrepancy of the complete products with the levels of
Section~\ref{sub:actual-data} is $O_A(N(\log N)^{-A})$ for
every fixed $A>0$ after the common contraction of
Section~\ref{dl:place}.
\end{proposition}
\begin{proof}

Take $\mu>0$ smaller than one tenth of the available margins
and of $\kappa_0$. Choose the small-prime support exponent
$\omega$ sufficiently small in terms of those margins, and
then $h>0$ sufficiently small in terms of $\omega$. The number
of rough positions is at most $(5/8)/h$. At fixed $h$ take
the mesh sufficiently fine and finally $N$ large. Place the
entire small-prime factor of support $N^\omega$ in $Q$.
For ranks zero through two the total exponent is at most
$2\rho+\omega+o(1)<.41$ and the large sieve proof applies
directly for medium variables.

For fixed input lengths subdivide the average in
\cite[Section~16]{L} by the retention inequalities, the
formula attaining the last level and the assignment to
$Q,R,U,D$. The formula is fixed on each piece, although
its value can vary. For fixed $h$ this is a finite subdivision.

In each mesh interval let $m_i$ count the factors of group $i$,
$1\le i\le4$, and put $m=\sum_i m_i$. Form unordered squarefree
products in each group. For $m$ distinct primes, exchangeability
gives the number of allocations and the coefficient of each,
respectively,
\[
 \binom{m}{m_1,m_2,m_3,m_4},\qquad
 \frac{\prod_i m_i!}{m!}.
\]

In the discrepancy only,
the restriction of distinctness between roles may be dropped,
since the resulting error is at most
\[
 N^{o(1)}\sum_{\substack{l\le N^{.64}\\
                 p^2\mid l\ \mathrm{for\ some\ prime}\ p\ge N^{\lambda h}}}
 (N/l+1+N/\varphi(l))
 \ll (N+N^{.64})N^{-\lambda h+o(1)} .
\]
The small and rough factors have disjoint prime support.
The remaining allocations have bounded multiplicity for fixed
$h$. All lengths may now be subdivided independently as in
Lemma~\ref{dl:criterion}. The mesh contributes $O_h(\Delta)$
to each exponent, the small polynomial $O(\omega)$ and the
dyadic lengths and change of logarithmic scale $o(1)$.
This proves~\eqref{dl:four} with the same $\mu$ throughout,
after reducing $\mu$ once if necessary.

Use Heath-Brown's identity~\cite{HB} of order three and
the smooth separation of~\cite[Sections~5--6 and~16]{L}. Each complete
product has between two and eighteen prime factors. On the
majorant each prime exceeds $N^{.035}$ and the resulting
dyadic product $X$ satisfies $N(\log N)^{-B}\ll X\ll N$
for some fixed $B$. Take $6\kappa_0<.0275$ and
$108\kappa_0+.96<1$. For a variable of exponent in
$[\kappa_0,1/3+\epsilon_0]$ use the rough sequence on that
variable for $\alpha$. The cutoff $z$ of~\cite{L} lies
between $z_0$ and $z_0^2$. The exact identities
\[
 {\bf1}_{P^->z}=1*(\mu_{\rm Mob}{\bf1}_{P^+\le z}),\qquad
 \mu_{\rm Mob}{\bf1}_{P^->z}=\mu_{\rm Mob}*{\bf1}_{P^+\le z}
\]
give~\eqref{dl:sw}, with $\mu_{\rm Mob}$ the M\"obius function.
Indeed put $Z=X^{1/\log\log X}$ and $\sigma=1/\log z$.
By Rankin's argument,
\[
 \sum_{\substack{d>Z\\P^+(d)\le z}}\frac1d
 \le Z^{-\sigma}\prod_{p\le z}(1-p^{\sigma-1})^{-1}
 \ll \exp(-c_1(\log\log X)^2)
\]
for an absolute $c_1>0$. For $d\le Z$ use complete character
periods for the constant sequence and Siegel--Walfisz for
the M\"obius function as in \cite[Section~10.3]{DL}.
The remaining length is $\gg X^{\kappa_0-o(1)}$ and
$\sum_{d\le Z}1/d\ll\log X$. Partial summation handles the
logarithm and the twists. The divisor bounds for the
complementary convolution, dyadic subdivision and Fourier
separation introduce only fixed powers of $\log X$, absorbed
by the arbitrary saving.

In the absence of a medium variable there are exactly two
long unrestricted variables. Each original prime requires at
least one by $6\kappa_0<.035$ and three would make the total
exponent too large. The sharp M\"obius factors have exponent
at most $1/3+o(1)$. Removing roughness on these two variables
uses the same divisor truncation, with Cauchy's inequality and
the shifted divisor moments of~\cite{L}. The removed divisors are $\le X^{o(1)}$. A multiplier not
coprime to $l$ gives zero in both terms. For a unit multiplier
use the two-variable Poisson calculation in \cite[Section~6]{L}.
The two frequency axes cancel against the coprime mean.
The Weil bound~\cite[Corollary~11.12]{IK} yields
$N^{o(1)}\sqrt l$ for each $l$. Thus, apart from the arbitrary
logarithmic saving, the total is
\[
 \ll N^{108\kappa_0+o(1)}
       \sum_{l\le N^{.64}}\sqrt l
 \ll N^{108\kappa_0+.96+o(1)} .
\]
\end{proof}

These arguments establish the discrepancy estimates used in
the finite sieve realization for every fixed smooth majorant.
The original coefficient, with all distinctness restrictions,
is used in the pointwise inequality and the density computation.
The choices in the proof of placement affect only the evaluation
of its discrepancy. Thus the limiting argument of
\cite[Propositions~16.9--16.10]{L} applies with the new level
rules and the common depth bound.

\section{The range of necessary bilinear tests}\label{dl:range}

\sectionopening{In this section, we group short variables in the
argument of Section~\ref{dl:transfer}. For fixed input exponent
$\nu\le1/3$, we reduce the two alternatives of
\cite[(79)--(80)]{DL} to the same four inequalities.}

Let $s=\sum_i t_i\le 5/8$ denote the total size of the auxiliary
factors in a retained term before contraction, with each
$t_i\le .19998$. For a given $\nu$ write $q$ for the sum
of a subset of their sizes and put $v=s-q$. Give each
remaining size a digit $0,1,2$ and write $p_0$ for the sum
with these multiplicities. Consider the inequalities
\begin{equation}\label{dl:nominal}
 q\le\nu,\qquad p_0\le2/7,\qquad
 2(\nu+v)\le 1+p_0,\qquad \nu+v+3p_0/2\le1 .
\end{equation}

\begin{lemma}\label{dl:grouping}
For $1/2<s\le5/8$ put
\[
 a(s)=\min\{1/6,1-3s/2\}.
\]
Suppose either $s\le1/2$ or, for every $\nu\in[a(s),1/3]$,
some assignment satisfies \eqref{dl:nominal}. Then the estimate
of Proposition~\ref{dl:products} holds after a common contraction
$\lambda<1$ sufficiently close to one. The strict margins in
the exponents are uniform in the nominal list for fixed $\lambda$.
\end{lemma}

\begin{proof}
For $s\le1/2$ use the large sieve part of
Lemma~\ref{dl:criterion} on any single medium variable as in
Section~\ref{dl:transfer}, taking $108\kappa_0+.96<1$.
In the absence of such a variable that section already proves
the result by completion. In either case choose the errors
in the modulus exponent smaller than $(1-\lambda)/10$.

Let $s>1/2$, $0<\epsilon_0<\min\{10^{-4},(1-\lambda)/100\}$.
Write the lengths in a dyadic term of the order-three identities
as $X^{b_i}$, where
\[
 X=\prod_i X^{b_i},\qquad b_i\ge0,\qquad
 \sum_i b_i=1,\qquad \#\{i\}\le108 .
\]
Take a single $b_i\in[a(s),1/3+\epsilon_0]$ if possible.
Otherwise add parts $b_i<a(s)$ in a fixed order until the
sum first reaches $a(s)$. If it does, then the resulting sum
$\nu'$ satisfies
\[
 a(s)\le\nu'<2a(s)\le1/3 .
\]

In either case let $B$ denote the selected set of indices,
$\nu'=\sum_{i\in B}b_i$. The corresponding convolution $\alpha$
is rough and divisor bounded up to logarithmic factors. Since
\[
 \max_{i\in B} b_i\ge a(s)/108\ge 1/1728,
\]
apply the proof of \eqref{dl:sw} to a longest constituent
and sum the others trivially, as in \cite[Section~10.3]{DL}.

Indeed, for any character $\chi$ one has
\[
 \sum_n\alpha_n\chi(n)=\prod_{i\in B}\sum_m\alpha_{i,m}\chi(m),
\]
where $\alpha_{i,m}$ are the separated coefficients. Use the
complementary convolution for $\beta$.

Let $\nu=\min(\nu',1/3)$ and take the assignment of
\eqref{dl:nominal}. Before support errors,
\[
\begin{aligned}
 f&=\nu'-\lambda q\ge (1-\lambda)/16,\qquad
 p=\lambda p_0\le2\lambda/7,\\
 2C_0-1-p&\le-(1-\lambda)/3+2\epsilon_0,\\
 C_0+3p/2-1&\le-2(1-\lambda)/3+\epsilon_0,
 \qquad C_0=\nu'+\lambda v .
\end{aligned}
\]
This gives~\eqref{dl:four} uniformly.

If both choices fail, then
\[
 \sum_{b_i<a(s)} b_i<a(s) .
\]

The remaining $k$ variables satisfy $b_i>1/3+\epsilon_0$, so
$k=1$ or $2$. They are unrestricted apart from roughness and
smooth weights. Remove the roughness as in Section~\ref{dl:transfer}.

Fix the other variables and the divisors from the removal of
roughness. A multiplier not coprime to $l$ contributes zero.
For a unit multiplier, the bounds per modulus are
\[
 \ll X^{o(1)}
 \begin{cases}
 1,&k=1,\\
 \sqrt l,&k=2.
 \end{cases}
\]
For $k=1$ the error in a reduced class relative to the
integral divided by $l$ is at most the supremum plus total
variation, uniformly in the class. The same bound holds
for the coprime mean. For $k=2$ apply the Poisson estimate
in the proof of Proposition~\ref{dl:products}.

The divisors just introduced are of size $X^{o(1)}$.
If the errors in the modulus exponent are at most
$\varepsilon<(1-\lambda)/10$, the resulting sum, apart from
arbitrary logarithmic errors, is
\[
 \ll X^{a(s)+3(\lambda s+\varepsilon)/2+o(1)}
   \le X^{1-3(1-\lambda)/4+3\varepsilon/2+o(1)} .
\]

All the selections, including the one using $a(s)$, may be
made on the nominal list for a given collection of input
lengths. The finite splitting and order of parameter choices
in Section~\ref{dl:transfer} therefore apply.
\end{proof}

\begin{lemma}\label{dl:equivalence}
Let $1/2<s\le5/8$, $0<\nu\le1/3$. In \cite[(81)]{DL} take
$d=1$, a common group $Q$ and two factorizations of the
remaining product into subproducts of the given factors.
If (78) and either (79) or (80) hold with $\eta=0$, then
some assignment satisfies \eqref{dl:nominal}.

Conversely, if $\nu$ is bounded away from zero, then
\eqref{dl:nominal} suffices for the distribution estimate
after contraction and sufficiently small support errors,
by (79) or the large sieve.
\end{lemma}

\begin{proof}

In the two representations count each factor by the number
of times it is used on the sides of lengths $I$ and $J$.
This gives digits $0,1,2$ and $p_0=\log_X(IJ)$ at the
nominal exponents. In either case (78) gives $q\le\nu$.
Write $C=\nu+v$. In (80) we have $v\le p_0\le1/4$.
Consequently
\[
 2C-p_0\le2\nu+v\le11/12,\qquad
 C+3p_0/2\le 1/3+1/4+3/8=23/24.
\]
In (79) the first two conditions give
$2C\le1+p_0$ and $C+3p_0/2\le1$.
If $p_0>2/7$, then $C<4/7$. Put $b=[2C-1]_+<1/7$.
Select copies with sum $p'_0$ satisfying
\[
 b\le p'_0\le 2/7.
\]
For $b=0$ use the empty set. Otherwise one copy of size at
least $b$ suffices, since each size is below $2/7$.
If all copies are smaller, add them until their sum first
reaches $b$. Then $p'_0<2b$. Replacing $p_0$ by $p'_0$
preserves both required inequalities.

The converse follows by the contraction calculation in
Lemma~\ref{dl:grouping}, with $(1-\lambda)\nu$ in the
lower bound for $f$.
\end{proof}

For a fixed finite list the necessity also holds in the limit
$\lambda\uparrow1$ as all support errors tend to zero. Indeed
one can pass to a subsequence with a constant assignment.
Lemma~\ref{dl:equivalence} concerns only the two direct
factorizations at fixed $\nu$.

\section{Choosing the input factors after the dyadic decomposition}
\label{univ:section}

\sectionopening{In this section, we extend Section~\ref{dl:range}
to products of input variables of exponent $0<\nu<1/2$.
For the application of Dai and Li~\cite[Proposition~7.1]{DL}
we reduce the choice to partitions of $1$ into at most five
parts. Section~\ref{univ:integer} gives the uniform estimate
for integer coefficients.}

\subsection{The finite test}\label{univ:test}
\sectionopening{In this subsection, we give two sufficient
conditions for the distribution estimate of
Section~\ref{dl:transfer}. Each permits completion in one or
two variables, with a choice of bilinear sums in the other cases.}

Let $\mathbf t=(t_i)$ be the list of auxiliary exponents,
$s=\sum_i t_i$ and $H=5/8$. We require $s\le H$ and accept
every list with $s\le1/2$. For $1/2<s\le H$ use the following
condition, denoted by $\mathcal D_{\rm in}$.

Take every ordered partition
\[
 b_1\ge\cdots\ge b_k\ge0,\qquad \sum_{i=1}^k b_i=1,\qquad
 1\le k\le5,\qquad b_{k-1}+b_k\ge1/3\quad(k\ge2).
\]
At least one of the following alternatives must hold.
\begin{enumerate}
\item $b_1\ge s$.
\item $k\ge2$, $b_2>1/3$ and $b_1+b_2\ge3s/2$.
\item Some subset of the parts has sum $0<\nu<1/2$
      for which one of the assignments below exists.
\end{enumerate}
In the last alternative choose a subset of the auxiliary list
$\mathbf t$ with sum $q\le\nu$ and put $v=s-q$.

For the first assignment give the complementary factors
digits $0,1,2$ with weighted sum $p$. Require
\begin{equation}\label{univ:79}
 p\le 2/7,\qquad 2(\nu+v)\le1+p,\qquad \nu+v+3p/2\le1.
\end{equation}
For the second assignment choose a subset of the complement
with sum $j$ and require
\begin{equation}\label{univ:80}
 \begin{gathered}
 v+j\le1/4,\qquad 3v+j\le1/2,\qquad s+\nu-j\le1,\\
 \min\{E_2,E_*\}\le0,\qquad
 E_2=\nu/2+2v+q/2-3/4+[2\nu+v+j-1]_+/2,\\
 E_*=3v/2+5j/4-1/4 .
 \end{gathered}
\end{equation}
We use either \eqref{univ:79} alone or the union of
\eqref{univ:79} and \eqref{univ:80}. The notation
$\mathcal D_{\rm in}$ applies to either choice made throughout.
In \eqref{univ:80} we use the first alternative of
\cite[(80)]{DL} and a sufficient condition for the starred
inequality. Indeed, for $f=\nu-q=\nu+v-s$,
\[
 v+f/2+5j/4-\nu/2=E_*-(s-1/2)/2 .
\]
At fixed $\nu$, contraction by $r$ multiplies the left side by
$r$, so equality may persist for the original starred inequality.
Similarly the expression $v+3f/4+5j/4-\nu/2$ becomes
\[
 r(v+3f/4+5j/4-\nu/2)+(1-r)\nu/4 .
\]
Both expressions may increase on deleting a factor of $Q$.
These facts account for the stronger condition in \eqref{univ:80}.

\begin{lemma}\label{univ:reduction}
The test is unchanged if all finite ordered partitions
of~$1$ are used. At each fixed length of $\mathbf t$ it is
a computable finite union of closed rational polyhedra.
It is preserved by permutation, deletion, decrease, splitting
and adjunction of zeros in the auxiliary list.
\end{lemma}
\begin{proof}
In any failing input partition merge two of the smallest parts
if their sum is at most $1/3$. The parts greater than $1/3$
are unchanged. Neither completion can become possible, and
each subset sum of the new partition was already available.
Iterate. At six or more parts the two smallest sum to at most
$1/3$. Thus any failure occurs also among the stated partitions.

At fixed input partition the strict tests on $b_2$ and $\nu$
are independent of $\mathbf t$. The remaining alternatives are
closed in $\mathbf t$, including the convention for $s\le1/2$.
Intersection over the partitions preserves closedness.
Elimination of the bounded real quantifiers in linear
inequalities gives finitely many rational polyhedra with
possibly open faces. Each can be replaced by its closure.

Decreasing complementary mass by $d$ decreases $p$ by at
most $2d$ in \eqref{univ:79}. In \eqref{univ:80} use
$s-j=q+(v-j)$ and monotonicity of the other expressions in
$q,v,j$. A split factor gives each of its parts the same role.
The remaining assertions follow directly.
\end{proof}

\subsection{Uniformity at the boundary}\label{univ:uniform}

\sectionopening{In this subsection, we make the strict
inequalities on $\nu$ in Section~\ref{univ:test} uniform
under contraction. The constants are independent of
the length of $\mathbf t$.}

\begin{lemma}\label{univ:cells}
Put $\theta=1/3600$. For $0<r<1$ each tested input partition
admits a decomposition
\[
 \mathbf b=r\mathbf z+(1-r)\mathbf w
\]
into two tested partitions of the same length $k$. If $k\ge2$ and $z_2>1/3$
then $b_2>1/3$. For every subset $A$ with
$0<z_A=\sum_{i\in A}z_i<1/2$, its sum $w_A$ satisfies
\[
 \theta\le w_A\le1/2-\theta .
\]
\end{lemma}
\begin{proof}
Subdivide the polytope in Section~\ref{univ:test} by
$b_A=1/2$ and, for $k\ge2$, $b_2=1/3$. In a closed cell
containing $\mathbf b$, Carath\'eodory's theorem gives
\[
 \mathbf b=\sum_{\ell=1}^m c_\ell P_\ell,\qquad
 c_\ell\ge0,\quad \sum_\ell c_\ell=1,\quad m\le k\le5 ,
\]
since the cell has dimension at most $k-1$. Each vertex
$P_\ell$ solves a nonsingular system $MP_\ell=y$ with
$M_{ij}\in\{0,\pm1\}$ and $6y\in\mathbb Z^k$. Thus
\[
 D_\ell P_\ell\in\mathbb Z^k,\qquad
 D_\ell=6|\det M|\le6k!\le720,\qquad 2\mid D_\ell .
\]
By continuity choose $u$ with
\[
 d_\ell=\min\{c_\ell/(1-r),u\},\qquad
 \sum_\ell d_\ell=1,\qquad u\ge1/m.
\]

Take
\[
 \mathbf w=\sum_\ell d_\ell P_\ell,\qquad
 \mathbf z=\sum_\ell\frac{c_\ell-(1-r)d_\ell}{r}P_\ell.
\]
These lie in the same cell. Each vertex used with positive
weight in $\mathbf z$ has weight at least $1/5$ in $\mathbf w$.
For a subset as in the statement all vertex sums are at most
$1/2$. Among the vertices used in $\mathbf z$, at least one
sum is positive and at least one is below $1/2$. Their respective
distances from the endpoints are at least $1/720$. This gives
the two asserted bounds. The assertion on $b_2$ follows from
the common cell.
\end{proof}

\begin{proposition}\label{univ:stability}
With $\alpha=1/4096$ one has
\[
 \mathcal D_{\rm in}(\mathbf t)\ \Longrightarrow\
 \mathcal D_{\rm in}(r\mathbf t+\mathbf u),\qquad
 0<r<1,\quad u_i\ge0,\quad \sum_i u_i\le\alpha(1-r).
\]
\end{proposition}
\begin{proof}
Write $d=1-r$, $\delta=\alpha d$. We may suppose the new
total exceeds $1/2$, so $s>1/2$. For a given $\mathbf b$
use Lemma~\ref{univ:cells} and test $\mathbf t$ at
$\mathbf z$. Either completion persists since $w_1\ge1/5$
and $w_1+w_2\ge2/5$ when $k\ge2$. Otherwise let $\nu=z_A$,
$a=w_A$ and $\nu'=b_A=r\nu+da$. Keep every assigned role.
Since $\theta\le a\le1/2-\theta$,
\[
 \nu'-q'\ge r(\nu-q)+\theta d-\delta>0,\qquad
 \theta d\le\nu'\le1/2-\theta d .
\]
In \eqref{univ:79} we obtain
\[
 \begin{aligned}
 rp\le p'&\le2r/7+2\delta<2/7,\\
 2(\nu'+v')-1-p'&\le-2\theta d+2\delta,\\
 \nu'+v'+3p'/2-1&\le-d/2+4\delta .
 \end{aligned}
\]
For \eqref{univ:80} use $v'\le rv+\delta$, $j'\le rj+\delta$
and $j'\ge rj$. Hence
\[
 v'+j'\le r/4+2\delta,\quad
 3v'+j'\le r/2+4\delta,\quad
 s'+\nu'-j'\le r+d/2+\delta .
\]
The function $E_2$ is convex and $E_2(a,0,0,0)\le-1/2$.
Since $[x+y]_+\le[x]_++y$ for $y\ge0$,
\[
 E_2'\le rE_2-d/2+7\delta/2,\qquad
 E_*'\le rE_*-d/4+11\delta/4 .
\]
Hence $\min\{E_2,E_*\}\le0$ implies $\min\{E_2',E_*'\}<0$.
All required inequalities follow from $\delta=d/4096$.
\end{proof}

\subsection{Realization on the integers}\label{univ:integer}

\sectionopening{In this subsection, we apply the bounds of
Section~\ref{univ:uniform} with $\mathbf u=0$. We account
for the dyadic endpoints of the truncated M\"obius factors
before grouping the variables.}

\begin{proposition}\label{univ:realization}
The complete-product discrepancy in Section~\ref{dl:transfer}
holds after a common contraction $\lambda<1$ sufficiently
close to one for every retained list passing
$\mathcal D_{\rm in}$. At fixed $\lambda$ the exponent margins
are independent of the length of the list.
\end{proposition}
\begin{proof}
Use the smooth dyadic decomposition, order-three identities
and roughness restrictions in Section~\ref{dl:transfer}.
The product of the input lengths is $X$, and their exponents
to base $X$ sum to one. The case $s\le1/2$ is as in
Lemma~\ref{dl:grouping}. Otherwise cap each truncated
M\"obius exponent at $1/3$ for purposes of the test, adding
the total excess to any one unrestricted variable, for
instance a logarithm factor. The change is $o(1)$ since
there are at most $108$ variables and the sharp endpoints
are at most $X^{1/3+o(1)}$. Do not change the actual sums.
Every adjusted exponent above $1/3$ now belongs to an
unrestricted variable. A variable exactly at $1/3$ need
not be unrestricted.

Merge parts as in Lemma~\ref{univ:reduction}. For the resulting
$\mathbf b$ use Lemma~\ref{univ:cells} with $r=\lambda$
and test $\mathbf t$ at $\mathbf z$. Put $d=1-\lambda$.
If a completion applies, the corresponding one or two
largest adjusted exponents are unchanged by merging and
belong to unrestricted variables. Their sum exceeds
$\lambda s$ or $3\lambda s/2$ by at least $d/5$ or $2d/5$,
respectively. Thus the progression summation or two-variable
Poisson bound of Lemma~\ref{dl:grouping} gives a power
saving after sufficiently small support errors.

In the remaining case take the product of the original
variables represented by the chosen subset of $\mathbf b$.
Writing $\nu'$ for its exponent and $\beta_i$ for those of
its constituents, we have
\[
 \theta d+o(1)\le\nu'\le1/2-\theta d+o(1),\qquad
 \max_i\beta_i\ge\nu'/108\ge\theta d/216
\]
for sufficiently large $N$.

Apply \eqref{dl:sw} to this factor and use multiplicativity
and trivial bounds for the others. All factors are rough.
The complementary product has the same divisor bounds as
in Lemma~\ref{dl:grouping}. In Lemma~\ref{dl:criterion}
the upper bound $1/3+\epsilon_0$ on the input exponent
can be replaced by $1/2$ in the bilinear estimate itself.
Indeed the large sieve bound there only needs both input
lengths at least $X^{\kappa_0}$ up to fixed factors, and
\cite[(78)--(83)]{DL} allows the shorter length up to
$X^{1/2}$. The derivation of (79) from \eqref{dl:four}
uses no smaller upper bound.

Prior to support errors the estimates of
Proposition~\ref{univ:stability} apply with $\delta=0$
and $f\ge\theta d$. Choose all exponent errors smaller
than $\theta d/1000$ in each of the finitely many length
parameters. For \eqref{univ:79} use Lemma~\ref{dl:criterion}.
For \eqref{univ:80} let $t$ be the actual modulus
exponent. If $t<1/2-\theta d/10$, use the large sieve
in the same lemma. Otherwise, in the notation of Dai and Li,
\[
 v-f=t-\nu'>\theta d/2,\qquad f\ge0,\quad i=v>\theta d/2.
\]
The preceding estimates give (78) and either the first or
the starred alternative of (80) with a fixed margin.
For the latter choose $\eta<\theta d/8$ sufficiently small,
so that $2\eta<f/2$, and use
\[
 \begin{aligned}
 v+f/2+5j/4-\nu'/2
 &=E_*-(t-1/2)/2\\
 &\le-d/4+\theta d/20+O(\theta d/1000).
 \end{aligned}
\]

The two representations take $I=V$ and the selected
subproduct of exponent $j$ for $J$. In the first, put the
entire inner product on the side of length $I$ and the
identity on the other side. In the second separate the
chosen subproduct from its complement. Both have rank
at most one, and the inner coefficient is independent of
the group $Q$.

For each fixed set of separated input lengths all choices
use the nominal sieve tuple. One can order the finitely
many candidate subsets and assignments and choose the
first successful one. Split the expectation into these
finitely many possibilities at fixed lower cutoff, with
the factorials, distinctness error and small-prime factor
as in Section~\ref{dl:transfer}. There is no extra interval
restriction on a product of different roles. The same
choice of support errors works for all input lengths.
The number of subdivisions is bounded by a fixed power
of $\log X$ for fixed sieve parameters. Thus (83) and
the large sieve supply the required arbitrary logarithmic
saving.
\end{proof}

\subsection{Comparison with the previous tests}\label{univ:compare}

\sectionopening{In this subsection, we compare the assignments
of Section~\ref{univ:test} with those of Section~\ref{dl:range}.
The two necessary values of $\nu$ below enter the lower
bounds in Section~\ref{univ:loss}.}

\begin{lemma}\label{univ:forced}
Each list allowed by Lemma~\ref{dl:grouping} passes
$\mathcal D_{\rm in}$ using \eqref{univ:79} alone.
Another sufficient condition is that \eqref{univ:79}
hold for each $\nu\in[15/64,15/32]$ with a possibly
different assignment. Conversely every accepted list
of total $s>1/2$ admits \eqref{univ:79} at both
$\nu=1/3$ and $\nu=1/4$, even if \eqref{univ:80}
is permitted.
\end{lemma}
\begin{proof}
For the first assertion use the grouping in
Lemma~\ref{dl:grouping} on the input partition itself.
For the second take any part in the indicated interval
or sum smaller parts until reaching its lower endpoint.
If neither succeeds, one or two parts exceed $15/32$.
With just one, it exceeds $1-15/64>H$.
With two, their sum exceeds $15/16=3H/2$.
Finally take three or four equal parts. Neither completion
applies and the only positive subset sum below $1/2$
is $1/3$ or $1/4$, respectively.
If \eqref{univ:80} holds there, give the factors of $j$
digit two and the rest of the complement digit one.
Then $p=v+j\le1/4$, $2(\nu+v)-p\le11/12$ and
$\nu+v+3p/2\le23/24$.
\end{proof}

\begin{proposition}\label{univ:example}
The list $(190,177,84,84)/1000$ satisfies $\mathcal D_{\rm in}$
using \eqref{univ:79} alone but fails the condition of
Lemma~\ref{dl:grouping}. These assertions persist in a
neighborhood of the list among ordered sizes.
\end{proposition}
\begin{proof}
In units of $1/1000$ the following assignments cover
$[15/64,15/32]$. The last line gives the right endpoint
of the interval starting at $q$, obtained by subtracting
$s-q$ from $\min\{(1+p)/2,1-3p/2\}$.
\[
\begin{array}{c|rrrrrrr}
 q&177&190&261&274&345&367&451\\
 p&252&252&190&261&190&252&168\\
 \text{endpoint}&264&277&321&347.5&405&454&500
\end{array}
\]
The intervals overlap strictly, so Lemma~\ref{univ:forced}
applies. Conversely $s=.535$ and $a(s)=1/6$.
At $\nu=1/6$ the only possible $q$ are $0$ and $.084$.
The first gives $\nu+v>5/8$. The second requires
$.235<p<.255$, impossible on $(.190,.177,.084)$.
Thus the grouped condition in Lemma~\ref{dl:grouping}
fails. All these comparisons are strict and involve only finitely
many assignments, proving the neighborhood assertion.
\end{proof}

In Proposition~\ref{univ:example} keep the fourth size equal
to the third. At lower cutoff $h=.08$ the enlarged
rule can retain each such triple with all even extensions
and omit the fifth terms. Its literal odd value is
$(1-\log(t_3/h))/h>0$. In the former class each such
triple must be omitted by the mandatory fourth extension.
This comparison at fixed $h$ does not imply distinct limits
as $h$ tends to zero.

Lemma~\ref{univ:reduction} and
Proposition~\ref{univ:stability} provide the hypotheses
of the finite optimization for arbitrary odd omissions
with $\alpha=1/4096$. At fixed auxiliary cutoff $h$ the
rank is at most $\lfloor H/h\rfloor$, independently of
the input partition. The test includes every choice of
an input subset with exponent in $(0,1/2)$ for
\eqref{univ:79} or \eqref{univ:80} and the two indicated
completions, requiring success on every input partition.
It makes no necessity assertion for a more restricted
family of dyadic inputs, other dispersion estimates or
additional applications of (80).

\paperpart{The fixed upper sieve}
\section{The limit of the fixed product recurrence}\label{sec:actual}

\sectionopening{In this section, we determine the limit of the upper sieve
of \cite[Section~4]{G} as the lower cutoff tends to zero.
Section~\ref{sec:clip} separates the terms with level above $T_*$.}
\subsection{The levels and the recurrence}\label{sub:actual-data}
\sectionopening{In this subsection, we recall the levels of
\cite[Section~16.1, pp.~82--85]{L} and \cite[Section~18.1, p.~48]{C},
with the changes of \cite[Section~4.1]{G}. We give the uniform lower
bound needed in Section~\ref{sub:actual-main}.}
Put
\[
 \rho=.19998,\qquad\Theta=.61795,\qquad e=1/480000,\qquad
 T_*=1/1.618710,\qquad T=5/8.
\]
For $\rho>t_1\ge\cdots\ge t_j>0$ put
\[
 S_j=\sum_{i\le j}t_i,\qquad
 d\omega_j=\prod_{i\le j}\frac{dt_i}{t_i}.
\]
Write $D_j$ for the current level, with $D_0=D_1=D_2=\Theta$.
A term extending a retained term is itself retained if and only if
\[
 j\equiv0\pmod 2\qquad\text{or}\qquad S_j+2t_j<D_j.
\]
Denote by $\mathcal E_j$ the set of first failures at $j$ and by
$\mathcal C_8$ the set retained through eight. Since $3\rho<\Theta$,
$\mathcal E_1=\varnothing$.

For $3\le j\le8$ the original levels are
\[
\begin{aligned}
 L(b)&=\min\{\Theta,(1+b)/2-e,(121/64-3b)/2-e,(105/64-2b)/2-e\},\\
 L_+(b)&=\min\{\Theta,(1+b)/2-e,(9.742-23b)/7\}\quad(b\le.2468),\\
 E_j&=\max\bigl(\{2t_2\}\cup
     \{\textstyle\sum_{2\le\ell<i}t_\ell+2t_i:4\le i<j\}\bigr),\\
 W_j&=\min\{\Theta,(32.742-23t_j)/53,.6234-t_j/2,1-E_j\}.
\end{aligned}
\]
For $L,L_+$ use $b=\sum_{i\in J}t_i$ with
$J\subseteq\{1,\ldots,j\}$. At $j=3$ put $(x,y,z)=(t_1,t_2,t_3)$.
For $d=\sum_{i\in J}2^{i-1}\in\{1,3,5,6,7\}$ require
\[
 \max(2x,x+2y)<D,\qquad
 \begin{cases}
 x+z+2y<D& (d=5),\\
 y+z+2x<D& (d=6)
 \end{cases}
\]
at the proposed level $D$. For $W_3$ require only the first inequality.

For $4\le j\le8$ take all $J\ni j$ and require
\[
 S_{i-1}+2t_i<D\quad(1\le i\le j),\qquad
 b+\sum_{\ell<i,\ \ell\notin J}t_\ell+2t_i<D\quad(i\notin J,\ i\le j).
\]
For $W_j$ require only the first family. Take the maximum of all
passing levels, including the preceding level for $j\ge4$. In particular,
\[
 L(b)\le233/384,\qquad \max\{L_+(b),W_j\}\le32.742/53<T_*.
\]

Before testing retention we allow the following changes.
For $3\le j\le6$, test all $a\in\{0,1,2\}^j\setminus\{0\}$,
with $a_j>0$ if $j>3$. Put
\[
 b_a=\sum_{a_i>0}t_i,\qquad p_a=\sum_i a_it_i,\qquad
 L_a=\min\bigl((1+p_a)/2-e,1-3p_a/2-e\bigr).
\]
For a switch above $T_*$ require $L_a>T_*$ and
\[
 S_{i-1}+2t_i<L_a\quad(1\le i\le j),\qquad
 b_a+\sum_{\ell<i,\ a_\ell=0}t_\ell+2t_i<L_a
 \quad(a_i=0,\ i\le j).
\]
Take the largest passing level if it exceeds every preceding switch.
Resolve ties in a fixed order.
At $j=3$ alone, if no such choice exists and the original maximum
fails the retention inequality, also allow $a=(0,1,1)$ at
\[
 s=t_2+t_3\in[.236220,.266600],\qquad
 L_s=\min(.617770,.999997-3s/2)
\]
subject to the same two families of inequalities at $L_s$. After a
switch keep the level constant until a higher switch. In every case
$D_j=D_8$ for $j>8$.

Let $F,f$ be the linear sieve functions in the normalization of
\cite[Proposition~16.3]{L}, with $f(s)=0$ for $s\le2$. Put
\[
 \bar G=G/(2e^\gamma),\qquad
 G_{2k}=F,\qquad G_{2k+1}=f.
\]
Fix $0<h<\rho$. At a retained term with $w=t_j\ge h$
($w=\rho$ at the root), put $R=D_j-S_j$. Before contraction the
comparison and literal recurrences of \cite[Proposition~16.3]{L} are
\[
 \begin{aligned}
 B_h(\mathbf t)
  &=\frac{G_j(R/h)}h-\int_h^w B_h(\mathbf t,v)\frac{dv}v,\\
 A_h(\mathbf t)
  &=\frac1h-\int_h^w A_h(\mathbf t,v)\frac{dv}v .
 \end{aligned}
\]
Set $B_h=A_h=0$ at omitted terms.

\begin{lemma}\label{lem:actual-gap}
For retained terms through depth eight one has
\[
 D_j-S_j>\delta_0=1/135 .
\]
On $\mathcal E_j$, $j=3,5,7$, one has
$t_j>\delta_0$.
\end{lemma}

\begin{proof}
Since $\Theta-2\rho>.2$, it suffices to treat $3\le j\le8$.
The singleton $\{1\}$ gives $(1+t_1)/2-e$ at depth three. This is
less than both $.600097\le L_s$ and $T_*$. Thus, writing
$Q_j=D_j-S_{j-1}$, we have
\[
 Q_3\ge\tfrac12-\tfrac32\rho-e>.2.
\]
For $j=3,5,7$ failure implies $t_j\ge Q_j/3$. Otherwise
$t_{j+1}\le t_j<Q_j/3$ and $D_{j+1}\ge D_j$, whence
\[
D_j-S_j>2Q_j/3,\qquad
 D_{j+1}-S_{j+1}\ge Q_j-t_j-t_{j+1}>Q_j/3.
\]
By induction $Q_{2k+3}>.2/3^k$ for $0\le k\le2$, and
$.2/3^3=1/135$.
\end{proof}

\subsection{The literal recurrence with constant continuation}
\label{sub:actual-constant}

\sectionopening{In this subsection, we prove equality in the limit
of the one-sided comparison of \cite[Proposition~16.3]{L} for a constant
level. We apply it at depth eight in Section~\ref{sub:actual-main}.}
Write $A_h^\pm(R,w)$ and $B_h^\pm(R,w)$ for constant continuation,
with $+$ at even terms and $-$ at odd terms. For $R\le2w$ put
$A_h^-(R,w)=B_h^-(R,w)=0$.

\begin{lemma}\label{lem:actual-constant}
For $s=R/w\ge1$,
\[
 \lim_{h\downarrow0} wA_h^+(R,w)=F(s),\qquad
 \lim_{h\downarrow0} wA_h^-(R,w)=f(s).
\]
\end{lemma}

\begin{proof}
For fixed $h$ the unrestricted expansion is absolutely convergent,
since its absolute sum is $h^{-1}\exp(\log(w/h))$. Group the omitted
terms by their first failure $(v_1,\ldots,v_r)$. Summing all
extensions of this failure gives
\[
 \frac1h\sum_{m=0}^\infty\frac{(-\log(v_r/h))^m}{m!}
 =\frac1{v_r}.
\]
Thus at a retained term
\[
 A_h^\pm(R,w)=\frac1w\pm
 \sum_{r\ge1}\int_{\substack{\text{first failure at }r\\v_r\ge h}}
 \frac{1}{v_r}\prod_{i=1}^r\frac{dv_i}{v_i}.
\]
Indeed $r$ is odd in the even case and even in the odd case.
By \cite[Proposition~16.3]{L},
\[
 1\le wA_h^+\le wB_h^+=F(s),\qquad
 f(s)=wB_h^-\le wA_h^-\le1.
\]
As $h\downarrow0$ the integrals increase. Scaling by $w$ gives
limits depending only on $s$. Put
\[
 E(s)=F(s)-\lim_{h\downarrow0}wA_h^+,\qquad
 O(s)=\lim_{h\downarrow0}wA_h^--f(s).
\]
Then $O(s)=0$ for $s\le2$. Both errors, finite and limiting, lie
between zero and
\[
 D(s)=F(s)-f(s)=\frac{2e^\gamma}{s}\rho_0(s-1),\qquad s\ge1 .
\]
Indeed the delay equations give $(sD(s))'=-D(s-1)$ for $s>2$
and $sD(s)=2e^\gamma$ on $[1,2]$. For the Dickman function $\rho_0$,
\[
 v\rho_0(v)=\int_{v-1}^v\rho_0(u)\,du\le\rho_0(v-1)
 \quad(v\ge1),\qquad
 \rho_0(v)\le1/\lfloor v\rfloor!.
\]

Subtract the recurrences and put $u=R/v$ in the integral.
The leading differences tend to zero, since they are bounded
in absolute value by $wD(R/h)/h$ after normalization.
Dominated convergence, using $D(u-1)$ on the nonzero ranges,
gives
\[
 sE(s)=\int_{\max(s,3)}^\infty O(u-1)\,du\quad(s\ge1),
 \qquad
 sO(s)=\int_s^\infty E(u-1)\,du\quad(s>2).
\]
The factorial bound gives finite first moments. By Tonelli's theorem,
\[
 \int_1^\infty sE(s)\,ds
 =\int_2^\infty uO(u)\,du
 =\int_1^\infty (u-1)E(u)\,du .
\]
Thus $\int_1^\infty E(u)\,du=0$. The second identity gives
$O=0$ everywhere, and the first then gives $E=0$ everywhere.
\end{proof}

\subsection{The limit and its optimality for the stated choices}
\label{sub:actual-main}

\sectionopening{In this subsection, we compare both recurrences with
constant level $T$ and prove minimality for the choices of
Section~\ref{sub:actual-data}. Section~\ref{sub:actual-compute} bounds
the last integral near $t_8=0$.}

\begin{theorem}\label{thm:actual}
As $h\downarrow0$, both $2e^{-\gamma}B_h(\varnothing)$ and
$2e^{-\gamma}A_h(\varnothing)$ tend to
\[
 \begin{aligned}
 K_{\rm act}
 ={}&\frac4\rho\bar F(T/\rho)
 +4\sum_{j\in\{3,5,7\}}\int_{\mathcal E_j}
       \bar f\left(\frac{T-S_j}{t_j}\right)\frac{d\omega_j}{t_j}\\
 &+4\int_{\mathcal C_8}
 \left\{\bar F\left(\frac{D_8-S_8}{t_8}\right)
        -\bar F\left(\frac{T-S_8}{t_8}\right)\right\}
        \frac{d\omega_8}{t_8}.
 \end{aligned}
\]
All the displayed integrals are absolutely convergent.
This limit is minimal among rules using only the choices in
Section~\ref{sub:actual-data} with the same eligibility conditions,
including the condition of failure of the full original test
for the lower switch.
\end{theorem}

\begin{proof}
Let $C_h$ denote $B_h$ at constant level $T$. Since
$D_j\le T$, the constant rule retains every term retained by the
given rule. Expand $B_h-C_h$ up to the first failure or depth eight.
At each retained term of depth $j<8$, Lemma~\ref{lem:actual-gap}
bounds the leading difference by $D(\delta_0/h)/h$ in absolute
value for $h<\delta_0$. Their total contribution is at most
\[
 \frac{D(\delta_0/h)}h
 \sum_{j=0}^7\frac{\log^j(\rho/h)}{j!}=o(1).
\]
At a first failure the signed difference is
\[
 (-1)^j(0-C_h(\mathbf t))=
 \frac1{t_j}f\left(\frac{T-S_j}{t_j}\right),\qquad t_j>\delta_0.
\]
This includes failure of both rules. At depth eight the two levels
are constant, so \cite[Proposition~16.3]{L} gives
\[
 \begin{aligned}
 0\le B_h(\mathbf t)-C_h(\mathbf t)
 &=\frac{F((D_8-S_8)/t_8)-F((T-S_8)/t_8)}{t_8}\\
 &\le\frac{D(\delta_0/t_8)}{t_8}\quad(t_8\le\delta_0).
 \end{aligned}
\]
The last bound is integrable against $d\omega_8$ by the factorial
estimate. With $C_h(\varnothing)=F(T/\rho)/\rho$ this proves the
assertion for $B_h$.

Expand $B_h-A_h$ instead. Up to depth seven the same error bound
applies, and both values vanish on omitted terms. At depth eight
Lemma~\ref{lem:actual-constant} gives convergence to zero pointwise
with the same integrable bound near zero. Dominated convergence
proves equality of the two limits.

A competing rule may omit a choice or select a smaller passing
level, subject to the same eligibility and continuation conditions.
Write $D'_j,A'_h,B'_h$ for its levels and values. We claim that on
every common retained initial segment the next levels satisfy
$D_{j+1}\ge D'_{j+1}$. Before a switch this follows from the
original maximum. A switch above $T_*$ dominates all original
levels at depths $3$ through $8$. The lower switch is available
only upon failure of the full original maximum, when it is the
only possible way to retain a triple in the absence of a higher
switch. Thereafter eligibility for any higher level depends only
on the initial segment and the level already attained. Induction
gives the claim and hence containment of the retained sets.

To compare the values at the first differing odd term, we show
that at every retained term of depth $3\le j\le8$,
\[
 (-1)^j\left(B_h(\mathbf t)-
   \frac{G_j((D_j-S_j)/t_j)}{t_j}\right)\le0 .
\]
At depth eight we have equality. Compare with constant continuation
at $D_j$ and argue by backward induction. The leading terms cancel.
For $v\in[h,t_j]$ the induction hypothesis and $D_{j+1}\ge D_j$ give
\[
 (-1)^{j+1}\left(B_h(\mathbf t,v)-
   \frac1v G_{j+1}\left(\frac{D_j-S_j-v}{v}\right)\right)\le0.
\]
At an omitted extension both terms vanish by the convention on $f$.
Integration gives the assertion at $j$. Thus if only the competing
rule omits a term, $j$ is odd and \cite[Proposition~16.3]{L} yields
\[
 A_h(\mathbf t)\ge B_h(\mathbf t)\ge
 f((D_j-S_j)/t_j)/t_j\ge0.
\]
On common terms the leading terms for $A_h,A'_h$ agree. Those for
$B_h,B'_h$ are ordered by monotonicity of $F,f$. Backward induction
therefore gives
\[
 (-1)^j(A_h-A'_h)\le0,\qquad (-1)^j(B_h-B'_h)\le0.
\]
Taking $j=0$ and then $h\downarrow0$ proves minimality.
\end{proof}

\begin{corollary}\label{cor:actual-gap5}
Let $K_{\rm rel}$ be the sum of the leading term and the integral
at $j=3$ in Theorem~\ref{thm:actual}. Then
\[
 K_{\rm act}-K_{\rm rel}>8.30\cdot10^{-8} .
\]
\end{corollary}

\begin{proof}
All omitted integrals are nonnegative. Put $a=.085$ and consider
the ordered region
\[
 t_5>a,\qquad \Theta<S_5+2t_5<T .
\]
Since $t_1<T-6a=.115$, the sums $p_{\mathbf a}$ satisfy
\[
 \sum_i a_i\le2\ \Longrightarrow\ p_{\mathbf a}<.230,\qquad
 \sum_i a_i\ge3\ \Longrightarrow\ p_{\mathbf a}>.255.
\]
No high switch is possible, since $L_{\mathbf a}>T_*$ requires
\[
 .23554<p_{\mathbf a}<.25482 .
\]

Moreover,
\[
 t_1+t_2+3t_3
 \le (t_1+t_2+t_3)+\tfrac23(t_1+t_2+t_3)
 <\tfrac53(T-4a)<.5 .
\]
The singleton level exceeds $.5$, so the triple is retained.
Since $D_5\le\Theta$, the first failure occurs at five.
Write $g=T-S_5-2t_5$. Then
$\prod_{i\le5}t_i\le(S_5/5)^5\le.091^5$ and $T-S_5<.2$.
Using $\log(1+w)\ge2w/(2+w)$ and $2<(T-S_5)/t_5<4$, we obtain
\[
 \frac{4\log(1+g/t_5)}{(T-S_5)\prod_{i\le5}t_i}
 \ \ge\ \frac{8g}{.2^2\cdot .091^5}
\]
for the density with respect to ordinary volume. Set
\[
 z_i=t_i-t_{i+1}\ (i<5),\quad z_5=t_5-a,\quad
 q=z_1+2z_2+3z_3+4z_4+7z_5.
\]
Then $g=u-q$, where
\[
 v=\Theta-7a=.02295<q<u=T-7a=.03 .
\]

Since
\[
 \operatorname{vol}\{z\ge0:q<w\}=w^5/(5!\cdot168) ,
\]
\[
 \begin{aligned}
 K_{\rm act}-K_{\rm rel}&\ge
 \frac8{.2^2\cdot.091^5}\int_v^u (u-w)\frac{w^4\,dw}{4!\cdot168}\\
 &=\frac8{.2^2\cdot.091^5}\frac{u^6-6uv^5+5v^6}{6!\cdot168}
 >8.30\cdot10^{-8}.
 \end{aligned}
\]
\end{proof}
Lower sums over other subsets of $\mathcal E_5$ may be added
when the regions are disjoint up to sets of measure zero.

\subsection{Effective enclosures and the exponent}\label{sub:actual-compute}

\sectionopening{In this subsection, we bound the truncation error in
Theorem~\ref{thm:actual} and determine the exponent for the resulting
scalar comparison. Section~\ref{sec:clip} gives a comparison with
the original sieve.}

\begin{proposition}\label{prop:actual-compute}
For each rational $\epsilon>0$ one can compute rational bounds
$K^-\le K_{\rm act}\le K^+$ with $K^+-K^-<\epsilon$.
\end{proposition}

\begin{proof}
For an integer $M\ge4$ the part of the last integral with
$t_8<\delta_0/M$, including the factor $4$, is at most
\[
 \begin{aligned}
 &\frac4{\delta_0\,7!}
 \int_M^\infty \rho_0(r-1)
     \log^7(\rho r/\delta_0)\,\frac{dr}{r}\\
 &\qquad\le
 \frac4{\delta_0\,7!}\sum_{m=M}^\infty\frac{(m+4)^7}{m!}
 \le
 \frac{4(M+4)^7}
 {\delta_0\,7!\,M!\bigl(1-((M+5)/(M+4))^7/(M+1)\bigr)} .
 \end{aligned}
\]
Indeed integration in $t_1,\ldots,t_7$ gives
$\log^7(\rho/t_8)/7!$. Put $r=\delta_0/t_8$. On $[m,m+1]$ we have
$\rho_0(r-1)/r\le1/m!$ and $\log(\rho r/\delta_0)\le4+m$.
The ratio of successive majorants decreases and is at most
$(9/8)^7/5<1$. At $M=32$ the bound is below $3.32\cdot10^{-26}$.

On the remaining compact sets the level inequalities partition each
domain into rational polytopes, with $D_8$ affine on each piece.
Subdivide into rational boxes of side $1/n$. The boxes meeting
a separating hyperplane have total volume $O_M(1/n)$.
Their contribution is $O_M(1/n)$ by
$0\le\bar f(s),\bar F(s)\le1$ for $s\ge1$ and the lower cutoffs.

On each remaining box take endpoint bounds for the affine forms
and the coordinates, and use monotonicity of the sieve functions.
The arguments of $\bar F$ are at least one by the preceding
odd test. Values of $\bar F,\bar f$ at rational endpoints are
computable by the delay equations
\[
 s\bar F(s)=1+\int_3^s\bar f(v-1)\,dv\quad(s\ge3),\qquad
 s\bar f(s)=\int_2^s\bar F(v-1)\,dv\quad(s\ge2).
\]
Starting with $s\bar F(s)=1$ for $1\le s\le3$ and $\bar f(s)=0$
for $s\le2$, use upper and lower sums on successive unit intervals.
By monotonicity these sums converge, and each previous value can
be enclosed with arbitrarily small rational error. Taking $M$
large and then refining the boxes proves the proposition.
\end{proof}

For fixed $S,U$ and $0<\eta<S$, the limiting comparison gives
\[
 S-K_{\rm act}(U-\log b)>\eta
 \quad\Longleftrightarrow\quad
 b>b_\eta:=\exp\!\left(U-\frac{S-\eta}{K_{\rm act}}\right).
\]
One must also have $b/(1+b)>.365$. This equivalence concerns
$h\downarrow0$, $c\to1$ and the fixed weight and levels of
\cite{G}. It leaves open the effect of changing the weight, the
levels, the distribution estimates or the fixed positive cutoff.
A numerical representation bound still requires an upper bound
for $K_{\rm act}$ and the analytic estimates of \cite{G}.

\section{Comparison above the reference level}
\label{sec:clip}

\sectionopening{In this section, we separate the contribution of the
switches above $T_*$ in Theorem~\ref{thm:actual}. The comparison includes
later switches on triples retained only at $L_s$.}

\subsection{Truncating the high levels}\label{sub:clipdef}

\sectionopening{In this subsection, we express the change in
$K_{\rm act}$ as a sum of four nonnegative integrals. We use this
identity in Sections~\ref{sub:clipupper} and~\ref{sub:clipbase}.}
Let $\mathcal B$ denote the original rule of \cite[Section~18.1]{C},
and $\mathcal A$ the rule of Section~\ref{sub:actual-data}.
Write $K(\mathcal P)$ for the
limiting coefficient of a rule $\mathcal P$. For the constant
rule at level $v$ put $K[v]=4\bar F(v/\rho)/\rho$.

For $r=2,\ldots,6$ let $\mathcal A_r$ agree with $\mathcal A$
through depth $r$. If a switch above $T_*$ occurred by depth $r$,
keep the last level thereafter. Otherwise continue the original rule
with the possible change to $L_s$ at three. At the first later
eligible switch above $T_*$ use $T_*$ permanently, testing eligibility
at the proposed level and retention at $T_*$. Thus $\mathcal A_6=\mathcal A$
and $\mathcal A_2$ truncates every high switch at $T_*$. The proof
of Theorem~\ref{thm:actual} gives convergence for each $\mathcal A_r$.

Let $\mathcal V_r$ consist of the tuples reached by $\mathcal A$
at which it changes to a higher level $v>T_*$. Put $u=T_*$ for
the first such switch and $u$ equal to the preceding high level
otherwise. Define
\[
H_r=4(-1)^{r+1}\int_{\mathcal V_r}
 \left\{\bar G_r\left(\frac{v-S_r}{t_r}\right)
       -\bar G_r\left(\frac{u-S_r}{t_r}\right)\right\}
 \frac{d\omega_r}{t_r}.
\]

\begin{lemma}\label{lem:clip}
Every $H_r$ is nonnegative and
\[
 K_{\rm act}=K(\mathcal A_2)-\sum_{r=3}^6 H_r .
\]
\end{lemma}

\begin{proof}
The rules $\mathcal A_{r-1}$ and $\mathcal A_r$ agree through
$r-1$. Outside $\mathcal V_r$ their continuations also agree.
On $\mathcal V_r$ the continuations are constant at $u$ and $v$,
respectively, even if the preceding level was $L_s$. For odd $r$
a failure at $u$ gives $f((u-S_r)/t_r)=0$. For even $r$ the
preceding odd inequality gives $u-S_r\ge t_r$.

Let $K_h$ denote the normalized comparison value at cutoff $h$.
By \cite[Proposition~16.3]{L},
\[
 K_h(\mathcal A_{r-1})-K_h(\mathcal A_r)
 =4(-1)^{r+1}\int_{\mathcal V_r\cap\{t_r\ge h\}}
 \left\{\bar G_r\left(\frac{v-S_r}{t_r}\right)
       -\bar G_r\left(\frac{u-S_r}{t_r}\right)\right\}
 \frac{d\omega_r}{t_r}.
\]
The signed integrand is nonnegative by monotonicity. Letting
$h\downarrow0$ and summing over $3\le r\le6$ proves the identity.
\end{proof}

\begin{corollary}\label{cor:high-sums}
The integrals in Lemma~\ref{lem:clip} satisfy
\[
 \begin{array}{c|r}
r&\text{lower bound for }10^{18}H_r\\\hline
 3&20093104976374111\\
 4&13040336833693500\\
 5&9099223098674308\\
 6&3083439581439755\\\hline
 \text{sum}&45316104490181674
 \end{array}
\]
\end{corollary}

\begin{proof}
The lower sums of \cite[Sections~4--5]{G} integrate only over
reached tuples at levels above $T_*$ and every earlier high level.
Thus the integrals on $(2,4)$ and $(4,6)$ at depth three apply
also to triples omitted by $\mathcal B$. The term $\Delta_0$ of
\cite[Section~4.3]{G} is separate. For the stated bounds use
Propositions~\ref{prop:high3} and~\ref{prop:fourth-direct} for
$r=3,4$ and the sums of Section~\ref{sec:result} for $r=5,6$.
\end{proof}
\subsection{An upper bound on the high contributions}
\label{sub:clipupper}

\sectionopening{In this subsection, we use Lemma~\ref{lem:clip}
to bound the contribution to Theorem~\ref{thm:actual} from tuples
with a switch above $T_*$.}
For $j=3,5,7$ and even $k$ put
\[
 p_j(v)=\frac4{t_j}\bar f\left(\frac{v-S_j}{t_j}\right),
 \qquad
 q_k(d,v)=\frac4{t_k}\left\{\bar F\left(\frac{d-S_k}{t_k}\right)
                     -\bar F\left(\frac{v-S_k}{t_k}\right)\right\}
\]
Let $\mathcal C_k$ denote retention through depth $k$. Write
$\mathcal N_j$ for the set of tuples reached at depth $j$ with
no eligible high choice at any depth through $j$.

\begin{proposition}\label{prop:clipupper}
One has
\[
 \begin{aligned}
 K(\mathcal A_2)-K[T_*]
 &=\sum_{j=3,5,7}\int_{\mathcal E_j\cap\mathcal N_j}
             p_j(T_*)\,d\omega_j
 +\int_{\mathcal C_8\cap\mathcal N_8}q_8(D_8,T_*)\,d\omega_8\\
 &\le \int_{\mathcal E_3\cap\mathcal N_3}p_3(T_*)\,d\omega_3
     +\int_{\mathcal C_4\cap\mathcal N_4}q_4(D_4,T_*)\,d\omega_4 .
 \end{aligned}
\]
The high contributions in Theorem~\ref{thm:actual} satisfy
\[
 \begin{aligned}
 &\sum_{j=3,5,7}\int_{\mathcal E_j\setminus\mathcal N_j}p_j(T)\,d\omega_j
 +\int_{\mathcal C_8\setminus\mathcal N_8}q_8(D_8,T)\,d\omega_8\\
 &\qquad\le K[T_*]-K[T]-\sum_{r=3}^6 H_r
 <.018496403886837079 .
 \end{aligned}
\]
The same bound holds for the integral of $q_6(D_6,T)$
on $\mathcal C_6\setminus\mathcal N_6$.
\end{proposition}

\begin{proof}
Compare $\mathcal A_2$ with constant level $T_*$. At depths one
and two both rules retain all tuples despite $\Theta>T_*$. The
leading differences tend to zero as in Theorem~\ref{thm:actual}.
Thereafter the level of $\mathcal A_2$ is at most $T_*$. At the
first high choice both continuations agree, including a possible
failure at that depth. Expansion to depth eight gives the first
identity. Stopping at four and applying the even inequality in the
proof of Theorem~\ref{thm:actual} gives the first upper bound.

On $\mathcal N_j$ and $\mathcal N_k$, respectively, we have
\[
 p_j(T)\ge p_j(T_*),\qquad q_k(D_k,T)\ge q_k(D_k,T_*).
\]
Subtract the first identity from Theorem~\ref{thm:actual} and use
Lemma~\ref{lem:clip}. On $\mathcal C_6\setminus\mathcal N_6$ the
level is constant thereafter. Thus the contributions at seven and
eight following a high switch sum to the indicated sixth integral.

It remains to evaluate
\[
 K[v]=\frac4v\left\{1+\int_0^{v/\rho-3}
               \frac{\log(1+x)}{2+x}\,dx\right\},
 \qquad v=T_*,T .
\]
On $0\le x\le T/\rho-3<1$, the alternating series for
$\log(1+x)$ and $(2+x)^{-1}$ give upper and lower bounds after
$25$ and $24$ terms, respectively. Integrating the products by
rational arithmetic as in \texttt{replay\_low/run.py} gives
\[
 K[T_*]-K[T]<.063812508377018753.
\]
Subtracting the lower sum in Corollary~\ref{cor:high-sums}
proves the numerical inequality.
\end{proof}

\subsection{A deduction from the original base value}
\label{sub:clipbase}

\sectionopening{In this subsection, we express $K(\mathcal A_2)$
of Lemma~\ref{lem:clip} in terms of the depth-eight coefficient
$K(\mathcal B)$ of \cite[Section~18.1]{C}.}
A superscript $\mathcal B$ denotes the original domains and levels.
For tuples reached by $\mathcal B$ write $\mathcal H_j$ for the
existence of an eligible level above $T_*$ through depth $j$.
On $\mathcal C_3^{\mathcal B}$ the lower switch is excluded.

On $\mathcal E_3^{\mathcal B}$ put $v=T_*$ if there is a
high choice at three. Otherwise take $v=L_s$ if available
and $v=0$ if unavailable. Define
\[
 \begin{aligned}
 \Delta_{\rm lift}&=\int_{\mathcal E_3^{\mathcal B}}p_3(v)\,d\omega_3,\\
 J_j&=\int_{\mathcal E_j^{\mathcal B}\cap\mathcal H_j}
                   p_j(T_*)\,d\omega_j\qquad (j=5,7),\\
 J_8&=\int_{\mathcal C_8^{\mathcal B}\cap\mathcal H_8}
                   q_8(D_8^{\mathcal B},T_*)\,d\omega_8 .
 \end{aligned}
\]

There is also a contribution on a triple retained solely by
$L_s$. For $r=4,5,6$ let $\mathcal L_r$ consist of the tuples
beginning with such a triple, retained through $r-1$ at $L_s$,
whose first eligible high choice is at $r$. Set
\[
 J_s=4\sum_{r=4}^6(-1)^{r+1}
 \int_{\mathcal L_r}
 \left\{\bar G_r\left(\frac{T_*-S_r}{t_r}\right)
       -\bar G_r\left(\frac{L_s-S_r}{t_r}\right)\right\}
 \frac{d\omega_r}{t_r}\ge0.
\]

\begin{proposition}\label{prop:clipbase}
Under the specified rules,
\[
 K_{\rm act}=K(\mathcal B)-\Delta_{\rm lift}-J_s-J_5-J_7-J_8
                     -\sum_{r=3}^6 H_r .
\]
Here $\Delta_{\rm lift}$ replaces $\Delta_0$ of
\cite[Section~4.3]{G} in full.
\end{proposition}

\begin{proof}
Split $K(\mathcal B)-K(\mathcal A_2)$ according to the triple.
On $\mathcal E_3^{\mathcal B}$ the original value vanishes.
Constant continuation at $v$ contributes $p_3(v)$ to the difference,
since $(-1)^3=-1$. Only for $v=L_s$ can the continuation change.
At the first subsequent high choice it becomes constant at $T_*$.
By the proof of Lemma~\ref{lem:clip} this contributes $J_s$.

On $\mathcal C_3^{\mathcal B}$ expand both recurrences against
constant level $T_*$. They agree up to the first high choice,
from which $\mathcal A_2$ coincides with the reference rule.
The remaining terms of $\mathcal B$ give $J_5,J_7,J_8$, including
failure at the first high choice itself. Hence
\[
 K(\mathcal B)-K(\mathcal A_2)
 =\Delta_{\rm lift}+J_s+J_5+J_7+J_8.
\]
Apply Lemma~\ref{lem:clip}.
\end{proof}

\subsection{The third integral by rational subdivision}
\label{sub:liftpoly}

\sectionopening{In this subsection, we enclose $\Delta_{\rm lift}$
of Proposition~\ref{prop:clipbase} by integrating polynomials on
tetrahedra. Section~\ref{sec:high3} uses the same subdivision for
a different integrand.}

\begin{lemma}\label{lem:lift-certified}
In the original normalization one has
\[
 .011038263716216895\le\Delta_{\rm lift}
                  \le .011038263716220112 .
\]
\end{lemma}

\begin{proof}
Write $(x,y,z)=(t_1,t_2,t_3)$ and $R=x+y+3z$.
On the support of $p_3(v)$ the singleton fails and $R<T_*$. Thus
\[
 2R\ge1+x-2e,\qquad 3z\ge\tfrac12-\tfrac32\rho-e>.2,\qquad
 0<g:=v-R<T_*-\tfrac12+e<2z.
\]
In particular $R>\max(2x,x+2y)$. Put $r=v-x-y-z=2z+g$.
Since $2<r/z<4$, the density with respect to $dx\,dy\,dz$ is
\[
 \frac{4}{xyzr}\log\frac{r-z}{z}.
\]

Intersect $0\le z\le y\le x\le\rho$ with $1+x-2e\le2R<2T_*$.
Remove $R<W_3$ and the regions
\[
 D>
 \begin{cases}
 R&d=3,7,\\
 \max(R,x+2y+z)&d=5,\\
 \max(R,2x+y+z)&d=6
 \end{cases}
\]
for each applicable $D=L(b),L_+(b)$ of Section~\ref{sub:actual-data}.

Next take successively the high choices $(i,j,k)\in\{0,1,2\}^3$
in order of digit sum, breaking ties lexicographically.
A sum of digits below two never qualifies. Test
\[
 p=ix+jy+kz,\qquad
 \min((1+p)/2-e,1-3p/2-e)>T_*.
\]
The remaining conditions on this minimum $D$ are
\[
 D>2x+{\bf1}_{j>0}y+{\bf1}_{k>0}z\quad(i=0),\qquad
 D>x+2y+{\bf1}_{k>0}z\quad(j=0).
\]
Indeed $3x<T_*$ and $x+y+2z<R$. Assign $v=T_*$ on each
successive region and remove it. On the remainder take $v=L_s$ if
\[
 s=y+z\in[.236220,.266600],\qquad L_s>\max(R,s+2x).
\]
Separate the two affine pieces of $L_s$.

For a polytope $P$ and successive half-spaces $U_i$, set
$P_0=P$, $P_i=P_{i-1}\cap U_i$. The sets $P_{i-1}\setminus P_i$
have disjoint interiors. Compute each new face as the convex hull
of the intersections with edges of $P_{i-1}$, ordered cyclically
by projection onto two coordinates of nonzero projected area.
Triangulate the faces opposite the lexicographically first vertex
$v_0$ and join their triangles to $v_0$. For each tetrahedron use
\[
 V=\tfrac16|\det(v_1-v_0,v_2-v_0,v_3-v_0)|.
\]
The calculation in \texttt{poly.py} checks volume additivity in
rational arithmetic at every proper subdivision.

On one resulting tetrahedron of volume $V$, write
\[
 (x_1,\ldots,x_5)=(x,y,z,r,r-z),\qquad
 M_i=\max x_i,\quad d_i=1-x_i/M_i,\quad b_0=\log(M_5/M_3).
\]
The maximum is attained at a vertex. Put $a=\max_{i} \max d_i$.
The program checks $a<.35$ and $0\le b_0\le1$.
Apart from the constant $4/\prod_{i=1}^4 M_i$ the required
integrand equals
\[
 \left(b_0+\sum_{\ell\ge1}\frac{d_3^\ell-d_5^\ell}{\ell}\right)
                       \prod_{i=1}^4(1-d_i)^{-1}.
\]
Truncate at total degree $N$ in these five arguments. The sum
of the absolute values of the terms of degree $j$ is at most
$3\binom{j+4}{4}a^j$ by the geometric series. Choose the first
$N\ge1$ for which
\[
 \tau_N=\frac{3\binom{N+5}{4}a^{N+1}}
                    {1-a(N+6)/(N+2)}<10^{-14}.
\]
The tail is bounded by $\tau_N$. The largest degree used is $43$.

For barycentric coordinates $\lambda=(\lambda_0,\ldots,\lambda_3)$,
\[
 \frac1V\int\binom j\alpha\lambda^\alpha\,dx\,dy\,dz
 =\binom{j+3}{3}^{-1}\qquad(|\alpha|=j).
\]
Thus the normalized integral is the mean of the Bernstein coefficients.
If $p_\alpha$ are the coefficients in degree $j-1$, multiplication
by $d_i$ gives at $|\alpha|=j$
\[
 \sum_{\nu:\,\alpha_\nu>0}\frac{\alpha_\nu}{j}
              d_i(v_\nu)p_{\alpha-e_\nu},
\]
where $v_\nu$ are the vertices and $e_\nu$ the coordinate
vectors. Apply this to $d_3^\ell,d_5^\ell$ and successively to
the geometric factors. Multiplication by $(1-d_i)^{-1}$ transforms
the homogeneous parts $P_j$ into
\[
 Q_0=P_0,\qquad Q_j=P_j+d_i Q_{j-1}\quad(1\le j\le N).
\]

Use integer intervals in units of $1/B$, $B=2^{53}$. Enclose
$Bd_i$ at a vertex between $\lfloor Bd_i\rfloor$ and
$\lfloor Bd_i\rfloor+1$. For $w=(M_5-M_3)/(M_5+M_3)$ use
\[
 0\le b_0-2\sum_{k=0}^{19}\frac{w^{2k+1}}{2k+1}
 \le\frac{2w^{41}}{41(1-w^2)}.
\]
Multiply by the nonnegative intervals for $d_i$ and round outwards
in division by $jB$ in the product, by $\ell$ in the logarithm,
and in each mean.
The program checks that each scaled Bernstein coefficient has
absolute value at most $24B$. In particular a weighted numerator
is at most $24jB^2$ and division in the logarithm uses at most
$48B^2$, both below $2^{127}$ for $j\le48$. The sums of
coefficients also use signed 128-bit arithmetic.

Add the means, enlarge in each direction by $\tau_N$, and
multiply by $4V/\prod_{i=1}^4M_i$. Exact rational summation
gives the following outward bounds in units of $10^{-18}$.
\[
 \begin{array}{l|r|r|r}
  v&\text{tetrahedra}&\text{lower}&\text{upper}\\\hline
  T_*&85&10569796030092179&10569796030095240\\
  .617770&6&934726867878&934726867879\\
  .999997-3s/2&3&467532959256836&467532959256994\\\hline
  \text{total}&94&11038263716216895&11038263716220112
 \end{array}
\]
Round the total after adding the exact sums. The calculation uses
\texttt{poly\_integral.py} with assertions enabled and \texttt{bern.cpp}
compiled under C++17.
\end{proof}

\section{The exact high integral at the third step}
\label{sec:high3}

\sectionopening{In this section, we evaluate $H_3$ in
Lemma~\ref{lem:clip} over all delays, imposing the complement
inequalities at each proposed level. The integral $\Delta_{\rm lift}$
of Section~\ref{sub:liftpoly} is separate.}

\subsection{The region of integration}\label{sub:high3-region}

\sectionopening{In this subsection, we use the radial coordinates
of \cite[Section~4]{G} to integrate out the common scale of the three
exponents. Section~\ref{sub:high3-mom} evaluates the resulting integral.}

Write $(t_1,t_2,t_3)=(x,y,1)/Y$ with $1\le y\le x$, and
$W=x+y+1+t$. For a nonzero $a\in\{0,1,2\}^3$, put
$P=a_1x+a_2y+a_3$. Let $R_a$ be the maximum of $W$ and the
applicable entries of the following table.
\[
 \begin{array}{c|l}
 a_1=0,\ a_3>0& 2x+{\bf1}_{a_2>0}y+1\\
 a_2=0,\ a_3>0& x+2y+1 .
 \end{array}
\]
Set $q_*=1/T_*$ and
\[
 D(x,y,t)=\max_a\left[q_*W-\max\left\{
 \frac{x}{\rho},\frac{2R_a-P}{1-2e},
                \frac{2R_a+3P}{2(1-e)}\right\}\right]_+ .
\]

\begin{lemma}\label{lem:high3-region}
The exact high contribution at three is
\[
 H_3=4\int_2^\infty\int_{1\le y\le x\le t+1}
          D(x,y,t)\bar f'(t)\frac{dx\,dy}{xy}\,dt .
\]
The part with $t>20$ is less than $22\cdot 10^{-18}$.
\end{lemma}

\begin{proof}
Write the difference of $\bar f$ in Lemma~\ref{lem:clip} as
an integral of $\bar f'(t)$. At delay $t>2$ the intermediate level
is $W/Y$. Since $t_1<\rho$ and $W/Y>T_*$,
\[
 x/\rho<Y<q_*W,\qquad 3x<3\rho q_*W<W,\qquad x<t+1.
\]
The full square inequalities follow from
$\max(3x,x+y+2)\le W$, as do the complement inequalities when
$a_3=0$. For $a_3>0$ the only additional restrictions are those
in $R_a$. Thus
\[
 L_a>R_a/Y
 \quad\Longleftrightarrow\quad
 Y>\max\left\{\frac{2R_a-P}{1-2e},\frac{2R_a+3P}{2(1-e)}\right\}.
\]
All intervals have upper endpoint $q_*W$, so their union has length
$D(x,y,t)$. Since $d\omega_3/t_3=dx\,dy\,dY/(xy)$ in absolute value,
integration in $Y$ gives the identity.

For $t\ge20$ the Dickman estimate in the proof of
Lemma~\ref{lem:actual-constant} gives
\[
 0\le\bar f'(t)
  =\frac{\bar F(t-1)-\bar f(t)}{t}
  \le\frac1{t(t-1)\lfloor t-2\rfloor!}.
\]
As $L_a\le5/8$, we have
\[
 D\le(q_*-8/5)W\le.05613(t+1),\qquad
 \int_{1\le y\le x\le t+1}\frac{dx\,dy}{xy}
 =\tfrac12\log^2(t+1)\le(t+1)/2.
\]
The remaining integral is at most
\[
 .11226\,\frac{441}{380}
 \sum_{n\ge18}\frac1{n!}
 \le .11226\,\frac{441}{380}\frac{19}{18\cdot18!}
 <22\cdot10^{-18}.
\]
\end{proof}

\subsection{A power series for the delay functions}
\label{sub:high3-delay}

\sectionopening{In this subsection, we bound the coefficients used in
Sections~\ref{sub:high3-mom} and~\ref{sub:fourth-delay}.}
For $2\le n\le39$ put $m=n/2+1/4$, $t=m+z/4$, $|z|\le1$. Write
\[
 \bar F(t)=\sum_{k\ge0}A_{n,k}z^k,\qquad
 \bar f(t)=\sum_{k\ge0}B_{n,k}z^k.
\]

\begin{lemma}\label{lem:high3-delay}
The two series converge absolutely and uniformly on $[-1,1]$, and
$\max(|A_{n,k}|,|B_{n,k}|)\le5^{-k}$.
\end{lemma}

\begin{proof}
For $n=2,3$ use $\bar F(t)=1/t$ and $\bar f(t)=0$.
For $n\ge4$ integrate the two delay equations on the
current interval and divide by $m+z/4$. This constructs
the series by induction. The constant terms are bounded
by $1$ since $0\le\bar f\le\bar F\le1$ for $t\ge1$.
For $k\ge1$ use
\[
  mA_{n,k}=\frac{B_{n-2,k-1}}{4k}-\frac{A_{n,k-1}}4,\qquad
  mB_{n,k}=\frac{A_{n-2,k-1}}{4k}-\frac{B_{n,k-1}}4.
\]
Induction gives the bound since $5(1+1/k)\le4m$ except at
$n=4,k=1$. There each difference in the numerators has absolute
value at most $1$, so both coefficients are at most $1/9$ in
absolute value.
\end{proof}

For $K=110$ and either sequence $C_{n,k}=A_{n,k},B_{n,k}$,
\[
 \sup_{|z|\le1}\left|\sum_{k>K}C_{n,k}z^k\right|
 \le\frac1{4\cdot5^K}.
\]
Put $\Phi(t)=t(\bar F(t),\bar f(t))$. Starting with $\Phi(2)=(1,0)$,
compute the midpoint and right endpoint from
\[
 \Phi(m+u/4)=\Phi(n/2)+\tfrac14\int_{-1}^u
 (\bar f,\bar F)(m-1+z/4)\,dz\qquad (u=0,1).
\]
The calculation in \texttt{delay.py} rounds outwards in units of
$10^{-90}$ at each midpoint, endpoint, integrated coefficient and
quotient coefficient. For $n\ge4$ put $u=z/5$. Termwise
differentiation gives
\[
 \bar f'(t)=\sum_{k\ge0}c_k u^k,\qquad
 c_k=4(k+1)5^k B_{n,k+1},\qquad
 |c_k|\le4(k+1)/5 .
\]

\subsection{Integration on tetrahedra}\label{sub:high3-mom}

\sectionopening{In this subsection, we evaluate the integral in
Lemma~\ref{lem:high3-region} by combining the subdivision of
Section~\ref{sub:liftpoly} with a generating function for simplex
moments.}

For $a=2,4,\ldots,18$ start with
\[
 a\le t\le a+2,\qquad 1\le y\le x\le a+3,\qquad x/\rho\le q_*W.
\]
Starting at $D=0$, take successive maxima over the ternary choices
in order of digit sum, with lexicographic ties. For a new minimum
$\min_i L_i$ of affine forms, intersect the current polytope with
$\bigcap_i\{L_i>D\}$. Keep $D$ outside and choose the least
$L_i$ inside by further affine cuts. Boundaries of distinct forms
have measure zero. This uses \texttt{high.py}, \texttt{poly.py}
and the subdivision of \texttt{extra.py}.

Discard $D=0$ and cut at half-integers in $t$. For $\xi=x,y$
in this order, bisect the range of $\xi$ whenever
$\max\xi/\min\xi>5/3$ and repeat on each part. Triangulate as in
Section~\ref{sub:liftpoly}. On a tetrahedron of volume $V$ put
$M_\xi=(\max\xi+\min\xi)/2$ and
\[
 d_1=1-x/M_x,\qquad d_2=1-y/M_y,\qquad d_3=u .
\]
Then $|d_i|\le1/4$. The integrand, apart from $4/(M_xM_y)$,
is
\[
 D\sum_{i,j,k\ge0} c_k d_1^i d_2^j d_3^k .
\]
By Lemma~\ref{lem:high3-delay} the absolute sum in degree $l$ is at most
\[
 4^{-l}\max D\sum_{i+j+k=l}(k+1)
 =4^{-l}\binom{l+3}3\max D.
\]
For $N=35$ the absolute tail is bounded by
\[
 \tau\max D,\qquad
 \tau=\frac{4^{-N-1}\binom{N+4}3}
             {1-(N+5)/(4N+8)}<3\cdot10^{-18}.
\]

\begin{lemma}\label{lem:high3-mom}
Let $v_r$ be the four vertices. In three formal variables
$\mathbf s$ put $w=\sum_{\ell=1}^3 s_\ell d_\ell$,
$w_r=w(v_r)$, $L_0=1$ and $M_0=0$. Set
\[
 L_r=\frac{L_{r-1}}{1-w_r},\qquad
 M_r=\frac{M_{r-1}+D(v_r)L_r}{1-w_r}\qquad(1\le r\le4).
\]
For $\alpha=(i,j,k)$, $l=|\alpha|$,
\[
 \frac1V\int Dd_1^id_2^jd_3^k\,dx\,dy\,dt
 =\frac{[\mathbf s^\alpha]M_4}
 {4\binom{l+4}4\binom{l}{i,j,k}} .
\]
\end{lemma}

\begin{proof}
The simplex integral of a monomial in barycentric
coordinates gives
\[
 \frac1V\int(1-w)^{-4}\,dx\,dy\,dt
       =\prod_{r=1}^4(1-w_r)^{-1}.
\]
Replace $w$ by $w+\lambda D$ and differentiate at $\lambda=0$.
Then
\[
 \frac4V\int D(1-w)^{-5}\,dx\,dy\,dt
 =L_4\sum_{r=1}^4\frac{D(v_r)}{1-w_r}=M_4.
\]
Equate coefficients of $\mathbf s^\alpha$.
\end{proof}

For $Q=P/(1-w_r)$, the calculation in \texttt{moments.cpp} uses
\[
 Q_\alpha=P_\alpha+
 \sum_{i:\alpha_i>0}d_i(v_r)Q_{\alpha-e_i}
\]
in increasing total degree in Lemma~\ref{lem:high3-mom}.

Use intervals scaled by $B=2^{49}$. Enclose $Bd_i(v_r)$
and $BD(v_r)$ by their floors and their floors plus one.
Enclose $Bc_k$ by the outward bounds of
Section~\ref{sub:high3-delay}. For interval multiplication use the
minimum and maximum of the four endpoint products. Sum the bounds
separately and round outwards after division by $B$. The scaled
coefficient endpoints of $L_r,M_r,c_k$ have verified bounds
$2^{62},2^{62},40B$, respectively. Since $D<2$, the intermediate
sums have magnitude at most $2^{115}$ and the products with $c_k$
at most $2^{117}$. Divide the latter outwards by
\[
 2^{36}\cdot4\binom{l+4}4\binom{l}{i,j,k}<2^{111}
\]
to obtain the mean in units of $2^{-62}$.
All sums use signed $128$-bit integers. In particular
the final sum has fewer than $10^4$ terms of size less
than $2^{80}$ after division.

For a mean enclosed in $[a_0,b_0]$, the contribution lies in
\[
 \frac{4V}{M_xM_y}
 \bigl[\max(0,a_0-\tau\max D),\,b_0+\tau\max D\bigr].
\]
The calculation in \texttt{high\_integral.py} uses the two delay
endpoints as arguments, assertions enabled and a C++17 compiler.
It rounds outwards in units of $10^{-27}$ before summation.

\begin{proposition}\label{prop:high3}
For the fixed rule one has
\[
 .020093104976374111\le H_3\le .020093104976634788 .
\]
\end{proposition}

\begin{proof}
Applying Lemma~\ref{lem:high3-mom} with the preceding error
bounds gives the following enclosures in units of $10^{-18}$.
\[
 \begin{array}{c|r|r|r}
  t&\text{tetrahedra}&\text{lower}&\text{upper}\\\hline
  (2,4)&1821&18563091186753557&18563091186762793\\
  (4,6)&3802&1515854123873931&1515854123890181\\
  (6,8)&4816&14116769773970&14116769798841\\
  (8,10)&5374&42839923108&42839956364\\
  (10,12)&6371&56018667&56059160\\
  (12,14)&6829&30878&66675\\
  (14,16)&6612&0&30562\\
  (16,18)&6612&0&33722\\
  (18,20)&6806&0&36468\\
  (20,\infty)& &0&22
 \end{array}
\]
The last line is Lemma~\ref{lem:high3-region}.
Adding the columns as in \texttt{high\_sum.py} proves
the proposition.
\end{proof}

\section{A lower bound for the fourth integral}\label{sec:fourth-direct}

\sectionopening{In this section, we estimate $H_4$ of
Lemma~\ref{lem:clip} on four ordered exponents. We include the
lower switch at depth three and restrict the delay to $[1,7]$
by monotonicity.}

\subsection{The integral and its domain}\label{sub:fourth-domain}

\sectionopening{In this subsection, we express the retention condition
of Section~\ref{sub:actual-data} by affine inequalities for the
subdivision in Section~\ref{sub:fourth-simplex}.}
Let $\rho>x\ge y\ge z\ge t>0$, write
$(t_1,t_2,t_3,t_4)=(x,y,z,t)$, and set
\[
 S_i=\sum_{j\le i}t_j,\qquad S=S_4,\qquad R=x+y+3z .
\]
Use $L_a$ and the two families of inequalities of
Section~\ref{sub:actual-data}. For $k=3,4$ let $\mathcal D_k$ be
the set of eligible $L_a>T_*$, with $a_4>0$ at four. Put
\[
 d=\max(\{T_*\}\cup\mathcal D_3),\qquad
 g=\max(\{d\}\cup\mathcal D_4).
\]

\begin{lemma}\label{lem:fourth-domain}
For $d>T_*$ the triple is retained if and only if $R<d$.
For $d=T_*$ put $M=\max(R,2x,x+2y)$. Retention is equivalent
to the existence of an entry $D$ in the following table exceeding
the corresponding bound.
\[
\begin{array}{c|c|c}
 D& b &\text{bound}\\\hline
 W_3 & - & M\\
 L(b),L_+(b)&x,x+y,x+y+z&M\\
 L(b),L_+(b)&x+z&\max(M,x+2y+z)\\
 L(b),L_+(b)&y+z&\max(M,2x+y+z)\\
 L_s&s=y+z&\max(M,2x+y+z)
\end{array}
\]
Use $L_+$ only for $b\le.2468$ and $L_s$ only for
$s\in[.236220,.266600]$.
\end{lemma}

\begin{proof}
For $d>T_*$ the switch precedes the odd test. Otherwise the first
four alternatives are exactly the original tests of
Section~\ref{sub:actual-data}. If they all fail, the lower switch
also requires $x+y+2z<L_s$, which follows from $R<L_s$.
Its remaining complement inequality is $2x+y+z<L_s$.
\end{proof}

On retained triples $S+t\le R<d$. Recall the normalization
\[
 \bar F(u)=1/u\quad(1\le u\le3),\qquad
 \bar f(u)=0\quad(1\le u\le2),
\]
\[
 (u\bar F(u))'=\bar f(u-1)\quad(u>3),\qquad
 (u\bar f(u))'=\bar F(u-1)\quad(u>2).
\]
By Lemma~\ref{lem:clip}, the fourth integral is
\[
 H_4=4\int_{\substack{\text{third term retained}\\g>d}}
 \left(\bar F\left(\frac{d-S}{t}\right)
             -\bar F\left(\frac{g-S}{t}\right)\right)
          \frac{dx\,dy\,dz\,dt}{xyzt^2}.
 \tag{H4}\label{eq:fourth-direct}
\]
The initial level in this comparison is $T_*$
whenever the first choice above $T_*$ occurs at four.

\subsection{Affine bounds on the delay intervals}\label{sub:fourth-delay}

\sectionopening{In this subsection, we bound the integrand of
\eqref{eq:fourth-direct} below by rational functions on the
polytopes of Section~\ref{sub:fourth-simplex}.}
On a delay interval $[l,r]$ put
\[
 w=\max(d,S+lt),\qquad v=\min(g,S+rt),\qquad
 D=v-w,\quad U=w-S,\quad V=v-S .
\]
Restrict to $D>0$ and put $\alpha=U/t$, $\beta=V/t$.

\begin{lemma}\label{lem:fourth-delay}
The function $G(s)=-s^2\bar F'(s)$ is nonnegative,
is $1$ on $[1,3]$, and is decreasing and convex on $[3,\infty)$.
For $3\le l<r$, suppose $A,B\ge0$ and $0\le A-Bs\le G(s)$
on $[l,r]$. Then the integrand of \eqref{eq:fourth-direct},
restricted to $[l,r]$ and with respect to $dx\,dy\,dz\,dt$,
is bounded below by
\[
 \frac{4D\{2At-B(U+V)\}}{2xyzt^2 UV}.
\]
For $[1,3]$ the exact integrand is $4D/(xyzt UV)$.
\end{lemma}

\begin{proof}
As in Lemma~\ref{lem:actual-constant},
\[
 s(\bar F(s)-\bar f(s))=\rho_0(s-1)>0.
\]
Indeed $u\rho_0(u)=\int_{u-1}^u\rho_0(v)\,dv$ for $u\ge1$
excludes a first zero. A first failure of $\bar F'<0$ or $\bar f'>0$
after $s=2$ would contradict
\[
 \bar F(s-1)\ge\bar F(s)>\bar f(s)\ge\bar f(s-1)
\]
and the delay equations. Thus $G\ge0$. We have $G=1$ for
$1\le s\le3$, and for $s>3$,
\[
 G(s)=s(\bar F(s)-\bar f(s-1)),\qquad
 G'(s)=-s\bar f'(s-1),\qquad
 G''(s)=\frac{(s+1)\bar f'(s-1)-s\bar F'(s-2)}{s-1}.
\]
Hence $G'<0$ and $G''>0$ on $(3,\infty)$. Pairing points
equidistant from $(\alpha+\beta)/2$ gives
\[
 \int_\alpha^\beta\frac{G(s)}{s^2}\,ds
 \ge\int_\alpha^\beta\frac{A-Bs}{s^2}\,ds
 \ge\left(A-B\frac{\alpha+\beta}2\right)\frac{tD}{UV}.
\]
Multiply by $4/(xyzt^2)$. On $[1,3]$ take $A=1$, $B=0$ for
equality.
\end{proof}

For each subinterval of length at most $1/4$ in $[3,7]$ take
$m=(l+r)/2$, $C=10^{30}$. Compute rational lower and upper
bounds $g_0\le G(m)$ and
$b_0\le-G'(m)\le b_1$ with $C(b_1-b_0)<1$. Set
\[
 B_0=\lceil Cb_1\rceil,\qquad
 A_0=\lfloor Cg_0\rfloor+\lfloor B_0m\rfloor-2 .
\]
The calculation checks $A_0\ge B_0r$. Since
$0\le B_0+CG'(m)<2$ and $|s-m|\le1/8$,
\[
 0\le\frac{A_0-B_0s}{C}
 \le G(m)+G'(m)(s-m)\le G(s).
\]
Take $A=A_0/C$, $B=B_0/C$ in Lemma~\ref{lem:fourth-delay}.

For the bounds at $m$ use Section~\ref{sub:high3-delay} with
degree $110$, tail at most $1/(4\cdot5^{110})$ and outward rounding
in units of $10^{-90}$. The required values follow from
\[
 G(m)=m(\bar F(m)-\bar f(m-1)),\qquad
 -G'(m)=\frac m{m-1}\bigl(\bar F(m-2)-\bar f(m-1)\bigr).
\]

The separate calculation in \texttt{h4\_prices.py} uses
$u=n+1/2+h/2$, $|h|\le1$, starting at $n=1$.
The same coefficient argument gives $3^{-k}$ in place of
$5^{-k}$, since $3(1+1/k)\le 2n+1$ for $n\ge2$ except at
$n=2,k=1$, where the difference of the two constant
coefficients has absolute value at most one. Use exact
rational intervals through degree $100$ and the tail bound
$1/(2\cdot 3^{100})$. Both calculations yield the same
integers $A_0,B_0$.

\subsection{A lower sum on four-dimensional simplices}\label{sub:fourth-simplex}

\sectionopening{In this subsection, we integrate a cubic lower bound
for the reciprocal products in Lemma~\ref{lem:fourth-delay} against
an affine or quadratic weight on each simplex.}

Use the three ranges $[a,b]=[1,3],[3,5],[5,7]$. For each
one start in the ordered simplex of
Section~\ref{sub:fourth-domain} and impose
\[
 R<5/8,\qquad S+at<5/8,\qquad S+bt>T_* .
\]
At depth three start with $d=T_*$. Order the ternary choices
by digit sum and then lexicographically. Omit sums below two since
$(1+\rho)/2<T_*$. Require the complement inequalities and
$L_a>\max(d,R)$. The full inequalities follow from
$3x<T_*$ and $x+y+2z<R$. If $d=T_*$ remains, apply
Lemma~\ref{lem:fourth-domain}. Indeed a switch with
$T_*<L_a\le R$ cannot yield retention unless a larger level
exceeds $R$, and then the smaller level is immaterial.

Discard $S+bt\le d$. At depth four start with $g=d$ and require
$L_a>\max(g,S+at)$ together with the complement inequalities.
The last full inequality follows from $S+t\le R<d$. Discard $g=d$.
The omitted terms contribute zero on $[a,b]$.

Each minimum exceeds an affine bound exactly when all its
entries do. Intersect successively with these half-spaces,
retaining the previous value on each rejected part.
On the intersection cut once more to choose the smaller
branch. The ordinary choices for $d=T_*$ are tested in
succession only on the as yet unretained part. For each
$[l,r]\subseteq[a,b]$ cut again at $g=S+lt$, $d=S+rt$
and at the two planes defining $w,v$. All resulting interiors
for one interval are disjoint. The same point for different
intervals contributes at disjoint delays.

Use integer homogeneous vertices. Each cut retains the old
vertices on the given side and introduces the intersections
with crossing edges. Two vertices form an edge exactly when
no third vertex lies on all their common supporting faces.
Indeed their smallest common face is the intersection of
the facets containing both. Triangulate by taking cones
from a vertex over the facets missing it, recursively.
For homogeneous vertices $(v_i,r_i)$ with $r_i>0$,
\[
 \mathcal V=\frac{|\det((v_i,r_i)_{i=1}^5)|}{24\prod_i r_i}.
\]
At all vertices verify a common third choice and, for every other
third choice, an affine branch bounded by $d$ or a failed inequality
on the entire polytope. Verify also a common fourth choice attaining
$g$. A larger fourth value can only increase the integral.

On each simplex of volume $\mathcal V$ write
$\lambda_1,\ldots,\lambda_5$ for barycentric coordinates.
Set $Q=10^{22}$. At the vertices put $d_i=\lfloor QD_i\rfloor$
and write $r_i(X)=\lfloor QX_i\rfloor$ for an affine
function $X$ at vertex $i$. Use the six functions
$x,y,z,t,U,V$ for $[1,3]$ and append another copy of $t$
on subsequent intervals. Denote their number by $n$.
For the $j$th function $X_j$ put $Y_{ji}=1+r_i(X_j)$ and
$Y_j=\sum_i Y_{ji}\lambda_i$. Put $d'=\sum_i d_i\lambda_i$.
For $n=7$ put also
\[
 h_i=\max\{0,2A_0r_i(t)-B_0(r_i(U)+r_i(V)+2)\},
 \qquad h'=\sum_i h_i\lambda_i .
\]
Nonnegativity of the exact affine numerator at the vertices gives
\[
 d'\le QD,\qquad QX_j\le Y_j,\qquad
 h'\le Q\{2A_0t-B_0(U+V)\}\quad(n=7).
\]
Take $(Z,c)=(d',1)$ for $n=6$ and $(Z,c)=(d'h',2C)$ for $n=7$.
By Lemma~\ref{lem:fourth-delay} a lower bound for the integral is
\[
 \frac{4\mathcal V Q^5}{c}\,
 \mathbb E\left[\frac{Z}{\prod_{j=1}^nY_j}\right] ,
\]
where $\mathbb E$ denotes uniform mean. Ignore simplices
with $\mathbb E Z=0$. Write $\mathbb E_Z P=\mathbb E[ZP]/\mathbb E Z$,
$\mu_j=\mathbb E_Z Y_j$ and set
\[
 B'=10^{12},\qquad
 u_{ji}=\left\lceil B'(Y_{ji}/\mu_j-1)\right\rceil,
 \qquad u_j=\sum_i u_{ji}\lambda_i .
\]

\begin{lemma}\label{lem:fourth-cubic}
With $p_k=\sum_{j=1}^n u_j^k$ put
\[
 P_3=1-\frac{p_1}{B'}+\frac{p_1^2+p_2}{2B'^2}
       -\frac{p_1^3+3p_1p_2+2p_3}{6B'^3}.
\]
Then a lower bound for the simplex integral is
\[
 \frac{4\mathcal V Q^5\,\mathbb E Z}
 {c\prod_j\mu_j}\max\{1,\mathbb E_Z P_3\}.
\]
\end{lemma}

\begin{proof}
The reciprocal product is convex on the positive orthant by its
Laplace integral. Jensen's inequality gives
\[
 \mathbb E_Z[(\prod_jY_j)^{-1}]\ge(\prod_j\mu_j)^{-1} .
\]

Since $Y_j/\mu_j\le1+u_j/B'$, define for $0\le q\le1$
\[
P(q)=\prod_{j=1}^n(1+q u_j/B')^{-1}
   =\int_{\mathbb R_+^n}
      \exp\left(-\sum_{j=1}^n (1+q u_j/B')v_j\right)\,d\mathbf v .
\]
Each
\[
 1+q u_j/B'\ge\min(1,Y_j/\mu_j)>0 .
\]
Thus
\[
 P^{(4)}(q)=\int_{\mathbb R_+^n}
 \left(\sum_j u_j v_j/B'\right)^4
 e^{-\sum_j(1+q u_j/B')v_j}\,d\mathbf v\ge0.
\]
Taylor's theorem gives
\[
 \prod_j(\mu_j/Y_j)\ge P(1)\ge P_3 .
\]

Taking $\mathbb E_Z$ proves the assertion.
\end{proof}

Write $(a)_k=a(a+1)\cdots(a+k-1)$ and $|\alpha|=\sum_i\alpha_i$
for $\alpha\in\mathbb Z_{\ge0}^5$. Set
\[
 \begin{aligned}
 D_\alpha&=\sum_i(1+\alpha_i)d_i,\qquad
 H_\alpha=\sum_i(1+\alpha_i)h_i,\\
 W_\alpha&=
 \begin{cases}
 D_\alpha & (n=6),\\
 D_\alpha H_\alpha+\sum_i(1+\alpha_i)d_i h_i &(n=7).
 \end{cases}
 \end{aligned}
\]
Here $H_\alpha$ is needed only for $n=7$. The standard
simplex moments $\mathbb E\lambda^\alpha=\alpha!/(5)_{|\alpha|}$
give
\[
 \mathbb E Z=\frac{W_0}{(5)_{n-5}},\qquad
 \mathbb E_Z\lambda^\alpha=
       \frac{\alpha! W_\alpha}{(n)_{|\alpha|}W_0}.
\]
For the cubic term sum over $i\le j\le k$ with coefficient
\[
\begin{gathered}
 a_i a_j a_k+a_i b_{jk}+a_j b_{ik}+a_k b_{ij}
                 +2\sum_\ell u_{\ell i}u_{\ell j}u_{\ell k},\\
 a_i=\sum_\ell u_{\ell i},\qquad b_{ij}=\sum_\ell u_{\ell i}u_{\ell j}.
 \end{gathered}
\]
The factor $\alpha!$ cancels the repeated-index divisor
arising on symmetrizing the ordered triples.

\begin{proposition}\label{prop:fourth-direct}
The fourth integral satisfies
\[
                   H_4\ge .013040336833693500 .
\]
\end{proposition}

\begin{proof}
Apply Lemma~\ref{lem:fourth-cubic} with delay intervals of length
$1/12$ on $[1,5]$ and $1/4$ on $[5,7]$. Rounding each simplex
integral down in units of $10^{-18}$ gives
\[
\begin{array}{c|r|r|r|r}
 [a,b]&\text{polytopes}&\text{simplices}&\text{Jensen}&\text{cubic}\\\hline
 {[1,3]}&3278&513940&8412479422962474&8427536162027078\\
 {[3,5]}&9502&2208594&4494560198431886&4506772411367674\\
 {[5,7]}&20325&1547679&105752406909978&106028260298748
\end{array}
\]
The calculation in \texttt{h4.py} uses $(a,b,1/(r-l))$ as
arguments. Summing the last column and using nonnegativity beyond
delay seven gives
\[
 \begin{aligned}
 10^{18}H_4&\ge8427536162027078+4506772411367674+106028260298748\\
 &=13040336833693500.
 \end{aligned}
\]
\end{proof}

\section{The first omitted triples at two levels}\label{sc:thirdpoly}
\sectionopening{In this section, we evaluate the integrals over
the first omitted triples in Sections~\ref{sec:actual} and~\ref{sec:clip}.
At $5/8$ we need a lower bound. At $T_*$ we need an upper bound
for use in Section~\ref{sc:main}.}

\subsection{The two regions}\label{sc:regions}
\sectionopening{In this subsection, we describe the two domains of
integration by the linear inequalities of Section~\ref{sub:actual-data}.
We use this description in Section~\ref{sc:tetra}.}

Put
$T=5/8$, $T_*=100000/161871$, $\rho=.19998$, $e=1/480000$,
and $\Theta=.61795$. Write
\[
 (x,y,z)=(t_1,t_2,t_3),\qquad R=x+y+3z,\qquad
 r_c=c-x-y-z,\qquad c\in\{T_*,T\}.
\]
Write $\mathcal E_3(\mathcal P)$ for the triples first omitted
at the third step under $\mathcal P$. For the two rules of
Section~\ref{sub:clipdef} put
\[
 V(T_*)=\mathcal E_3(\mathcal A_2)\cap\{R<T_*\},\qquad
 V(T)=\mathcal E_3(\mathcal A)\cap\{R<T\}.
\]
Define
\[
 J(c)=4\int_{V(c)}\bar f(r_c/z)\,\frac{dx\,dy\,dz}{xyz^2}.
\]
Boundary equalities here and below do not affect the integrals.

\begin{lemma}\label{sc:region}
Consider the triples $\rho>x\ge y\ge z>0$ satisfying
\begin{equation}\label{sc:first}
 (1+x)/2-e\le R<c .
\end{equation}
Then $V(c)$ is the complement, in \eqref{sc:first}, of the union of the following regions.
\begin{enumerate}
\item Delete the width region
\[
 R<\min(\Theta,(32.742-23z)/53,.6234-z/2,1-2y).
\]
For $J\subseteq\{1,2,3\}$ with $|J|\ge2$, take $b,A$ as follows.
\[
\begin{array}{c|c|l}
 J&b&A\\\hline
 \{1,2\}&x+y&R\\
 \{1,3\}&x+z&\max(R,x+z+2y)\\
 \{2,3\}&y+z&\max(R,y+z+2x)\\
 \{1,2,3\}&x+y+z&R
\end{array}
\]
Delete a triple when either of the two tests holds,
\begin{align*}
 A&<\min(\Theta,(1+b)/2-e,(121-192b)/128-e,105/128-b-e),\\
 b&\le.2468,\qquad A<\min(\Theta,(1+b)/2-e,(9.742-23b)/7).
\end{align*}
\item Delete the region
\[
 .236220\le y+z\le.266600,\qquad
 \max(R,2x+y+z)<\min(.617770,.999997-3(y+z)/2).
\]
\item For $a=(i,j,k)\in\{0,1,2\}^3$ put $p=ix+jy+kz$.
Delete the region where $D=\min((1+p)/2,1-3p/2)-e$ exceeds
$\max(T_*,R)$ and satisfies
\[
 D>2x+{\bf1}_{j>0}y+{\bf1}_{k>0}z\quad(i=0),\qquad
 D>x+2y+{\bf1}_{k>0}z\quad(j=0).
\]
\end{enumerate}
Throughout $V(c)$ one has $0<c-R<z$, and therefore
\begin{equation}\label{sc:elementary}
 J(c)=4\int_{V(c)}\frac1{xyz\,r_c}
          \log\frac{r_c-z}{z}\,dx\,dy\,dz .
\end{equation}
\end{lemma}
\begin{proof}
Since $5\rho<1-2e$, omission requires
\[
 \max(2x,x+2y)\le3x<(1+x)/2-e\le R,\qquad x+y+2z<R .
\]
Thus \eqref{sc:first} holds, and all three full square
conditions follow from the cube condition. The last inequality
also treats the third complementary square.
The first deletion is precisely the remaining original retention
test. Every original level is below $T_*$, since the first
subset formula gives at most $233/384-e$, the second gives
at most $(32.742-46e)/53$, and $32.742/53<T_*$.

For a high choice only the first two complementary squares
remain to be checked. The condition on its proposed level is
\[
  D>\begin{cases}
         T_* & (c=T_*),\\
         \max(T_*,R)& (c=T).
     \end{cases}
\]
These conditions agree with the third deletion since $R<c$.

The second deletion concerns the lower choice. Where an original
choice succeeds the triple is already deleted. If the lower choice
would succeed and a high choice is available, then
$R<.617770<T_*<D$, so the high choice also succeeds.
Elsewhere the lower choice is available after original failure.
This proves the assertion about the union.

Finally \eqref{sc:first} and $y\le x$ imply
\[
 z\ge\frac{1-3x-2e}{6}>\frac1{15},\qquad
 c-R\le\frac18-\frac x2+e<\frac{1-3x-2e}{6}.
\]
Thus $2<r_c/z<3$ and $\bar f(s)=\log(s-1)/s$ on this interval
by the delay equations.
\end{proof}

\subsection{Integration on tetrahedra}\label{sc:tetra}
\sectionopening{In this subsection, we apply the Bernstein
integration of Section~\ref{sub:liftpoly} to the two regions
in Lemma~\ref{sc:region}.}

\begin{proposition}\label{sc:boththird}
The two bounds, rounded outwards in units of $10^{-18}$, are
\[
\begin{array}{c|r|r}
 c &\text{lower bound on }10^{18}J(c)&
     \text{upper bound on }10^{18}J(c)\\\hline
 T_*&6629935218732763&6629935218734647\\
 T&12491850553735625&12491850553738953
\end{array}
\]
\end{proposition}
\begin{proof}
Let $Q$ be a convex polytope and $H_1,\ldots,H_k$ the
half-spaces defining one region to be removed. Up to boundaries,
\[
 Q\setminus\bigcap_{i=1}^k H_i
   =\bigsqcup_{j=1}^{k}
    \left[\left(Q\cap\bigcap_{i<j}H_i\right)\setminus H_j\right].
\]
Apply this decomposition successively to the regions in
Lemma~\ref{sc:region}, treating the two subset conditions separately.

At a proper cut, intersect crossing edges by linear interpolation,
and use the convex hull of the plane intersections for the new
face. Ordering its vertices in any coordinate projection of
positive area gives their cyclic order. Each resulting solid is
a union of tetrahedra with disjoint interiors, obtained by joining
its lexicographically first vertex to triangulations of the faces
not containing that vertex. The determinant divided by six in
absolute value gives each volume. All vertices are rational. At each cut the calculation verifies
$\operatorname{vol}(Q)=\operatorname{vol}(Q\cap H_j)
+\operatorname{vol}(Q\setminus H_j)$ by rational arithmetic.

On a tetrahedron of volume $V$, write
\[
 (u_1,u_2,u_3,u_4,u_5)=(x,y,z,r_c,r_c-z),\qquad
 M_i=\max u_i,\qquad d_i=1-u_i/M_i,\qquad a=\max_{i}\max d_i.
\]
The maxima occur at vertices. If $a\ge.31$, bisect the edge
between a minimizing and a maximizing vertex of $u_i$ for the
first index attaining $a$, then repeat on the two parts. Ties in
the vertices use their first occurrence. Put
$b=\log(M_5/M_3)$. By Lemma~\ref{sc:region},
$1\le M_5/M_3\le2$ and $0\le b<1$.
The integrand in \eqref{sc:elementary} is $4/\prod_{i=1}^4M_i$
times
\begin{equation}\label{sc:poly}
 \left(b+\sum_{\ell\ge1}\frac{d_3^\ell-d_5^\ell}{\ell}\right)
 \prod_{i=1}^4\frac1{1-d_i}.
\end{equation}
At degree $j$ the sum of absolute values is bounded by
$3\binom{j+4}{4}a^j$, by expanding the four geometric series.
Choose the first positive degree $n$ for which
\[
 \tau_n=\frac{3\binom{n+5}{4}a^{n+1}}{1-a(n+6)/(n+2)}<10^{-14}.
\]
The ratio of successive majorants beyond $n$ is at most
$a(n+6)/(n+2)$. Hence $\tau_n$ bounds the omitted terms.

Let $\lambda=(\lambda_1,\ldots,\lambda_4)$ be barycentric
coordinates on a tetrahedron $Q$. For $|\alpha|=j$ put
\[
 B_{\alpha}(\lambda)=j!\lambda^\alpha/\alpha! .
\]
Then
\[
 \frac1V\int_Q B_\alpha\,dx\,dy\,dz
 =\frac{3!j!}{(j+3)!}=\binom{j+3}{3}^{-1}.
\]
Thus the mean of each homogeneous part is the arithmetic mean
of its Bernstein coefficients. Multiplying coefficients $p_\alpha$ of degree $j-1$
by the affine function $d_i$ gives coefficients of degree $j$
\[
 \sum_{\nu:\,\alpha_\nu>0}\frac{\alpha_\nu}{j}
        d_i(v_\nu)p_{\alpha-e_\nu},\qquad |\alpha|=j ,
\]
where the $v_\nu$ are the four vertices. This computes the powers
in \eqref{sc:poly}. For each of the four geometric factors in
turn, transform the incoming homogeneous parts $P_j$ by
$Q_0=P_0$ and $Q_j=P_j+d_iQ_{j-1}$. This gives precisely the
truncation at total degree $n$.

At scale $B=2^{53}$ enclose $Bd_i(v_\nu)$ by its floor and
its floor plus one. For $w=(M_5-M_3)/(M_5+M_3)$ use
\[
 0\le b-2\sum_{j=0}^{19}\frac{w^{2j+1}}{2j+1}
 \le\frac{2w^{41}}{41(1-w^2)} .
\]
Round outwards at the same scale. In each multiplication use
the upper endpoint of a nonnegative factor for a negative lower
or a positive upper coefficient, and the lower endpoint otherwise.
Round the divisions by $jB$ and the means outwards.
All coefficients are checked to have magnitude at most $24B$
in these units. Thus the products before division are bounded
by $\max(24j,48)B^2<2^{127}$ for $j\le48$. The sums of
coefficients fit in signed 128-bit integers as well.
Enlarge the sum of the means by $\tau_n$ in each direction,
multiply by $4V/\prod_{i=1}^4M_i$ and sum over tetrahedra using
exact rationals.

The calculation for $T_*$ uses \texttt{sievecheck/residual.py}.
It keeps the remaining solids after the original tests, the
high choices in order of digit sum and then lexicographic order,
and the lower choice. For $T$ use
\texttt{sievecheck/actualthird.py}. This applies the lower
deletion first, then the original subsets in reverse order
with the second formula first, the width and finally the
digits in reverse lexicographic order. The two scripts use
\texttt{limit/poly.py} and \texttt{limit/bern.cpp}.
The counts before and after bisection are
\[
\begin{array}{c|r|r|r|r}
 c&\text{solids}&\text{initial tetrahedra}&
     \text{final tetrahedra}&\max n\\\hline
 T_*&34&155&155&33\\
 T&80&393&428&37
\end{array}
\]
The final rational sums give the stated enclosures.
\end{proof}

\begin{corollary}\label{sc:shell}
One has
\[
 12491850553735712\le10^{18}J(T)\le12491850553738868.
\]
\end{corollary}
\begin{proof}
By Lemma~\ref{sc:region},
\[
 V(T)=V(T_*)\sqcup\bigl(V(T)\cap\{T_*\le R<T\}\bigr).
\]
On the second set only a high choice with $D>R$ can retain a
triple. Removing the corresponding regions leaves nine polytopes.
The program \texttt{sievecheck/shell.py} verifies the identity
of volumes over $\mathbb Q$. Applying the preceding integration
to both sets with $r_c=r_T$ gives the asserted bounds.
\end{proof}

For the upper comparison in Section~\ref{sec:clip} one uses
$J(T_*)$ once, with no further subtraction for the lower third
choice. For the lower comparison in Theorem~\ref{thm:actual},
the integral $J(T)$ may be added to any lower sum over first
failures at five, since the two regions are disjoint.

\section{An upper estimate by integration in the fifth variable}
\label{sc:main}
\sectionopening{In this section, we estimate $K(\mathcal A_2)$
in Lemma~\ref{lem:clip}. We separate the integral of
Section~\ref{sc:thirdpoly} from the contribution of the fifth
prime and bound the latter in Section~\ref{sc:fourth}.}

\subsection{The integral over the levels}\label{sc:derivative}
\sectionopening{In this subsection, we use the continuation
formula of Section~\ref{sub:actual-constant} to integrate
with respect to the level at the fifth prime.}

Throughout this section $U$ denotes an upper level. Put
\[
 T_*=\frac{100000}{161871},\qquad U=.617776>T_*,
 \qquad R=t_1+t_2+3t_3 .
\]
Write $V_3=V(T_*)$ as in Section~\ref{sc:regions} and let
$V_4$ consist of the quadruples retained under $\mathcal A_2$
without a high choice through four.
On $V_4$ write $S=S_4$, $w=t_4$, and let $D_5(v)$ be the level
of $\mathcal A_2$ just before the fifth test at $t_5=v$.
Recall that the changes of level are tested before retention.
In particular
\[
 D_4\le D_5(v)\le T_*,\qquad
 D_5(v)=T_*\quad\text{if a high choice is available at five}.
\]

To compare the ordinary levels with $T_*$, recall the formulas of Section~\ref{sub:actual-data}. For
$\Theta=.61795$, $e=1/480000$, a subset of mass $b$ uses
\begin{align*}
 L(b)&=\min\left(\Theta,(1+b)/2-e,(121-192b)/128-e,
                           105/128-b-e\right),\\
 L_+(b)&=\min\left(\Theta,(1+b)/2-e,(9.742-23b)/7\right)
                    \qquad (b\le.2468).
\end{align*}
For $j=3,4,5$ the widths are
\[
 \begin{gathered}
 W_j=\min\left(\Theta,\frac{32.742-23t_j}{53},
              .6234-t_j/2,1-E_j\right),\\
 E_3=E_4=2t_2,\qquad E_5=\max(2t_2,t_2+t_3+2t_4).
 \end{gathered}
\]
Combining the increasing branch with the last branch of each
subset level gives
\[
 L(b)\le233/384-e,\qquad L_+(b)\le(32.742-46e)/53,\qquad
 W_j\le32.742/53<T_*.
\]
The same width bound holds later. The lower third choice never
exceeds $.617770$. The high choices alone are replaced by $T_*$
once they qualify at their proposed levels.

\begin{lemma}\label{sc:levels}
Extend $\bar f$ by zero on $(-\infty,2]$. Then
\begin{align*}
 K(\mathcal A_2)&\le K[T_*]+I_3+I_4,\\
 I_3&=J(T_*)=\int_{V_3}\frac4{t_3}
       \bar f\left(\frac{T_*-S_3}{t_3}\right)d\omega_3,\\
 I_4&=4\int_{V_4}\int_0^w
       \int_{D_5(v)}^{T_*}
       \bar f'\left(\frac{\lambda-S}{v}-1\right)
       d\lambda\,\frac{dv}{v^3}\,d\omega_4 .
\end{align*}
\end{lemma}
\begin{proof}
For a constant continuation of residual level $a$ and cutoff
$w$ at a retained term of depth $j$, its value in $B_h$ is
$G_j(a/w)/w$. Indeed, for $h<v\le w$ the delay equations give
\[
 \frac{d}{dv}\frac{G_j(a/v)}v
   =-\frac{G_{j+1}(a/v-1)}{v^2}.
\]
Integrate from $h$ to $w$ and use backward induction, finite since
each extension consumes at least $h$. An omitted odd extension
contributes zero by the convention on $f$.

Compare $B_h$ with constant $T_*$. Both rules
retain the first two terms. On common retained terms through four,
the sum of the differences of the leading terms in absolute value
is at most
\[
 \frac{(F-f)(\delta_0/h)}h
 \sum_{j=0}^4\frac{\log^j(\rho/h)}{j!}=o(1)
\]
by Lemma~\ref{lem:actual-gap} and the Dickman bound in
Lemma~\ref{lem:actual-constant}. At a first high choice through
four the two continuations coincide, including simultaneous
omission. The negative sign at three gives $I_3$ in the limit.

For $j\ge3$, write $B_{h,j}$ for the value at a retained
tuple of length $j$. Since the levels are nondecreasing,
\[
 (-1)^j\left(B_{h,j}
 -\frac{G_j((D_j-S_j)/t_j)}{t_j}\right)\le0 .
\]
Indeed, equality holds at eight. For the induction step the
leading terms at depth $j$ cancel. The integral has a minus
sign, and an increase of level decreases $F$ and increases $f$.
An additional odd term is nonnegative by the induction hypothesis.

In particular, on $V_4$, for $h\le v\le w$,
\[
 2e^{-\gamma}B_{h,5}\ge
 \frac4v\bar f\left(\frac{D_5(v)-S}{v}-1\right),
\]
with both sides zero on omission. The fifth term enters with
a minus sign. Its contribution to the difference, including
$dv/v$, is bounded above by
\[
 \frac{4\,dv}{v^2}
 \left[\bar f\left(\frac{T_*-S}{v}-1\right)
       -\bar f\left(\frac{D_5(v)-S}{v}-1\right)\right]
 =\frac{4\,dv}{v^3}\int_{D_5(v)}^{T_*}
       \bar f'\left(\frac{\lambda-S}{v}-1\right)d\lambda .
\]
Integrate over $V_4$ and let $h\downarrow0$ by monotone
convergence.
\end{proof}

For the integration in $v$ define $P(s)=1$ for $0<s\le3$ and
\[
 P(s)=-s^2\bar F'(s)
     =s\bigl(\bar F(s)-\bar f(s-1)\bigr)\quad(s>3),
 \qquad P(\infty)=0 .
\]
The delay equations give $P'(s)=-s\bar f'(s-1)$ almost everywhere.
Thus $P$ decreases weakly, with the indicated limit since
\[
 0\le P(s)\le \frac{s}{s-1}\rho_0(s-2)\qquad(s>3).
\]
Here $\rho_0$ is the Dickman function of
Lemma~\ref{lem:actual-constant}. For $r>0$ and $0\le a<b$,
change variables to $r/v$ to obtain
\begin{equation}\label{sc:kernel}
 \int_a^b \bar f'(r/v-1)\frac{dv}{v^3}
    =\frac{P(r/b)-P(r/a)}{r^2},
 \qquad P(r/0)=0 .
\end{equation}

\begin{lemma}\label{sc:tail}
The contribution to $I_4$ from $w<.006$ is less than $5\cdot10^{-18}$.
\end{lemma}
\begin{proof}
By the singleton bound and retention at three,
\[
 D_3-S_2>.2,\qquad
 D_3-S_3>\tfrac23(D_3-S_2)>2/15,\qquad
 D_4-S>2/15-.006>a=.127 .
\]
Extend the level integral to $[D_4,U]$. By \eqref{sc:kernel}
the integral with the four coordinates fixed is at most
\begin{align*}
 \frac4w\left(\bar F\left(\frac{D_4-S}w\right)
          -\bar F\left(\frac{U-S}w\right)\right)
 &\le\frac4{D_4-S}\rho_0\left(\frac{D_4-S}w-1\right)\\
 &\le\frac4a\rho_0(a/w-1).
\end{align*}
The ordered volume for the first three coordinates is
$\log^3(\rho/w)/6$. Put $u=a/w>21$ and use
$\rho_0(u-1)/u\le1/n!$ on $n\le u<n+1$. The result is at most
\[
 \frac4{6a}\sum_{n\ge21}
 \frac{\log^3(\rho(n+1)/a)}{n!}
 \le\frac{4(3.55)^3}{6a\,21!}
 \left(1-\frac{(23/22)^3}{22}\right)^{-1}<5\cdot10^{-18}.
\]
Indeed $\log x/x$ is decreasing here and
$\sum_{j=0}^{20}3.55^j/j!>22\rho/a$.
\end{proof}

\subsection{First failures at three}\label{sc:third}
\sectionopening{In this subsection, we give a second upper sum
for $I_3$ in Lemma~\ref{sc:levels}. Its comparison with the
tetrahedral estimate of Section~\ref{sc:tetra} is given in
Section~\ref{sc:round}.}

For an integer $m$ divisible by eight, $1000\le m\le96000$,
take boxes of side $1/m$ with lower indices $i\ge j\ge k\ge0$
and $i<\rho m$. Denote the lower endpoints by $x,y,z$ and
the upper endpoints by $X,Y,Z$. Write $H=\lceil mU\rceil$ and
$R^+=X+Y+3Z$.

\begin{lemma}\label{sc:triple}
It suffices to sum over
\[
 \max\left(1,\left\lfloor\frac{m-i-2j}{6}\right\rfloor-3\right)
 \le k\le j,\qquad i+j+3k<H .
\]
Discard every box with $(1+x)/2-e>R^+$ and any further box
on which a uniform choice retains all ordered triples with
$R<T_*$. For each remaining box put
$g=H-i-j-3k$ and $r=2k+g$. An upper bound for its contribution is
\begin{equation}\label{sc:thirdsum}
 \frac{8mg(3r^2-2g^2)}
 {3r(r^2-g^2)\,ijk\,(r-3)} .
\end{equation}
\end{lemma}
\begin{proof}
The singleton is always available since $5\rho<1-2e$.
Thus $R\ge(1+t_1)/2-e$ on $V_3$, giving $3t_3>.2$ and
\[
 k\ge\frac{m-i-2j}{6}-\frac32-\frac{me}{3}.
\]
The other restriction follows from $R<T_*$. A box remaining
after the singleton test has $R^+\ge(1+x)/2-e$, whence
$k>m/20$ and
\[
 0<g/m\le U+6/m-1/2-i/(2m)+e<.1<2k/m .
\]
Increase $T_*$ to $H/m$ in $I_3$. At a contributing point
\[
 2<s=(H/m-S_3)/t_3\le2+g/k<4 .
\]
On this range
$\bar f(s)=\log(s-1)/s$ and
\[
 \log(1+g/k)=2\sum_{n\ge0}\frac{(g/r)^{2n+1}}{2n+1}
 \le\frac{2g(3r^2-2g^2)}{3r(r^2-g^2)} .
\]
Now $H/m-S_3\ge(r-3)/m$ and the logarithmic measure
of the box is at most $1/(ijk)$.
\end{proof}

We specify the sufficient conditions for retention used in
\texttt{direct/correctlow.cpp}. In any level use the lower endpoint
in each increasing branch and the upper endpoint in each decreasing
branch. For $L_+$ require the upper mass to be at most $.2468$.
All left sides of square tests use upper endpoints.
\begin{itemize}
\item Besides the singleton test, put
\[
 C=\max(R^+,2X,X+2Y),\qquad
 C_J=\begin{cases}
 \max(C,X+Z+2Y),&J=\{1,3\},\\
 \max(C,Y+Z+2X),&J=\{2,3\},\\
 C,&\text{otherwise}.
 \end{cases}
\]
Discard a box if $W_3$ at $Z,Y$ exceeds $C$, or if a subset
level from Lemma~\ref{sc:region} exceeds $C_J$.
\item For $[y+z,Y+Z]\subset[.236220,.266600]$, use the lower
level $\min(.617770,.999997-3(Y+Z)/2)$ if it exceeds
$\max(R^+,2X,X+2Y,Y+Z+2X)$. This test suffices even if the
original choice passes on only part of the box. Where it fails
and there is no high choice, the lower choice applies.
\item For digits $a_i\in\{0,1,2\}$ through three let $p,P_0$
be the lower and upper masses $\sum a_it_i$. Require
$\min((1+p)/2,1-3P_0/2)-e>\max(T_*,R^+)$ and the complement
squares at that lower level for unselected $i=1,2$.
The first two full squares follow from $3\rho<T_*$ on the
ordered part. The last square follows from $R<T_*$. Eligibility
uses the proposed level, and retention then uses $T_*$.
\end{itemize}
All these conditions are sufficient. Their failure merely includes
the box in \eqref{sc:thirdsum}.

\subsection{Quadruples and intervals of fifth exponents}\label{sc:fourth}
\sectionopening{In this subsection, we treat the range
$w\ge.006$ left by Lemma~\ref{sc:tail}. We first bound the
level at four, then remove intervals of $v$ on which the
integral of Section~\ref{sc:derivative} vanishes.}

We give the inequalities used in \texttt{largeaudit/low5\_ordinary.cpp}
in real units. They are required only on the ordered part
of each box.

Take $500\mid m$, $500\le m\le20000$, $q=10^4m$ and
$\epsilon_q=\lceil qe\rceil/q$. Use lower endpoints
$x,y,z,u$ with indices $i,j,k,r$ in units of $1/m$, where
\[
 \rho m>i\ge j\ge k\ge r\ge.006m,\qquad
 R^-=x+y+3z<U .
\]
Write $X,Y,Z,W$ for the upper endpoints and put
$R^+=X+Y+3Z$, $S^-=x+y+z+u$, $S^+=X+Y+Z+W$.
For $J\subseteq\{1,2,3\}$ set
\[
 C_3(J)=\max\left(\{0\}\cup
 \left\{\sum_{\ell\le i}X_\ell+X_i+
 \sum_{\substack{\ell>i\\\ell\in J}}X_\ell:
          1\le i\le3,\ i\notin J\right\}\right),
 \qquad (X_1,X_2,X_3)=(X,Y,Z).
\]
For $J\subseteq\{1,2,3,4\}$ use
\[
 C_4(J)=\begin{cases}
 C_3(J\setminus\{4\})+W,&4\in J,\\
 \max(C_3(J),X+Y+Z+2W),&4\notin J .
 \end{cases}
\]
These bound all the complement squares. In fact each selected
position contributes once, independently of its positive digit.
Selecting the next position with exponent $v$ adds $v$ to each
previous complement square.

\begin{lemma}\label{sc:lower}
A lower bound $d$ for $D_4$ on the part in $V_4$ is given by
the following tests. Evaluate the levels as in Section~\ref{sc:third},
using $\epsilon_q$ for $e$ and rounding lower levels down in
units of $1/q$.
\begin{enumerate}
\item Let $A$ be the largest of the singleton and the third
width and subset lower bounds that exceed the applicable
square bounds of Section~\ref{sc:third} for positions one
and two. Omit $R^+$ from these tests. Put $L=\max(A,R^-)$.
\item Let $B$ be the maximum of $L$, the fourth width lower
bound at $W,Y$ and the lower bounds for the subsets $J\cup\{4\}$
exceeding $C_3(J)+W$.
\item If
\begin{equation}\label{sc:freeze}
 R^+\ge A,\qquad [y+z,Y+Z]\cap[.236220,.266600]\ne\varnothing,
\end{equation}
take
\[
 d=\min\bigl(B,\max\{L,\min(.617770,.999997-3(Y+Z)/2)\}\bigr),
\]
with downward rounding. Otherwise put $d=B$.
\end{enumerate}
In either case $d-S^+>.058$.
\end{lemma}
\begin{proof}
On $V_4$ the third cube gives $D_3>R\ge R^-$. If $A>R$,
the candidate giving $A$ passes the third square as well,
since $t_1+t_2+2t_3<R$.
Hence $D_3\ge L$ in all cases.

The full squares through four are below $D_3$, by the singleton,
third retention and $w\le t_3$. For a fourth subset raising the
level, only the complementary squares remain. The condition
on $C_3(J)+W$ suffices. Thus
\[
 D_4\ge
 \begin{cases}
 B,&\text{after ordinary retention at three},\\
 \max\{L,\min(.617770,.999997-3(Y+Z)/2)\},
    &\text{after the lower choice}.
 \end{cases}
\]
The second case requires \eqref{sc:freeze}, since original
failure implies $A\le R$. Taking the smaller bound in that
case gives $d$.

For $a=(1-x)/2-y-\epsilon_q>.2$ the singleton is exact apart
from the change of $e$, since $q$ and $qx$ are even. Hence
\[
 d-S^+\ge\max(a-z-u,2z-u)-4/m
 \ge a/3-4/m>.058 .
\]
\end{proof}

Discard a box if $d\ge U$. Further discards and removals of fifth
intervals use
\[
 \ell_0=2(U+\epsilon_q)-1,\qquad
 h_0=2(1-U-\epsilon_q)/3 .
\]
For any digits on three or four positions write $J$ for the
positive positions and $p,P_0$ for the extreme masses.

\begin{lemma}\label{sc:high}
A box has empty intersection with $V_4$ if either of the following
holds for some ternary digits through three, with $a=1$ or $2$
in the second test.
\begin{align*}
 C_3(J)&<U,&p&\ge\ell_0,& P_0&\le h_0,\\
 C_3(J)+W&<U,&p+au&\ge\ell_0,& P_0+aW&\le h_0.
\end{align*}
On a remaining box, take all digits through four and $a=1,2$.
The intervals
\begin{equation}\label{sc:highinterval}
 0<v\le u,\qquad C_4(J)+v<U,\qquad
 p+av\ge\ell_0,\qquad P_0+av\le h_0
\end{equation}
may be omitted throughout the level integral of $I_4$.
\end{lemma}
\begin{proof}
The proposed level is at least $U>T_*$ in each test. On $V_4$
the full squares through four are below $T_*$ by
Lemma~\ref{sc:lower}. A qualifying choice at three or four
contradicts membership in $V_4$. At five the integrand in
Lemma~\ref{sc:levels} is zero unless
$S+3v<\lambda\le T_*$, apart from endpoints. This implies
the last full square. Hence \eqref{sc:highinterval} gives
$D_5(v)=T_*$ wherever the integrand could be positive.
\end{proof}

In the fourth test one can skip consecutive indices $r$ satisfying
the same three inequalities. Indeed, with fixed earlier digits the
lower mass test is increasing in $r$, and the other two give upper
bounds for $r+1$. Their intersection is a single integer interval.
All intervals of $v$ are rounded inward on the grid $1/q$,
subtracting $1/q$ before rounding an upper bound that must hold
strictly at grid points.

For each remaining box divide $[d,U]$ at
$d+\lfloor jq(U-d)/4\rfloor/q$ for $j=1,2,3$.
Write $[\lambda_0,\lambda_1]$ for one of the four intervals of
positive length. The next lemma treats this interval only.

\begin{lemma}\label{sc:ordinary}
Suppose \eqref{sc:freeze} fails. Take $t=\lambda_1$ and restrict to
$0<v\le u$, $S^++2v<t$. On the present interval of levels
one may also omit the following subsets in the fifth variable.
\begin{enumerate}
\item For the width take
\[
 \max(2Y,Y+Z+2W)\le1-t,\qquad
 v\le\min\{(32.742-53t)/23,1.2468-2t\}.
\]
\item For each $J\subseteq\{1,2,3,4\}$ use digits one on $J$
and zero elsewhere. Take
\begin{align*}
 C_4(J)+v&<t,\qquad p+v\ge2(t+\epsilon_q)-1,\\
 P_0+v&\le\max\left\{
 \min\left(\frac{121-128(t+\epsilon_q)}{192},
                   \frac{105}{128}-t-\epsilon_q\right),
 \min\left(.2468,\frac{9.742-7t}{23}\right)\right\}.
\end{align*}
\end{enumerate}
\end{lemma}
\begin{proof}
Suppose $D_5(v)<\lambda\le\min(t,T_*)$. Then $D_4<t$
and no high choice occurs at five. By the failure of
\eqref{sc:freeze}, the ordinary estimates are available.
The four preceding full squares hold at $D_4$ and
$S+2v\le S^++2v<t$. In the two cases respectively,
\[
 W_5\ge t,\qquad
 \max\{L(p_{\rm act}+v),L_+(p_{\rm act}+v)\}\ge t,
\]
where $p_{\rm act}=\sum_{j\in J}t_j$ and $L_+$ is omitted
outside its domain. Indeed $p\le p_{\rm act}\le P_0$ and
$t\le U<\Theta$. The two minima in the second test are the
upper restrictions on the mass from $L$ and $L_+$ respectively.
The remaining squares follow from $C_4(J)+v<t$. Hence either
test gives $D_5(v)\ge t$, a contradiction.
\end{proof}

\begin{proposition}\label{sc:sum}
For each interval of levels merge the intervals of
Lemmas~\ref{sc:high} and~\ref{sc:ordinary} and denote their
disjoint components by $(a,b)$, ignoring endpoints. Put
\[
 \alpha=\lambda_0-S^+,\qquad \beta=\lambda_1-S^+,\qquad
 \xi=\lambda_1-S^-,\qquad
 E=P(\alpha/W)-\sum_{(a,b)}
       [P(\xi/b)-P(\alpha/a)]_+ .
\]
If $\Pi$ is the product of the factorials of the multiplicities in
$(i,j,k,r)$, the contribution to $I_4$ from this box and interval
of levels is at most
\begin{equation}\label{sc:fourthsum}
 \frac{4E(\lambda_1-\lambda_0)}{\alpha\beta\, i j k r\,\Pi}.
\end{equation}
\end{proposition}
\begin{proof}
By Tonelli's theorem we may integrate first in $v$.
Remove the intervals $(a,b)$ before enlarging the domain
in $\lambda$ to $[\lambda_0,\lambda_1]$. The remaining kernel
is nonnegative, so this gives an upper bound.

Put $r_0=\lambda-S\in[\alpha,\xi]$ and
$V=(0,w]\setminus\bigcup(a,b)$. Since $b\le u\le w\le W$,
\eqref{sc:kernel} and monotonicity of $P$ give
\[
 r_0^2\int_V\bar f'(r_0/v-1)\frac{dv}{v^3}
 =P(r_0/w)-\sum_{(a,b)}[P(r_0/b)-P(r_0/a)]\le E .
\]
Finally,
\[
 \int_{\lambda_0}^{\lambda_1}\frac{d\lambda}{(\lambda-S)^2}
 \le\frac{\lambda_1-\lambda_0}{\alpha\beta},
 \qquad
 \int_{\text{ordered box}}d\omega_4
 \le\frac{m^{-4}}{\Pi}\frac{m^4}{ijkr}.
\]
Multiplication by $4E$ gives \eqref{sc:fourthsum}.
\end{proof}

\subsection{Directed arithmetic and totals}\label{sc:round}
\sectionopening{In this subsection, we bound the rounding errors in
Sections~\ref{sc:third} and~\ref{sc:fourth} and evaluate the
upper bound of Lemma~\ref{sc:levels}.}

For \eqref{sc:thirdsum}
test the inequalities by cross multiplication with unit denominator
$48000000m$. This makes the endpoint masses and the terms with
$e$ exact. For \eqref{sc:fourthsum} use the integer units of
Section~\ref{sc:fourth}. In computing lower bounds one may replace a
negative quotient rounded toward zero by zero when comparing it
with a positive required level. A nonpositive upper endpoint for
$v$ gives no interval.

\begin{lemma}\label{sc:delay}
Let $M=65536$ and $A_0=10^{12}$. The following calculation encloses
$P$ at scale $10^8$. At $s_j=j/M$ for $M\le j\le10M$, compute
\begin{align*}
 s_j\bar F(s_j)&=1+\int_3^{s_j}\bar f(y-1)\,dy,\\
 s_j\bar f(s_j)&=\int_2^{s_j}\bar F(y-1)\,dy ,
\end{align*}
taking an integral as zero below its initial point. Use endpoint
sums of mesh $1/M$, rounding the division by $s_j$ outwards
at scale $A_0$. For $j>3M$ subtract the resulting intervals
in $s_j(\bar F(s_j)-\bar f(s_j-1))$, round outwards at scale
$10^8$ and intersect with $[0,1]$. Use $P=1$ through three,
and use $[0,P^+(10)]$ beyond ten.
\end{lemma}
\begin{proof}
For the increasing integrand the left endpoint lower sum and right
endpoint upper sum enclose the integral. For the decreasing integrand
reverse the endpoints. Every ordinate used was computed earlier,
so induction proves the enclosures. The extension follows from
$0\le P\le1$ and monotonicity.
\end{proof}

At off-grid arguments use the preceding grid point for an upper
bound and the following one for a lower bound. In $E$ of
Proposition~\ref{sc:sum} use the upper bound in the first term
and the lower bound for each subtracted positive part.
Round each resulting summand and each \eqref{sc:thirdsum} upward
in units of $10^{-18}$.

All intermediate level tests fit in signed 64-bit integers.
At three, the largest positive product in testing $T_*$ is bounded
by $(5/8)\,m\cdot48000000\cdot1618710<2^{63}$.
At four, the largest endpoint products are below $10^{15}$.
The fourth exclusions involve at most $2\cdot3^3$ intervals.
At five there are at most $2\cdot3^4+1+2^4=179$ intervals per
level interval. In Lemma~\ref{sc:delay} the upper ordinates before
scaling are at most one by induction, so the partial sums and the
products in the subtraction are at most $10MA_0$.

For the final divisions use signed 128-bit integers.
At three, $k\le H/5$, $g<.1m$ and $r<.35m$.
The sum of the scaled numerator and denominator is below
\[
 24\cdot10^{18}\cdot .1\cdot .35^2 m^4+3m^7<2^{127}.
\]
At four the corresponding bound is
\[
 4\cdot10^{18}q^2+24q^2(4000)^4<2^{127}.
\]
For the sums themselves use $i,j,k>m/20$ and $r-3>.09m$
at three, and $\alpha>.058$ and $i,j,k,r\ge.006m$ at four.
Even replacing the numbers of summands by $m^3$ and $4m^4$,
respectively, gives totals below $10^{31}$ in the scaled units.

\begin{proposition}\label{sc:total}
The coefficient of the rule in Section~\ref{sub:clipdef} satisfies
\[
 K(\mathcal A_2)<6.499004255226728460 .
\]
\end{proposition}
\begin{proof}
Here are the counts of boxes included and the resulting upper
sums in units of $10^{-18}$. The final column at four excludes
$w<.006$.
\[
\begin{array}{c|r|r|r}
 &m&\text{boxes}&\text{upper sum}\\\hline
 I_3&62504&1857989463&6715171618085639\\
 I_4&7500&10290743798&5383418658285076
\end{array}
\]
For the final comparison replace the third sum by the
upper estimate for $I_3=J(T_*)$ in Proposition~\ref{sc:boththird}.
Adding five units at four by Lemma~\ref{sc:tail} gives
\[
 I_3+I_4<.006629935218734647+.005383418658285081
         =.012013353877019728 .
\]
For $b=T_*/\rho-3\in(0,.1)$
the delay identities give
\[
 K[T_*]=\frac4{T_*}\left(1+\int_0^b\frac{\log(1+x)}{2+x}\,dx\right)
 <6.486990901349708732 .
\]
Indeed, the first $25$ terms of each Taylor series give positive
upper estimates on $(0,b]$. The rational constant comparison is recorded
in \texttt{replay\_low/run.py}. Apply Lemma~\ref{sc:levels}.
\end{proof}

\section{A lower bound for the first failure at five}
\label{sec:fifth-enclosure}

\sectionopening{In this section, we bound the term $j=5$ of
Theorem~\ref{thm:actual} from below. It is disjoint from the
first omissions at three in Section~\ref{sc:thirdpoly} and the
terms retained through six in Section~\ref{sec:lastsix}.}

\subsection{An interval of omitted fifth sizes}
\label{sec:five-cases}

\sectionopening{In this subsection, we construct an interval of
fifth exponents on which all the choices in
Section~\ref{sub:actual-data} omit the fifth term. The same
interval in the variable $g$ will serve for a whole box in
Section~\ref{sec:refined5}.}

Put $T=5/8$, $(t_1,t_2,t_3,t_4,t_5)=(x,y,z,w,v)$ and
\[
 S=S_4,\qquad A=T-S,\qquad R=S+3v,\qquad g=T-R .
\]
Our aim is to find $l<h$ such that $l<g<h$ implies $D_5\le R$.

Use the ordered part of a box of side $1/m$ with descending
upper endpoints $(X,Y,Z,W)/m$, where $8\mid m$ and
$3200\le m\le8000$. Write $u_i$ for its lower endpoints,
$A_+=T-\sum_{i=1}^4u_i$ and $A_-=A_+-4/m$.
Require $X\le m\rho$, $X+Y+3Z<mT$ and retention through
three throughout the ordered part. Use the third tests
in Section~\ref{sub:actual-data}, replacing every full square,
complementary square and cube by its upper bound, and every
proposed level by the minimum of the lower bounds for its
affine branches. In particular the decreasing branches of $W_3$
use $Z/m$. For the lower choice test the entire interval
$[u_2+u_3,u_2+u_3+2/m]$ for inclusion in $[.236220,.266600]$.
If this choice would pass but is unavailable, either an original
test has passed or a higher choice retains the triple.

Set
\[
 l=\max(0,A_+-3u_4),\qquad
 h=\min\left(\frac18,\frac{2A_-}5,
 \frac{.0096+A_-}{7},\frac{1.149+23A_-}{182}\right).
\]
For $l<g<h$ we have
\[
 0<v=(A-g)/3\le w,\qquad 0<g<2A/5,\qquad R>1/2.
\]
Since $v\le w\le z$,
\[
 m/2<mR\le X+Y+Z+4W\le X+Y+5Z .
\]
Thus $W>(m/2-X-Y-Z)/4$. For the lower sum we retain only boxes with
\[
 X+Y+4Z>m/2,\qquad
 W\ge\max\{1,\lfloor(m/2-X-Y-Z)/4\rfloor\}.
\]
The stronger restriction on $Z$ may discard contributing boxes.
This is permissible since the integrand defining $J_5^{\rm act}$
in Section~\ref{sec:refined5} is nonnegative.

For $3\le j\le5$, Section~\ref{sc:derivative} gives
\[
 W_j\le\min\{.6234-v/2,(32.742-23v)/53\}.
\]
Hence $W_j>R$ requires $7g>.0096+A$ and
$182g>1.149+23A$, contrary to the definition of $h$.

\begin{lemma}\label{five:affine}
Suppose a remaining choice at level $D$ retains the fifth
term, and put $G=T-D$. Write $p=\sum_{i=1}^4 a_it_i+d v$
with $a_i,d\in\{0,1,2\}$, using zero digits beyond the last
selected position. Define
\[
 \begin{gathered}
 P=\sum a_i u_i,\quad r=\sum a_i,\quad s=\#\{i:a_i=0\},\\
 C_d^-=3P-3/4+d(A_+-s/m),\qquad
 C_d^+=3(P+r/m)-3/4+d(A_+-(4-s)/m).
 \end{gathered}
\]
Then $0\le G<g$. Each expression in the first line and
each expression for the indicated choice is a lower bound for $G$.
\[
\begin{array}{c|l}
\text{choice}&\text{lower bounds}\\\hline
\text{all}&(dg-C_d^+)/6,\ (C_d^--dg)/2\\
L,L_+&.00705\\
L&(.109375+C_d^--dg)/2,\ (.1640625+C_d^--dg)/3\\
L_+&(1.149+23C_d^--23dg)/21\\
L_s&.00723
\end{array}
\]
Moreover $dg\ge C_d^-+.0096$ for $L_+$, and
$C_d^--.01446<dg<C_d^++ .04338$ for a high choice.
\end{lemma}
\begin{proof}
The coefficients of $t_i$ in $3p-3/4+dg$ are $3a_i-d$.
Hence
\[
 C_d^-\le3p-3/4+dg\le C_d^+ .
\]

For all remaining choices,
\[
 D\le\min\{(1+p)/2,1-3p/2\},\qquad
 G\ge\max\{-(3p-3/4)/6,(3p-3/4)/2\}.
\]
For $L$ use $105/128-p-e>1/2$, so $p<.321$ and
$105/128-p-e<1-3p/2$. For $L_+$ use $p\le.2468$,
and for $L_s$ use $p\ge.236220$. The remaining bounds follow
by inserting the corresponding affine branches of the levels.
For a high choice,
\[
 G<T-T_*<.00723
 \implies C_d^- - 2\cdot.00723<dg<C_d^++6\cdot.00723 .
\]
\end{proof}

Put
\[
 B(\mathbf t)=\max\left(
 \left\{\sum_{a_i>0}t_i\right\}\cup
 \left\{\sum_{j<i}t_j+2t_i+\sum_{j>i,\,a_j>0}t_j:a_i=0\right\}
 \right)
\]
on the first four positions. The complementary squares give
\[
 \begin{array}{ll}
 d=0:&G<T-B(\mathbf u),\\
 d>0:&B(\mathbf t)+v<D,\quad
       g>3G+3B(\mathbf t)-S-2T\ge3G+J .
 \end{array}
\]
Here $J$ is the maximum of the separate affine minima on the
box in $3B(\mathbf t)-S-2T$. The sum of the selected sizes
is at most $S+v<D$. After the last selected position the
additional squares follow from the third cube, the first two
squares and ordering. This also treats the original third choices
with only the specified complementary squares.

For a direct calculation of $mJ$ start with zero. At a
nonzero digit add $3m u_i$. At a zero digit replace the
current number $j$ by
\[
 \max\left(j-1,\ 3m\left(\sum_{k<i}u_k+2u_i\right)\right).
\]
Finally add $m(A_+-3T)$. This uses the coefficient $-1$
of each later omitted coordinate in the corresponding affine
form.

For each digit choice substitute the bounds of
Lemma~\ref{five:affine} in $g>G$ and the additional inequalities.
For example the complementary condition for a positive final
digit gives
\[
 (2-d)g>2J-C_d^+,\qquad (2+3d)g>2J+3C_d^- .
\]
For $d=1$ and $L_+$ put $a=1.149+23C_d^-$.
The last bound for $L_+$ gives $44g>a$ and $30g>a+7J$.
Ordinary subsets have only zero and one as digits. The lower
choice $L_s$ uses $(0,1,1,0,0)$. If a choice is possible, let $H_a$ be the largest of the
necessary lower bounds on $g$ just obtained, including zero.
Replace $h$ by $\min(h,H_a)$. It is harmless to include extra
choices or to decrease $H_a$. At any intermediate step,
\[
 B(\mathbf u)\ge T\quad\text{or}\quad 3P-3/4\ge2h
\]
excludes all extensions of the chosen digits. Indeed both left
sides are nondecreasing upon extension, and
$g>(3p-3/4)/2$. If $h\le l$ the box contributes zero.

\subsection{Integration over the boxes}\label{sec:refined5}

\sectionopening{In this subsection, we integrate the fifth
term of Theorem~\ref{thm:actual} over the intervals obtained
in Section~\ref{sec:five-cases}.}

Put
\[
 J_5^{\rm act}=4\int_{\mathcal E_5}\bar f((T-S_5)/t_5)\frac{d\omega_5}{t_5}.
\]

\begin{proposition}\label{prop:refined5}
The contribution from the first failure at five satisfies
\[
 J_5^{\rm act}\ge 0.001284260944357806 .
\]
\end{proposition}
\begin{proof}
On the common interval $l<g<h$ one has $2<(A-v)/v<4$.
Changing variables to $g$, the density before the first four
logarithmic measures is
\[
 \frac{4\log(1+g/v)}{3v(2v+g)} .
\]
Put $r=g/A$. Keeping the first two terms of the odd logarithm
series with argument $g/(2v+g)=3r/(2+r)$ gives, relative
to $18g/A^3$, the lower bound
\[
 \frac{1+3r^2/(2+r)^2}{1-(3r^2+r^3)/4}
 \ge 1+\frac{61}{48}r^2 .
\]
Indeed $r\le2/5$ gives $3/(2+r)^2\ge25/48$. Thus the integral
in $g$ is at least
\[
 \frac{9(h^2-l^2)}{A^3}
 \left(1+\frac{61(h^2+l^2)}{96A^2}\right).
\]
If $h>l$, then $A_+>0$ and $u_4>0$, since $u_4=0$
would imply $l=A_+>h$. For $k=3,5$ the function
\[
 \log\frac1{A^k xyzw}=-k\log A-\sum_{i=1}^4\log t_i
\]
is convex, so $1/(A^k xyzw)$ is convex as well.
Permutations of coordinates with the same interval
preserve this function. Hence its mean over the ordered part
equals its mean over the full box, and Jensen's inequality
gives a lower bound at the four midpoints.

The program \texttt{direct/lower/refined.cpp} uses
$Q=840$, $H=Qmh$, $L=Qml$ and $M=mA_+-2$.
Let $\Pi$ denote the product of factorials of multiplicities
of the four upper endpoints. The ordered volume is $1/(\Pi m^4)$.
The contribution in units of $10^{-18}$ is bounded below by
\[
 b+\left\lfloor\frac{61b(H^2+L^2)}{96Q^2M^2}\right\rfloor,
 \qquad
 b=\left\lfloor
 \frac{144m(H^2-L^2)10^{18}}
 {Q^2M^3\Pi\prod_{i=1}^4(2mu_i+1)}
 \right\rfloor .
\]
Round the initial $h$ and intermediate lower thresholds down
in units of $1/(Qm)$. The starting $l$ is exact. Truncation
of negative lower thresholds towards zero is harmless since
zero already enters the maximum. The high lower inequality
involving $.01446$ subtracts an extra unit after rounding
the subtracted quantity down. The tests for discarding
choices use exact cross products or weaker necessary tests.

Since $H\le Qm/8$, $M\le m$, $\Pi\le24$, $2mu_i+1\le2m/5$
and $b<10^{18}$ as checked by the program, the displayed
products fit in signed $128$-bit arithmetic. The correction
is at most $.204b$ since $h\le2A_-/5$.
At $m=8000$ the numbers of visited boxes and positive summands
and the sum are
\[
 55555348234,\qquad 17979615055,\qquad 1284260944357806 .
\]
Only the last integer divided by $10^{18}$ is used.
\end{proof}

\section{A contribution after six retained factors}\label{sec:lastsix}

\sectionopening{In this section, we estimate the part of
Theorem~\ref{thm:actual} left after the contributions of
Sections~\ref{sc:thirdpoly} and~\ref{sec:fifth-enclosure}.
A level close to $5/8$ requires a sum of the six exponents
with coefficients in $\{0,1,2\}$ close to $1/4$.}

\subsection{Reduction to one exponent}\label{lastsix:reduce}

\sectionopening{In this subsection, we normalize the six
exponents by $T-S_5$ to separate the first integration in
Section~\ref{lastsix:average}.}

Write $T=5/8$, $e=1/480000$, $\rho=.19998$ and
$D=\max(T_*,D_6)$ on the set $\mathcal C_6$ retained through six.
All subsequent levels are bounded by $D$. Put
\[
 \mathcal L=K_{\rm act}-\frac4\rho\bar F(T/\rho)
 -4\sum_{j=3,5}\int_{\mathcal E_j}
       \bar f((T-S_j)/t_j)\frac{d\omega_j}{t_j}.
\]
The following lower estimate will allow us to use the ordered
variables after a common change of scale.

\begin{lemma}\label{lastsix:identity}
Let $r=T-S_5$, $x_i=t_i/r$ for $i\le6$ and $B=1+x_2+x_3+x_4+x_5$.
Define $D_0(s)=-s^2\bar F'(s)$ for $s\ge1$.
With $\Delta=T-D$ one has
\[
 \mathcal L\ge
 \frac4{T^2}\int_{\mathcal C_6}\Delta
   \left(1+\frac{B}{x_1}\right)D_0(1/x_6-1)
   \frac{dx_1}{(1-x_6)^2}\prod_{i=2}^6\frac{dx_i}{x_i}.
\]
Here $\mathcal C_6$ denotes its image in the new coordinates.
\end{lemma}
\begin{proof}
At each retained sextuple use constant continuation at $D$.
The even value with the original rule is at least this
comparison value, by the alternating argument of
Theorem~\ref{thm:actual}. In particular an omitted seventh term
has value zero, at most the comparison value there.
This gives the lower bound
\[
 4\int_{\mathcal C_6}
 \left(\bar F((D-S_6)/t_6)-\bar F((T-S_6)/t_6)\right)
 \frac{d\omega_6}{t_6}.
\]
The fifth cube puts both arguments in $[1,\infty)$.
Since $D_0=P$ there, Section~\ref{sc:derivative} gives
\[
 \frac{\bar F((D-S_6)/t_6)-\bar F((T-S_6)/t_6)}{t_6}
 =\int_D^T\frac{D_0((v-S_6)/t_6)}{(v-S_6)^2}\,dv
 \ge\frac{\Delta D_0((T-S_6)/t_6)}{(T-S_6)^2}.
\]
With $t_i=r x_i$ we have
\[
 r=\frac{T}{B+x_1},\qquad T-S_6=r(1-x_6),
\]
\[
 \det\left(\frac{\partial\log t_i}{\partial\log x_j}\right)
 =1-\frac{\sum_{i=1}^5x_i}{B+x_1}
 =\frac1{B+x_1}.
\]
Substitution proves the lemma.
\end{proof}

\subsection{The averaging inequality}\label{lastsix:average}
\sectionopening{In this subsection, we integrate $\Delta$
in the first variable of Lemma~\ref{lastsix:identity}. The other
five variables range over a box as in Section~\ref{lastsix:sum}.}

Choose $m$ divisible by five.
For $2\le i\le6$ take the ordered part of
$(n_i-1)/m<x_i<n_i/m$ with $n_2\ge\cdots\ge n_6>m/5$.
Put $b=m+\sum_{i=2}^5n_i$, $\alpha=(1/2-e)/T=239999/300000$,
and
\[
 \begin{aligned}
 \ell&=\max\left\{n_2,
 \left\lceil\frac{n_2+3n_3-\alpha(b-2)}{\alpha-1/2}\right\rceil,
 \left\lceil\frac{(1-\alpha)b-m+2n_5}{\alpha-1/2}\right\rceil\right\},\\
 u&=\left\lfloor\frac{\rho(b-4)}{T-\rho}\right\rfloor .
 \end{aligned}
\]
Use only boxes with $\ell<u$ and restrict to $\ell<X=mx_1<u$. These bounds give $t_1<\rho$
and ensure that the third and fifth cubes hold at the singleton
level $(1+t_1)/2-e$. Indeed their left sides after division
by $r$ and subtraction of $\alpha B+x_1$ are
$x_2+3x_3-\alpha B$ and $(1-\alpha)B-1+2x_5$.
Both are below $(\alpha-1/2)x_1$ by the extreme endpoints.
Thus all six terms are retained.

For every $0\le d\le 1/160$, the inequality $\Delta<e+d$
requires a high choice, since $T_*\le T-e-1/160$.
Append zeros to its digits to obtain $a_1,\ldots,a_6$.
Writing $p=\sum a_i t_i$, we necessarily have
\[
 1/4-2d<p<1/4+2d/3 .
\]
For every $i\le5$ with $a_i=0$ we also have
\[
 x_i+{\bf1}_{a_6>0}x_6
 <1+\sum_{\substack{i<j\le5\\a_j=0}}x_j .
\]
This follows by replacing the level in the complementary square
by $T$. After the last selected index it follows from the
third and fifth cubes and ordering. Discard a choice when
$n_i-1+{\bf1}_{a_6>0}(n_6-1)\ge m+\sum_{i<j\le5,\ a_j=0}n_j$
for any such index $i\ge2$. At $i=1$ the same test gives an
upper endpoint for $X$.

Let $M=b+u$, $c=5a_1-2$ and
\[
 C=m\left(\sum_{i=2}^5(5a_i-2)x_i+5a_6x_6-2\right).
\]
Denote the extreme values on the full box by $C^-,C^+$.
The condition on $p$ implies $-16dM<cX+C<16dM/3$.
For fixed $k\in\{160,800,4000\}$, intersect $[\ell,u]$,
the upper bound just given for $X$ when applicable,
and the interval defined by
\[
 -C^+-\lceil16M/k\rceil\le cX\le-C^-+\lceil16M/(3k)\rceil ,
\]
rounding the two endpoints for $X$ outwards to integers.
Write $[L_a,U_a]$ for the result and ignore intervals of zero
or negative length. Put $P=1024$ and
\[
 \begin{aligned}
 W&=\left\lfloor P(u-\ell)\frac{u+\ell+2(b-4)}{u+\ell}\right\rfloor,\\
 Z_k&=\sum_a
 \left\lceil\frac{64P(b+L_a)(b+U_a)}{3L_a|5a_1-2|}\right\rceil .
 \end{aligned}
\]
The sum uses all ternary choices satisfying these necessary tests.

\begin{lemma}\label{lastsix:ave}
For each such $k$,
\[
 mP\int_{\ell/m}^{u/m}
 \left(1+\frac B{x_1}\right)\Delta\,dx_1
 \ge eW+
 \begin{cases}
 W^2/(2Z_k),&Z_k\ge kW,\\
 (2kW-Z_k)/(2k^2),&Z_k< kW .
 \end{cases}
\]
\end{lemma}
\begin{proof}
The weighted length of the whole interval times $mP$ is at
least $W$ by convexity in $x_1$. For fixed $x_2,\ldots,x_6$
and $0<d\le1/k$, each contributing choice has $L_a\le X\le U_a$.
In the necessary inequalities involving $C$ we may replace
$M$ by $b+U_a$, since $m(B+x_1)\le b+U_a$.
The length in $X$ excluded by this choice is at most
$64d(b+U_a)/(3|c|)$. Since $1+B/x_1\le1+b/L_a$ there,
we obtain
\[
 mP\int_{\substack{\ell/m<x_1<u/m\\\Delta\ge e+d}}
 \left(1+\frac B{x_1}\right)\,dx_1\ge[W-dZ_k]_+ .
\]
Since $\Delta\ge e$ everywhere, the claimed bound follows by
integrating in $d$ and adding $eW$. Indeed,
\[
 \int_0^{1/k}[W-dZ_k]_+\,\mathrm{d}d
 = W\eta-\tfrac12 Z_k\eta^2,\qquad
 \eta=\frac{W}{\max\{kW,Z_k\}}.
\]
\end{proof}

\subsection{The finite sum}\label{lastsix:sum}
\sectionopening{In this subsection, we sum the lower bounds of
Section~\ref{lastsix:average} in Lemma~\ref{lastsix:identity}.
On each box we take the largest of the three bounds corresponding
to $k=160,800,4000$.}

Let $K'=10^8$ and multiply the two summands on the right side
of Lemma~\ref{lastsix:ave} by $K'$, taking their floors
separately. Write $J$ for the largest of the three resulting sums.
For $s=m/(n_6-1)-1$ put
\[
 R=
 \begin{cases}
 1,&s\le3,\\
 \displaystyle
 1-\frac{s}{s-1}\left(2a+\frac{2a^3}{3(1-a^2)}\right),
       \qquad a=\frac{s-3}{s-1},&3<s\le4.
 \end{cases}
\]
Indeed $D_0(1/x_6-1)\ge D_0(s)$. For $3<s\le4$ one has
$D_0(s)=s(\bar F(s)-\bar f(s-1))\ge1-s\log(s-2)/(s-1)\ge R$
by the odd series for the logarithm.

\begin{proposition}\label{lastsix:score}
The remaining contribution satisfies
\[
 \mathcal L\ge .000392559033037232 .
\]
\end{proposition}
\begin{proof}
Write $\Pi$ for the product of factorials of multiplicities
among $n_2,\ldots,n_6$. On the ordered part $E$ of the box, symmetry and the midpoint
inequality give
\[
 \int_E\prod_{i=2}^6\frac{dx_i}{x_i}
 =\frac1\Pi\prod_{i=2}^6\log\frac{n_i}{n_i-1}
 \ge\frac{2^5}{\Pi\prod_{i=2}^6(2n_i-1)}.
\]
Since $(1-x_6)^{-2}\ge m^2/(m+1-n_6)^2$, Lemmas
\ref{lastsix:identity} and~\ref{lastsix:ave} give the following
lower bound for the contribution of $E$ in units of $10^{-18}$.
\[
 \left\lfloor
 \frac{8192\cdot10^{18}m\lfloor JR\rfloor}
 {25 P K' (m+1-n_6)^2\Pi\prod_{i=2}^6(2n_i-1)}
 \right\rfloor .
\]
The program \texttt{fifthref/terminal.cpp} uses $5\mid m$,
$10\le m\le100$. Restrict to $n_2\le 3m$, $n_3\le 11m/10$,
$n_5\le 5m/12$, with the ordering and lower limit already
specified. The omitted integrals are nonnegative.
All computations have integer arguments. In particular
$b\le7m$, $u\le4m$, $\ell>m/5$ give $W\le18mP$,
$Z_k<10^{12}$ and $J<2\cdot10^{12}$.
The integer products with $K'$ in Lemma~\ref{lastsix:ave},
the product for $\lfloor JR\rfloor$, the numerator and
denominator of the final summand and the sum are formed in
signed $128$-bit arithmetic. They are each below $10^{37}$
using $n_i\le300$, $\Pi\le120$ and the checked bound $10^{18}$
for each summand. The remaining products are below $10^{17}$.
The counts of boxes with $\ell<u$ and the resulting sums are
\[
 \begin{array}{r|r|r}
 m&\text{boxes}&\text{sum}\\\hline
 20&6550&49183370009960\\
 30&57732&112501194123379\\
 40&264437&183042104565210\\
 60&2179505&278830065196168\\
 100&29855660&392559033037232
 \end{array}
\]
The last line gives the assertion.
\end{proof}

\paperpart{The common level in the signed estimates}
\section{The common level for the two bilinear estimates}
\label{sec:mixed_recovery29}

\sectionopening{In this section, we apply the two bilinear estimates
of Dai and Li~\cite[Proposition~7.1]{DL} to the excess terms of
\cite[Section~6]{G}. We determine the largest common level in
Section~\ref{mixed29:sharp} and evaluate the resulting densities
in Section~\ref{mixed29:integrate}.}

Lemma~\ref{verify:principal} treats the principal medium variables
directly. We retain the estimates for smooth terms and small
cofactors in \cite[Section~6]{G}. Let
\[
 \begin{gathered}
 e=10^{-7},\qquad .33305\le h\le .36,\qquad a\in\{.055,.060,.064\},\\
 T=(2-h)/3-20e,\qquad A=h+15e,\qquad E=1-T-10e .
 \end{gathered}
\]
Let $s\in[h-.00005,h)$ be the exponent of the large marked
prime. In a pair the second exponent $s'$ satisfies
\[
 s'\ge a,\qquad s+2s'<T,\qquad T-s-s'>2a .
\]
Write $M=s$ for a single mark and $M=s+s'$ for a pair. Then
\begin{equation}\label{mixed29:marks}
 M\le (T+h)/2=E-20e,\qquad E-e>.44435 .
\end{equation}
In this part $K$ denotes the sum of the two excess masses of
\cite[Section~6]{G}, counting both contributions on their
intersection. Write $\gamma_{\rm E}$ for Euler's constant and put
\[
 V_+(r,a)=\frac{2e^{-\gamma_{\rm E}}}{a}F_{\rm sieve}(r/a),
 \qquad
 V_-(r,a)=\frac{2e^{-\gamma_{\rm E}}}{a}f_{\rm sieve}(r/a),
 \qquad D_*=\frac{35}{58}.
\]

\begin{proposition}\label{mixed29:main}
Let $.6034\le D\le D_*$. In units of $\delta H_N$ the counts
on the large marked intervals of \cite[Sections~6 and~9]{G}
admit the upper density $\mathcal A(s)\,ds/s$ for one mark
and the lower density $\mathcal C(s+s')\,(ds/s)(ds'/s')$ for
two marks, where
\begin{align*}
 \mathcal A(s)&=(1+K)V_+(T-s,a)-K V_-(D-s,a),\\
 \mathcal C(s+s')&=
 \big[(1+K)V_-(T-s-s',a)-K V_+(D-s-s',a)\big]_+ .
\end{align*}
Both inequalities hold after integration over fixed admissible
cells, uniformly in the interval of Section~\ref{sec:intro}.
One may replace $K$ by any upper bound for it.
\end{proposition}

\subsection{Two factorizations of the modulus}
\label{mixed29:exponents}

\sectionopening{In this subsection, we verify the length
inequalities of \cite[(78)--(80)]{DL} for the two sieve
polynomials used in Section~\ref{mixed29:apply}.}

Write the modulus as $QV$ with the marks in $Q$. For
$I,J\mid V$ let $q,v,i,j$ denote the respective exponents of
$Q,V,I,J$. Write $\nu$ for the exponent of the shorter input and put
\[
 t=q+v,\quad c=\nu+v,\quad f=\nu-q=c-t,\quad
 p=i+j,\quad a_0=\max(1/4,p).
\]
In \cite[(79)]{DL} the four left sides are
\[
 \begin{aligned}
 H_1&=2c-1-p,& H_2&=c+p/2+a_0-1,\\
 H_3&=3p/4+a_0-t+B,&
 H_4&=5p/8+a_0+f/2-1/2+B,
 \end{aligned}
 \qquad B=\tfrac7{64}[c+t-4a_0]_+ .
\]
For \cite[(80)]{DL} take $I=V$ and write
\[
 \begin{aligned}
 E_1&=t+\nu-1-j,\\
 E_2&=\tfrac14-\nu+2c-1-f/2+[c+\nu+j-1]_+/2,\\
 E_3^*&=v+f/2+5j/4-\nu/2,\qquad E_3=E_3^*+f/4 .
 \end{aligned}
\]
In the length inequalities we may include the endpoints for
the marks. Fix
\[
 .6034\le D<D_*,\qquad
 \gamma=\frac{D_*-D}{1000},\qquad C=D+\gamma .
\]
Thus $0<\gamma<e$.

\begin{lemma}\label{mixed29:placement}
Let $E-e\le\nu\le1/2$ and $a\ge u_1\ge\cdots\ge u_\ell>0$.
Suppose that
\[
 M+\sum_{r<k}u_r+\sigma_k u_k\le D\qquad (1\le k\le\ell),
 \qquad
 \sigma_k=\begin{cases}
 3&\text{if $k$ plus the number of marks is odd},\\
 2&\text{otherwise}.
 \end{cases}
\]
The factors can be divided between $Q$ and $V$, with the marks
in $Q$, so that either $t<1/2-\gamma/2$ or there are
$J\mid I\mid V$ with $f\ge\gamma$, $i\ge\gamma/2$ satisfying
one of the following conditions.
\begin{enumerate}
\item $\max_{1\le r\le4}H_r\le-\gamma$.
\item $I=J=V$, $p<.207$, $3v+j<.414$, $E_1\le-\gamma$ and
\[
 E_2\le-\gamma\qquad\text{or}\qquad
 f\le v-.031,\quad E_3^*\le-\gamma .
\]
\end{enumerate}
\end{lemma}
\begin{proof}
Put
\[
 q_0=\nu-\gamma,\qquad v_0=C-\nu,\qquad q_0+v_0=D .
\]
By \eqref{mixed29:marks}, $M\le q_0$. Start with the marks
in $Q$. If the current exponents are $q',v'$, place $u_k$ in
$Q$ when $q'+u_k\le q_0$ and in $V$ otherwise. Indeed,
\[
 (q_0-q')+(v_0-v')=D-M-\sum_{r<k}u_r\ge2u_k .
\]
For each factor in $V$ we have $u_k>q_0-q'\ge q_0-q$. Hence
\begin{equation}\label{mixed29:basic}
 c\le C,\quad f\ge\gamma,\quad
 u_k>f-\gamma\quad\text{for every factor in }V .
\end{equation}
Assume $t\ge1/2-\gamma/2$. Then $v=t-\nu+f\ge\gamma/2$.

\proofstep{The range $\nu\le1/2-\gamma$}
If $V$ contains two factors of exponent greater than $.055$,
let $I=J$ be the product of its two largest factors. Then
\[
 .22<p\le4\cdot.064=.256,\qquad H_1<2D_*-1-.22<-.013 .
\]
Otherwise take $I=V$ and multiply the factors of $V$ in
decreasing order until the product $J$ first satisfies
\[
 j\ge \tau=c+\nu-1+\gamma .
\]
Allow $J=1$ when $\tau\le0$. Since $\tau\le v-\gamma$,
such a $J$ exists and
\[
 H_1=\tau-\gamma-j\le-\gamma .
\]

If $J$ has at most one factor then
\[
 p\le D_*-.44435+.064<.224 .
\]

Otherwise its last factor has size at most $.055$, whence
\[
 p=v+j<v+\tau+.055=2c-1+\gamma+.055<.262 .
\]
In both cases $i\ge\gamma/2$. Put $b=.262$. Since
$2D_*-4a_0>0$, the bounds for $H_3,H_4$ obtained by
replacing $p$ by $a_0$ and $c+t$ by $2D_*$ increase with
$a_0\in[1/4,b]$. Thus
\[
 \begin{aligned}
 H_2&\le D_*+3b/2-1<-.003,\\
 H_3&\le 7b/4-1/2+\gamma/2+\tfrac7{64}(2D_*-4b)<-.024,\\
 H_4&\le 13b/8+(D_*-1/2+\gamma/2)/2-1/2
                  +\tfrac7{64}(2D_*-4b)<-.005 .
 \end{aligned}
\]

\proofstep{The range $\nu>1/2-\gamma$}
Take $I=J=V$. Since $C=D_*-999\gamma$,
\[
 v<3/29-998\gamma,\quad p=2v<.207,\quad
 3v+j=4v<.414,\quad E_1=q+\nu-1\le-\gamma .
\]
For $v\le .064$ we have
\[
 E_2=\tfrac14-\nu+2c-1-f/2+[2c-1]_+/2
 \le\begin{cases}
 1/4-\nu & (c<1/2),\\
 2\nu+3v-5/4\le-.058 &(c\ge1/2).
 \end{cases}
\]
Suppose $v>.064$ and let $m$ count the factors of $V$. Then
$m\ge2$ and \eqref{mixed29:basic} gives
\[
 f<v/m+\gamma,\qquad v-f> .031.
\]
If $m\ge3$, we obtain
\[
 E_3^*=\frac94 v+\frac f2-\frac\nu2
       \le\frac{29}{12}v+\frac\gamma2-\frac\nu2<-\gamma .
\]

\proofstep{Two factors in $V$}
Suppose $m=2$ and $E_3^*>-\gamma$. Then
\[
 f>\nu-9v/2-2\gamma>1/29+4488\gamma,\qquad
 v>(\nu-3\gamma)/5>.0999.
\]
Write $\beta\ge u$ for the two exponents. Thus
$\beta\ge v/2>.0499$ and $u>f-\gamma>1/29$.
Just before $\beta$ let $q'$ be the exponent of $Q$ and
$k$ its number of factors other than the mark of exponent $s$.
Include the second mark when present. We have
\[
 .333+k\beta\le q'\le q=\nu-f<.5-1/29 ,
\]
so $k\le 2$. For a single mark the first factor enters $Q$
since $\nu-\gamma-s>.084$. Thus $k\ge1$ in both cases.

A factor between $\beta$ and $u$ would enter $Q$ and have
size at least $u$, giving the contradiction
\[
 .064\ge\beta>\nu-\gamma-q'\ge f+u-\gamma>2/29 .
\]
For $k=1$,
\[
 q'\le\max(.36+.064,T-2a)<.446 .
\]
Since $Q$
has not changed, $u>\nu-\gamma-q'>.0539$, whereas
$u\le v/2<3/58$. Hence $k=2$. The index of $u$ is four for
a single mark and three for a pair. In either case
\[
 q'+\beta+3u\le D,\qquad q'+\beta>\nu-\gamma,\qquad
 3u<D-\nu+\gamma<3/29 .
\]
This contradicts $u>1/29$.
\end{proof}

\subsection{Sharpness of the common level}
\label{mixed29:sharp}

\sectionopening{In this subsection, we show that four residual
factors suffice to restrict the common level of
Section~\ref{mixed29:exponents}. Section~\ref{rn:section}
treats the shorter inputs bounded away from exponent $1/2$.}

A level is admissible if the following requirements hold with
one $\eta>0$ for every list and every $\nu$ in
Lemma~\ref{mixed29:placement}. Keep the marks in $Q$ and set
$d=1$. Allow the large sieve for $t\le1/2-\eta$. Otherwise
require $f,i\ge\eta$ and allow any $I,J\mid V$, $j\le i$, with
$\max_r H_r\le-\eta$ or the conditions of \cite[(80)]{DL}.
The latter require $I=V$, $p\le1/4-\eta$, $E_1\le-\eta$ and
one of
\[
\begin{aligned}
 3v+j&\le1/2, & E_2&\le-\eta,\\
 3v+j&\le1/2,\quad f\le v, & E_3^*&\le-\eta,\\
 3v+j&\le1/2+f/2-2\eta,\quad f\le v, & E_3&\le-\eta .
\end{aligned}
\]

\begin{proposition}\label{mixed29:sharpness}
The supremum of the admissible common levels is $35/58$,
even for lists of at most four residual factors.
\end{proposition}
\begin{proof}
Lemma~\ref{mixed29:placement} gives the lower bound with
$\eta=\gamma/10$. For the upper bound take
\[
 h=.33305,\quad s=.333,\quad a=.055,\quad
 s'=\frac{25}{58}-.333,\quad \nu=1/2,\quad
 u_1=\cdots=u_4=b=1/29.
\]
These marks occur in list $\mathtt{2@00}$ of support one.
Indeed $100/1149<s'<.105$, $s+2s'<T$ and $T-s-s'>2a$.
The pair cubes at indices one and three and the other squares
require at most $M+5b=35/58$. We have
\[
 t=M+4b=33/58>1/2,\qquad H_1\ge 2c-1-2v=0 .
\]
For \cite[(80)]{DL}, $f>0$ allows at most one of the four
residual factors in $Q$ since $M+2b=1/2$. Thus $v\ge3b$ and
$f=v-2b\ge b$. The inequality $E_1<0$ implies $j>2b$,
hence $j\ge3b$. Consequently
\[
 E_2=-1/4+2v+b+j/2\ge-1/4+17b/2>0,\qquad
 E_3\ge E_3^*\ge 3b+b/2+15b/4-1/4=0.
\]
This excludes every alternative. Open tests for a higher level
allow the same sizes. In the limit four input primes of exponent
$1/4$ lie on the support of $C_4$ and give $\nu=1/2$. Taking
limits of strictly ordered sizes yields the same obstruction
to fixed positive margins, since there are finitely many
divisions and choices of subproducts.
\end{proof}

The proposition concerns common lengths. It gives no upper
bound for arguments which treat a set of small mass separately
or change the distribution estimates.

\subsection{Application to the excess terms}
\label{mixed29:apply}

\sectionopening{In this subsection, we apply
Lemma~\ref{mixed29:placement} to the sifted sums of
\cite[Section~6]{G}. As in Section~\ref{dl:transfer}, we
choose the factorizations before summing over the moduli.}

\begin{lemma}\label{verify:principal}
For the four placements of \cite[Section~6]{G}, the estimate for
the principal medium-variable sums follows from
\cite[Proposition~7.1]{DL} and the small-modulus argument of
Lemma~\ref{dl:criterion}.
\end{lemma}
\begin{proof}
Use the notation $n,q,\beta,r$ of \cite[Section~6]{G}. In this
proof $q,\beta,r$ denote the actual dyadic exponents relative
to the scale $X$ of the product. Take the placement parameter
of \cite[Section~6]{G} equal to $e/100$. Put
\[
 t=q+\beta+r,\qquad f=n-q,\qquad c=n+\beta+r.
\]
The three modulus coefficients are separate, and the last two
are rough. At fixed mesh the primes outside the small-prime
blocks exceed $N^{h_0}$. Each block goes to one prescribed group
and the blocks have disjoint prime supports. Thus each modulus
has $O_{h_0}(1)$ allocations. For fixed $a_0$ the early blocks
assigned to group three in the first placement consist of primes
above a fixed positive power of $N$. The medium variable satisfies \eqref{dl:sw} by the
character estimates of \cite[Section~6]{G}. If $t<.49$, the
large sieve proof of Lemma~\ref{dl:criterion} applies unchanged
since $a_0/3\le n<.46$ there, with $a_0$ as in \cite{G}.

Suppose $t\ge.49$. Write $q_*,\beta_*,r_*$ for the three
upper bounds in any one placement, before the small-prime
polynomial and mesh errors. Substitution in the four placements
gives
\[
 q_*+r_*<.46,\quad \beta_*<.23,\quad
 n+\beta_*+r_*=T+n-q_*<.56,\quad
 2n+2r_*+\beta_*\le 1-e ,
\]
where $e=10^{-7}$. In the last inequality the perturbation
by the placement parameter in the second and fourth cases
can be absorbed in the respective gaps $10e$ and $4e$,
leaving at least $e$. Thus after the fixed support and mesh
losses of \cite{G},
\[
 .02<\beta<.23,\quad t\le c<.56,\quad
 0<f\le .07,\quad 2n+2r+\beta\le1-e/2 .
\]
The lower bound on $f$ is fixed by the choice of placements,
including the division of the small-prime polynomial in the
first case.

In \cite[(78)--(81)]{DL} use $\nu=n$, $D_0=1$,
$V=X^{\beta+r}$, $I=X^\beta$ and $J=1$. The two
factorizations are
\[
 \lambda_r*\lambda_\beta
   =(\lambda_r*\lambda_\beta)*\mathbf1_{\{1\}},
\]
where the subscripts denote the corresponding groups.
Their matrices have rank at most one and are independent of
the first modulus variable. Now $p=\beta$ and
$\max(1/4,p)=1/4$. The first expression in \cite[(79)]{DL}
is $2n+2r+\beta-1$. The other three are at most
\[
 \begin{aligned}
 .56+.23/2+1/4-1&<-.07,\\
 3(.23)/4+1/4-.49+(7/64)(.12)&<-.05,\\
 5(.23)/8+1/4+.07/2-1/2+(7/64)(.12)&<-.05 .
 \end{aligned}
\]
Thus the required margins are strict. The residue $N$ is
at most $X^{1+\kappa}$ for each fixed $\kappa>0$ and large $N$.
Choose the parameter $\eta$ of \cite{DL} below
$\min(a_0/3,\inf f,e/2)$ and the other parameters sufficiently
small in terms of it. Apply \cite[(83)]{DL}, taking the coefficient on the first
modulus group outside the two factorizations.
\end{proof}

\begin{lemma}\label{mixed29:partition}
On the limiting simplex of either excess term, the input
primes admit a partition into two products whose exponents
are both at least $E$.
\end{lemma}
\begin{proof}
We use the support conditions for $C_4,C_5,C_6$ and the
additional excess in \cite[Section~6]{G}. At four primes write
$x_1\le\cdots\le x_4$ for the exponents. Each pair has sum
at most $A$ or at least $E$. If $x_1+x_2$ and $x_1+x_3$
were both at most $A$, then $x_4\le A$ would give
\[
 1=\sum_{i=1}^4x_i\le3A-x_1\le3A-(1-2h)/3<1 .
\]
Thus one of these two sums lies in $[E,1/2]$.

At five primes let $u$ be the distinguished exponent and $w$
the least of the other four. At six primes write $v$ for
the sum of any three exponents. The respective bounds are
\[
 E\le u+w\le u+(1-u)/4\le(1+3A)/4<.53,\qquad
 \max(v,1-v)\le3A/2 .
\]
For the additional excess take the three single primes and
the complementary product. The sum $z$ of the three exponents
satisfies
\[
 9(1-T)/8-.0002\le z\le3A/2 .
\]
In all three cases use
\[
 E<.458<\min\{1-3A/2,\,9(1-T)/8-.0002\}.
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{mixed29:main}]
Fix $D<D_*$. Use the decomposition of \cite[Section~6]{G},
obtained there from Heath-Brown's identity~\cite{HB} of order
eleven. In the notation of that section,
\[
 \mathcal M-\mathcal R=P+\mathcal E_{\rm tot},
 \qquad \mathcal E_{\rm tot}=\mathcal E+\mathcal E_*,
 \qquad P,\mathcal E,\mathcal E_*\ge0 .
\]
For the sifted indicator $S_*$ use
$L_R\le S_*\le U_R$ at $R=T,D$. Hence
\[
 \begin{aligned}
 P S_* &\le(\mathcal M-\mathcal R)U_T-\mathcal E_{\rm tot}L_D,\\
 P S_* &\ge(\mathcal M-\mathcal R)L_T-\mathcal E_{\rm tot}U_D .
 \end{aligned}
\]
Use the upper bound for one mark and the lower bound for a
pair. The alternating cubes of \cite[Section~6]{L} therefore
have the parity in Lemma~\ref{mixed29:placement}. Each cube
implies the square at the same index and, by ordering, at the
next index. For a single mark the initial square follows from
$D-h>2a$. Replacing the small-prime indicator by the polynomials
of \cite[Section~6]{L} leaves these inequalities unchanged.

\proofstep{The two input lengths}
On each indexed dyadic box meeting the support, choose a point
of the support and a partition maximizing the smaller exponent
there. If $X=N^{1+o(1)}$ is the scale of the product, place
the shorter product on the $\alpha_n$ side. Its length $X^\nu$
satisfies
\[
 E-e\le\nu\le1/2
\]
for sufficiently large $N$. Indeed, any contrary sequence has
a subsequence for which the chosen points converge on the
limiting simplex. The maximum over finitely many partitions is
continuous, and the exponents vary by $o(1)$ on each box.
This contradicts Lemma~\ref{mixed29:partition}.

No ordering across the two products is required. Separate the
smooth weights by Fourier inversion as in \cite[Section~6]{G},
absorbing fixed powers of $\log N$ in the required precision.
Unique factorization bounds the multiplicities. Each prime
exceeds $N^{.093}$, so the shorter product is rough. Fix all
but one of its primes. The Siegel--Walfisz theorem
\cite[Theorem~10.11]{Ked} and partial summation give
\eqref{dl:sw}, as required by \cite[(82)]{DL}.
The shifted divisor bounds of \cite[Section~6]{G} give a
power saving for repeated large primes.

\proofstep{The modulus factors}
Apply Lemma~\ref{mixed29:placement} to the auxiliary exponents.
For each fixed dyadic input box, split the expectation according
to signs and multiplicities in the four groups
\[
 Q,\quad V/I,\quad I/J,\quad J .
\]
In a mesh interval with $m_r$ primes in group $r$ use unordered
squarefree products and the factor
\[
 \binom{m_1+\cdots+m_4}{m_1,m_2,m_3,m_4}^{-1}
  =\frac{\prod_{r=1}^4m_r!}{(\sum_{r=1}^4m_r)!} .
\]
This follows by symmetry as in \cite[Sections~5--6]{L}.
Only in the discrepancy do we drop distinctness between groups.
For fixed lower cutoff $h_0>0$, the moduli divisible by $p^2$
with $p\ge N^{h_0}$ contribute $O(N^{1-h_0+o(1)})$ as in
Section~\ref{dl:transfer}. Put all primes of the small-prime
polynomial in $Q$. Choose its support allowance first, $h_0$
sufficiently small next and the mesh sufficiently fine last.
There are $O(1/h_0)$ rough factors, so the errors in each of
$q,v,i,j$ can be made smaller than $\gamma/100$.

\proofstep{Small moduli}
Let $t_0$ denote the nominal modulus exponent in
Lemma~\ref{mixed29:placement} and $t$ the actual exponent.
If $t_0<1/2-\gamma/2$, then
$t\le t_0+2\gamma/100<1/2-.48\gamma$.
Use the multiplicative large sieve as in
Lemma~\ref{dl:criterion}. Write the modulus as $rl$ with
primitive conductor $r\asymp Y>1$ and impose the two
coprimality conditions modulo $l$. For fixed $l$, Cauchy's
inequality and the large sieve give, up to powers of $\log X$,
\[
 \frac{\sqrt{X(X^\nu+Y^2)(X^{1-\nu}+Y^2)}}{Y\varphi(l)}
 \ll\frac{X/Y+X^{1-(E-e)/2}+Y\sqrt X}{\varphi(l)} .
\]
Use this for $Y$ larger than a sufficiently large power of
$\log X$ and sum by $\sum_{l\asymp Z}1/\varphi(l)\ll1$.
For smaller conductors use \eqref{dl:sw}. The terms removed by
$(n,l)=1$ are multiples of prime divisors of $l$ exceeding
$N^{.093}$, whence their contribution has a power saving.

\proofstep{The bilinear estimate}
For $t_0\ge1/2-\gamma/2$ take $\eta=\gamma/10$ in
\cite[(78)--(80)]{DL}. Changing $q,v,i,j$ by at most
$\gamma/100$ each changes the four $H_r$ and the progression
expressions by at most $7\gamma/100$. Indeed $c,f$ change by
at most $\gamma/100$ and $t,p,a_0$ by at most $2\gamma/100$
each. The strict inequalities of Lemma~\ref{mixed29:placement}
therefore suffice.

For any fixed admissible $\kappa>0$ the residue $N$ satisfies
$N\le X^{1+\kappa}$ for large $X$. Take one copy of $d=1$,
put the coefficient of $Q$ in $\gamma_{1,q}$ and use
\[
 \lambda_V=\lambda_{V/I}*(\lambda_{I/J}*\lambda_J)
          =(\lambda_{V/I}*\lambda_{I/J})*\lambda_J
\]
in \cite[(81)]{DL}. Both matrices have rank at most one.
Impose coprimality to $N$ separately on each factor. For
large $X$ every prime of $V$ exceeds $X^{1/(\log\log X)^3}$.
An empty group has coefficient one. The factors of $Q$ have
no roughness restriction.

Since $\lambda_V$ is independent of $q$, the additional
hypothesis $EV\le MX^{-\eta}$ of \cite[Proposition~7.1]{DL},
in the notation of that paper, is unnecessary. The choice of
subproducts involves only auxiliary exponents. Both input
sequences are independent of the integer modulus, and
\cite[(83)]{DL} gives an arbitrary fixed logarithmic saving.

\proofstep{Passage to the densities}
Evaluate the coprime mean as in \cite[Section~6]{G}. The
two densities before taking the positive part have respective
derivatives in $K$ equal to
\[
 V_+(T-s,a)-V_-(D-s,a)\ge0,\qquad
 V_-(T-M,a)-V_+(D-M,a)\le0 .
\]
Indeed $f_{\rm sieve}\le1\le F_{\rm sieve}$ even when $D>T$.
Refining the cells and using nonnegativity of the pair counts
gives the positive part in $\mathcal C$.

For fixed $D<D_*$, take the upper limit in $N$ for one mark
and the lower limit for two. On each fixed cell the densities
are bounded and continuous in $D$. Dominated convergence as
$D\uparrow D_*$ now gives the endpoint estimates.
\end{proof}

\subsection{Integration on the original mesh}
\label{mixed29:integrate}

\sectionopening{In this subsection, we integrate the bounds of
Proposition~\ref{mixed29:main} on the $540$ strips of
\cite[Section~9]{G}. We give the series in the range needed
also for Section~\ref{rn:integrate}.}

\begin{lemma}\label{mixed29:series}
Put
\[
 c_0=1,\quad c_j=\frac2j\sum_{\substack{1\le i<j\\i\ {\rm odd}}}\frac1i
 \quad(j\ge1),\qquad y=\frac{r-3a}{r-a},\quad z=\frac{r-4a}{r-2a}.
\]
Then
\[
 \begin{aligned}
 \frac{rV_+(r,a)}4&=\sum_{j\ge0}c_j y^j &&(3<r/a<5),\\
 \frac{rV_-(r,a)}4&=\log 3+
 \sum_{n\ge1}\frac{z^n}n\sum_{k=1}^{n}(1-3^{-k})c_{n-k}
 &&(4<r/a<6).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
The first series is given in \cite[Section~9]{G}.
Integrate the lower delay equation from $4$ to $r/a$.
For the shifted variable $t$ put $w=(t-3)/(t-1)$. Then
\[
 \frac{rV_-(r,a)}4-\log 3
 =\int_3^{r/a-1}\frac{atV_+(at,a)}4\,\frac{dt}{t}
 =\int_0^z\sum_{j\ge0}c_j w^j
    \left(\frac1{1-w}-\frac1{3-w}\right)\,dw .
\]
Since $0<z<1/2$ and $0\le c_j\le2$, termwise integration gives
the second series.
\end{proof}

\begin{proposition}\label{mixed29:sum}
Replacing the $362$ high terms of \cite[Section~9]{G} by
their limiting estimates at $D=D_*$ gives
\[
 S=4.699777084789968277546758 .
\]
\end{proposition}
\begin{proof}
On each strip use $B_{\rm reg}(E)+B_{\rm irr}(E)+B_5+B_6+B_*$
for the upper bound on $K$. Write $\mathcal C_0$ for the
expression inside the positive part in Proposition~\ref{mixed29:main}.
By \cite[Section~14]{L}, $\mathcal A$ is increasing and convex
and $\mathcal C_0$ decreasing and concave. Indeed, for $s>2$
the delay equations give
\[
 (s^2F'_{\rm sieve})'=s f'_{\rm sieve}(s-1)\ge0,\qquad
 (s^2f'_{\rm sieve})'=s F'_{\rm sieve}(s-1)\le0
\]
between successive breakpoints.

\proofstep{Integration against harmonic measure}
As in \cite[Section~9]{G}, subdivide the smaller marked intervals
at multiples of $1/4000$. Keep the exact harmonic lengths.
In the residual levels round the endpoints $s_i,s'_j$ upwards
to $\hat s_i,\hat s'_j$ on the mesh of step $1/30000000$,
keeping $30000000D_*=525000000/29$ exact. For $y=\hat s'_1$
use zero for the pair unless $h+2y<T$ and $T-h-y>2a$.
The lower bounds per unit harmonic measure for the two
signed contributions are respectively
\[
 -\frac12\sum_{i=0}^1\mathcal A(\hat s_i),\qquad
 \left[\frac14\sum_{i,j=0}^1\mathcal C_0(\hat s_i+\hat s'_j)\right]_+ .
\]
Indeed the normalized harmonic mean of the coordinate on
$[u,v]$ is
\[
 (v-u)/\log(v/u)\le(u+v)/2 .
\]
Apply the chord
inequality successively in each variable, then use
nonnegativity of the pair count.

\proofstep{Arithmetic}
In addition to Lemma~\ref{mixed29:series} use
\[
 \frac{rV_-(r,a)}4=\log\frac{r-a}a\quad(2<r/a\le4),\qquad
 \frac{rV_+(r,a)}4=1\quad(0<r/a\le3).
\]
For $\log x$ use $2\operatorname{arctanh}((x-1)/(x+1))$.
All series coefficients belong to $[0,2]$, and the arguments
are at most $1/2$. Thus the remainder from degree $m$ is in
$[0,4\cdot2^{-m}]$. In \texttt{audit29/high\_replay.py} the
degrees are $150$ for the sieve series and $159$ for the
logarithms, with $m=151,161$, respectively. Round each
operation outwards at scale $10^{40}$ and round each signed
sum down to units of $10^{-15}$ before multiplying by its
amplitude.

The calculation in \texttt{signedref/sharp\_arithmetic.py}
uses degree $120$ and scale $10^{29}$. Horner's rule with
initial remainder bounds $0,4$ gives the same integer from
both sides for each of the $362$ lists, also at $D_*-10^{-18}$.
The resulting contributions, in units of $10^{-24}$, are
\[
 \begin{array}{cc|r|r}
 a & \text{marks} & \text{lists}& \text{contribution}\\\hline
 .055&1&54&-231557400727570500886851\\
 .055&2&200&19208240292325900800160\\
 .060&1&35&-49157545124802268472458\\
 .060&2&53&1372840022240933718763\\
 .064&1&14&-4994327844035886349486\\
 .064&2&6&47381005763730886876\\\hline
 &&362&-265080812376078090302996
 \end{array}
\]
Subtracting the previous signed contribution in
\cite[Section~9]{G} gives
\[
\begin{aligned}
 S&=4.696625748244267330822450\\
 &\quad+10^{-24}(268232148921779037027304-265080812376078090302996)\\
 &=4.699777084789968277546758 .
\end{aligned}
\]
\end{proof}

\section{A common recovery level away from equal input lengths}
\label{rn:section}

\sectionopening{In this section, we remove a neighborhood of
the hyperplanes on which the input lengths coincide. The example
in Section~\ref{mixed29:sharp} has $\nu=1/2$. Away from this
endpoint the common level increases to $14/23$. In
Section~\ref{rn:exceptional} we bound the contribution of the
omitted region.}

\subsection{The length inequalities}\label{rn:length}

\sectionopening{In this subsection, we use the notation of
Section~\ref{mixed29:exponents} and both alternatives of
\cite[Proposition~7.1]{DL}. We show that five residual factors
determine the supremum when $\nu$ stays away from $1/2$.}

Fix $0<\varepsilon<10^{-3}$. In the definition of admissibility
in Section~\ref{mixed29:sharp} replace the interval for $\nu$ by
\[
 E-e\le\nu\le1/2-\varepsilon .
\]
Allow $\eta$ to depend on $\varepsilon$ and the level.

\begin{theorem}\label{rn:sharp}
The supremum of the admissible common levels is $D_1=14/23$.
The same holds for lists of at most $n$ residual factors
for any $n\ge5$.
\end{theorem}
\begin{proof}
Put
\[
 \lambda=1/23,\quad D=D_1-1000\gamma,\quad C=D+\gamma,
 \qquad 0<\gamma<\min(\varepsilon,10^{-7}).
\]
Use \eqref{mixed29:basic} with $q_0=\nu-\gamma$ and
$v_0=C-\nu$. We have $c\le C$ and $f\ge\gamma$.
We may assume $t\ge1/2-\gamma/2$, so $v\ge\gamma/2$.

\proofstep{Sufficient conditions}
We seek $J\mid I\mid V$ satisfying
\[
 5\lambda\le p=i+j\le6\lambda
 \qquad\text{or}\qquad I=J=V,\quad 2v<5\lambda .
\]
In either case $i\ge\gamma/2$ and
\[
 H_1\le\begin{cases}
 2C-1-5\lambda=-1998\gamma &(p\ge5\lambda),\\
 2\nu-1\le-2\gamma &(I=J=V).
 \end{cases}
\]
As in Lemma~\ref{mixed29:placement}, use $p\le a_0\le6\lambda$,
$c+t\le2D_1$ and $f\le D_1-1/2+\gamma/2$. Maximizing at
$a_0=6\lambda$ gives
\[
 \begin{aligned}
 H_2&\le C+9\lambda-1=-999\gamma,\\
 H_3&\le 21\lambda/2-1/2+\gamma/2+7\lambda/16
       =-9/368+\gamma/2,\\
 H_4&\le 39\lambda/4+(D_1-1/2)/2-1/2+\gamma/4+7\lambda/16
       =-1/368+\gamma/4 .
 \end{aligned}
\]

\proofstep{Choice of subproducts}
Let $m$ be the number of factors of $V$ with exponent
greater than $\lambda$. If $m\le2$, start with their product
for both $I$ and $J$. Then $p\le4\cdot.064<6\lambda$.
Include each remaining factor first in $I$ and then in $J$,
stopping at $p\ge5\lambda$. Each increment is at most
$\lambda$. If $p$ never reaches $5\lambda$, then $I=J=V$.

For $m\ge3$ denote the first three exponents of $V$ by
$x\ge y\ge z>\lambda$. Just before $z$ write $q'$ for the
exponent of $Q$ and $k$ for the number of its factors other
than the first mark. Then $k\ge1$, since at a single mark
$\nu-\gamma-h>.084$. If $k=1$, the index of $z$ is four
for one mark and three for two. Hence
\[
 q'+x+y+3z\le D,\qquad q'+x>\nu-\gamma,\qquad
 C>\nu+y+3z>.44435+4\lambda>D_1 .
\]
This contradiction gives $k\ge2$. The square at $z$ yields
\[
 .333+x+y+4z\le q'+x+y+2z\le D .
\]
Take the first two factors for $J$ and the first three for $I$.
Then
\[
 5\lambda<p=2x+2y+z\le2D-.666-7z<6\lambda .
\]

\proofstep{Upper bound for the supremum}
Take the single mark of $\mathtt{@29}$ in the first support
with
\[
 h=.34785,\quad a=.055,\quad s=8\lambda,\quad \nu=11\lambda,
 \qquad u_1=\cdots=u_5=\lambda .
\]
Every square and cube is at most $14\lambda$.
Since $t=13\lambda>1/2$ and $f>0$, at most two residual
factors may enter $Q$. Thus $v\ge3\lambda$, $c\ge14\lambda$
and $f=v-2\lambda$. For \cite[(79)]{DL},
\[
 H_1<0\ \Longrightarrow\ p>5\lambda\
 \Longrightarrow\ p\ge6\lambda\
 \Longrightarrow\ H_2\ge14\lambda+9\lambda-1=0 .
\]
For \cite[(80)]{DL},
\[
 E_1<0\ \Longrightarrow\ j>\lambda\
 \Longrightarrow\ j\ge2\lambda\
 \Longrightarrow\ E_2\ge5/92,\quad E_3\ge E_3^*\ge1/46 .
\]
Here $i,j$ are integer multiples of $\lambda$, even for
independently chosen subproducts.
\end{proof}

\begin{corollary}\label{rn:open}
On the four-prime simplex of \cite[Section~6]{G}, no common
level above $D_1$ is admissible even if both the partition of
the input primes and the group containing the mark may vary.
The exclusions hold on an open set of ordered exponents.
\end{corollary}
\begin{proof}
Take $(5,6,6,6)\lambda$ for the input exponents. The individual
and large pair cutoffs equal one. For each partition into
pairs $\nu=11\lambda$, whereas for each other partition
\[
 5\lambda\le\nu\le6\lambda<s .
\]
With $s$ in $Q$ apply
Theorem~\ref{rn:sharp} in the former case and $f<0$ in the
latter.

With $s$ in $V$, \cite[(80)]{DL} requires $I=V$, so
\[
 p\ge v\ge8\lambda>1/4 .
\]
For \cite[(79)]{DL} we have
\[
 \begin{aligned}
 p\ge s&\ \Longrightarrow\ H_2\ge13\lambda+12\lambda-1=2\lambda,\\
 p\le2(v-s)&\ \Longrightarrow\ H_1\ge2(\nu+s)-1\ge3\lambda .
 \end{aligned}
\]
The first inequality applies when either subproduct contains
the mark and the second when neither does.

At any level above $D_1$ put $s=8\lambda+2\delta$,
$\nu=11\lambda+\delta$, with $\delta>0$ sufficiently small,
and take
\[
 (x_1,x_2,x_3,x_4)=\tfrac12(3\nu-1,1-\nu,1-\nu,1-\nu).
\]
For a partition into pairs with $s$ in $Q$, three or more
residual factors in $Q$ give $f\le-\delta$. With at most two,
\[
 H_1\ge2\delta\ (p\le5\lambda),\quad
 H_2\ge\delta\ (p\ge6\lambda),\quad
 E_1\ge3\delta\ (j\le\lambda).
\]
For $j\ge2\lambda$ the strict bounds for $E_2,E_3^*$ persist
by continuity. There are finitely many choices, so we can
perturb all sizes to distinct ordered values.
\end{proof}

\subsection{The set of nearly equal lengths}\label{rn:exceptional}

\sectionopening{In this subsection, we apply the uniform estimate
of Section~\ref{mixed29:apply} near the exceptional hyperplanes
and Theorem~\ref{rn:sharp} elsewhere. We split only the two
excess terms.}

\begin{proposition}\label{rn:level}
The density estimates of Proposition~\ref{mixed29:main} hold
also for $D=14/23$.
\end{proposition}
\begin{proof}
Take $\varepsilon,\gamma,D$ as in Theorem~\ref{rn:sharp}.
For each excess term write $x_1,\ldots,x_k$ for its input
prime exponents, where $4\le k\le6$. Choose a smooth function
$0\le\psi\le1$ equal to one on $[-2,2]$ and zero outside
$[-3,3]$. Split its nonnegative weight by $g$ and $1-g$, where
\[
 g(x)=\prod_{\varnothing\ne A\subsetneq\{1,\ldots,k\}}
 \left(1-\psi\left(\frac{\sum_{i\in A}x_i-1/2}
                             {\varepsilon}\right)\right).
\]
Write $W$ for the weight of either excess. Before applying
the sieve polynomials use
\[
 W=gW+(1-g)W .
\]
Both summands are independent of the modulus and smooth with
bounded derivatives for fixed $\varepsilon$. Thus the Fourier
separation of Section~\ref{mixed29:apply} applies to each.

On the support of $g$, every proper nonempty partial sum
differs from $1/2$ by at least $2\varepsilon$. Since dyadic
subdivision and normalization of the total exponent change
these sums by $o(1)$, the shorter product satisfies
$\nu\le1/2-\varepsilon$ for large $N$. Use level
$D=D_1-1000\gamma$ for $gW$ and $.6034$ for $(1-g)W$.

On $\sum_i x_i=1$ eliminate $x_k$. For any proper nonempty
$A$, some coefficient in the resulting partial sum is $\pm1$.
Integration in this coordinate yields
\[
 \int_{\operatorname{supp} W}
 (1-g)\frac{dx_1\cdots dx_{k-1}}{x_1\cdots x_k}
 \le .093^{-k}(2^k-2)\,6\varepsilon .
\]
This also applies to the additional excess after separating
the complementary primes. Since both sieve densities are
bounded, the change in each estimate relative to level $D$
throughout is $O(\varepsilon)$ uniformly on the strips.
Use the upper bound for the full mass as in
Proposition~\ref{mixed29:main}. Take the limits in the order
$N\to\infty$, $\gamma\downarrow0$, $\varepsilon\downarrow0$.
\end{proof}

\subsection{Signed coefficients on the original strips}
\label{rn:integrate}

\sectionopening{In this subsection, we evaluate
Proposition~\ref{rn:level} on the subdivisions of
Section~\ref{mixed29:integrate}, keeping the same bounds for
the excess masses.}

\begin{proposition}\label{rn:sum}
Replacing the $362$ high terms of \cite[Section~9]{G} by
their limiting estimates at $D=D_1$ gives
\[
 S=4.699833217612142418409151 .
\]
\end{proposition}
\begin{proof}
The two series of Lemma~\ref{mixed29:series} suffice since
\[
 \frac{D_1-.333}{.055}<6,\quad
 \frac{D_1-.333-.055}{.055}<5,\quad
 30000000D_1=\frac{420000000}{23}.
\]
With the rounding of Proposition~\ref{mixed29:sum} we obtain
\[
 \begin{array}{cc|r|r}
 a&\text{marks}&\text{lists}&10^{24}\,\text{contribution}\\\hline
 .055&1&54&-231538261603498663632512\\
 .055&2&200&19238139615415339655094\\
 .060&1&35&-49153088231840913826075\\
 .060&2&53&1374873132562096737408\\
 .064&1&14&-4993815371526883124230\\
 .064&2&6&47472904985074749712\\\hline
 &&362&-265024679553903949440603
 \end{array}
\]
The calculation in \texttt{ref\_num/almost.py} checks the
length inequalities and gives the same integer from both
sides for each list, also at $D_1-10^{-18}$. Hence
\[
\begin{aligned}
 S&=4.696625748244267330822450+.003207469367875087586701\\
  &=4.699833217612142418409151 .
\end{aligned}
\]
\end{proof}

Theorem~\ref{rn:sharp} concerns a common level away from
equal input lengths. It leaves open the choice of different
levels on sets of positive mass.

\paperpart{Optimal choices of levels and omissions}
\section{The infimum for increasing levels}\label{opt:main}

\sectionopening{In this section, we minimize the upper sieve
of \cite[Section~4]{G} over the nondecreasing levels of
Section~\ref{opt:admissible}. In Section~\ref{opt:rates}
we give a convergent series for the infimum and explicit
bounds for its truncation.}

Write
\[
 H=5/8,\quad \rho=.19998,\quad \Theta=.61795,\quad
 \bar F=F/(2e^\gamma),\quad \bar f=f/(2e^\gamma),
 \quad S_j=t_1+\cdots+t_j .
\]
We use the linear sieve functions of \cite[Proposition~16.3]{L},
with $f(s)=0$ for $s\le2$, and the recurrences $A_h,B_h$ of
Section~\ref{sub:actual-data}, as in~\cite{L}. Throughout this section we fix
the signed and angular coefficients $S,U$. We vary the assignment
of the factors in Lemma~\ref{dl:criterion} and allow any finite
number of changes of level from the third prime onwards.

\subsection{Admissible assignments and levels}\label{opt:admissible}

\sectionopening{In this subsection, we pass from the strict
inequalities of Section~\ref{dl:bilin} to inequalities on the
uncontracted exponents. We then compare the recurrences for
two choices of levels.}

Fix a rational number $0\le a\le 1/2700$ and put $M=1/3$.
In the main comparison we may take $a=1/2700$.
Let $\mathbf t=(t_1,\ldots,t_j)$ with $t_i\ge0$ and
$s=S_j\le H$. For $s\le1/2$ impose no further condition.
For $s>1/2$ require that for each $\nu\in[a,M]$ there exist
$Q\subseteq\{1,\ldots,j\}$ and $a_i\in\{0,1,2\}$ for
$i\notin Q$ such that
\[
 q=\sum_{i\in Q}t_i,\qquad v=s-q,\qquad
 p=\sum_{i\notin Q}a_it_i
\]
satisfy
\begin{equation}\label{opt:assignment}
 q\le\nu,\qquad p\le2/7,\qquad
 2(\nu+v)\le 1+p,\qquad \nu+v+3p/2\le1 .
\end{equation}
Denote this condition by $\mathcal D(\mathbf t)$.
For fixed $\nu$ the union over all assignments is finite
and closed. Intersection over $\nu$ preserves closedness.

Splitting a factor preserves $\mathcal D$ if all its parts
retain the original assignment. Decreasing a factor also
preserves $\mathcal D$. Indeed, a decrease of $d$ in $v$
reduces $p$ by at most $2d$. In particular we may delete factors.

\begin{lemma}\label{opt:realiz}
After the contraction $\mathbf t\mapsto\lambda\mathbf t$,
$0<1-\lambda$ sufficiently small, each retained term satisfying
$\mathcal D$ admits the estimate of Section~\ref{dl:transfer}.
The strict inequalities hold uniformly in the number of factors.
\end{lemma}
\begin{proof}
For $s\le1/2$, $\lambda s\le1/2-(1-\lambda)/2$. Apply the
large sieve as in Lemma~\ref{dl:criterion}. Suppose $s>1/2$.
Choose $\kappa_0,\epsilon_0$ with
\[
 1/3000<\kappa_0<1/2700,\qquad
 0<\max\{1/2700-\kappa_0,\epsilon_0\}<(1-\lambda)/20000,
 \qquad \epsilon_0>0 .
\]
Then $6\kappa_0<.0275$ and $108\kappa_0+.96<1$.
For the input exponent $\kappa_0\le\nu'\le M+\epsilon_0$
before the support errors, put $\nu=\min\{M,\max\{a,\nu'\}\}$.
Since $\nu\ge\kappa_0$ and $|\nu'-\nu|<(1-\lambda)/20000$,
\[
 \nu'-\lambda q\ge(1-\lambda)\nu-|\nu'-\nu|>0,
 \qquad \lambda p\le 2\lambda/7 .
\]
Putting $C_0=\nu'+\lambda v$, we get
\[
 \begin{aligned}
 2C_0-1-\lambda p
 &\le (1-\lambda)(2\nu-1)+2|\nu'-\nu|,\\
 C_0+3\lambda p/2-1
 &\le (1-\lambda)(\nu-1)+|\nu'-\nu|.
 \end{aligned}
\]
Thus \eqref{dl:four} holds with $\mu=(1-\lambda)/40000$.
The digits $0,1,2$ specify the three groups complementary
to $Q$ in Lemma~\ref{dl:criterion}. Only the assignment depends
on $\nu'$. For fixed $h$ place the small-prime factor in $Q$
and take the support errors as in Section~\ref{dl:transfer}.
\end{proof}

Let $\rho\ge t_1\ge\cdots\ge t_j>0$. Choose the levels measurably,
with $T_j$ depending only on $(t_1,\ldots,t_j)$ and
\[
 T_0=T_1=T_2=\Theta,\qquad T_3\le T_4\le\cdots\le H.
\]
Retain every even term and retain an odd term precisely when
$S_j+2t_j<T_j$. An omission excludes all extensions.
Require $\mathcal D$ at every retained tuple.

For $j\ge3$, call a level $T$ available at $\mathbf t$
if
\[
 S_j+d_jt_j\le T\le H,\qquad
 d_j=\begin{cases}2& j\ \text{odd},\\1&j\ \text{even},\end{cases}
\]
and $\mathcal D$ holds on the tuple itself and every ordered
extension satisfying
\begin{equation}\label{opt:cubes}
 0\le t_i\le t_{i-1},\qquad S_i+d_i t_i\le T\quad(i>j).
\end{equation}
All extensions are finite, with no prescribed bound on their
length. The even inequalities follow from the preceding odd
inequalities and the ordering. In defining availability we
allow arbitrary $t_1$, imposing $t_1\le\rho$ in the recurrence.

\begin{lemma}\label{opt:levels}
Let $\mathcal T_m(\mathbf t)$ be the set of levels satisfying
the preceding conditions for extensions of length at most
$m\ge0$. Its graph is a finite union of rational polyhedra.
Whenever $\mathcal T(\mathbf t)=\bigcap_{m\ge0}\mathcal T_m(\mathbf t)$
is nonempty,
\[
 L_m(\mathbf t):=\max\mathcal T_m(\mathbf t)
 \ \downarrow\ L(\mathbf t):=\max\mathcal T(\mathbf t).
\]
\end{lemma}
\begin{proof}
For fixed $j,m$ each assignment gives finitely many rational
linear inequalities. Projecting the sets of exceptions and
taking complements gives a finite union of polyhedral regions,
possibly with some faces omitted.

To see that the graph is closed, take
$(\mathbf t^{(n)},T^{(n)})\to(\mathbf t,T)$ in the graph.
Put $R=T-S_j$ and $R_n=T^{(n)}-S_j^{(n)}$.
For $Rt_j>0$, multiply each extension of $\mathbf t$ by
\[
 \lambda_n=\min\{1,t_j^{(n)}/t_j,R_n/R\}\longrightarrow1 .
\]
The resulting extension satisfies \eqref{opt:cubes} at
$(\mathbf t^{(n)},T^{(n)})$. If $Rt_j=0$ only zero extensions
are possible. In either case use the closedness of $\mathcal D$.
Thus we may take the closures of all the polyhedral
regions. The convergence follows by nested compactness.
\end{proof}

\begin{lemma}\label{opt:order}
At each tuple of length $j\ge3$ take the largest available
level. Omit an odd term if no available level exceeds
$S_j+2t_j$. This rule has nondecreasing levels from rank
three and minimizes both root values $A_h,B_h$ among the
rules satisfying the conditions on all extensions.
\end{lemma}
\begin{proof}
Every retained tuple has its chosen level available. Indeed,
every extension satisfying \eqref{opt:cubes} with strict odd
inequalities is retained since subsequent levels cannot decrease.
Shrink the extension and use closedness for the weak inequalities.

Conversely, if $T$ is available at $\mathbf t$ and an extension
satisfies \eqref{opt:cubes}, concatenation gives availability
of $T$ at the extended tuple. Thus every reached even term
admits the preceding level. At an omitted odd term one may
use the preceding level for the test, or $S_3$ at rank three.
Measurability follows from Lemma~\ref{opt:levels}.

Write $B^+$ for the recurrence with the larger levels on
common tuples and $B^-$ for the other. Every tuple retained
by the latter is retained by the former. By backward induction
from $j=\lfloor H/h\rfloor$ we have
\[
 (-1)^j(B^--B^+)\ge0 .
\]
On common terms this follows from the minus sign in the
recursion and the monotonicity of $(-1)^jG_j$, with
$G_{2i}=F$, $G_{2i+1}=f$. At an odd term retained only
by $B^+$, compare with constant continuation at $T_j$.
The leading terms agree there and the comparison at the
following rank is known by induction. Hence
\[
 B^+(\mathbf t)\ge \frac1{t_j}
 f\left(\frac{T_j-S_j}{t_j}\right)\ge0
\]
by \cite[Proposition~16.3]{L}. For $A_h$ the common leading
terms agree, and at an odd term retained only by the larger
choice the same proposition gives $A_h\ge B_h\ge0$.
\end{proof}

Averaging over rules chosen before iteration preserves the
lower bound. As in \cite[Proposition~16.9]{L}, each auxiliary
prime has the same nominal exponent throughout the iteration.

\subsection{Relation with the original choices}\label{opt:relation}
\sectionopening{In this subsection, we show that the levels
of \cite[Section~4]{G} are bounded above by those of
Lemma~\ref{opt:order}. We give sufficient conditions for all
extensions in Section~\ref{opt:admissible}.}

For $4/7\le T\le H$ put
\[
 l=2T-1,\qquad u=2(1-T)/3.
\]
Then $1/7\le l\le u\le2/7$.

\begin{lemma}\label{opt:extend}
Suppose
\[
 S_{i-1}+2t_i\le T\quad(1\le i\le j),\qquad
 S_j+d_jt_j\le T .
\]
For each $\nu\in[a,M]$ suppose there are choices as in
Section~\ref{opt:admissible} with $q\le\nu$, $v\le T-\nu$
and one of the following three properties
\[
\begin{array}{ll}
 \text{(i)} & l\le p\le u,\\
 \text{(ii)} & p\le l,\quad \nu+v-p\le1-T,\quad t_j\le u-l,\\
 \text{(iii)} & T-\nu\le u.
\end{array}
\]
Then $T$ is available at $\mathbf t$.
\end{lemma}
\begin{proof}
For the next exponent $t$ one has
$(\nu-q)+(T-\nu-v)\ge2t$. Hence at least one group can
receive $t$. Iterate on the extension.

In (i) leave the digits unchanged, so $\nu+v_{\rm final}\le T$.
In (ii) assign digit one to each further factor of the second
group until the marked sum first reaches $l$. It is then at
most $l+t_j\le u$. If the sum stays below $l$ and the new
factors of that group have total $w$, then $p+w<l$ and
\[
 2(\nu+v+w)-1-(p+w)
 \le 2(\nu+v-p)-1+l\le0 .
\]
In (iii) mark every factor of the final second group singly.
Here
\[
 2\nu+v_{\rm final}\le\nu+T<1 .
\]
Thus
\eqref{opt:assignment} holds in all cases.
\end{proof}

\begin{proposition}\label{opt:original}
The maximal levels of Lemma~\ref{opt:order} retain every
term of the rule of Section~\ref{sub:actual-data}. At each
retained triple the maximal level is at least
\[
 T_{\rm init}(t_1)=\max\{4/7,(1+t_1)/2\} .
\]
\end{proposition}
\begin{proof}
For $a_i\in\{0,1,2\}$ put
$b=\sum_{a_i>0}t_i$, $p=\sum a_it_i$. Take
\[
  1/7\le p\le2/7,\qquad
  T=\min\{(1+p)/2,1-3p/2\}.
\]
Assume the full and complementary square inequalities of~\cite[Section~4]{G},
with weak inequalities at the nominal level, and the current
retention test. If $\nu\le T-b$, put the marked factors in
the second group. The complementary squares permit division
of the remaining factors under $\nu,T-b-\nu$.
If $\nu>T-b$, use the full squares and divide all factors
under $\nu,T-\nu$. Then $T-\nu<b\le p\le u$.
These are cases (i) and (iii) of Lemma~\ref{opt:extend}.

For $x=t_1\ge1/7$ the singleton gives $T_{\rm init}(x)$
whenever the third cube passes, since $3x\le(1+x)/2$.
For $x\le1/7$ take $T=4/7$. The squares permit division
under $\nu,T-\nu$. In the second group add marks singly
until the sum reaches $1/7$. We obtain (i), or (ii) with
$p=v$ and $\nu\le1/3<1-T$ if the sum stays below $1/7$.
The same argument works at subsequent ranks under the full
squares.

\proofstep{Subsets and widths}
Every attaining original subset with mass $b\in[1/7,2/7]$
is dominated by the ternary choice $p=b$. If $b<1/7$,
the original level is at most $4/7$, and if $b>2/7$,
the bound $121/128-3b/2$ is smaller than $4/7$.
The latter case has no $L_+$ option. The additional third
choice $s=t_2+t_3$ in~\cite{G} is dominated by $p=s$.
The original high choices satisfy the new inequalities as well.

For the widths of \cite[Section~4]{G} set
\[
 E_j=\max\left(\{2t_2\}\cup
 \left\{\sum_{2\le i<k}t_i+2t_k:4\le k<j\right\}\right).
\]
We may use
\[
 t_j\le1/7,\qquad
 T=\min\{1-E_j,5/8-3t_j/8\}
\]
when $T\ge4/7$ and the full squares and current retention
test hold. Require also $x+y+3z\le T$ for the first three sizes
$x,y,z$, automatic if increasing from the retained third level.
This covers the earlier width whenever its value is at least
$4/7$ and $t_j\le1/7$. For $t_j>1/7$ the original bound
$.6234-t_j/2$ is already below $4/7$.

If $l\le x$ the singleton suffices by the full squares.
Otherwise put $x$ in the singly marked group, and place the
second through $(j-1)$st sizes under the bounds $\nu,1-T-\nu$.
These bounds have sum $1-T\ge E_j$. For the third size,
if $x+z\ge l$ then $y+2z\le T-l=1-T$. Otherwise
\[
 y+2z\le x+2z<3l/2\le1-T .
\]
Thus every insertion fits.

Finally place $t_j$ under one of the three bounds
$\nu,1-T-\nu,l$ if possible. The second and third groups
give $v$, and only the third is marked. We obtain (ii) since
$t_j\le(5-8T)/3=u-l$. Otherwise adjoin $t_j$ to the marked
group. Now $l<p\le l+t_j\le u$ and $q+t_j>\nu$, whence
\[
 v=S_j-q\le T-t_j-q<T-\nu .
\]
This is (i).
A width need not be dominated by a ternary choice on the
same tuple. For example $(.17,.145,.005)$ admits no ternary
sum between $.231$ and $.257$ but its original width
exceeds $.6155$.

If the initial cube fails, retention already requires
$T_3>T_{\rm init}(x)$. Otherwise $T_{\rm init}(x)$ is
available. The lower bound persists at all subsequent
retained terms. Hence the choices below $4/7$ in the original
rule require no separate comparison. The conclusion follows by
induction using Lemma~\ref{opt:order}.
\end{proof}

\subsection{A finite criterion below the maximal level}\label{opt:finite}

\sectionopening{In this subsection, we reduce the extension
condition of Section~\ref{opt:admissible} to a finite covering
problem for $T<H$. We write $a(T)=a$ in the fixed case and
allow the endpoint of Lemma~\ref{dl:grouping} as well.}

For $4/7\le T\le H$ and $s=S_j$, set
\[
 l=2T-1,\qquad u=2(1-T)/3,\qquad
 w(T)=u-l=(5-8T)/3,\qquad B(p)=\min((1+p)/2,1-3p/2).
\]
Using all partitions and digits on the current list, let
$\mathcal C_T$ be the following covering condition:
\begin{equation}\label{opt:cover}
 [a(T),1/3]\subseteq\bigcup_{p\le u}
       [q,B(p)-v].
\end{equation}
As before $q+v=s$. An interval with reversed endpoints is empty.

\begin{lemma}\label{opt:exact}
Let $t_j>0$ and $S_j+d_jt_j\le T$. Then $T$ is available if
and only if \eqref{opt:cover} holds on the given tuple and
all its extensions satisfying \eqref{opt:cubes} in which
every additional size exceeds $w(T)$. For $T<H$ this takes at
most $(T-S_j)/w(T)$ additional sizes. The maximum $L$ clipped
at any rational $H'\in[3/5,H)$ therefore has rational piecewise
affine values on the region where $4/7$ or more is available
and $S_j+d_jt_j\le H'$.
\end{lemma}

\begin{proof}
Suppose $T$ is available. From any permitted positive
extension, including the given tuple itself, continue by
\[
 t_{i+1}=\min\{t_i,(T-s_i)/3\},\qquad s_{i+1}=s_i+t_{i+1}.
\]
Then \eqref{opt:cubes} holds and $s_i\uparrow T$, since
eventually $T-s_{i+1}=2(T-s_i)/3$. Fix $a(T)<\nu\le1/3$.
For large $i$ we have $s_i>1/2$ and $a(s_i)\le\nu$.
Choose an assignment in $\mathcal D$ at $s_i$, with sums
$q_i,v_i,p_i$. Since $q_i\le\nu$,
\[
 s_i\le\nu+v_i\le 1-3p_i/2,\qquad p_i\le 2(1-s_i)/3 .
\]
Deletion gives $q\le\nu$ and $\nu+v\le B(p)$. Indeed
$0\le p_i-p\le2(v_i-v)$, so
\[
 B(p)-v\ge B(p_i)-v_i.
\]
Pass to a subsequence with constant assignment on the
original tuple. Then $p\le u$. The finite union in
\eqref{opt:cover} is closed, giving also $\nu=a(T)$.

Conversely, the covering condition implies $\mathcal D$ since
$a(s)\ge a(T)$ when $1/2<s\le T$ and $u\le2/7$.
It suffices to prove that \eqref{opt:cover} persists upon
adjoining any size $0\le t\le w(T)$ with $s+2t\le T$.
For each $\nu$ take the indicated partition and digits.
If $q+t\le\nu$ put the new size in the first group.
Otherwise put it in the second, so
\[
 \nu+v+t<s+2t\le T.
\]
Choose the new digit by
\[
 e=\min\{2,\max(0,\lceil(l-p)/t\rceil)\}.
\]
Here $t>0$. If $p+2t\ge l$, then $l\le p+et\le u$ since
$t\le u-l$, so $B(p+et)\ge T$. Otherwise $e=2$ and
\[
 2(\nu+v+t)\le1+p+2t,\qquad
 \nu+v+t+3(p+2t)/2\le T+3u/2=1 .
\]
This proves persistence, since $t_{i+1}\le t_i\le w(T)$ once $t_i\le w(T)$.

Finally, restriction to smaller levels above the threshold
preserves availability. For $4/7\le T\le H'$ we have
\[
 \#\{\text{additional sizes exceeding }w(T)\}
 \le (T-S_j)/w(T)\le H'/w(H').
\]
Thus \eqref{opt:cover} involves only finitely many quantified
linear inequalities over $\mathbb Q$. Elimination of the
quantifiers and closedness of the available levels prove
the assertion about $\min(L,H')$.
\end{proof}

\begin{lemma}\label{opt:stability}
Put
\[
 \alpha=\begin{cases}
 1/64,&a=0,\\
 \min(a/2,1/64),&a>0 .
 \end{cases}
\]
Fix the lower endpoint $a$.
If a list satisfying $\mathcal D$ is multiplied by $0<r<1$
and its sizes are then increased by a total of at most
$\delta=\alpha(1-r)$, it still satisfies $\mathcal D$.
One may append zeros before this operation.
\end{lemma}
\begin{proof}
For $s\le1/2$ use $rs+\delta\le1/2$. Suppose $s>1/2$.
For $a>0$ take the original assignment at the same $\nu$.
Then $q'\le r\nu+\delta\le\nu$. When $a=0$ take it instead
at $\nu_0=\max(\nu-\delta,0)$. If $\nu_0=0$ place all original
zeros in the complement so that $q'=0$. Otherwise
\[
 q'\le r(\nu-\delta)+\delta\le\nu .
\]
In both cases, writing
$\nu_0=\nu$ for $a>0$, we have
\[
 \nu+v'\le r(\nu_0+v)+(1-r)M+2\delta,\qquad
 rp\le p'\le rp+2\delta .
\]
Consequently $p'\le2/7$ and
\[
 \begin{aligned}
 2(\nu+v')-1-p'&\le (1-r)(2M-1)+4\delta\le0,\\
 \nu+v'+3p'/2-1&\le (1-r)(M-1)+5\delta\le0 .
 \end{aligned}
\]
The total size is at most $rH+\delta\le H$.
\end{proof}
\begin{lemma}\label{opt:scaling}
Whenever the right side is defined we have
\[
 L(r\mathbf t)\ge rL(\mathbf t)+\alpha(1-r)\qquad(0<r<1).
\]
\end{lemma}
\begin{proof}
Put $T=L(\mathbf t)$ and $\delta=\alpha(1-r)$. In any
extension of $r\mathbf t$ at $rT+\delta$, replace each
additional size $x_i$ successively by
\[
 x_i'=\min\{x_i,(rT-S_{i-1}')/(1+d_i)\},
 \qquad w_i=\sum_{j<\ell\le i}(x_\ell-x_\ell').
\]
Here $j$ is the length of $\mathbf t$ and $S_i'$ the
modified partial sum. By \eqref{opt:cubes},
\[
 0\le x_i-x_i'\le(\delta-w_{i-1})/(1+d_i),
 \qquad w_i\le\delta .
\]
Whenever $x_i'<x_i$, the next upper bound is
$d_ix_i'/(1+d_{i+1})$, equal to $x_i'$ for odd $i$
and $x_i'/3$ for even $i$. Thus order is preserved.
Divide by $r$ to obtain an extension at $T$ and apply
Lemma~\ref{opt:stability} to recover the given extension.
\end{proof}

\subsection{Positive differences and the last integral}\label{opt:last}
\sectionopening{In this subsection, we separate the contribution
of first omissions from the integral at the last even rank.
The uniform bound for this integral gives the convergence
estimate in Section~\ref{opt:rates}.}

Let $n=2k\ge4$. For a rule $\mathcal P$ through depth $n$,
freeze the level thereafter. Write $E_j$ for the set where the
first omission occurs at rank $j$, and $R_n$ for the tuples
retained through rank $n$. Integrate in decreasing order below
$\rho$ with $d\omega_j=\prod_{i\le j}dt_i/t_i$.
The zero extension of $\bar f$ applies to all arguments at
most two. Put
\[
 \begin{aligned}
 K_0&=4\bar F(H/\rho)/\rho,\\
 A_n(\mathcal P)&=K_0+
 4\sum_{\substack{3\le j<n\\j\ {\rm odd}}}
 \int_{E_j}\bar f((H-S_j)/t_j)\,\frac{d\omega_j}{t_j},\\
 Z_n(\mathcal P)&=4\int_{R_n}
 \{\bar F((T_n-S_n)/t_n)-\bar F((H-S_n)/t_n)\}
                      \,\frac{d\omega_n}{t_n}.
 \end{aligned}
\]
In these formulas the first depth is always retained.
Both $A_n-K_0$ and $Z_n$ are nonnegative.

\begin{lemma}\label{opt:sum}
Suppose $\mathcal P$ has nondecreasing levels from rank three,
retains every triple passing at $T_{\rm init}$, and uses at
least $T_{\rm init}$ at every retained triple. Then
\[
 2e^{-\gamma}\lim_{h\downarrow0} B_h(\varnothing)
 =2e^{-\gamma}\lim_{h\downarrow0} A_h(\varnothing)
 =A_n(\mathcal P)+Z_n(\mathcal P).
\]
\end{lemma}
\begin{proof}
Set $d=4/7-2\rho$, $d_i=d/3^i$. At the initial level the
remainder after two terms is at least $d$. Each retained
odd term leaves at least $2/3$ of the remainder, and the
next even term leaves at least $1/2$ of that amount. Hence
\[
 t_{2i+1}\ge d_i\quad\text{on }E_{2i+1},\qquad
 T_n-S_n\ge d_{k-1}\quad\text{on }R_n .
\]

Compare with constant $H$ from the start. At fixed $h$, every
first omission contributes the constant continuation, and
at depth $n$ both rules give constant continuations, by
\cite[Proposition~16.3]{L}. Their normalized differences are
the displayed integrands with $t_j\ge h$. Before depth $n$
the remaining contributions on retained tuples are differences
of the leading terms at scale $h$ in that proposition.
The normalized difference $\bar D=\bar F-\bar f$ satisfies
\[
 s\bar D(s)=\varrho(s-1),\qquad
 0\le\varrho(v)\le1/\lfloor v\rfloor!\quad(v\ge0).
\]
Indeed $s\bar D(s)=1$ on $1\le s\le2$, and the delay
equations give $(s\bar D(s))'=-\bar D(s-1)$ above two.
The Dickman equation implies
$v\varrho(v)=\int_{v-1}^v\varrho(w)\,dw$ for $v\ge1$.
Monotonicity gives the factorial bound by induction.
In fact $\bar D(s)\le 2/s^2$ for $s\ge1$. Indeed
\[
 s^2\bar D(s)
 \begin{cases}
 =s,&1\le s\le2,\\
 =s(1-\log(s-1)),&2\le s\le3,\\
 \le s/\lfloor s-1\rfloor!,&s\ge3,
 \end{cases}
\]
and the middle expression is decreasing. Thus the leading
differences total $O_n(h(1+|\log h|^n))$, and the last
integrand before $d\omega_n$ is at most $8t_n/d_{k-1}^2$.
For $B_h-A_h$ use the same estimate of the leading terms.
At the final even depth the constant continuation has
$0\le B_h-A_h\le (F-f)((T_n-S_n)/t_n)/t_n$ by
Lemma~\ref{lem:actual-constant} and its proof. This bound
is integrable, and that lemma gives convergence to zero
pointwise. For the lower bound with a varying restricted
domain below, the last continuation is at the fixed level
$H$, so even the error before multiplying by the retention
indicator tends to zero pointwise.
\end{proof}

To bound $Z_n$ uniformly consider a ray $t_i=\lambda_1 u_i$,
$u_1=1$, with $u_i$ fixed. We require that on the portion of
the ray in $R_n$, subdivided into at most $J$ intervals, the
terminal level obey
\[
 T_n(r\mathbf t)\ge rT_n(\mathbf t)+\beta(1-r)
 \quad(0<r<1)
\]
within each interval for some $\beta>0$. The maximal rule using
$L$ has $J=1,\ \beta=\alpha$ by Lemma~\ref{opt:scaling}.
This also shows that equalities in the odd tests occur on
null sets for that rule.

\begin{lemma}\label{opt:tail}
For every such rule satisfying Lemma~\ref{opt:sum},
\[
 0\le Z_{2k}\le \frac{52J}{\beta}(.742)^k .
\]
\end{lemma}
\begin{proof}
Set $q_i=u_i/u_{i+1}$ for $i<n$ and
\[
 y_i=\frac{T_n-S_i}{t_i},\quad s=y_n.
\]
The logarithmic measure in $(\lambda_1,q_1,\ldots,q_{n-1})$
is unchanged. At fixed ratios write $x=1/\lambda_1$.
Within each interval,
\[
 s(x')-s(x)\ge\frac{\beta}{u_n}(x'-x)\quad(x'>x),\qquad
 \frac{|d\lambda_1|}{\lambda_1t_n}=\frac{dx}{u_n}.
\]
The inverse image of an interval of length $b$ therefore
has total length at most $Ju_nb/\beta$. The resulting
measure is bounded by $J\,ds/\beta$, even at jumps.

The odd tests, ordering, $T_n\ge T_{\rm init}$ and the
increasing levels give
\[
 y_i\ge d_i^*,\qquad
 d_i^*=\begin{cases}2&i\ {\rm odd},\\1&i\ {\rm even},\end{cases}
 \qquad y_i=(1+y_{i+1})/q_i .
\]
At fixed $s$ the remaining measure is $\prod_{i<n}dy_i/y_i$
by the triangular substitution. Enlarge the angular region to
$d_i^*\le y_i\le 1+y_{i+1}$. Integrating first in $y_1$ and
then successively, use
\begin{equation}\label{opt:kernels}
 2^{-b}\int_a^{1+b}\frac{2^v}{v}\,dv\le C_a,\qquad
 C_1=1.06,\quad C_2=.70,\quad b\ge3-a,\quad a=1,2.
\end{equation}
There are $k$ lower limits two and $k-1$ lower limits one.
Starting with $1\le2^{y_1}$ bounds the angular volume by
\[
 C_2^k C_1^{k-1}2^s\le(.742)^k2^s .
\]
Moreover
\[
 \int_1^\infty 2^s\bar D(s)\,ds
 \le \sum_{i\ge0}\frac{2^{i+2}}{(i+1)!}
 = 2(e^2-1)<13 .
\]
Consequently,
\[
 \bar F((T_n-S_n)/t_n)-\bar F((H-S_n)/t_n)\le\bar D(s),
 \qquad Z_{2k}\le 4\cdot13J(.742)^k/\beta .
\]

For \eqref{opt:kernels}, let $P_a(b)$ denote its left side.
At $b=a+1$ apply the trapezoid rule to the convex function
$2^v/v$, with step $1/4$ and $2^{1/4}<1.1893$. Thus
\[
 P_a(a+1)\le
 \sum_{j=0}^8
 \frac{(1+{\bf1}_{0<j<8})(1.1893)^j}{4(4a+j)}
 <\begin{cases}1.055&a=1,\\.696&a=2.\end{cases}
\]
Now $P_a'=2/(1+b)-(\log2)P_a$, with $\log 2>.693$.
For $a=1$ the derivative is negative at $P_1=1.06$ for
$b\ge2$. For $a=2$ it is positive at $P_2=.696$ for
$1\le b\le3$, using $\log 2<.7$. Thus $P_2<.696$ there.
On $[3,25/8]$ we have
$P_2\le .696+(.5-.693\cdot .696)/8<.70$ by bounding
the derivative whenever $P_2\ge.696$.
For $b\ge25/8$ the derivative is negative at $P_2=.70$.
\end{proof}

\subsection{The sharp comparison and its approximation}\label{opt:rates}
\sectionopening{In this subsection, we combine the finite tests of
Section~\ref{opt:finite} with the integral estimate of
Section~\ref{opt:last}. Restricting the levels to $T\le H'<H$
changes the infimum by at most $4(\bar F(H'/\rho)-\bar F(H/\rho))/\rho$.}

\begin{theorem}\label{opt:answer}
Let $\mathcal P$ use $L$ at every reached tuple. The infimum
of the limiting normalized recurrences for the class of
Section~\ref{opt:admissible} is the computable number
\begin{equation}\label{opt:K}
 K_{\mathcal D}=K_0+
 4\sum_{\substack{j\ge3\\j\ {\rm odd}}}
 \int_{E_j(\mathcal P)}
       \bar f((H-S_j)/t_j)\,\frac{d\omega_j}{t_j}.
\end{equation}
Both the literal and normalized recurrences give this
infimum. The same infimum is obtained by allowing only finitely many
changes and choices on finite unions of rational polyhedra.
It is unchanged if choices at cutoff $h$ need only be valid
on lists of factors of size at least $h$, taking the lower
limit as $h\downarrow0$.

Consequently the threshold in the scalar comparison with
fixed $S,U$ is
\[
 b_{\mathcal D}=\exp(U-S/K_{\mathcal D}).
\]
Every $b>b_{\mathcal D}$ with $b<1$ and $b/(1+b)>.365$
gives a positive margin, assuming the signed and angular
estimates of~\cite{G}. No $b\le b_{\mathcal D}$ in this
comparison does so. With desired lower coefficient
$0<\eta<S$, replace $S$ by $S-\eta$.
\end{theorem}

\begin{proof}
\proofstep{Increasing levels}
Let $I$ denote the infimum with all extensions tested and
$n=2k\ge4$. Continue $\mathcal P$ at the constant level $H$
from rank $n$ for the lower bound, and at the attained level
$T_n$ for the upper bound. Lemmas~\ref{opt:order},
\ref{opt:sum} and~\ref{opt:tail} give
\[
 A_n(\mathcal P)\le I\le A_n(\mathcal P)+Z_n(\mathcal P)
 \le A_n(\mathcal P)+\frac{52}{\alpha}(.742)^k .
\]
The $A_n$ increase and are bounded by the value obtained by
keeping the initial triple level fixed. This proves \eqref{opt:K}.

\proofstep{Restricted extensions}
At cutoff $h$ let $L_h$ be the supremum obtained by testing
extensions with $t_i\ge h$ and strict odd inequalities.
Only lengths $\le H/h$ need be considered.
An odd extension passing strictly at $L_h$ passes at available
levels tending to $L_h$, so it inherits this supremum as a
lower bound.
For an even extension the preceding strict odd inequality
supplies the strict square. The resulting comparison
continued at $H$ from rank $n$ dominates every restricted
rule by Lemma~\ref{opt:order}. It retains all triples
passing the initial test and uses at least the initial
level on every retained triple. Hence the estimate of
the leading terms in Lemma~\ref{opt:sum} is uniform in $h$.

For each fixed positive tuple with available level we have
$L_h\downarrow L$ as $h\downarrow0$. Indeed every strict
positive extension at a limit of tested levels passes for
all sufficiently small $h$ along the sequence. Shrinking
extensions and deleting zeros gives the closed tests. This
also excludes such a sequence if no level is available.
By Lemma~\ref{opt:scaling} odd equalities form null sets.
Thus for the first omissions of the restricted maximizing rule,
\[
 {\bf1}_{E_{j,h}}\longrightarrow{\bf1}_{E_j(\mathcal P)}
 \quad\text{a.e.}
\]
Fatou's lemma gives the lower bound $A_n(\mathcal P)$ for
the lower limit of either restricted recurrence. Let $n\to\infty$.

\proofstep{Restriction to rational levels at the upper endpoint}
Fix $H'\in\mathbb Q\cap[3/5,H)$. Keep the first two decisions
and impose $T_j\le H'$ thereafter. Use primes for the associated
quantities $\mathcal P',A'_n,Z'_n,K'_0,K'_{\mathcal D}$,
leaving $\mathcal D$ unchanged. Since $H'>T_{\rm init}(x)$,
Lemmas~\ref{opt:exact} and~\ref{opt:scaling} give on common retained tuples
\[
 L'=\min(L,H'),\qquad L'(r\mathbf t)\ge rL'(\mathbf t)+\alpha(1-r).
\]
The preceding comparisons and tail estimate therefore still apply.

If a tuple in $E_j(\mathcal P')$ contributes positively, then
$S_j+2t_j<H'$. The rule $\mathcal P$ also reaches it and
must omit it, since otherwise $L'$ would suffice for retention.
By monotonicity of $\bar f$,
\[
 A'_n(\mathcal P')-K'_0\le A_n(\mathcal P)-K_0 .
\]
Pass to the limit and use inclusion of the two classes to obtain
\[
 0\le K'_{\mathcal D}-K_{\mathcal D}
      \le K'_0-K_0,\qquad
 K'_0=4\bar F(H'/\rho)/\rho .
\]
In particular, the bounds
\[
 K^-_{n,H'}=K_0+A'_n(\mathcal P')-K'_0,\qquad
 K^+_{n,H'}=A'_n(\mathcal P')+Z'_n(\mathcal P')
\]
satisfy
\begin{equation}\label{opt:gap}
 K^-_{n,H'}\le K_{\mathcal D}\le K^+_{n,H'},\qquad
 K^+_{n,H'}-K^-_{n,H'}
 \le K'_0-K_0+\frac{52}{\alpha}(.742)^k .
\end{equation}
The upper bound is realized in the limit by freezing the
level of $\mathcal P'$ at depth $n$. The decisions up to this
depth are rational polyhedral by Lemma~\ref{opt:exact} and
the initial lower bound for every retained level.

\proofstep{Realization by integers}
Apply Lemma~\ref{opt:realiz} and Section~\ref{dl:transfer},
taking successively the contraction close to one, the polynomial
support small, $h$ small, the auxiliary mesh fine, and $N$
large. At fixed $h$ only finitely many factors occur.
The pointwise majorant uses the parity of the first omission
and a common nominal exponent for each prime. Integrating
the ordered nominal exponents within each mesh interval
requires no continuity of the decisions.

\proofstep{Effective approximation}
First take $H'\uparrow H$ and $k$ large in \eqref{opt:gap}.
For fixed $H',k$, first omissions stay away from the
coordinate planes by the bounds in Lemma~\ref{opt:sum}.
On $t_n<\epsilon$ the integrand relative to $d\omega_n$ is at most
$8t_n/d_{k-1}^2$. Integrating over
$t_n\le t_{n-1}\le\cdots\le t_1\le\rho$ bounds the discarded part by
\[
 \frac8{d_{k-1}^2}\int_0^\epsilon
            \frac{(\log(\rho/t))^{n-1}}{(n-1)!}\,dt .
\]
It tends effectively to zero. On the remaining compact domains
the polyhedral boundaries are finite. The delay functions
have rational enclosures of arbitrarily small diameter by the
delay equations and upper and lower rectangles on successive
unit intervals, starting at $\bar F(s)=1/s$ through three
and $\bar f(s)=0$ through two. Riemann sums on these domains
therefore give convergent bounds in both directions, proving
computability and the finite realization assertion.

Finally, for $0<b<1$ and $U\ge0$,
\[
 S-K(U+\log(1/b))>\eta
 \quad\Longleftrightarrow\quad
 b>\exp\{U-(S-\eta)/K\}\qquad(0\le\eta<S).
\]
Use $K\ge K_{\mathcal D}$ for necessity and \eqref{opt:gap}
for sufficiency.
\end{proof}

\begin{proposition}\label{opt:contract}
Suppose a rule of Section~\ref{opt:admissible} is only required
to satisfy $\mathcal D$ after the auxiliary sizes are multiplied
by $0<c\le1$, possibly depending on $h$. For the normalized
literal and majorant recurrences including the factor $1/c$,
the same lower bound $K_{\mathcal D}$ holds in the lower limit.
It is strict if $\limsup_{h\downarrow0}c<1$.
\end{proposition}
\begin{proof}
Use cutoff $ch$, keep the first two levels $\Theta$ and set
\[
 \widetilde T_j(\mathbf t)=
 \begin{cases}
 cT_j(\mathbf t/c),&t_1<c\rho,\\
 T_{\rm init}(t_1),&c\rho\le t_1\le\rho
 \end{cases}\qquad(j\ge3).
\]
This gives a restricted rule in Theorem~\ref{opt:answer}.
Let $\widetilde A$
denote its literal recurrence. Substitution on the first part
and $3x<T_{\rm init}(x)$ on the second give
\[
 \frac{B_h(\varnothing)}c\ge\frac{A_h(\varnothing)}c
 =\widetilde A_{ch}(\varnothing)
  +\int_{c\rho}^{\rho}
       A^-_{ch}(T_{\rm init}(x)-x,x)\,\frac{dx}{x}.
\]
Here $A^-_{ch}$ denotes the constant continuation of
Section~\ref{sub:actual-constant}. By the finite comparison
of~\cite[Proposition~16.3]{L}, the integrand before $dx/x$
is at least
\[
 f((T_{\rm init}(x)-x)/x)/x>0 .
\]

The assertion follows on multiplying by $2e^{-\gamma}$ and
using Theorem~\ref{opt:answer}.
\end{proof}

\begin{corollary}\label{opt:cap}
Proposition~\ref{opt:contract} holds without an a priori upper
bound on the levels from rank three onwards.
\end{corollary}
\begin{proof}
Extend $\mathcal D$ to all positive totals by the same
assignment inequalities. These give
$s\le\nu+v\le B(p)\le H$ whenever $s>1/2$.
Consider a retained tuple at level $T$ with cutoff $h$.
Its actual sum $s=cS_j$ and every actual sum of a retained
extension are therefore at most $H$. If $cT>H+3ch$, append
\[
 \left\lfloor\frac{H-s}{ch}\right\rfloor+1
\]
copies of $h$. The resulting actual sum is in $(H,H+ch]$.
The odd tests all pass strictly since the levels cannot
decrease. At an initial last size greater than $h$ one could
equally use a strictly decreasing sequence just above $h$.
This contradiction gives $cT\le H+3ch$ on retained tuples.
Replace $c$ by $c'=cH/(H+3ch)$ in the scaling argument of
Proposition~\ref{opt:contract}. All retained levels now
satisfy $c'T\le H$, and one can clip the other scaled levels
at $H$ without changing any decision. The assignment condition
persists under this further contraction, and $c'/c\to1$.
The literal lower bound follows as before, and the majorant
recurrence dominates the literal one since the recursion
terminates after at most $H/(ch)$ retained factors.
\end{proof}

\begin{corollary}\label{opt:group}
Theorem~\ref{opt:answer} holds for
$a(s)=\min(1/6,1-3s/2)$ on $s>1/2$ with $\alpha=1/64$.
The resulting infimum is at most that for $a=1/2700$.
\end{corollary}
\begin{proof}
Use Lemma~\ref{dl:grouping} in place of Lemma~\ref{opt:realiz}.
The lower endpoint is at least
$1/16$, is continuous and piecewise affine, and increases
weakly when sizes decrease. In the stability argument
$rs+\delta\le s$ on $s>1/2$. Hence every new exponent
$\nu$ to be tested was already included before scaling.
Splitting factors leaves $s$ unchanged. The proof of
closedness and the finite linear projections therefore apply
as before. The comparison follows from $a(s)\ge1/16>1/2700$.
\end{proof}

\subsection{An explicit obstruction at the third rank}\label{opt:obstruction}

\sectionopening{In this subsection, we bound the infimum of
Section~\ref{opt:rates} from below by identifying a set of
omitted triples of positive measure. By Corollary~\ref{opt:group}
it suffices to use the variable endpoint.}

\begin{proposition}\label{opt:lower}
For either assignment class we have
\[
 K_{\mathcal D}>6.426852191670984 .
\]
With $S=4.696625$ and $U=.288676$ this implies
\[
 b_{\mathcal D}>.642681797436 .
\]
\end{proposition}
\begin{proof}
Let $x>y>z>0$, $x<\rho$, $T=x+y+3z\in[4/7,H)$.
If the triple passes, then $T$ is available by restriction
to a smaller level. Add $z$ as the fourth size. The list
$x,y,z,z$ must pass \eqref{opt:cover} at $T$, with
$a(T)=1-3T/2$. Failure persists when any of $x,y,z$ increases
while $T<H$. Indeed $a(T)$ and $u$ decrease as $T$ increases.
Reducing sizes preserves each assignment at a fixed $\nu$,
as in Lemma~\ref{opt:exact}. For this test we may use any
positive sizes, imposing the ordering only for integration.

For the calculation in \texttt{cover.cpp} put $m=76800$,
$i=X-1$, $j=Y-1$. Consider the rectangles
\[
 i\le mx\le X,\qquad j\le my\le Y,\qquad
 1\le j<i,\quad X\le m\rho .
\]
Start $j$ at $\lceil(4m-7i)/28\rceil$.
For each $i,j$ find the least $k$ with $4m/7\le i+j+3k<5m/8$
such that \eqref{opt:cover} fails at $(i,j,k,k)/m$.
If none exists omit the rectangle. At fixed $i$ this first
failure, with $\lceil(5m/8-i-j)/3\rceil$ denoting no failure,
is nonincreasing in $j$. Hence it suffices to scan downwards
from the preceding value, imposing also the current upper limit.
There are at most $2\cdot2\cdot3=12$ choices for the
multiplicities defining $q$. For each take the maximum of
$B(p)$ over eligible ternary digits on the complement. Starting
at $a(T)$, extend the covered interval in units of $1/(6m)$.

Put $A=5m/8-X-Y$. Integrate over the preceding rectangle and
$k\le mz\le\min(j,A/3)$ whenever $k<\min(j,A/3)$.
All such triples are omitted up to null sets, by monotonicity.
Here $z>(4/7-2\rho)/3>H-4/7$, so
\[
 1\le W=(H-x-y-2z)/z<2 .
\]
The integrand in \eqref{opt:K} at $j=3$, including the factor
four, is
\[
 \frac{4\log W}{xyz(H-x-y-z)}\,dx\,dy\,dz .
\]
It is bounded below by its value at $mx=X,\ my=Y$,
since $\log W/(1+W)$ is increasing for $1\le W\le2$.
With $u=(W-1)/(W+1)$ at these upper endpoints, set
\[
 u_0=\frac{A-3k}{A-k},\quad
 u_1=\max\left(0,\frac{A-3j}{A-j}\right).
\]
The denominator $A-j$ is positive since $3\rho<H$.
Substitution in $z$ gives the following lower bound per rectangle:
\[
 \begin{aligned}
 \frac{4m}{AXY}\int_{u_1}^{u_0}
                 \frac{\log((1+u)/(1-u))}{1-u}\,du
 &\ge\frac{4m}{AXY}\sum_{n=2}^{12}
    \sum_{\substack{1\le r<n\\r\ {\rm odd}}}
      \frac{2(u_0^n-u_1^n)}{nr}.
 \end{aligned}
\]
The omitted terms are nonnegative.

Set $D=10^{18}$ and
\[
 P_0=Q_0=D,\quad P_n=\lfloor u_0P_{n-1}\rfloor,\quad
 Q_n=\lceil u_1Q_{n-1}\rceil .
\]
Replace each summand in units of $D^{-1}$ by
$\lfloor2\max(0,P_n-Q_n)/(nr)\rfloor$.
Round down again after multiplying by $4m/(AXY)$.
There are $21957435$ rectangles and the resulting integer sum
is $3673798698294292$. Products in the integrations use signed
128-bit integers. Before division the numerator for any one
rectangle is at most $4m\cdot 72D$, and even the sum of these
numerators over $m^2$ rectangles is smaller than $2^{127}$.
One can reproduce the sum by compiling \texttt{cover.cpp} as
C++17 and passing the single argument \texttt{76800}.

Finally,
\[
 K_0=\frac4H\left(1+\int_0^{H/\rho-3}\frac{\log(1+v)}{2+v}\,dv\right).
\]
In each factor of the integrand take the first 24 terms of its
alternating series for a lower bound. Adding the integer sum
divided by $D$ gives the stated inequality for $K_{\mathcal D}$.
For $b=.642681797436$ use
\[
 \log(1/b)>2\sum_{j=0}^{17}
        \frac{((1-b)/(1+b))^{2j+1}}{2j+1}
\]
to check that
\[
 K_{\mathcal D}(U+\log(1/b))>S .
\]

The script for these comparisons is
\texttt{cover\_verify.py}.
\end{proof}

\section{The infimum with arbitrary odd omissions}\label{bell:arb}

\sectionopening{In this section, we use the literal recurrence of
Section~\ref{opt:main} to minimize over arbitrary deterministic
omissions at odd ranks. Section~\ref{bell:finite} gives the
finite recurrence. We retain the ordering, the first two ranks,
the compulsory even terms and $\mathcal D$ of
Section~\ref{opt:admissible}.}

An omission removes the entire continuation. We allow no
change of sign or additional weight on a term and keep $S,U$ fixed.

\subsection{Finite optimization}\label{bell:finite}
\sectionopening{In this subsection, we express the optimum at
fixed cutoff by two integrals, one for each parity. The
assignment condition of Section~\ref{opt:admissible} enters
only at odd ranks.}
Let $0<h<\rho$ be the lower cutoff, or $0<h<d$ for
a variable outer cutoff $d$. For the majorant require a positive
residual at each retained even term and extend
$F(s)=2e^\gamma/s$ to $0<s<1$. At a reached tuple $\mathbf t$
write $w=t_j$ for its last size, with $w=\rho$ at the empty
tuple. Since $S_j\le H$ on every retained term, we may use
backward induction through at most $\lfloor H/h\rfloor$
retained terms.

At every odd rank $j\ge3$ permit an omission or a retention.
The latter requires
\begin{equation}\label{bell:dup}
 \mathcal D(\mathbf t,w).
\end{equation}
Indeed every next even term must be retained. Decreasing the
last size or removing it preserves $\mathcal D$, and closedness
allows the equality in \eqref{bell:dup}. Thus
\eqref{bell:dup} is also sufficient for the present decision,
as one may omit every subsequent odd term. The value $w=h$
is immaterial to the integrals.

\begin{proposition}\label{bell:rec}
The least literal value at the empty tuple is
$1/\rho+E_h(\varnothing)$, where
\[
 E_h(\mathbf t)=\int_h^w O_h(\mathbf t,v)\,\frac{dv}v
 \qquad(j\ {\rm even}).
\]
For odd $j\ge3$ put $O_h=1/w$ if \eqref{bell:dup} fails.
Otherwise use
\[
 O_h(\mathbf t)=\min\left\{\frac1w,
      \int_h^w E_h(\mathbf t,v)\,\frac{dv}v\right\}.
\]
For $j=1$ use the integral without the minimum. All these
quantities are nonnegative and nondecreasing as $h$ decreases.
\end{proposition}

\begin{proof}
The minus sign in the literal recurrence requires minimization
at even terms and maximization at odd terms. Write
\[
 A_h^{\rm opt}(\mathbf t)=
 \begin{cases}
 1/w+E_h(\mathbf t),&j\ {\rm even},\\
 1/w-O_h(\mathbf t),&j\ {\rm odd}.
 \end{cases}
\]
Substitution with
\[
 \frac1h-\int_h^w\frac{dv}{v^2}=\frac1w
\]
gives the recursions. The value of an omitted term is zero.
Nonnegativity follows by induction, and so does monotonicity
by comparing at two cutoffs on the common part of the domain.
The minimizing rule can always be chosen measurably, by
retaining an eligible odd term when the integral is below
$1/w$ and omitting it otherwise.
\end{proof}

\begin{corollary}\label{bell:approx}
For rational $h$ the least literal value is computable and
can be approached by decisions on rational polyhedra.
\end{corollary}
\begin{proof}
The eligibility sets are finite unions of rational polyhedra
by Section~\ref{opt:admissible}. On the compact ordered domain
each function in Proposition~\ref{bell:rec} can be enclosed
between nonnegative rational step functions, constant on
polyhedra, with arbitrarily small difference in integrated
absolute value for the measure $d\omega_j$. Indeed this holds
for $1/w$. If $D_{j+1}\ge0$ denotes the difference of the
bounds at the next rank, then Fubini's theorem gives
\[
 \int\left(\int_h^w D_{j+1}(\mathbf t,v)\,\frac{dv}v\right)d\omega_j
 =\int D_{j+1}\,d\omega_{j+1}.
\]
To integrate each bound, first enclose $1/v$ uniformly on $[h,\rho]$
by rational step functions. The lengths of the resulting
vertical intervals are piecewise affine on rational polyhedra,
so admit uniform rational step approximations. Restricting
to an eligibility region and taking the minimum preserve
the enclosures. This proves the assertion by induction.

Check \eqref{bell:dup} exactly and minimize the upper
approximations at each eligible decision. If $D_j^{(i)}$
is the difference of the bounds for choice $i=1,2$,
the total error by successive integration is at most
\[
 \sum_{\substack{3\le j\le H/h\\j\ {\rm odd}}}
 \int(D_j^{(1)}+D_j^{(2)})\,d\omega_j .
\]
This finite sum can be made arbitrarily small.
\end{proof}

\subsection{Removal of the cutoff}\label{bell:real}

\sectionopening{In this subsection, we extend the finite rules of
Section~\ref{bell:finite} to smaller sizes at constant levels.
Lemma~\ref{opt:stability} bounds the additional total size
permitted after a common contraction.}

Put
\[
 V_h=2e^{-\gamma}(1/\rho+E_h(\varnothing)),\qquad
 K_*=\lim_{h\downarrow0}V_h .
\]
The limit exists and $K_*\le K_{\mathcal D}$, by
Proposition~\ref{bell:rec} and inclusion of the increasing
rules. Let $\alpha$ be as in Section~\ref{opt:finite},
including $\alpha=1/64$ for the assignment condition of
Lemma~\ref{dl:grouping}.

\begin{theorem}\label{bell:limit}
The infimum of the limiting normalized literal recurrences
in the present class equals the computable number $K_*$.
For $0<r<1$, $\delta=\alpha(1-r)$ and $3rh<\delta$,
\begin{equation}\label{bell:error}
 V_h\le K_*\le V_h/r+32\rho r^2h/\delta^3 .
\end{equation}
The upper comparison is attainable to arbitrary accuracy
by finite rational polyhedral decisions followed by constant
levels. The same infimum holds for the majorant recurrence
when the retained odd terms are tested at levels chosen before
each decision, with no monotonicity condition and no
a priori level cap. It holds also after allowing the
contractions of Proposition~\ref{opt:contract}.
\end{theorem}

\begin{proof}
\proofstep{Extension of a finite rule}
Fix an optimal rule at $h$ and take $h'<rh$.
For $rh\le t_i<r\rho$ use its decisions at $\mathbf t/r$.
At any retained tuple of such sizes with sum $s$, including
the empty tuple, continue at the constant level $s+\delta$
when the next size falls below $rh$. Indeed
\[
 \sum_{\text{additional sizes}}t_i\le\delta,\qquad
 3rh<\delta,\qquad s+\delta\le rH+\delta\le H.
\]
Lemma~\ref{opt:stability} gives $\mathcal D$ and the first
small size is retained. For $r\rho\le t_1\le\rho$ take
$T_{\rm init}(t_1)$ from rank three. This part contributes
a nonpositive term by Proposition~\ref{opt:contract}.

At each retained tuple, including the empty one, the
leading term $1/(rh)$ becomes $A^+_{h'}(\delta,rh)$ at even
rank and $A^-_{h'}(\delta,rh)$ at odd rank. By
Lemma~\ref{lem:actual-constant} and its proof,
\[
 2e^{-\gamma}\left|A^\pm_{h'}(\delta,rh)-\frac1{rh}\right|
 \le 4\bar D(\delta/(rh))/(rh)\le 32(rh)^2/\delta^3 .
\]
In fact $\bar D(s)=\varrho(s-1)/s$ and $s^3\bar D(s)\le8$
for $s\ge3$, by the factorial bound in Lemma~\ref{opt:sum}.
The sum of the logarithmic volumes of all ordered lists
from $[h,\rho]$, including the empty tuple, is
\[
 \sum_{j\ge0}\frac{(\log(\rho/h))^j}{j!}=\frac{\rho}{h}.
\]
Thus
\[
 V_{h'}\le V_h/r+\frac{\rho}{h}\frac{32(rh)^2}{\delta^3}.
\]
Let $h'\downarrow0$ and use monotonicity for the reverse
bound in \eqref{bell:error}. Take $r\uparrow1$ and then $h$
sufficiently small to obtain arbitrary accuracy.

\proofstep{Finite realization}
For fixed rational $h,r$ apply Corollary~\ref{bell:approx}
to the initial rule. All continuations below $rh$
have constant level, as do those for $t_1\ge r\rho$
from rank three. Hence the new rule has a limiting literal
value by Lemma~\ref{lem:actual-constant} and finite integration.
It gives integer sieve polynomials by the same argument as
in Theorem~\ref{opt:answer}. In particular the pointwise
upper inequality only uses the odd parity of every first
omission.

\proofstep{Majorant recurrence}
From rank three use the levels
\[
 T_j=
 \begin{cases}
 H+3\rho,&\text{retained term of the scaled rule},\\
 S_j,&\text{omitted odd term of the scaled rule},\\
 s+\delta,&\text{continuation below }rh .
 \end{cases}
\]
Each retained sum still satisfies $\mathcal D$. At the finitely
many scaled ranks all leading remainders are bounded away
from zero. Since $\bar D(s)\le2/s^2$, the normalized leading
differences tend uniformly to zero. At the start of the small
continuation the same estimate permits replacement of the
leading remainder by $\delta$ with error tending to zero.
Apply Lemma~\ref{lem:actual-constant} to the continuation.
For a first or second rank on the small continuation one
may likewise keep $\Theta$, since $3rh<\delta$ and the
residual for these two levels is bounded away from zero.
The error there is $O_{r,h}(h'(1+|\log h'|^2))$ after
integration. The same argument applies to the first two
ranks on $t_1\ge r\rho$.
Conversely the majorant always dominates the literal root
value by~\cite[Proposition~16.3]{L}.
Finally scaling as in Proposition~\ref{opt:contract}
works for arbitrary omissions as well, using
Proposition~\ref{bell:rec} at cutoff $ch$.
\end{proof}

\subsection{The constraint on the total size}\label{bell:mass}

\sectionopening{In this subsection, we replace $\mathcal D$ of
Section~\ref{opt:admissible} by its consequence $S_j\le H$.
The resulting comparison shows that imposing $S_j+2t_j<H$
at retained odd terms leaves the infimum of
Section~\ref{bell:real} unchanged.}

\begin{lemma}\label{bell:classical}
Consider the auxiliary problem with remaining total $R>0$
and maximal next size $w>0$. Starting at an even term, the
least literal value tends to $F(R/w)/w$ as $h\downarrow0$,
where $F(s)=2e^\gamma/s$ also for $0<s<1$.
Starting at an odd term with the option to omit it, the
largest literal value tends to $f(R/w)/w$.
\end{lemma}
\begin{proof}
Write $P(s)$ and $Q(s)$ for the respective limits multiplied
by $w$, with $s=R/w$. Scaling shows that they depend only
on $s$. The monotonicity in Proposition~\ref{bell:rec} applies
to the auxiliary constraint as well. Here the odd term must
be omitted when $s<1$, so put $Q(s)=0$ throughout $s<1$.
The bounds
\[
 1\le P(s)\le F(s),\qquad f(s)\le Q(s)\le1
\]
follow from that proposition and comparison with ordinary
constant continuation. For $s<1$ use $w'=R$ at the even
term, omitting all next sizes greater than $R$.
This proves existence and finiteness of the limits.

Use the substitution $u=R/v$ in the two recursions for the
nonnegative differences from $1/w$. Monotone convergence gives
\begin{align*}
 sP(s)&=s+\int_s^\infty(1-Q(u-1))\,du &&(s>0),\\
 sQ(s)&=\max\left(0,s-\int_s^\infty(P(u-1)-1)\,du\right)
       &&(s\ge1).
\end{align*}
At $s=1$ interpret the last integral as improper at $u=1$. Both tails converge
for $s>1$ by the bounds above and Lemma~\ref{opt:sum}.
For $s<2$ the first equation gives $sP(s)\ge2$. Hence
$I(s)=\int_s^\infty(P(u-1)-1)\,du$ decreases from
$+\infty$ to $0$ as $s$ runs from $1$ to $\infty$.
Consequently
\[
 Q(s)=0\ \Longleftrightarrow\ s\le\kappa,\qquad
 I(\kappa)=\kappa,\quad \kappa>1 .
\]

Put $d(s)=s(P(s)-Q(s))$. The equations show that $d$ equals
a positive constant $C$ on $0<s\le\kappa$ and
\[
 -d'(s)=d(s-1)/(s-1)\qquad(s>\kappa).
\]
By the upper bound $d(s)\le s(F(s)-f(s))$ we have
$sd(s)\to0$ and $d$ is integrable. Integration of the delay
equation gives
\[
 \int_{\kappa-1}^\infty d(v)\,dv/v=C .
\]

Taking its first moment gives
\[
 \kappa C+\int_\kappa^\infty d(s)\,ds
 =\int_{\kappa-1}^\infty(1+1/v)d(v)\,dv
 =2C+\int_\kappa^\infty d(s)\,ds .
\]
Thus $\kappa=2$ and
\[
 sP(s)=C\ (0<s\le3),\qquad
 (sP)'=Q(s-1)\ (s>3),\qquad (sQ)'=P(s-1)\ (s>2).
\]
Successive unit intervals give
$(P,Q)=C(F,f)/(2e^\gamma)$. Both functions tend to one,
so $C=2e^\gamma$.
\end{proof}

\begin{proposition}\label{bell:cube}
The infimum $K_*$ is unchanged if one requires
$S_j+2t_j<H$ on every retained odd tuple, or equivalently
permits arbitrary levels up to $H$ with the usual odd tests
and the same assignment condition.
\end{proposition}
\begin{proof}
Fix $h_0>0$ and use an optimal rule at $h<h_0$.
Omit every previously retained odd term of last size
$w\ge h_0$ violating $S_j+2w<H$, together with its
continuation. Let $D_{j,h}$ be the set of first such omissions
and $Q_h(R,w)$ the optimal odd value under the total constraint
alone. The increase at the empty tuple satisfies
\[
 0\le\Delta_h\le
 \sum_{\substack{3\le j\le H/h_0\\j\ {\rm odd}}}
 \int_{D_{j,h}} Q_h(H-S_j,w)\,d\omega_j .
\]
Indeed each old optimal retained value is nonnegative and
bounded by $Q_h$. On $0<R=H-S_j\le2w$,
\[
 0\le Q_h(R,w)\le1/w\le1/h_0,\qquad
 Q_h(R,w)\longrightarrow f(R/w)/w=0
\]
by Lemma~\ref{bell:classical}. Dominated convergence on
the fixed domains $w\ge h_0$, $0<R\le2w$ gives $\Delta_h=o(1)$.

Now restrict this modified rule to sizes at least $h_0$.
Its literal root value can only decrease. Indeed the
recursions of Proposition~\ref{bell:rec} apply with a
prescribed choice at each odd term in place of the minimum.
Nonnegativity and monotonicity of the differences persist by
induction. Thus the optimum at $h_0$ with the additional
inequalities, in normalized units, is at most $K_*$.
Letting $h_0\downarrow0$ gives equality by inclusion.
The upper approximation of Theorem~\ref{bell:limit} respects
these inequalities on scaled terms, now with the single level
$H$ on all copied retained terms from rank three. Every
copied residual is then at least $(1-r)H$. The continuations
below $rh$ already have levels at most $H$ by stability, so
the majorant approximation holds with the same cap.
\end{proof}

In particular, by comparison with the auxiliary problem,
\[
 K_0\le K_*\le K_{\mathcal D},\qquad
 b_*=\exp(U-S/K_*).
\]
Here $b_*$ is the strict threshold for this enlarged class
with fixed signed and angular coefficients, in the same sense
as in Theorem~\ref{opt:answer}. The lower bound for
$K_{\mathcal D}$ in Proposition~\ref{opt:lower} uses
increasing levels. A lower bound for $K_*$ beyond $K_0$
requires a different comparison.

\subsection{A quantitative lower bound for arbitrary omissions}
\label{bell:lower}

\sectionopening{In this subsection, we combine the comparison of
Section~\ref{bell:mass} with the necessary part of
\eqref{opt:cover}. Each fourth size admits its own bound
for the total of a retained extension.}

\begin{proposition}\label{bell:score}
For the cutoff $\rho=.19998$ and either assignment condition,
\[
 K_*\ge K_0+.000240405683726095>6.423418798656416 .
\]
For $S=4.696625$, $U=.288676$ this gives $b_*>.642430807657$.
\end{proposition}
\begin{proof}
Use the optimal literal rules of Proposition~\ref{bell:rec}
for $\mathcal D$ and for the total constraint alone.
In the latter case the first term is always retained, since
$3\rho<H$ and ordinary constant continuation gives a positive
odd value. Write $A_{h,H}$ and $A_{h,\mathcal D}$ for the
two optimal literal values. The leading terms cancel at
the first two ranks, giving
\[
 V_h-2e^{-\gamma}A_{h,H}(\varnothing)
 =2e^{-\gamma}\int
 \bigl(A_{h,H}(x,y,z)-A_{h,\mathcal D}(x,y,z)\bigr)\,d\omega_3 .
\]
The integrand is nonnegative.

Take $x>y>z$ below $\rho$, with $4/7\le T=x+y+3z<H$.
Write $g=H-T$, so $0<g<z$. Suppose \eqref{opt:cover} fails
for $x,y,z,kz$ at $T$ with $.8\le k<1$.
Use the larger assignment class $a(T)=1-3T/2$.
At any fourth size $t\ge kz$ no retained continuation can
have total at least $T$. Indeed an assignment at any such
total for $\nu\ge a(T)$, $\nu\le1/3$, has $p\le u(T)$.
Deleting subsequent sizes and reducing $t$ to $kz$ would
give \eqref{opt:cover}, as in Lemma~\ref{opt:exact}.

If the odd triple is omitted its limiting loss, in units
of $2e^\gamma$, is
\[
 L=\frac1z\bar f((H-x-y-z)/z)
   =\frac{\log(1+g/z)}{2z+g}.
\]
If retained, the loss at each finite cutoff is the integral
of the differences at the fourth position. At $kz\le t\le z$
the even value for $\mathcal D$ is bounded below by the
optimum with total constraint $T$. Thus for any
$k<l\le1$ this interval contributes in the lower limit
at least
\[
 \int_{kz}^{lz}
 \left(\frac1{2z-t}-\frac1{2z+g-t}\right)\frac{dt}t
 \ \ge\
 \frac{(l-k)g}{l(2-k)(2-k+g/z)z^2} .
\]
Indeed $t\ge.8z$ and $g<z$ give
\[
 (2z-t)/t\le(2z+g-t)/t<3 .
\]

Apply Lemma~\ref{bell:classical} at totals $T,H$ and
Fatou's lemma to the nonnegative differences.

Use only intervals $k=j/100$, $l=(j+1)/100$ for
$80\le j\le99$ on which the indicated failure holds.
The sum of these lower bounds is at most
\[
 \frac{.25g}{z(z+g)}\le\frac{g}{(2z+g)(z+g)}\le L ,
\]
since $\sum(l-k)/l\le .25$. It therefore also applies if
the triple is omitted, even when the decision changes
with the cutoff. Another application of Fatou's lemma permits
integration over all triples.

The file \texttt{bell\_lower.cpp} evaluates this bound with
$m=19200$. For each $k,l$ use the same rectangles and
monotonicity as in Proposition~\ref{opt:lower}, now testing
four sizes $i,j,n,kn$ in units of $1/m$ at the lower
endpoints. Here $n$ denotes the least integer of failure,
in place of the previous $k$. Use units $1/(600m)$ for the
intervals and all sixteen subsets. As there set
$A=5m/8-X-Y$, $X=i+1$, $Y=j+1$ and
$b=\min(j,A/3)$. On a nonempty rectangle with $n<b$,
\[
 \frac gz\le G=\frac{A+2-3n}{n}.
\]
In the numerator use $g\ge A/m-3z$. Including
$4\,dx\,dy\,dz/(xyz)$, a lower bound per rectangle is
\[
 \frac{l-k}{l(2-k)(2-k+G)}
 \cdot\frac{4m}{XY}\int_n^b\frac{A-3v}{v^3}\,dv.
\]
The integral equals $(b-n)(A(b+n)-6bn)/(2n^2b^2)$.
Round the second factor down at scale $10^{18}$, then the
product down at the same scale. All integer products fit
in signed 128-bit arithmetic. For example, after removing
the denominators the second factor's numerator is at most
$4m^4\cdot10^{18}$, and the product with the numerator
$10^4 n$ of the first factor is formed only after division,
when the second factor after rounding is below $10^{18}$.

Run the C++17 program with arguments $19200,j,j+1$ for
each integer $80\le j\le99$. The integers sum to
$240405683726095$. The arithmetic for $K_0$ and $b_*$ is
as in Proposition~\ref{opt:lower} and is reproduced in
\texttt{bell\_verify.py}.
\end{proof}

\subsection{The two forced lengths}\label{univ:loss}

\sectionopening{In this subsection, we adapt the comparison of
Section~\ref{bell:lower} to the classes of Section~\ref{univ:test}.
In place of the interval $[1-3T/2,1/3]$ we use the two
lengths forced by Lemma~\ref{univ:forced}.}

\begin{proposition}\label{univ:score}
At the fixed cutoff $\rho=.19998$ the infimum for arbitrary
odd omissions in either class of Section~\ref{univ:test} satisfies
\[
 K_{\rm in}\ge K_0+.000148527071259495>6.423326920043949.
\]
For $S=4.696625$ and $U=.288676$ this gives
\[
 \exp(U-S/K_{\rm in})>.642424088758 .
\]
\end{proposition}
\begin{proof}
Let $T=x+y+3z\ge4/7$. For every retained extension of
total $s\ge T$ and fourth size $t\ge kz$,
Lemma~\ref{univ:forced} gives \eqref{univ:79} at both
$\nu=1/3$ and $\nu=1/4$. Thus
\[
 T\le s\le\nu+v\le1-3p/2,\qquad p\le2(1-T)/3 .
\]
Delete the subsequent factors and reduce $t$ to $kz$.
As in Lemma~\ref{opt:exact}, both lengths belong to the union of
\[
 \left[q,\ \min\{(1+p)/2,1-3p/2\}-v\right],
 \qquad p\le2(1-T)/3,
\]
formed from the four sizes $x,y,z,kz$.
Failure at either length persists on increasing $x,y,z$.
It rules out every extension of total at least $T$ for
fourth sizes between $kz$ and $z$. The integration in
Proposition~\ref{bell:score} applies with precisely this
failure condition. Its comparison with the total constraint
uses only the mandatory even extensions and the deletion
property proved in Lemma~\ref{univ:reduction}.

The file \texttt{product29/forced\_lower.cpp} uses the same
integer subdivision and directed integration as in
Proposition~\ref{bell:score}. It checks the two endpoints
directly in units $1/(600m)$. At $m=19200$ the sum over
$k=.80,.81,\ldots,.99$ with $l=k+.01$ is
$148527071259495$ in units $10^{-18}$. The rational
comparisons for $K_0$ and the exponential use the series
of Proposition~\ref{opt:lower}. Their verification is in
\texttt{product29/verify.py}.
\end{proof}

\section{Optimization of the first cutoff}\label{cut:main}

\sectionopening{In this section, we vary the first cutoff $\rho=.19998$
in the upper sieve of Section~\ref{bell:arb}. We characterize the
least optimal cutoff by the sign of the first odd term and bound it
from both sides in Sections~\ref{cut:gain} and~\ref{cut:endpoint}.}

\subsection{The first decision}\label{cut:first}

\sectionopening{In this subsection, we extend the recurrence of
Section~\ref{bell:arb} to the first prime. The two conditions
of Section~\ref{opt:admissible} give the same formula for the
variation of the upper coefficient.}

Allow omission also at the first odd term. For $0<h\le x\le H/2$
write $P_h(x)$ for the largest literal value at $t_1=x$.
The recursion of Proposition~\ref{bell:rec} gives
\[
 P_h(x)=
 \begin{cases}
 \displaystyle\left[\frac1x-\int_h^x E_h(x,v)\frac{dv}v\right]_+
     &\text{if \eqref{bell:dup} holds at }x,\\
 0 &\text{otherwise}.
 \end{cases}
\]
Thus $P_h(x)$ is independent of the first cutoff $d\ge x$, and
\[
 P_h(x)\downarrow P(x)\quad(h\downarrow0),\qquad
 0\le P(x)\le 1/x .
\]
Let $K(d)$ denote the limiting normalized upper coefficient for
$0<d\le H/2$.

\begin{lemma}\label{cut:variation}
For rational $d$, $K(d)$ is computable. For any $0<d<D\le H/2$,
\begin{equation}\label{cut:integral}
 K(d)-K(D)=2e^{-\gamma}\int_d^D P(x)\,\frac{dx}x
 \qquad\text{and hence}\qquad K(d)\ge K(D).
\end{equation}
\end{lemma}
\begin{proof}
The difference of the two finite recurrences at the empty tuple
is $2e^{-\gamma}\int_d^D P_h(x)\,dx/x$. Apply dominated
convergence with majorant $2e^{-\gamma}/x^2$.
For computability apply Theorem~\ref{bell:limit} with $d$ in
place of $\rho$ and omit the first terms in $(rd,d]$ after
contraction by $r$. The first two terms require no majorant
level in this comparison.
\end{proof}

A retained first term requires the even extension $(x,x)$,
whence $2x\le H$. At each $h$ the cutoff $H/2$ permits every
smaller cutoff by omission. Thus $K(H/2)$ is a lower bound
also for cutoffs depending on $h$, including the contractions
of Proposition~\ref{opt:contract} after the indicated change
of variables.

\begin{lemma}\label{cut:interval}
There is a number $\xi\le H/3$ such that $P(x)>0$ for
$0<x<\xi$ and $P(x)=0$ for $x>\xi$. For $0<x<\xi$,
\[
 P(x)\ge 1/x-1/\xi.
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{bell:classical} and Section~\ref{opt:relation},
\[
 P(x)=0\quad(x\ge H/3),\qquad
 P(x)\ge \frac1x f\left(\frac{T_{\rm init}(x)-x}{x}\right)>0
       \quad(0<x<1/5).
\]
Put $\xi=\sup\{y:P(y)>0\}$. For $h<x<y$ with $P(y)>0$,
use at $x$ the optimal continuation at $y$, deleting the
second sizes $v\in(x,y]$. Decreasing the first size preserves
$\mathcal D$. Each deleted even term is at least $1/v$ by
Proposition~\ref{bell:rec}. Hence
\[
 P_h(x)\ge P_h(y)+\int_x^y\frac{dv}{v^2}
         =P_h(y)+1/x-1/y .
\]
Let $h\downarrow0$, then take $y\to\xi$ with $P(y)>0$.
\end{proof}

\subsection{An extension beyond one fifth}\label{cut:gain}

\sectionopening{In this subsection, we enlarge the interval of
first sizes in Section~\ref{cut:first}. The construction uses
a constant level from the third prime onwards, chosen according
to the first two primes as in Section~\ref{opt:relation}.}

\begin{proposition}\label{cut:improve}
Under either interval condition,
\[
 P(x)>0\quad(0<x\le.2006),\qquad K(.19998)-K(.2006)>.0002549.
\]
The same strict decrease holds on adjoining the following
continuations to any rule of Section~\ref{opt:admissible}
or Section~\ref{bell:arb} with first cutoff $.19998$.
\end{proposition}
\begin{proof}
For $.19998\le x\le.2006$ put
\[
 T_x=(1+x)/2,\qquad w=(1-x)/4,\qquad
 J=[.101,.133],\qquad T_y=\min(1/2+y,1-3y).
\]
For $0<y\le x$ continue from the third prime at level
\[
 T(x,y)=
 \begin{cases}
  T_y & y\in J,\\
  T_x & y\le w,\ y\notin J,\\
  1/2 & y>w .
 \end{cases}
\]
For $y\le w$ use the digit one on $x$ at $T_x$, or the
digit two on $y$ at $T_y$ if $y\in J$. Indeed,
\[
 \begin{aligned}
 y\le w&\ \Longrightarrow\ x+2y\le T_x,\quad T_x-x>1/3,\\
 y\in J&\ \Longrightarrow\
 \max\{y+2x,2x,x+2y\}\le T_y,\quad T_y-y>1/3 .
 \end{aligned}
\]
The insertion argument of Section~\ref{opt:relation} now
gives \eqref{opt:assignment}. For $w<y\le x$ every retained
total is at most $1/2$. In this case $0<1/2-x-y<y$.
Every larger third size is omitted, so the next upper
cutoff may be decreased from $y$ to $1/2-x-y$.

First set $T=T_x$ throughout $0<y\le m=\min(x,w)$. Since
$T_x-x=2w$, the limiting first value is $f(2w/m)/m\ge0$.
At $m=w$ the leading term is retained at equality, as justified
in the proof of Lemma~\ref{br:lower} below.

On $J$ both even sieve arguments lie in $[1,3]$. Replacing
$T_x$ by $T_y$ increases the first value in units of
$2e^\gamma$ by
\[
 \int_J \frac{T_y-T_x}{y(T_x-x-y)(T_y-x-y)}\,dy
 \ge\frac{.032(.613-.6003)}{.0104}>.039 .
\]
Indeed, with $g(y)=y(.40001-y)(.42502-y)$, we have
\[
 \frac1{|J|}\int_J T_y\,dy=.613,\qquad
 y(T_x-x-y)(T_y-x-y)\le g(y)\le g(.133)<.0104,
\]
since $g$ increases on $J$. The subtraction for
$w<y\le x$ is at most
\[
 \frac{(x-w)_+}{w(1/2-2x)}
 \le 63.31(x-.2)_+ .
\]
Since $.039-63.31\cdot.0006>0$, positivity follows.
By \eqref{cut:integral} the decrease is at least
\[
 \frac4{.2006}
 \left(.00062\cdot.039-\frac{63.31}{2}(.0006)^2\right)
 >.0002549 .
\]
The calculation uses constant continuations on compact
intervals with the residuals bounded away from zero, so the
same limit holds for the majorant by the argument of
Theorem~\ref{bell:limit}.
\end{proof}

\subsection{The upper endpoint and the infimum}\label{cut:endpoint}

\sectionopening{In this subsection, we bound $\xi$ from above
by restricting the second prime. We combine this restriction
with the construction of Section~\ref{cut:gain} to enclose the
infimum for the interval conditions.}

\begin{lemma}\label{cut:cap}
Let $.2<x<H/3$ and $w=(1-x)/4$. If $w<y\le x$, no
retained extension of $x,y$ can have total greater than
$1/2$. Consequently
\[
 \frac{P(x)}{2e^\gamma}\le\max(0,L(x)-J(x)),
\]
where
\[
 L(x)=\frac{\log((H-2x)/x)}{H-x},\quad
 J(x)=\int_w^x\frac{H-1/2}{y(1/2-x-y)(H-x-y)}\,dy .
\]
In particular $\xi\le.204$.
\end{lemma}
\begin{proof}
Suppose $s>1/2$. In \eqref{opt:assignment} let
$\nu\uparrow y$ with $1/6<\nu<y$. After deleting all sizes
beyond $x,y$ we have
\[
 q=0,\qquad v=x+y,\qquad p\le x\quad(2y>2/7).
\]
Thus $2(\nu+x+y)\le1+x$, contrary to $x+4y>1$.

The limiting first value with only the total restriction
$s\le H$ is $2e^\gamma L(x)$ by Lemma~\ref{bell:classical}.
For $w<y\le x$ both even arguments are below three, and
\[
 \frac1{1/2-x-y}-\frac1{H-x-y}
 =\frac{H-1/2}{(1/2-x-y)(H-x-y)} .
\]
If $x$ is retained, Fatou's lemma gives the subtraction
$J(x)$ in the lower limit. If $x$ is omitted its value is zero.

The functions $L$ and $J$ are decreasing and increasing,
respectively. Write $m=(x+w)/2$. The integrand of $J$ is
log-convex in $y$, so at $x=.204$,
\[
 J(x)\ge\frac{(x-w)(H-1/2)}{m(1/2-x-m)(H-x-m)}
 >.149>.147>L(x)>.146 .
\]
For $L$ use the alternating series of $\log(1+(H-3x)/x)$
through degrees two and three. Now apply Lemma~\ref{cut:interval}.
\end{proof}

\begin{theorem}\label{cut:opt}
The infimum over arbitrary odd omissions and all first
cutoffs, with either assignment condition, is the computable
number
\[
 K_{\rm all}=K(.204)=K(H/2).
\]
The same infimum holds with the first two ranks mandatory
up to the selected first cutoff, and with levels at most $H$.
The least cutoff attaining $K_{\rm all}$ in
\eqref{cut:integral} is computable and satisfies
\[
 .2006\le\xi\le.204 .
\]
We have
\[
 6.411812259582726<K_{\rm all}<K_*-.0002549.
\]
For the fixed comparison $S=4.696625,\ U=.288676$ the
strict threshold $\exp(U-S/K_{\rm all})$ is greater than
$.641581078399$.
\end{theorem}

\begin{proof}
The first assertion and the bounds for $\xi$ follow from
\eqref{cut:integral}, Lemma~\ref{cut:interval},
Proposition~\ref{cut:improve} and Lemma~\ref{cut:cap}.
To compute $\xi$, for rational $d\in[.2,.204]$ use
\[
 K(d)-K_{\rm all}
 \ge \frac{e^{-\gamma}}{(.204)^3}(\xi-d)_+^2 .
\]
This follows from Lemma~\ref{cut:interval} by integration
over $(d,\xi)$ when $d<\xi$. For $\epsilon>0$ refine the
enclosures of $E=K(d)-K_{\rm all}$ until one of
\[
 E>0\ \Longrightarrow\ d<\xi,\qquad
 E<e^{-\gamma}\epsilon^2/(.204)^3\ \Longrightarrow\ \xi<d+\epsilon
\]
applies. These strict alternatives cover $E\ge0$, so a
rational mesh of step $\epsilon$ determines $\xi$ within
$2\epsilon$.

For rational $d<\xi$ every first term below $d$ is retained
in the optimal literal rule at finite cutoff, since
$P_h(x)\ge P(x)>0$. Thus mandatory retention gives the same
limit. Proposition~\ref{bell:cube} applies without disturbing
the first rank since $3d<H$. In Theorem~\ref{bell:limit}
use the upper approximation with first cutoff $rd$, so
there is no extra interval to fill. Let $r\uparrow1$ and
$d\uparrow\xi$. This proves the assertion on mandatory ranks
and the level cap, including the limiting majorant values.

For the arithmetic application choose $\omega>0$ so small that
\[
 3t_1\le .612<\Theta,\qquad 2t_1+\omega<.41
 \qquad (t_1\le .204).
\]
Lemmas~\ref{dl:criterion} and~\ref{dl:grouping} use only the
assignment and the total. Lemma~\ref{dl:equivalence} requires
$t_1\le2/7$. The bound $N-m>N^{c\rho}$ for the complementary
prime persists with $.204$ in place of $\rho$ on the trimmed
interval. Thus $S,U$ are unchanged.

For a lower bound compare with the restriction on the total
alone at cutoff $.204$. On $x\le .19998$ use
Proposition~\ref{bell:score}, since these first terms are
retained. On $.2<x<.204$ the difference of the first values
in units of $2e^\gamma$ is at least $\min\{L(x),J(x)\}$.
As $1/2-x-y\le.1$ and $H-x-y\le.225$,
\[
 J(x)\ge \frac{50}{9}\frac{x-w}{x}
       =\frac{125}{18}\frac{x-.2}{x}.
\]
The last expression is below $.146$, whereas $L(x)>.146$.
This gives
\[
 K_{\rm all}\ge \frac4{.204}\bar F(H/.204)
 +.000240405683726095
 +\frac{125}{9}\left(\frac{.004}{.204}\right)^2 .
\]
The strict upper comparison follows by appending the rule of
Proposition~\ref{cut:improve} to rules approaching $K_*$.
The rational checks of this section, including the strict
threshold, are in \texttt{bell\_verify.py}.
\end{proof}

\section{A refinement of the first cutoff}\label{br:main}

\sectionopening{In this section, we sharpen Theorem~\ref{cut:opt} for
both conditions of Section~\ref{opt:admissible}, keeping the signed
and angular coefficients fixed. The construction in
Section~\ref{br:third} applies to any weaker condition permitting
the same continuations.}

\begin{theorem}\label{br:thm}
For either assignment condition in Theorem~\ref{cut:opt},
\[
 .20108\le \xi\le .20396193,\qquad
 6.412229122496891<K_{\rm all}<K_*-.000841429168934 .
\]
For $S=4.696625$ and $U=.288676$ the infimum in the strict
scalar comparison satisfies
\[
 \exp(U-S/K_{\rm all})>.641611631212366 .
\]
\end{theorem}

\subsection{An additional choice at the third position}\label{br:third}

\sectionopening{In this subsection, we extend the interval in
Proposition~\ref{cut:improve} by applying the ternary construction
of Section~\ref{opt:relation} to the first three sizes.}

Let $\rho=.19998$, $\rho\le x\le .20108$, and put
\[
 w=(1-x)/4,\quad m=\min(x,w),\quad T_x=(1+x)/2,\quad
 V(y)=\min(1/2+y,1-3y),\quad J=[.101,.133].
\]
For $0<y\le m$ choose
\[
 T_0=\begin{cases}V(y)&y\in J,\\ T_x&y\notin J.\end{cases}
\]
The choices $p=x$ and $p=2y$ are justified respectively by
\[
 x+2y\le T_x,\qquad
 y+2x\le V(y),\quad V(y)\ge .601>T_x\quad(y\in J).
\]
For $w<y\le x$ use the constant level $1/2$ from the third position,
so every retained total is at most $1/2$.

At $0<z\le y\le m$, consider the choices
\[
 (i,j,l)\in\{0,1\}\times\{0,1,2\}^2,\quad
 p=ix+jy+lz,\qquad 1/7\le p\le 2/7 .
\]
Let $\mathcal P$ consist of those $p$ for which the full and
complementary square inequalities of Section~\ref{opt:relation}
hold at $B(p)=\min((1+p)/2,1-3p/2)$ and $x+y+3z<B(p)$. Set
\[
 T_1=\max\big(\{T_0\}\cup\{B(p):p\in\mathcal P\}\big).
\]
Test $x+y+3z<T_1$ and continue at $T_1$. The square inequalities
and this test give the ternary assignment. The first two levels
remain $\Theta$, since $3x<\Theta$.

\begin{lemma}\label{br:lower}
The limiting odd value of this rule at $x$, divided by
$2e^\gamma$, is bounded below by
\[
 G_2(x)+G_3(x)-\frac{5(x-.2)_+}{4w(1/2-2x)},
\]
where
\begin{align*}
 G_2(x)&=\int_J
   \frac{V(y)-T_x}{y(T_x-x-y)(V(y)-x-y)}\,dy ,\\
 G_3(x)&=\int_{0<z\le y\le m}
   \left\{\bar f\left(\frac{T_1-x-y-z}{z}\right)-
          \bar f\left(\frac{T_0-x-y-z}{z}\right)\right\}
   \frac{dy\,dz}{yz^2}.
\end{align*}
\end{lemma}
\begin{proof}
With $y\le m$ and constant level $T_x$, the limiting odd value
is $f(2w/m)/m\ge0$. At $m=w$ the leading term is retained.
The delay equations give
\[
 \frac{f(2m/h)}h-\int_h^m B_h^+(2m-v,v)\frac{dv}{v}=0.
\]
In the literal recurrence the corresponding expression is
\[
 \frac1h-\int_h^m A_h^+(2m-v,v)\frac{dv}{v}=o(1).
\]
Indeed $(1-f(2m/h))/h=o(1)$, and Lemma~\ref{lem:actual-constant}
gives convergence of the difference of the integrals with majorant
$(F-f)((2m-v)/v)/v^2=O_m(1)$ near zero.

On $J$,
\[
 1\le(T_x-x-y)/y\le(V(y)-x-y)/y\le3 .
\]

Thus $\bar F(t)=1/t$ gives $G_2$ after division by $2e^\gamma$.
Restoring $w<y\le x$ subtracts
\[
 \int_w^x\frac{dy}{y(1/2-x-y)}
 \ \le\ \frac{5(x-.2)}{4w(1/2-2x)}
 \qquad (x>.2).
\]
Here $1/2-x-y<y$ and we can reduce the next upper size to
$1/2-x-y$, since every larger third size is omitted.
The third position has positive sign. Since $T_1\ge T_0$, the
zero extension of $\bar f$ gives the nonnegative difference in $G_3$.
For $i=0,1$ each retained term satisfies
\[
 T_i-x-y-z>\tfrac23(T_i-x-y)\ge\tfrac23(T_x-x-y)>\tfrac23\cdot .19 .
\]
The Dickman estimate of Lemma~\ref{opt:sum} therefore gives an
integrable majorant near $z=0$, even with the factor
$\int_z^m dy/y=\log(m/z)$. Both recurrences give the same limit.
\end{proof}

\subsection{Rational lower sums}\label{br:boxes}

\sectionopening{In this subsection, we bound $G_2+G_3$ in
Section~\ref{br:third} from below by rational sums evaluated in
\texttt{extend.cpp} and \texttt{extend\_verify.py}.}

Subdivide $[\rho,.20108]$ into $55$ equal intervals $[a,b]$
of length $.00002$. For $y,z$ take mesh $\Delta=.00005$ and
write $Y=y+\Delta$, $Z=z+\Delta$ for the upper endpoints.
Use $y\ge .05$, $Y\le\min(a,(1-b)/4)$, $z\ge .04$, $Z\le y$.
These intervals in $y$ separate $J$ exactly. For $G_2$ the
contribution on each such $[y,Y]\subset J$ is at least
\[
 \frac{\Delta(\min(V(y),V(Y))-T_b)}
 {Y((1-a)/2-y)(\min(1/2,1-4y)-a)} .
\]
For $G_3$ put $p_-=ia+jy+lz$, $p_+=ib+jY+lZ$. Require
$1/7\le p_-\le p_+\le2/7$. Test the full and complementary
squares and the strict cube at $(b,Y,Z)$ with the level
\[
 C=\min((1+p_-)/2,1-3p_+/2).
\]
Thus the same choice passes throughout the rectangle.
For the largest passing $C$, put
\[
 r=\min(4,(C-b-Y-Z)/Z),\qquad
 s=\max(2,(A-z)/z),\quad
 A=\begin{cases}
 \min(1/2,1-4y)-a&[y,Y]\subset J,\\
 (1-a)/2-y&\text{otherwise}.
 \end{cases}
\]
Round $r$ down and $s$ up at step $10^{-5}$. For $s<r$
use the contribution
\[
 \frac{\Delta^2}{YZ^2}\{\bar f(r)-\bar f(s)\}.
\]
Use zero otherwise, including rectangles with no passing $C$.
All discarded contributions are nonnegative.

For $2\le t\le4$ use $u=(t-2)/t\le1/2$ and
\[
 0\le\bar f(t)-\frac2t\sum_{\substack{1\le j\le21\\ j\ {\rm odd}}}
  \frac{u^j}{j}
 \le\frac{2^{-23}}{23(1-1/4)}<10^{-8}.
\]
At scale $10^{14}$ round each successive power, division
and final multiplication by $2/t$ outwards. Add $10^{-8}$
to the upper endpoint. Round the nonnegative contributions
to $G_2,G_3$ down at that same scale. Denote their sum for
each interval $[a,b]$ by $g_{a,b}$, and put
\[
 C_b=\frac{5}{(1-b)(1/2-2b)} .
\]
\begin{lemma}\label{br:sums}
The lower sums satisfy
\begin{align*}
 \min_{a,b}\big\{g_{a,b}-C_b(b-.2)_+\big\}&>.00095,\\
 \sum_{a,b}\frac4b\left\{(b-a)g_{a,b}
 -\frac{C_b}2\big((b-.2)_+^2-(a-.2)_+^2\big)\right\}
 &>.000841429168934 .
\end{align*}
\end{lemma}
\begin{proof}
Summing the preceding rational bounds over the $55$ intervals
gives the two inequalities, as verified in \texttt{extend\_verify.py}.
\end{proof}

For $a\le x\le b$, Lemmas~\ref{br:lower} and~\ref{br:sums} give
\[
 G_2(x)+G_3(x)-\frac{5(x-.2)_+}{4w(1/2-2x)}
 \ge g_{a,b}-C_b(x-.2)_+>.00095.
\]
Hence $\xi\ge .20108$. Keeping the decisions below $\rho$ unchanged
and integrating with $4\,dx/x\ge4\,dx/b$ on each interval gives
$K_*-K_{\rm all}>.000841429168934$ by Lemma~\ref{br:sums}.

\subsection{The converse estimate}\label{br:cap}

\sectionopening{In this subsection, we complement the construction
of Section~\ref{br:third} by integrating a midpoint lower bound for
$J(x)$ in Lemma~\ref{cut:cap}.}

\begin{proof}[Completion of the proof of Theorem~\ref{br:thm}]
Write $L(x)$ and $J(x)$ as in Lemma~\ref{cut:cap}.
For $.2<x\le .204$, put $m_0=(x+w)/2$ and
\[
 J_0(x)=\frac{x-w}{8m_0(1/2-x-m_0)(H-x-m_0)} .
\]
The integrand of $J(x)$ is log-convex in the second size, so
$J(x)\ge J_0(x)$. The function $J_0(x)$ increases, since
$(x-w)/m_0$ increases and both remaining denominator factors
decrease. Set $a=.20396191$, $b=.20396193$. Using ten and
eleven terms in the alternating series for
$\log(1+(H-3x)/x)$ gives
\[
 J_0(a)<L(a),\qquad J_0(b)>L(b).
\]
Therefore $\xi\le b$. Up to $a$ the additional odd loss
in Lemma~\ref{cut:cap} is at least $J_0(x)$. The argument
of Theorem~\ref{cut:opt} now gives
\[
 K_{\rm all}\ge \frac4b\bar F(H/b)
 +.000240405683726095 + 4\int_{.2}^a J_0(x)\,\frac{dx}{x}.
\]
For $t=x-.2$ the integrand $J_0(x)/x$ equals
\[
 \frac{5t}{32(.2)^2(.1)(.225)}
 \prod_{z\in\{-5,-15/8,55/4,55/9\}}\frac1{1-zt}.
\]
Since $|zt|<1$, we have
\[
 \frac1{1-zt}-\sum_{j=0}^9(zt)^j=\frac{(zt)^{10}}{1-zt}\ge0 .
\]
Integration of the product of these positive partial sums gives
\[
 K_{\rm all}>6.412229122496891,\qquad
 \exp(U-S/K_{\rm all})>.641611631212366
\]
by the rational calculations in \texttt{rational.py} and \texttt{cap.py}.
\end{proof}

\section{Variable cutoff with the choice of input factors}
\label{br:in}

\sectionopening{In this section, we extend Section~\ref{br:main}
to $\mathcal D_{\rm in}$ of Section~\ref{univ:test}. Since $\nu$
may depend on the partition, we construct partitions for which
every eligible sum of parts fails both assignment tests.}

Let $K_{\rm in}$ be the infimum at the fixed cutoff $\rho=.19998$
in Proposition~\ref{univ:score}, and let $K_{\rm in}^{\rm var}$
be the infimum with arbitrary first cutoff and arbitrary odd
omissions. Write $\xi_{\rm in}$ for the endpoint in
Lemma~\ref{cut:interval} with this assignment condition.

\begin{lemma}\label{br:inputforce}
Let $.2<x<H/3$, $w=(1-x)/4$ and $w<y\le x$. Every retained
extension of $x,y$ under either test in Section~\ref{univ:test}
has total $s$ bounded by
\[
 s\le
 \begin{cases}
  2(1-y)/3 & w<y\le .2,\\
  1/2 & .2<y\le x .
 \end{cases}
\]
\end{lemma}
\begin{proof}
Assume $s>1/2$. We have $y>w>1/6$. For an input sum $\nu$
in either of the intervals
\[
 I_1=\big((1-x)/2-y,\ y\big),\qquad
 I_2=\big((1-y)/2,\ x+y\big),
\]
the auxiliary subset for $q$ cannot include both $x,y$.
Hence $v\ge y>1/6$, ruling out \eqref{univ:80} by $3v+j\le1/2$.
In \eqref{univ:79} delete the sizes after $x,y$, preserving
$q\le\nu$ and $2(\nu+v)\le1+p$. Since $2y>2/7$, we obtain
\[
 \begin{aligned}
 \nu\in I_1&\implies q=0,\quad p\le x,\quad
       \nu\le (1-x)/2-y,\\
 \nu\in I_2&\implies v\ge y,\quad p\le v,\quad
       \nu\le (1-v)/2\le(1-y)/2 .
 \end{aligned}
\]
Both conclusions contradict the definitions of $I_1,I_2$.

If $y>.2$, take five equal parts. The only positive subset sums
below $1/2$ are $.2\in I_1$ and $.4\in I_2$. Neither completion
is available, a contradiction.

Suppose now $y\le.2$ and $s>2(1-y)/3$. Take $u<y$ sufficiently
close to $y$ and the three parts
\[
 ((1-u)/2,(1-u)/2,u).
\]
We can ensure $u\in I_1$ since $x+4y>1$, and
$(1-u)/2\in I_2$ since $2x+3y>(1+5x)/4>1$.
These are the only positive subset sums below $1/2$.
Each part is less than $1/2<s$, and $1-u<3s/2$ for $u$
sufficiently close to $y$. Again neither completion is available.
\end{proof}

\begin{theorem}\label{br:inputthm}
For either assignment condition of Section~\ref{univ:test},
\[
 .20108\le\xi_{\rm in}\le .20415338,\qquad
 6.411602311820234<K_{\rm in}^{\rm var}<K_{\rm in}-.000841429168934.
\]
The infimum is computable by the finite comparisons in
Theorems~\ref{bell:limit} and~\ref{cut:opt}, with
$\alpha=1/4096$ and $.20415338$ in place of $.204$.
For $S=4.696625$ and $U=.288676$ one has
\[
 \exp(U-S/K_{\rm in}^{\rm var})>.641565689905915 .
\]
\end{theorem}
\begin{proof}
Lemma~\ref{univ:forced} permits the choices of Section~\ref{br:third}.
Hence Lemma~\ref{br:sums} gives
\[
 \xi_{\rm in}\ge .20108,\qquad
 K_{\rm in}-K_{\rm in}^{\rm var}>.000841429168934.
\]

For the reverse comparison put $r=1/5$, $c=(3+x)/6$,
$m_1=(w+r)/2$ and $m_2=(r+x)/2$. On $w<y\le r$ use
$2(1-y)/3\le c$. The same comparison of even terms as in
Lemma~\ref{cut:cap}, now with Lemma~\ref{br:inputforce},
shows that the additional odd loss divided by $2e^\gamma$
is at least $\min(L(x),J_1(x)+J_2(x))$, where
\[
 J_1(x)=\frac{(r-w)(H-c)}{m_1(c-x-m_1)(H-x-m_1)},\qquad
 J_2(x)=\frac{x-r}{8m_2(1/2-x-m_2)(H-x-m_2)}.
\]
Indeed the two terms use the midpoint lower bounds on
$(w,r)$ and $(r,x)$ respectively. In both cases the arguments
of $\bar F$ are positive and less than three.

Both functions increase on $r<x<H/3$. For $J_1$ this follows
from the increase of $(x-r)(11/120-(x-r)/6)$ and the decrease
of the three denominator factors. For $J_2$ use the increase
of $(x-r)/m_2$. For $a=.20415337$ and $b=.20415338$ the same
alternating series as in Section~\ref{br:cap} gives
\[
 J_1(a)+J_2(a)<L(a),\qquad J_1(b)+J_2(b)>L(b).
\]
This proves $\xi_{\rm in}\le b$. With
Proposition~\ref{univ:score} we obtain
\[
 K_{\rm in}^{\rm var}\ge \frac4b\bar F(H/b)
 +.000148527071259495 +4\int_r^a \frac{J_1(x)+J_2(x)}{x}\,dx .
\]
Put $t=x-r$. In the two integrands write the denominators
relative to their constant terms. The expressions are
\begin{align*}
 \frac{J_1(x)}x
 &=\frac{t(11/120-t/6)}{4r^2(2/15)(9/40)}
 \prod_{z\in\{-5,5/8,85/16,35/9\}}\frac1{1-zt},\\
 \frac{J_2(x)}x
 &=\frac{t}{8r^2(1/10)(9/40)}
 \prod_{z\in\{-5,-5/2,15,20/3\}}\frac1{1-zt}.
\end{align*}
Replacing each $(1-zt)^{-1}$ by $\sum_{j=0}^9(zt)^j$ as in
Section~\ref{br:cap} and integrating gives
\[
 K_{\rm in}^{\rm var}>6.411602311820234,\qquad
 \exp(U-S/K_{\rm in}^{\rm var})>.641565689905915
\]
by the rational calculation in \texttt{input\_cap.py}.

Finally Lemma~\ref{univ:reduction} and
Proposition~\ref{univ:stability} give all the hypotheses on
the assignment condition in the proofs of
Theorems~\ref{bell:limit} and~\ref{cut:opt}. In the formal
comparison one can use the same test for first sizes up to
$H/2$. The arithmetic realization needs only $t_1\le b$,
where $3b<\Theta$ and $2b<.41$. Thus
Proposition~\ref{univ:realization} applies with the same
order of choices and sufficiently small support errors.
\end{proof}

\subsection{The sharp value for the partition conditions}\label{part:conclusion}
\sectionopening{In this subsection, we determine the infimum for
the partition conditions of Section~\ref{univ:test}. The error
estimate also improves \eqref{bell:error} for the interval conditions.}

For $0<h<d\le H/2$ let $V_h(d)$ denote the least literal
value in the units of Proposition~\ref{bell:rec} after multiplying
by $2e^{-\gamma}$. Here the option of omission is allowed also
at the first term. Use either version of $\mathcal D_{\rm in}$
from Section~\ref{univ:test}. Define
\[
 \mathcal K(d)=\lim_{h\downarrow0} V_h(d).
\]

\begin{theorem}\label{part:sharp}
For either partition condition the sharp infimum with arbitrary
odd omissions and variable first cutoff is
\[
  \mathcal K=\mathcal K(.20415338)=\mathcal K(H/2).
\]
It is the same for the two recurrences, allowing rational
polyhedral decisions down to a fixed positive size, constant
continuation thereafter and common contractions approaching one.
The least first cutoff attaining the infimum of the limiting
values is computable and lies in $[.2006,.20415338]$.
With $\alpha=1/4096$, for any integer $m\ge4$ and $0<mh<\alpha$,
\begin{equation}\label{part:fast}
 V_h(d)\le \mathcal K(d)\le
 \frac{V_h(d)}{1-mh/\alpha}+\frac{4d}{h^2 m!}.
\end{equation}
This enclosure holds also for the interval conditions with the
corresponding $\alpha$ of Theorem~\ref{bell:limit}. For fixed
$d,\alpha$ the width can be taken to be
$O(h\log(1/h)/\log\log(1/h))$.
\end{theorem}
\begin{proof}
Lemma~\ref{univ:reduction} supplies the deletion and
closedness hypotheses of Proposition~\ref{bell:rec} and its
finite approximation. Proposition~\ref{univ:stability}
supplies the continuation required by Theorem~\ref{bell:limit}.
For first sizes outside the contracted interval we may simply
omit the first term. Thus the limit exists and is finite.
For instance, at any fixed first cutoff below $1/6$
constant level $1/2$ suffices, and one may omit all larger
first sizes. By \eqref{cut:integral}, Lemma~\ref{cut:interval}
and Theorem~\ref{br:inputthm},
\[
 \mathcal K(d)=\mathcal K(H/2)
 \qquad(.20415338\le d\le H/2).
\]
Proposition~\ref{cut:improve} and Lemma~\ref{univ:forced} yield
the lower bound $.2006$. The computability argument of
Theorem~\ref{cut:opt} applies with $.20415338$ in place of $.204$.
For the mandatory first two terms choose rational cutoffs
$d_j<\xi_{\rm in}$ with $d_j\uparrow\xi_{\rm in}$.
As in Theorem~\ref{cut:opt}, \eqref{cut:integral} gives
\[
 \lim_{j\to\infty}\mathcal K(d_j)
 =\mathcal K(\xi_{\rm in})=\mathcal K(.20415338).
\]
Here $.20415338$ is only an upper bound for $\xi_{\rm in}$. The inequalities
$3\cdot.20415338<\Theta$ and $2\cdot.20415338<.41$ suffice.
Proposition~\ref{bell:cube} gives the level cap $H$,
and Proposition~\ref{univ:realization} gives the arithmetic
realization for every fixed choice sufficiently close to this
infimum.

For the error set $r=1-mh/\alpha$ and $\delta=mh$.
The change from $1/(rh)$ at each retained term of the scaled
rule, including the empty term, is at most
\[
 \frac4{rh}\bar D(\delta/(rh))
 =\frac4{\delta}\varrho(\delta/(rh)-1)
 \le\frac4{mh(m-1)!}
\]
in normalized units. Indeed $\delta/(rh)\ge m$ and the
Dickman bound applies. The total logarithmic volume is at most
$d/h$ by Theorem~\ref{bell:limit}. Thus
\[
 0\le\mathcal K(d)-V_h(d)
 \le V_h(d)(r^{-1}-1)+\frac{4d}{h^2m!},
\]
which is \eqref{part:fast}. Take $L=\log(1/h)$ and
$m=\lceil4L/\log L\rceil$. For large $L$,
\[
 \log(m!)\ge m\log m-m+1\ge3L,\qquad
 \frac{4d}{h^2m!}=O(h),\qquad V_h(d)(r^{-1}-1)=O(mh).
\]
\end{proof}

\paperpart{Refinements of the first cutoff}
\section{A choice at the fourth position for increasing the first cutoff}
\label{fourcut:main}

\sectionopening{In this section, we refine the construction of
Section~\ref{br:third} for both interval conditions of
Section~\ref{opt:admissible} and both partition conditions of
Section~\ref{univ:test}. As in Section~\ref{cut:first}, any odd
position may be omitted.}

Write $K_{\rm fix}$ for the
infimum with first cutoff $\rho=.19998$, and $K_{\rm var}$ for the
infimum with variable first cutoff in the same class. In either case
$\xi$ denotes the endpoint of Lemma~\ref{cut:interval} for that class.

\begin{proposition}\label{fourcut:result}
With the coefficients of the signed comparison fixed, we have
\[
\begin{array}{c|cc}
 &\xi\ \text{at least}&K_{\rm fix}-K_{\rm var}\ \text{greater than}\\\hline
 \text{either interval condition}&.20216&.003034450074080\\
 \text{either partition condition}&.20227&.003220340660072
\end{array}
\]
\end{proposition}

\subsection{The two largest auxiliary sizes}\label{fourcut:large}

\sectionopening{In this subsection, we attain the upper bound in
Lemma~\ref{br:inputforce} on the range $w<y\le1/5$ for the
partition conditions of Section~\ref{univ:test}.}

For $1/5<x\le .20416$ put $w=(1-x)/4$, $c=1/5$.
Throughout this section a constant continuation at level $B$ after
the pair $x,y$ retains every even term and tests $S_j+2t_j<B$ at
every odd depth $j\ge3$.

\begin{lemma}\label{fourcut:partition}
On $w<y\le c$ the constant continuation at $B=2(1-y)/3$
satisfies the partition condition with \eqref{univ:79} alone.
\end{lemma}
\begin{proof}
Consider a retained total $s>1/2$, necessarily $s\le B$. Every size
after $x,y$ is at most $(B-x-y)/3<.045$. Put
$A=(1-x-2y)/2$, so $.197<A<y$. For any input part $\nu$ in
the following ranges start with
\[
 q_0=\begin{cases}
 0&0<\nu\le A,\\
 y&y\le\nu\le1/3 .
 \end{cases}
\]
Insert the subsequent sizes successively whenever the sum remains
at most $\nu$. In the complement take $p=x$. If an insertion fails,
$\nu-q<.045$. Thus $q\le\nu$ and
\[
 \nu+s-q\le
 \begin{cases}
 B+.045<.6&\text{if an insertion fails},\\
 \max(A+x+y,1/3+x)=(1+x)/2&\text{otherwise}.
 \end{cases}
\]
Since $x<1/4$, $(1+x)/2<1-3x/2$, proving \eqref{univ:79}.

It remains to treat input partitions whose positive parts at most
$1/3$ are all in $(A,y)$. If at least two occur, take their sum
$\nu$. Put all sizes except $y$ in the selected group and give
$y$ digit one. Then
\[
 q=s-y\le B-y<.336<2A<\nu<2y,\qquad
 \nu+y<3y\le(1+y)/2 .
\]
Again \eqref{univ:79} holds. Otherwise one or two input parts
exceed $1/3$, with sum greater than $1-y=3B/2$.
The corresponding completion applies.
\end{proof}

\subsection{A branch at a fixed first size}\label{fourcut:choices}

\sectionopening{In this subsection, we combine the continuation of
Section~\ref{fourcut:large} with choices at the third and fourth
positions for $y\le w$.}

Take $x=d$, $.2005\le d\le.20227$, and $w=(1-d)/4$. Put
\[
 A=(1+d)/2,\quad
 B(p)=\min((1+p)/2,1-3p/2),\quad J=[.101,.133].
\]
For $y>w$ use the constant continuation at $B_i(y)$, where
$i=0$ for either interval condition and $i=1$ for either
partition condition, with
\[
  B_0(y)=1/2,\qquad
  B_1(y)=
  \begin{cases}
    2(1-y)/3 & y\le c,\\
    1/2 & y>c .
  \end{cases}
\]
This is permissible by Lemma~\ref{fourcut:partition} or the
test on totals at most $1/2$.

On $0<y\le w$ start at level $T_2=\max(A,B(2y))$ on $J$
and $T_2=A$ elsewhere. Write $z=t_3$ and $r=t_4$.
At each of positions three and four use the maximum of the
preceding level and the proposed levels in the following
table. A proposal has value $B(p)$ and is allowed if this value
is at least the corresponding entry in the last column.
\[
\begin{array}{c|l|l}
 j&p&\text{required lower bound}\\\hline
 3& y+2z,\ 2y+z&2d+y+z\\
 3& d+z&d+2y+z\\\hline
 4& d+r&\max(d+r+2y,d+y+r+2z)\\
 4& y+2r,\ 2y+r&\max(y+r+2d,d+y+r+2z)\\
 4& z+2r,\ 2z+r,\ 2z+2r&\max(z+r+2d,d+z+r+2y)
\end{array}
\]
Use $T_3$ before the third test and continue constantly at $T_4$
after reaching four.

\begin{lemma}\label{fourcut:valid}
Every retained term of this construction satisfies the
corresponding assignment condition.
\end{lemma}
\begin{proof}
Only $y\le w$ requires proof. We verify the interval test for
every $\nu\in[0,1/3]$, which suffices for all four classes by
Lemma~\ref{univ:forced}. The first two sums are at most $1/2$.
At later positions let $T$ be the most recently chosen level,
with $p=d$ if it equals $A$. If $T>A$, then
\[
 d<p<(1-d)/3<2/7,\qquad T-p>(1+5d)/6>1/3.
\]
For $T=A$ one has $T-d=(1-d)/2>1/3$ as well.
Place the sizes used in $p$ in the complement with the indicated
digits, and let $b$ be their sum counted once each. The other sizes
are distributed in order between groups with bounds
$\nu$ and $T-\nu-b$, with digit zero in the complement.
For the next size $u$, write $R$ for the sum already distributed
between these two groups. We need only
\[
 T-b-R\ge2u.
\]
For the initial choices this follows from $d+2y\le A$ and
$2d+y\le B(2y)$ on $J$. For the later choices these are precisely
the inequalities in the last column. After the choice they follow
from the odd tests and the ordering at the next even position.
Thus at least one group has room for $u$, and finally
$q\le\nu$, $\nu+s-q\le T=B(p)$.
\end{proof}

\subsection{Comparison with a constant continuation}\label{fourcut:formula}

\sectionopening{In this subsection, we compare the rule in
Section~\ref{fourcut:choices} with the constant level $A$ for
$y\le w$ and evaluate the subtraction for $y>w$.}

Put $S_2=d+y$, $S_3=S_2+z$, $S_4=S_3+r$ and define
\[
\begin{aligned}
 G_2(d)&=\int_J\frac{T_2-A}{y(A-S_2)(T_2-S_2)}\,dy,\\
 G_3(d)&=\int_{0<z\le y\le w}
 \left(\bar f((T_3-S_3)/z)-\bar f((T_2-S_3)/z)\right)
 \frac{dy\,dz}{yz^2},\\
 G_4(d)&=\int_{\substack{0<r\le z\le y\le w\\ S_3+2z<T_3}}
 \left(\bar F((T_3-S_4)/r)-\bar F((T_4-S_4)/r)\right)
 \frac{dy\,dz\,dr}{yzr^2}.
\end{aligned}
\]
The functions $\bar F,\bar f$ use the normalization in
Section~\ref{sub:actual-data}.

\begin{lemma}\label{fourcut:copy}
For every $\rho\le x\le d$, the limiting optimal first value
of Section~\ref{cut:first} satisfies
\[
 \frac{P(x)}{2e^\gamma}\ \ge\
 G_2(d)+G_3(d)+G_4(d)
   -\int_w^x\frac{dy}{y(B_i(y)-d-y)} .
\]
\end{lemma}
\begin{proof}
For the branch at $d$ truncate the second sizes to $y\le w$
and first use constant level $A$. Since $A-d=2w$, the leading
literal value tends to zero. To check this endpoint directly
use the identity
\[
 \frac{f(2w/h)}h-\int_h^w\frac{F((2w-y)/y)}{y^2}\,dy=0
\]
from the delay equations. As in Lemma~\ref{br:lower},
Lemma~\ref{lem:actual-constant} and the Dickman estimate give
\[
 \frac1h-\int_h^w A_h^+(2w-y,y)\frac{dy}y=o(1).
\]

Replacing $A$ by $T_2$ gives $G_2$ after normalization since
both arguments of $\bar F$ lie between one and three on $J$.
Replacing the continuation at three and then at four gives
$G_3$ and $G_4$ respectively, by the constant continuation
formula and alternating signs. The convention $\bar f=0$
through argument two includes the third failures.
The retained residuals at three and four are bounded below
by $(A-d-w)/3>0$. Thus the integrated leading differences
tend to zero and the terminal integrals converge by the
Dickman bound as in Theorem~\ref{thm:actual}.
For $y>w$ the residual $B_i(y)-d-y$ is positive and less
than $y$. By Lemma~\ref{bell:classical}, or by omitting
all third sizes above the residual and using constant
continuation, the contribution is the displayed subtraction
with $x=d$.

For $\rho\le x\le d$ keep the decisions at $d$ and discard
$y>x$. Decreasing the first size preserves admissibility and leaves
each remaining literal continuation unchanged. Since $w<\rho\le x$,
the first value in units of $2e^\gamma$ increases by
\[
 \int_x^d\frac{dy}{y(B_i(y)-d-y)} .
\]
Taking the optimum at $x$ proves the lemma.
\end{proof}

\subsection{Directed integration}\label{fourcut:numeric}

\sectionopening{In this subsection, we bound the three nonnegative
integrals of Section~\ref{fourcut:formula} from below to prove
Proposition~\ref{fourcut:result}.}

The program \texttt{fourth\_feasible.cpp} uses integer coordinates
in units of $1/M$, $M=1200000$. We give the unscaled bounds.
Use intervals $[y,Y]$, $[z,Z]$, $[r,R]$ of a common length
$\Delta$, keeping $Y\le w$, $Z\le y$ and $R\le z$.
Start $y$ at zero and separate $J$ exactly.
For $G_3$ start $z$ at $.04$ and for $G_4$ at $.02$.
In either case use only $d+Y+3Z<5/8$.

Write $T_j^-,T_j^+$ for lower and upper bounds on each level.
For a proposal $p$ with bounds $p_-,p_+$ use
\[
 C_-=\min((1+p_-)/2,1-3p_+/2),\qquad
 C_+=\min(5/8,(1+p_+)/2,1-3p_-/2).
\]
Include $C_-$ in the lower maximum only if it passes the
last column at the upper corner. Include $C_+$ in the upper
maximum whenever it passes at the lower corner.
Apply the same bounds to $B(2y)$ on $J$.

For $G_2$ use
\[
 \frac{\Delta(T_2^--A)}
 {Y(A-d-y)(T_2^+-d-y)} .
\]
For $G_3$ require $T_3^->d+Y+3Z$ and $T_3^->T_2^+$.
Use
\[
 \frac{\Delta^2}{YZ^2}
 \left[\bar f\left(\min\left(4,\frac{T_3^--d-Y-Z}Z\right)\right)-
       \bar f\left(\max\left(2,\frac{T_2^+-d-y-z}z\right)\right)
 \right]_+ .
\]
Round the first argument down and the second up at step
$1/50000$. For $2\le t\le4$ compute
\[
 \bar f(t)=\frac2t\sum_{\substack{1\le j\le29\\ j\ {\rm odd}}}
 \frac{((t-2)/t)^j}{j}+e_t,\qquad
 0\le e_t\le\frac{2^{-31}}{31(1-1/4)}<10^{-10}.
\]
Round the successive powers, divisions and final product
outwards at step $10^{-16}$ and allow $10^{-10}$ in the upper
bound for the tail.

For $G_4$ require $T_3^->d+Y+3Z$. Start $r$ at the integer
part of $M(T_3^+-d-y-z)/6$, increased to at least $M/100$
and then to the next even integer if odd, in units $1/M$.
Set $s=d+y+z+r$. Integrate over levels
$T_3^+\le L\le T_4^-$ and take zero if this interval is empty.
For the lower endpoint of the fourth maximum it suffices to
use the new proposals alone. Write
\[
 D(t)=-t^2\bar F'(t),\qquad
 D(t)=1+\int_3^t\bar f(v-1)\,dv-t\bar f(t-1)
       \quad(3\le t\le5).
\]
One has $D=1$ on $[1,3]$ and $D'(t)=-t\bar f'(t-1)\le0$
for $3<t<5$. Before integration in $y,z,r$ the derivative
with respect to $L$, with the positive sign, is
\[
 \frac{D((L-S_4)/t_4)}{t_2t_3t_4(L-S_4)^2}
 \ \ge\ \frac{D((L-s)/r)}{YZR(L-s)^2}
 \qquad (L-s\le5r).
\]
Indeed $S_4\ge s$, $t_4\ge r$, and the third retention ensures
the smaller argument is at least one.
For $k=1,\ldots,32$ let $D_k$ be the nonnegative part of
\[
 1+\frac1{16}\sum_{j=0}^{k-1}\bar f(2+j/16)
     -(3+k/16)\bar f(2+k/16)
\]
rounded down using the stated enclosures. Put $D_0=1$.
The quantity $D_k$ bounds $D$ from below through $3+k/16$.
For successive portions $[u,v]$ of
$[T_3^+-s,T_4^--s]$ ending at or below
$r(3+k/16)$ use
\[
 \frac{\Delta^3 D_k(v-u)}{YZRuv}.
\]
Use $k=0$ through $3r$, then $k=1,\ldots,32$ in turn,
rounding each right endpoint down in units $1/M$ and
discarding the remainder above $5r$.

\begin{proof}[Proof of Proposition~\ref{fourcut:result}]
Round down each nonnegative summand in the preceding
integrals to units $10^{-16}$. For $G_2,G_3$ take
$\Delta=60/M$, and for $G_4$ take $\Delta=300/M$,
replacing $60,300$ by $40,200$ on the two starred entries.
The program gives the following lower bounds in these units.
\[
\begin{array}{c|rrr}
 d&G_2&G_3&G_4\\\hline
 .20050&410183185774898&310936128492381&727986157363035\\
 .20100&403003205133611&300313713323539&722710085083939\\
 .20150&395784849518750&290260485104253&715720769074674\\
 .20200&388527885525521&280749425424035&708243772343571\\
 .20212&386787532056932&278536148016530&707159538184870\\
 .20216^*&386683633897409&280514205254831&723358719719338\\
 .20224&385048849707713&276362945226077&706010590099516\\
 .20227^*&385089825866673&278491281703744&722563570819332
\end{array}
\]
With the indicated mesh, level differences are at most $.025$.
The fourth numerator and products of five lengths satisfy
\[
 10^{16}(.025M)M\cdot300^3<2^{114},\qquad M^5<2^{102}.
\]
The program uses signed $128$-bit integers for the products and sums.

Use the first six entries for the interval conditions and all
eight for the partitions. For each entry let $a$ denote
the preceding first size, using $\rho$ for the first entry,
and write $G$ for the sum of its three lower bounds.
Put $W_i(y)=1/(y(B_i(y)-d-y))$. This function is increasing
on each side of $c$ and has at most an upward jump there.
Divide $[w,d]$ at $a,c$, subdividing each piece equally
into 128 intervals. The two upper sums
\[
 U_i=\sum_{[u,v]}(v-u)W_i(v),\qquad
 V_i=\sum_{[u,v]}(v-u)W_i(v)
       \left(d-\frac{\max(a,u)+\max(a,v)}2\right)
\]
bound respectively the subtraction in Lemma~\ref{fourcut:copy}
at $x=d$ and its integral over $a\le x\le d$. Round each
summand up in units $10^{-18}$. The file
\texttt{fourth\_verify.py} checks
\[
\begin{array}{c|rr}
 i&\min_d(G-U_i)>&\displaystyle\sum_d
     \frac4d\big((d-a)G-V_i\big)>\\\hline
 0&.00047279&.003034450074080\\
 1&.00016406&.003220340660072
\end{array}
\]
The minimum is positive in both cases. Keeping the choices below
$\rho$ unchanged, Lemma~\ref{fourcut:copy} and \eqref{cut:integral}
give
\[
 K_{\rm fix}-K_{\rm var}\ge
 \sum_d\frac4d\big((d-a)G-V_i\big),
\]
since $1/x\ge1/d$ on $[a,d]$.
\end{proof}

\section{Changing the levels with the first size}\label{br:move}

\sectionopening{In this section, we sharpen Proposition~\ref{fourcut:result}
by increasing the residuals between the eight right endpoints of
Section~\ref{fourcut:numeric}.}

\begin{proposition}\label{br:moveres}
Keep the choices below $.19998$ unchanged. Extending the rule
over $(.19998,d]$ decreases the limiting upper coefficient by
at least $\Delta K$, where
\[
 \begin{array}{c|cc}
 &d&\Delta K\\\hline
 \text{either interval condition}&.20216&.00314421587970\\
 \text{either partition condition}&.20227&.00329744019601
 \end{array}
\]
\end{proposition}

\subsection{The level at a retained triple or quadruple}
\label{br:shift}

\sectionopening{In this subsection, we vary the levels at retained
triples and quadruples on each interval $[a,d]$ of
Section~\ref{fourcut:numeric}.}

For $a\le x\le d$ set
\[
 w_x=(1-x)/4,\qquad A_x=(1+x)/2,\qquad \epsilon=(d-x)/2.
\]
Let $G$ be the sum of the three recorded lower bounds at $d$.
For $y\le w_d$ use the same third decisions as at $d$.
On the retained triples and quadruples take the new levels
\[
 T'_3=T_3-\epsilon,\qquad T'_4=T_4-\epsilon.
\]
Continue at $T'_4$ thereafter. At previously omitted triples
keep the omission. This can be done by choosing level $x+y+z$
before the third test on this set.

Indeed for $j=3,4$ the new residual equals
\[
 T'_j-x-\sum_{\ell=2}^jt_\ell
 =T_j-d-\sum_{\ell=2}^jt_\ell+\epsilon,
\]
so the third inequality persists. In Section~\ref{fourcut:choices}
the digit of $d$ in any proposed sum $p$ is either zero or one.
Consequently the new sum $p'$ satisfies
\[
 p-2\epsilon\le p'\le p,\qquad
 B(p')\ge B(p)-\epsilon.
\]
For every chosen sum, including $p=d$, we have
$p'\ge x>1/7$ and $p'\le(1-d)/3<2/7$. Also
\[
 T'_j-p'\ge A_x-(1-d)/3>1/3
 \qquad(\rho\le x\le d,\ d\ge.2005).
\]
Each full and complementary square through the choice has
coefficient at least one on the first size. Its left side
decreases by at least $2\epsilon$. Thus the assignment proof
of Lemma~\ref{fourcut:valid} still applies, with
$\nu+s-q\le T'_j\le B(p')$.

\begin{lemma}\label{br:deriv}
Choose intervals $[y,Y]\subset(0,w_d]$ with disjoint interiors. Put
\[
 Z=\min\{y,(A_d-d-Y)/3\},\qquad L=H-(d+a)/2-y .
\]
With $D(t)=-t^2\bar F'(t)$, the limiting first value divided by
$2e^\gamma$, before inserting second sizes above $w_d$, is at least
\[
 G+(d-x)C,\qquad
 C=\sum_{[y,Y]}\frac{(Y-y)D(L/Z)}{2YL^2}.
\]
\end{lemma}
\begin{proof}
At $d$ the truncated first value is at least $G$ in the stated
units by the proof of Lemma~\ref{fourcut:copy}. The third decisions
are unchanged. Each fourth residual increases by $\epsilon$, so the
even values decrease. The uniform residual bound in that lemma
justifies passage to the limit.

On $[1,\infty)$, $D$ is nonnegative and nonincreasing since
$D=1$ through three and $D'(t)=-t\bar f'(t-1)\le0$ above three.
Hence $-\bar F'(t)=D(t)/t^2$ is nonincreasing. Fix
$t_2\in[y,Y]$ and write $R=H-d-t_2$. Every $0<z<Z$ survives
the old third test and $R>3z$. At every $0<r\le z$ the old
fourth residual is at most $R-z-r$ and at least $r$.
The actual residual increases by $\epsilon$, so the contribution
for these $z,r$ before integration against $dt_2/t_2$ is at least
\begin{align*}
 &\int_0^Z\int_0^z
  \left\{\bar F\left(\frac{R-z-r}r\right)
        -\bar F\left(\frac{R+\epsilon-z-r}r\right)\right\}
       \frac{dr\,dz}{r^2 z}\\
 &\quad=\int_0^Z
  \left\{\bar f\left(\frac{R+\epsilon-z}z\right)
        -\bar f\left(\frac{R-z}z\right)\right\}\frac{dz}{z^2}\\
 &\quad=\frac1Z
  \left\{\bar F\left(\frac RZ\right)
        -\bar F\left(\frac{R+\epsilon}Z\right)\right\}
  =\int_R^{R+\epsilon}\frac{D(u/Z)}{u^2}\,du
  \ \ge\ \frac{\epsilon D(L/Z)}{L^2}.
\end{align*}
The first two identities follow by subtracting the constant
continuation formulas. At zero the leading differences vanish by
Lemma~\ref{opt:sum}. Finally $R+\epsilon\le L$ and
\[
 \int_y^Y dt_2/t_2\ge(Y-y)/Y .
\]
Summation gives $(d-x)C$.
\end{proof}

\subsection{The remaining second sizes}\label{br:remainder}

\sectionopening{In this subsection, we complete the estimate of
Section~\ref{br:shift} by including the second sizes $y>w_d$ and
integrate the resulting lower bound by concavity.}

Put $m_x=\min(x,w_x)$.
On $w_d<y\le m_x$ take the constant continuation at $A_x$
from the third position. The singleton $x$ works since
$x+2y\le A_x$. The even argument $(2w_x-y)/y$ lies in
$[1,3]$. Thus the subtraction in normalized units is
\[
 \int_{w_d}^{m_x}\frac{dy}{y(2w_x-y)}
 \ \le\ \frac{m_x-w_d}{w_d^2}.
\]
If $x>c=1/5$, use the constant continuation at $B_i(y)$
of Section~\ref{fourcut:choices} for $w_x<y\le x$. This
is permissible by Lemma~\ref{fourcut:partition} in the
partition case and by the total bound in the other cases.
The remaining subtraction is
\[
 H_i(x)=\int_{w_x}^x\frac{dy}{y(B_i(y)-x-y)} .
\]
Put $H_i(x)=0$ for $x\le c$. The resulting lower bound for
the first value in units of $2e^\gamma$ is
\[
 P_i^-(x)=G+(d-x)C-\frac{m_x-w_d}{w_d^2}-H_i(x).
\]

\begin{lemma}\label{br:chord}
On each side of $c$, $P_i^-$ is concave. For $u<v$ on
one such interval, if the endpoint lower bounds are positive,
the decrement in the normalized upper coefficient is at least
\[
 \frac{2(v-u)}v\{P_i^-(u)+P_i^-(v)\}.
\]
\end{lemma}
\begin{proof}
Only convexity of $H_i$ for $x\ge c$ requires proof.
Write $t=x-c$. Split the integral at $c$ and parametrize
the two parts by $y=c-qt/4$ and $y=c+qt$ with $0\le q\le1$.
In each case the integrand without the Jacobian is the
reciprocal of a product of two positive affine functions
of $t$, hence log-convex. On the first part both denominator
factors decrease weakly. On the second, the logarithmic
derivative of the reciprocal is
\[
 -\frac qy+\frac{1+q}{1/2-x-y}>0.
\]
For each reciprocal $g$ we thus have
$(tg)''=2g'+tg''\ge0$. Integrating in $q$ proves convexity of
$H_i$. Since $m_x$ is affine on either side of $c$, concavity gives
\[
 4\int_u^v P_i^-(x)\frac{dx}x
 \ge\frac4v\int_u^v
 \frac{(v-x)P_i^-(u)+(x-u)P_i^-(v)}{v-u}\,dx
 =\frac{2(v-u)}v\{P_i^-(u)+P_i^-(v)\}.
\]
\end{proof}

\subsection{Rational evaluation}\label{br:movecheck}

\sectionopening{In this subsection, we evaluate Lemma~\ref{br:chord}
in \texttt{moving.py} using the eight values of
Section~\ref{fourcut:numeric}.}

\begin{proof}[Proof of Proposition~\ref{br:moveres}]
In Lemma~\ref{br:deriv} take intervals of length $1/4000$
starting at $.07$ and ending at or below $w_d$. Discard terms
with $L/Z>5$. For each remaining term round $L/Z$ up to
$3+k/256$ and use
\[
 D(3+k/256)\ \ge\
 \left[1+\frac1{256}\sum_{j=0}^{k-1}\bar f(2+j/256)
       -(3+k/256)\bar f(2+k/256)\right]_+.
\]
For $H_i(x)$ split the interval at $c$ and use the identity
\[
 \int_l^r\frac{dy}{y(B-ky)}
 =\frac1B\log\frac{r(B-kl)}{l(B-kr)},
\]
where $B-ky=B_i(y)-x-y$ in the interior.
For $q\ge1$, $z=(q-1)/(q+1)$ use
\[
 0\le \log q-2\sum_{j=0}^{n-1}\frac{z^{2j+1}}{2j+1}
 \le \frac{2z^{2n+1}}{(2n+1)(1-z^2)} .
\]
Take $n=12$ in $\bar f(t)=\log(t-1)/t$ and $n=6$ in $H_i$.
At step $10^{-14}$ round the bounds for $\bar f$ outwards,
the lower bounds for $D$ and the contributions to $C$ down,
and the upper bound on $H_i$ up.

Split $[a,d]$ at $c$ if necessary and subdivide each piece
into $32$ equal intervals. Round endpoint bounds and the
contribution of each chord down at the same step. All
endpoints have positive lower bounds. The resulting sums
of the decrements are
\[
\begin{array}{c|r|r}
 d& i=0&i=1\\\hline
 .20050&134063619090&134848192123\\
 .20100& 94195188912& 96562423056\\
 .20150& 59743550815& 63713991490\\
 .20200& 25076739324& 30671291100\\
 .20212&  1205049777&  2791811386\\
 .20216&   137440052&   687476447\\
 .20224& &405602030\\
 .20227& &63231969\\\hline
 \text{total}&314421587970&329744019601
\end{array}
\]
in units of $10^{-14}$.
\end{proof}

\section{An upper bound for the first cutoff from the third decision}
\label{fx:main}

\sectionopening{In this section, we sharpen Theorem~\ref{br:inputthm}
for $x\ge1/5$ and $y\le(1-x)/4$, complementing the estimate for
$x\le .19998$ in Section~\ref{bell:lower}. After a retained triple
the fourth term is mandatory. We compare its value with that for
the constant bound $H=5/8$ on the total.}

\begin{proposition}\label{fx:result}
With the notation of Proposition~\ref{fourcut:result} and
$S=4.696625$, $U=.288676$, one has
\[
\begin{array}{c|ccc}
 &\xi\le &K_{\rm var}>&\exp(U-S/K_{\rm var})>\\\hline
 \text{either interval condition}&.20389&6.412664470652181&.641643536162551\\
 \text{either partition condition}&.20413&6.411776257445176&.641578439604133
\end{array}
\]
\end{proposition}

\subsection{Necessary lengths for a continuation}\label{fx:length}

\sectionopening{In this subsection, we derive necessary conditions
on the input length $\nu$ for the interval conditions of
Section~\ref{opt:admissible} $(i=0)$ and the partition conditions
of Section~\ref{univ:test} $(i=1)$.}
For four nonnegative sizes $x,y,z,r$ and $1/2<D\le H$ let
$\mathcal I(D)$ be the following finite union. For each subset
of sum $q<1/2$ let $v=x+y+z+r-q$. Give the complementary sizes
digits in $\{0,1,2\}$ with corresponding sum $p$. Include
\[
 \left[q,\min\{(1+p)/2,1-3p/2\}-v\right]
 \quad\text{if}\quad p\le 2/7,\quad 1-3p/2\ge D .
\]
As usual an interval with reversed endpoints is empty.

\begin{lemma}\label{fx:cover}
If some retained continuation of these four sizes has total
$s\ge D$, the following conditions are necessary even after
decreasing the first four sizes in the definition of $\mathcal I(D)$.
For $i=0$ one has
\[
 [\min(1/6,1-3D/2),1/3]\subseteq\mathcal I(D).
\]
For $i=1$ one has
\[
\begin{aligned}
 \{1/3,1/4\}&\subseteq\mathcal I(D),\\
 [4/3-2D,1/3]&\subseteq\mathcal I(D)\cup(1-2\mathcal I(D)),\\
 D>17/30&\ \Longrightarrow\ \mathcal I(D)\cap\{1/5,2/5\}\ne\varnothing .
\end{aligned}
\]
\end{lemma}
\begin{proof}
For a successful assignment by \eqref{univ:79} at the original
sizes, $\nu+v\ge s$ gives $1-3p/2\ge D$. Deleting the sizes
after four and decreasing the first four preserves all four
inequalities by Lemma~\ref{univ:reduction}. Thus $\nu$ belongs to
$\mathcal I(D)$. This proves the first assertion since the
interval for $D$ is contained in the required one for $s$.

For the partitions, three and four equal parts force $1/3$ and
$1/4$ by Lemma~\ref{univ:forced}. Take also
\[
 ((1-t)/2,(1-t)/2,t),\qquad 4/3-2D<t<1/3 .
\]
Neither completion applies, since each part is below $1/2$ and
$1-t<2D-1/3<3D/2$. The only positive sums below $1/2$ satisfy
\[
 \nu\in\{t,(1-t)/2\},\qquad
 \nu\le (1-t)/2<D-1/6\le s-1/6 .
\]
This excludes \eqref{univ:80}, which requires $v\le1/6$ and hence
$\nu\ge s-1/6$. Therefore $t$ or $(1-t)/2$ lies in $\mathcal I(D)$.
Taking closures gives the second inclusion.
For five equal parts the two possible lengths are $1/5,2/5$.
Again \eqref{univ:80} is excluded for $D>17/30$.
\end{proof}

The second alternative in \cite[(80)]{DL} allows
\[
 3v+j\le1/2+f/2,\qquad v+3f/4+5j/4\le\nu/2.
\]
Eliminating $f$ gives $22v+11j\le3+2\nu$, hence only $v\le2/11$
for $\nu\le1/2$. This suffices in Lemma~\ref{br:inputforce},
since one of the first two sizes remains in the complement and
\[
 v\ge y>w>(1-H/3)/4=19/96>2/11 .
\]
In particular $y>.1989$ for $x\le.20415338$.
Lemma~\ref{fx:cover} uses the restricted alternative
\eqref{univ:80} of Section~\ref{univ:test}.

\subsection{An integral over the third and fourth sizes}\label{fx:local}

\sectionopening{In this subsection, we apply the necessary conditions
of Section~\ref{fx:length} to bound the loss relative to the constant
total $H$ for each retained first size.}

Take intervals $[x,X]$, $[y,Y]$, $[z,Z]$ satisfying
\[
 1/5\le x\le X\le .20413,\quad
 Y\le(1-X)/4,\quad Z\le y,\quad
 x+y+5z\ge H,\qquad g=H-X-Y-3Z>0 .
\]
The first interval may consist of one point.
All first values in this subsection are in units of $2e^\gamma$.

\begin{lemma}\label{fx:localbound}
Put $s_0=x+y+z$ and $A=2g/(2Z+g)^2$. If
Lemma~\ref{fx:cover} fails at $(x,y,z,z)$ for a level $D<s_0+z$,
then the loss on each triple in this rectangle is at least $A$
in the lower limit. Otherwise consider disjoint fourth intervals
$kt_3/40\le t_4\le(k+1)t_3/40$, $20\le k<40$. Use only those
with $s_0+4r\ge H$ for $r=kz/40$ and a failure at
$(x,y,z,r)$ at some level $D_k$. If $D_k\le s_0+r$ the same
loss $A$ applies. In all other cases the lower bound is
\[
 \min\left(A,\ \sum_k
 \frac{H-D_k}{(k+1)(H-s_0-r)(D_k-s_0-r)}\right).
\]
\end{lemma}
\begin{proof}
At an omitted triple the loss is at least
\[
 \frac1Z\bar f\left(\frac{H-X-Y-Z}{Z}\right)
 =\frac{\log(1+g/Z)}{2Z+g}\ge A
\]
by monotonicity, since $0<g\le2Z$ and
$\log(1+t)\ge2t/(2+t)$ for $t\ge0$.
Failure at $(x,y,z,z)$ with $D<s_0+z$ excludes the duplicate
fourth size in \eqref{bell:dup}. If $D_k\le s_0+r$, every fourth
size in the indicated interval gives
\[
 S_4=t_1+t_2+t_3+t_4\ge s_0+r\ge D_k.
\]
Lemma~\ref{fx:cover} excludes all these mandatory terms, so again
the triple must be omitted for sufficiently small cutoffs.

For a retained triple subtract the optimal literal recurrence
for total $H$ from that for the restricted condition as in
Proposition~\ref{bell:score}. The differences at the even terms
are nonnegative. For each of the indicated fourth intervals the
total is less than $D_k$, by Lemma~\ref{fx:cover}. Since
$S_4\ge s_0+r$ and $s_0+4r\ge H$,
\[
 0<D_k-S_4\le H-S_4\le3r\le3t_4.
\]
By Lemma~\ref{bell:classical} the even difference in the lower
limit is at least
\[
 \frac1{D_k-S_4}-\frac1{H-S_4}\ \ge\
 \frac{H-D_k}{(H-s_0-r)(D_k-s_0-r)} .
\]
Along any sequence of cutoffs tending to zero on which the triple
is retained, every fixed fourth interval is eventually included.
Fatou's lemma and
\[
 \int_{kt_3/40}^{(k+1)t_3/40}\frac{dt_4}{t_4}
 =\int_k^{k+1}\frac{du}u\ge\frac1{k+1}
\]
give the sum in the assertion. Taking the minimum with $A$ covers
sequences on which the decision varies.
\end{proof}

We now form a sum $\Lambda_i(x,X)$ from this lemma.
Use steps $h=.00012$ in the second and third coordinates,
starting at $.05$ and $.04$ respectively. In
\texttt{fixed\_loss.cpp} all coordinates use integer units
$1/M$ with $M=120000000$. For the levels use
\[
 D_j=\frac12+\frac2M\left\lfloor \frac{jM}{16\cdot1024}\right\rfloor,
 \qquad 1\le j\le1024.
\]
The conditions in Lemma~\ref{fx:cover} become more restrictive
as $D$ increases. Find the first failure by bisection, taking
the upper bound $H$ if there is no failure or the first failure
is at $H$. In the check with $r=z$ skip the rectangle if
the bound is $H$. In the other cases take $k$ in decreasing
order, stopping at $H$, when $s_0+4r<H$, or as soon as the
accumulated bound reaches $A$. All unused terms are nonnegative.
Round $A$ and each term in the sum of Lemma~\ref{fx:localbound}
down in units $10^{-15}$. Multiply the resulting lower bound
by $h^2/(YZ)$, round down in the same units and sum over the
rectangles. The numerator of an individual fourth term before
integer division is bounded by $10^{15}M^2<2^{104}$.
Even the sum of twenty such bounds fits in signed 128-bit
arithmetic. For multiplication by the rectangle measure use
the minimum with $A\le1/z$ first.

\subsection{The first integral}\label{fx:outer}

\sectionopening{In this subsection, we combine the integral in
Section~\ref{fx:local} with the restrictions of Lemmas~\ref{cut:cap}
and~\ref{br:inputforce} on the disjoint range $y>(1-u)/4$.}

For $c=1/5\le u\le .20413$ write
\[
 L(u)=\frac{\log((H-2u)/u)}{H-u},\qquad
 J_i(u)=\int_{(1-u)/4}^{u}\left(\frac1{B_i(y)-u-y}
                   -\frac1{H-u-y}\right)\frac{dy}y,
\]
with $B_i$ as in Section~\ref{fourcut:choices}.

\begin{proof}[Proof of Proposition~\ref{fx:result}]
At a retained first size $u\in[x,X]$ the additional loss
relative to the total condition is at least
$J_i(u)+\Lambda_i(x,X)$. This follows from Lemma~\ref{cut:cap}
or Lemma~\ref{br:inputforce} on the second sizes $y>(1-u)/4$
and Lemma~\ref{fx:localbound} below $(1-X)/4$.
All comparisons use nonnegative differences before taking
limits, as in Proposition~\ref{bell:score}. The loss at an
omitted first size is $L(u)$. Thus
\[
 L(u)-\frac{P(u)}{2e^\gamma}
 \ \ge\ \min\{L(u),J_i(u)+\Lambda_i(x,X)\}.
\]
At the two individual test points the following rational
bounds hold in units $10^{-15}$.
\[
\begin{array}{c|r|r|r}
 (i,d)&J_i(d)\ \text{lower}&L(d)\ \text{upper}&\Lambda_i(d,d)\\\hline
 (0,.20389)&145155925887674&150388335881378&5461387763998\\
 (1,.20413)&140915328594387&142422678521531&1604359036618
\end{array}
\]
Each sum exceeds the respective $L(d)$, so $P(d)=0$.
Lemma~\ref{cut:interval} gives $\xi\le d$.

For the integral over $[c,d]$ the following are the computed
$\Lambda_i$ in units $10^{-15}$. The left endpoint is $c$
or the preceding right endpoint.
\[
\begin{array}{c|rr}
 X&i=0&i=1\\\hline
 .20050&5985335807661&2687655167070\\
 .20100&5941347075614&2524307711691\\
 .20150&5769866461453&2342904016274\\
 .20200&5716102758957&2170799007148\\
 .20250&5553775697330&2035716114676\\
 .20300&5383426509547&1881508972098\\
 .20350&5334967214668&1765884453531\\
 .20389&5243454764633&1628232753244\\
 .20413& &1601685667059
\end{array}
\]
On each of these intervals $[x,X]$ divide into $256$ equal
parts $[a,b]$. The function $L$ decreases, while $J_i$ increases
by inclusion and monotonicity of its integrand. Use the lower sum
\[
 E_i=\sum_{[a,b]}\frac{4(b-a)}b
       \min\{L(b),J_i(a)+\Lambda_i(x,X)\}.
\]
By Proposition~\ref{fourcut:result} and Lemma~\ref{cut:interval},
the first terms below $.19998$ may be required to be retained.
Let $R_i$ be the corresponding lower bound from
Proposition~\ref{bell:score} or~\ref{univ:score}. By \eqref{cut:integral},
\[
 K_{\rm var}\ge 4\bar F(H/d)/d+E_i+R_i.
\]
The three lower bounds in units of $10^{-18}$ are
\[
\begin{array}{c|r|r|r}
 i&4\bar F(H/d)/d&E_i&\text{first sizes below } .19998\\\hline
 0&6406552546826651587&5871518141803999&240405683726095\\
 1&6405863602920292671&5764127453624278&148527071259495
\end{array}
\]

For the directed arithmetic in \texttt{fixed\_verify.py}
use
\[
 \int_a^b\frac{dy}{y(C-u-\lambda y)}
 =\frac1{C-u}\log\frac{b(C-u-\lambda a)}{a(C-u-\lambda b)} .
\]
For these logarithms and $L$ take the odd expansion
$2\sum_{j=1,3,\ldots,9} t^j/j$ with $t=(v-1)/(v+1)$
for $\log v$, adding $2t^{11}/(11(1-t^2))$ for the upper
bound. The program checks $0\le t<1/10$ and rounds down
each summand of $E_i$ in units $10^{-18}$.
For $4\bar F(H/d)/d$ use Section~\ref{sub:clipupper}
with $d$ in place of $\rho$ and
\[
 \frac{\log(1+t)}{2+t}=
 \sum_{j\ge1}(-1)^{j+1}b_jt^j,\qquad
 b_0=0,\quad b_j=(b_{j-1}+1/j)/2.
\]
The coefficients decrease weakly from $j=1$ by
$b_j\ge1/(j+1)$. Thus integrating through degree 24 gives
a lower bound. Finally use the Taylor polynomial through
degree 25 for the exponential at the negative argument.
\end{proof}

\section{Bilinear sums with equal exponents}\label{half:section}

\sectionopening{In this section, we extend the second partition condition of
Section~\ref{univ:test} to complementary products of length
$X^{1/2}$. We compare the resulting infima in
Sections~\ref{half:strict} and~\ref{half:bounds}.}

\subsection{The additional assignment}\label{half:definition}

\sectionopening{In this subsection, we verify at $\nu=1/2$
the uniformity and distribution estimates of
Sections~\ref{univ:uniform} and~\ref{univ:integer}.}

In the third alternative of Section~\ref{univ:test}, use
\[
 \mathcal D_{1/2}\colon\quad
 \begin{cases}
 \eqref{univ:79}\ \text{or}\ \eqref{univ:80},&0<\nu<1/2,\\
 \eqref{univ:80},&\nu=1/2 .
 \end{cases}
\]
Indeed, Dai and Li~\cite[Proposition~7.1]{DL} permit the
shorter length $X^{1/2}$. At this endpoint
\[
 \eqref{univ:79}\quad\Longrightarrow\quad
 2v\le p\le 2v.
\]
A common contraction preserves equality, whereas
\cite[(79)]{DL} requires a strict inequality.

\begin{proposition}\label{half:extension}
Lemmas~\ref{univ:reduction} and~\ref{univ:cells} and
Propositions~\ref{univ:stability} and~\ref{univ:realization}
extend to $\mathcal D_{1/2}$ with the same constants.
The Bellman formulas in Sections~\ref{bell:finite}
and~\ref{bell:real} and the first-size comparison of
Section~\ref{cut:first} hold with this condition.
\end{proposition}
\begin{proof}
For a fixed partition, the equality $\nu=1/2$ is independent
of the auxiliary exponents. Each subset sum after merging parts
was already a subset sum before merging. The proof of
Lemma~\ref{univ:reduction} therefore applies, including closedness
and monotonicity under decrease.

Put $\mathbf b=r\mathbf z+d\mathbf w$, $d=1-r$, as in
Lemma~\ref{univ:cells}. It remains to consider
$z_A=z_{A^c}=1/2$. For $B=A,A^c$, some vertex occurring in
$\mathbf z$ has positive sum on $B$, hence sum at least
$1/720$. Its coefficient in $\mathbf w$ is at least $1/5$.
Thus
\[
 w_A,w_{A^c}\ge\theta=\frac1{3600}.
\]
Interchanging $A$ and $A^c$ if necessary, take $a=w_A\le1/2$.
The same auxiliary factors apply to both choices since
$z_A=z_{A^c}$. We have
\[
 \nu'=b_A=r/2+da\le1/2,\qquad
 \nu'-rq=r(1/2-q)+da\ge\theta d .
\]

The calculation for \eqref{univ:80} in
Proposition~\ref{univ:stability} only needs
$\theta\le a\le1/2$. This proves stability for the new rule,
including the allowed perturbation of mass $d/4096$.

For the passage to integers take $r=\lambda$. Before adjusting
the M\"obius exponents, let $X_A,X_{A^c}$ be the complementary
lengths. Since $X_AX_{A^c}=X$,
\[
 \nu_{\rm act}=\log_X\min(X_A,X_{A^c})\le\tfrac12,\qquad
 \nu_{\rm act}=\min(b_A,1-b_A)+o(1)=\nu'+o(1).
\]
Each product has a factor of fixed positive exponent. Hence
the character estimate and divisor bounds in
Proposition~\ref{univ:realization} apply to either choice.

Before the support errors, $f\ge\theta d$. Take the exponent
errors below $\theta d/1000$. For the actual total $t$ use
the large sieve if $t<1/2-\theta d/10$. Otherwise
\[
 i=v\ge t-r/2-\theta d/1000
 \ge d(1/2-\theta/10-\theta/1000)>.49d .
\]
This gives both lower bounds of \cite[(78)]{DL}.

The first alternative of \cite[(80)]{DL} does not require
$f\le v$. For the starred alternative and $s>.54$,
\[
 v-f=t-\nu_{\rm act}\ge t-1/2>0
\]
once $\lambda$ is sufficiently close to one. For
$1/2<s\le.54$, suppose $E_*\le0$ at $\nu=1/2$.
Writing $\delta=s-1/2$, we obtain
\[
 \delta\le j\le v,\qquad
 3v/2+5j/4\le1/4,\qquad j\le1/11 .
\]
Move every factor of the complement outside the subproduct
of size $j$ into the selected group. The new values
$q'=s-j\le1/2$ and $v'=j$ give
\[
 v'+j=2j<1/4,\quad 3v'+j=4j<1/2,\quad
 E_2'=-1/4+5j/2+\delta/2
       \le-1/4+5/22+.02<0 .
\]
The inequality $s+\nu-j\le1$ persists.
Apply the first alternative after contraction.
All support errors may now be chosen in the same order as
in Proposition~\ref{univ:realization}.

Closedness and monotonicity give \eqref{bell:dup}.
Stability gives the continuation below the contracted cutoff.
Thus Proposition~\ref{bell:rec}, Theorem~\ref{bell:limit}
and Lemma~\ref{cut:interval} apply.
\end{proof}

\subsection{Strict comparison at a finite cutoff}\label{half:strict}

\sectionopening{In this subsection, we compare the literal recurrences of
Section~\ref{bell:finite} at $h=.08$. We first reduce the
partition condition to three parts for $s>5/9$.}

\begin{lemma}\label{half:three}
For $s>5/9$, any of the partition tests here or in
Section~\ref{univ:test} can be checked on three input parts alone.
\end{lemma}
\begin{proof}
Use the reduced partitions of Lemma~\ref{univ:reduction}.
One or two parts give a completion. Suppose neither completion
applies. For four or five parts form the three sums
\[
 \begin{array}{c|ccc}
 k&\multicolumn{3}{c}{\text{parts after merging}}\\\hline
 4&b_1&b_2&b_3+b_4\\
 5&b_1&b_2+b_5&b_3+b_4 .
 \end{array}
\]
For $k=4$,
\[
 1/3\le b_3+b_4\le1/2,\qquad 1/6\le b_2\le b_1<s.
\]
For $k=5$, $b_4+b_5\ge1/3$ and $b_3\ge1/6$ give
$b_1\le1/3$ and $2b_2\le1-b_3-b_4-b_5\le1/2$.
Thus the three new parts lie in $[1/6,1/2]$.

In either case each part is below $s$ and each pair has
sum at most $5/6<3s/2$. Neither completion applies after
merging. Every subset sum of the three parts occurs in the
original partition.
\end{proof}

\begin{proposition}\label{half:finite}
For first cutoff $\rho=.19998$ and lower cutoff $h=.08$,
the least literal value at the empty tuple for $\mathcal D_{1/2}$ is
strictly smaller than for either partition condition of
Section~\ref{univ:test}. This comparison also holds when
$S_j+2t_j<H$ is required at retained odd terms.
\end{proposition}
\begin{proof}
Consider the triple $(.176,.175,.0897)$ and its mandatory
extension by the last size. In units $10^{-4}$ the sizes are
\[
             1760,\ 1750,\ 897,\ 897,\qquad s=5304 .
\]
We use these units throughout the assignment checks below.
By Lemma~\ref{univ:forced}, either original condition requires
\eqref{univ:79} at $\nu=2500$. For
$q\in\{0,897,1750,1760,1794\}$ the first two values give
$\nu+v>6250$. For the remaining choices, \eqref{univ:79} implies the following bounds.
\[
 \begin{array}{c|c|c}
 q&\text{required range of }p&\text{possible values of }p\\\hline
 1750,\ 1760 &[2088,7912/3]&p\le1794\ \text{or}\ p\ge2647\\
 1794 &[2020,2660]&p\le1760\ \text{or}\ p\ge3500 .
 \end{array}
\]
Both intersections are empty.

In the following table $Q$ puts a size in the selected group
and a digit specifies its multiplicity in $p$. The interval for \eqref{univ:79} is
\[
 [q,b]\cap(0,5000),\qquad
 b=\min\{(10000+p)/2,10000-3p/2\}-v .
\]
\[
\begin{array}{c|rrr@{\qquad}c|rrr}
 &q&p&b&&q&p&b\\\hline
 0110&0&2647&725.5&1Q1Q&2647&2657&3357.5\\
 011Q&897&2647&1622.5&Q11Q&2657&2647&3382.5\\
 1Q10&1750&2657&2460.5&QQ21&3510&2691&4169.5\\
 Q110&1760&2647&2485.5&QQQ2&4407&1794&5000
\end{array}
\]
At $\nu=5000$ use $q=4407$, $v=j=897$. The bounds
$v+j=1794$, $3v+j=3588$, $s+\nu-j=9407$ and
$E_2=-105.5$ verify \eqref{univ:80}.

We check every reduced input partition, since here $s<5/9$
in the original units. In a failing partition each positive
part would have to lie in one of the five intervals
\[
 \begin{gathered}
 [725.5,897],\quad [1622.5,1750],\quad [2485.5,2647],\\
 [3382.5,3510],\quad [4169.5,4407] .
 \end{gathered}
\]
Indeed a part above $5000$ either gives the first completion
or has its complement in the last covered interval.
Discard zero parts. For three parts let $i_1\ge i_2\ge i_3$
index their intervals in the displayed order. If $i_2=5$,
the two largest have sum at least $2\cdot4169.5>3s/2$,
giving the second completion. Otherwise the sum $\Sigma$ of
the three parts satisfies
\[
 \begin{array}{c|c}
 (i_1,i_2,i_3)&\text{bound on }\Sigma\\\hline
 (5,4,i_3),\ i_3\ge3&\Sigma\ge10037.5\\
 (5,4,i_3),\ i_3\le2&\Sigma\le9667\\
 (5,i_2,i_3),\ i_2\le3&\Sigma\le9701\\
 (4,4,4)&\Sigma\ge 3\cdot3382.5\\
 i_1\le4,\ i_3\le3&\Sigma\le9667 .
 \end{array}
\]
In each case $\Sigma\ne10000$.

For four parts merge the smallest two as in
Lemma~\ref{half:three}. A new completion would require
$b_2\le10000-3s/2=2044$, since the merged size is at
least $10000/3$. The five intervals then give $b_2\le1750$
and $b_1\ge4750$, a contradiction.

For five parts use the same grouping as in that lemma. A new completion requires
$b_1\le2044$, but $2000\le b_1\le2044$ lies in the covered
range. This proves acceptance.

All exclusions persist in a neighborhood of the triple.
The covering intervals that are combined overlap strictly,
the last upper endpoint remains $5000$ by $\min(5000+t,10000-3t)=5000+t$
for $t$ near $897$, and the second assignment there is strict.
The same argument applies to the separated sums
used for the input partitions and to the failure at $2500$.
The file \texttt{endpoint\_verify.py} checks these rational
calculations.

Finally
\[
 1760+1750+3\cdot897=6201<6250 .
\]

In the original units every such triple may be retained under
the new rule, by the duplicate-size test, followed by retention
of every fourth size and omission at five. Its literal odd
value is $(1-\log(t_3/h))/h>0$. The old rule must omit it.
Indeed $t_1+t_2<1/2$ and, even with all triples omitted,
the first odd value satisfies
\[
 \frac{1-\log(t_1/h)}h\ge\frac{1-\log(\rho/h)}h>0,
 \qquad \rho/h<5/2<e .
\]
Both optima retain the first terms. The positive increase
at three on an open set strictly decreases the integral at
the empty tuple by Proposition~\ref{bell:rec}. The inequalities
at the retained odd terms remain strict.
\end{proof}

The limiting comparison requires a separate argument,
given in Theorem~\ref{refcut:strictlimit}.

\subsection{Bounds on the limiting infima}\label{half:bounds}

\sectionopening{In this subsection, we extend Section~\ref{fx:main} to
$\mathcal D_{1/2}$ and include the range $1/8\le t_1\le.19998$.
As in Section~\ref{fx:outer}, let $S=4.696625$, $U=.288676$
and $b(K)=\exp(U-S/K)$.}

\begin{proposition}\label{half:limits}
For the interval conditions and for the partition conditions
including $\mathcal D_{1/2}$ we have respectively
\[
\begin{array}{c|c|cc}
 &\xi&K_{\rm fix}>&K_{\rm var}>\\\hline
 \text{intervals}&[.20216,.20389]&6.424269963336238&6.413515635332004\\
 \text{partitions}&[.20227,.20413]&6.423622741462942&6.412072078864169
\end{array}
\]
In the same order the bounds for the scalar thresholds are
\[
 \begin{array}{c|cc}
 &b(K_{\rm fix})>&b(K_{\rm var})>\\\hline
 \text{intervals}&.642493045833068&.641705906735681\\
 \text{partitions}&.642445721151746&.641600121429695
 \end{array}
\]
\end{proposition}
\begin{proof}
The construction of Proposition~\ref{fourcut:result}
still applies by inclusion. Neither adverse partition in
Lemma~\ref{br:inputforce} has a subset of sum $1/2$.
The three equal parts, the five equal parts and the partitions
$((1-t)/2,(1-t)/2,t)$ in Lemma~\ref{fx:cover} are also unchanged.
It remains to examine four equal parts.
If \eqref{univ:80} holds for $\nu=1/2$, put $\delta=s-1/2$.
Both $v,j\ge\delta$, and
\[
 E_2=-1/4+2v+j/2+\delta/2\ge-1/4+3\delta,\qquad
 E_*\ge-1/4+11\delta/4 .
\]
Thus $\delta\le\max(1/12,1/11)=1/11$, or $s\le13/22$.
The condition $1/4\in\mathcal I(D)$ is retained only for $D>13/22$.

With this single change the program \texttt{endpoint\_loss.cpp}
gives exactly the same sums $\Lambda_1$ as
Section~\ref{fx:outer}, both at $.20413$ and over the nine
intervals there. Thus the same upper endpoint and the same
second and fourth contributions apply on $[1/5,.20413]$.

For the additional integral take
\[
 x=1/8+.001k<\rho,\quad X=\min(x+.001,\rho),\quad
 Y\le x<(1-X)/4.
\]
Use mesh $.0002$ in the second and third coordinates.
The proof of Lemma~\ref{fx:localbound} applies here, since
it uses only ordering, the bounds on $g$, and Lemma~\ref{fx:cover}.
For $1/8\le u\le\rho$, we have
\[
 \frac{\bar f((H-u)/u)}u
 =\frac{\log((H-2u)/u)}{H-u}\ge
   \frac{2(H-3u)}{(H-u)^2}\ge\frac15 .
\]
Every recorded $\Lambda_i(x,X)$ is smaller than $1/5$,
so it bounds the loss even for an omitted first term.
Thus the additional contribution is at least
$\sum 4(X-x)\Lambda_i(x,X)/X$. The cumulative sums, rounded
down in units $10^{-18}$, are
\[
\begin{array}{c|r|r}
 X & \text{intervals}&\text{partitions}\\\hline
 .13&0&0\\
 .14&1784236010&0\\
 .15&439397828589&0\\
 .16&5221770950183&0\\
 .17&55851273835146&3258674203502\\
 .18&215935825469865&61822497196894\\
 .19&553019866194670&182480941676584\\
 .19998&1091570363549015&444348490252664
\end{array}
\]
For the fixed cutoff add the last entries to the bound
\[
 4\bar F(H/\rho)/\rho>6.423178392972689978 .
\]

For the variable cutoff use the last entries instead of the
final column in the last table of Section~\ref{fx:outer}.
The script \texttt{endpoint\_verify.py} checks the sums and
the scalar comparison by the same series as in that section.
\end{proof}

\section{Reduction to the first assignment for large sums}
\label{sameq:section}

\sectionopening{In this section, we show that the two partition conditions of
Section~\ref{univ:test} coincide for $s\ge38/65$. We prove
sharpness in Section~\ref{refcut:partition} and compare the
full inequalities of Dai and Li~\cite[(80)]{DL} with
\eqref{univ:80} in Section~\ref{sameq:raw}.}

\begin{proposition}\label{sameq:threshold}
Let $s\ge38/65$ and $0<\nu\le1/2$. For each choice of
$q,j$ in \eqref{univ:80}, the same selected factors and a
suitable choice of digits satisfy \eqref{univ:79}.
At $\nu=1/2$ this conclusion concerns only the nominal
inequalities. For the implication at a given $\nu$, the uniform threshold $38/65$ is sharp
even if every auxiliary size is below $.15$ and one allows
a new selection in \eqref{univ:79}.
\end{proposition}
\begin{proof}
Since $v=s-q\ge s-\nu$ and $j\ge s+\nu-1$, we have
\[
 E_2\ge 3\nu/2+2v+s/2+j/2-5/4\ge3s-7/4 .
\]
For $s>7/12$ it follows from \eqref{univ:80} that
\[
 11s-\nu-5\le 6v+5j\le1,\qquad
 \nu\ge11s-6,\qquad j\ge12s-7 .
\]
In particular $j\ge1/65$ for $s\ge38/65$. Assign digit two
to the factors of total $v-j$. On the factors of total $j$
choose the least $d\in\{0,1,2\}$ such that
\[
 \nu+(1-d/2)j\le1/2.
\]
Then $p=2(v-j)+dj$ satisfies $2(\nu+v)\le1+p$.

If $\nu+j\le1/2$, take $p=2(v-j)$. Then
\[
 p\le(1-11j)/3\le18/65<2/7,\qquad
 \nu+v+3p/2=\nu+4v-3j\le5/3-s-16j/3\le1 .
\]
If $\nu+j>1/2$ and $\nu+j/2\le1/2$, take $p=2v-j$.
Now $j>(s-1/2)/2>1/25$, so
\[
 p\le(1-8j)/3<2/7,\qquad
 \nu+v+3p/2\le7/6-16j/3<1 .
\]
Finally, if $\nu+j/2>1/2$, then $j>2(s-1/2)/3>1/20$.
Thus $v<1/8$, and $p=2v$ gives
$p<1/4$ and $\nu+4v<1$. When $\nu=1/2$
we have $2(\nu+v)=1+p$, and the observation
in Section~\ref{half:definition} applies.

For sharpness let $0<e<10^{-4}$ and use the five sizes
$(a,a,a,b,j)$ with
\[
 a=28/195-2e,\qquad b=9/65+11e,\qquad j=1/65-6e.
\]
Their sum is $s=38/65-e$. Take $\nu=28/65-5e$,
$q=3a=\nu-e$, $v=b+j$. Then
\[
 v+j=11/65-e,\qquad 3v+j=31/65+9e,\qquad
 s+\nu-j=1,\qquad 6v+5j=1 ,
\]
so \eqref{univ:80} holds. For \eqref{univ:79} every possible
selected sum $q'$ satisfies $s+\nu-5/8\le q'\le\nu$.
Since $b<a$, $2a+j<s+\nu-5/8$ and $2a+b+j>\nu$,
only $3a$ and $2a+b$ need be considered.

For $q'=3a$ the complementary factors have sizes $b,j$.
The required and possible values satisfy
\[
 11/65\le p\le18/65,\qquad
 p\le b+2j<11/65\quad\text{or}\quad p\ge2b>18/65.
\]
For $q'=2a+b$ the complementary sizes are $a,j$.
Since $2a>2/7$, we must have $p\le a+2j$, whereas
\[
 2(\nu+a+j)-1-(a+2j)=1/195-12e>0 .
\]
Both choices are impossible.
\end{proof}

The example fixes $\nu$. The partition conditions allow
$\nu$ to vary with the partition, as in
Section~\ref{refcut:partition}.

\subsection{Comparison with the full inequalities}\label{sameq:raw}

\sectionopening{In this subsection, we compare \eqref{univ:80}
with the full inequalities of Dai and Li~\cite[(80)]{DL}
in the notation of Section~\ref{mixed29:exponents}.}

Put $f=\nu-q\ge0$ and $v=s-\nu+f$. We call the inequalities
with all strict margins set to zero nominal. We shall use
only \eqref{univ:80} in the numerical estimates.

\begin{proposition}\label{sameq:envelope}
Fix $1/2<s\le H$ and $0<\nu\le1/2$. When the auxiliary
sizes are free to be chosen, the full nominal inequalities
of \cite[(80)]{DL} are feasible precisely when
\[
 \nu\ge\max(s-1/6,2s-3/4,9s-5).
\]
For \eqref{univ:80} the corresponding condition is
\[
 \nu\ge\max(s-1/6,11s-6).
\]
The upper endpoints for $s$ are $11/18$ and $13/22$,
respectively.
\end{proposition}
\begin{proof}
Every alternative of the full estimate requires
\[
 3(s-\nu)+j+5f/2=3v+j-f/2\le1/2,\qquad
 j\ge\max(0,s+\nu-1).
\]
Hence
\[
 \nu\ge\max(s-1/6,2s-3/4) .
\]

If $E_2\le0$, Proposition~\ref{sameq:threshold} and its proof give
$s\le7/12$, so $9s-5\le s-1/6$.
Otherwise $E_3^*\le E_3$ and $E_3^*\le0$, whence
\[
 11s-\nu-5\le6v+5j=2s+4E_3^*\le2s .
\]
This gives $\nu\ge9s-5$.
For \eqref{univ:80}, the proof of
Proposition~\ref{sameq:threshold} gives the claimed lower
bounds if $s>7/12$. At smaller totals $11s-6\le s-1/6$.

Conversely take $q=\nu$, $v=s-\nu$ and $j=\max(0,s+\nu-1)$.
The lower bounds in either case give $3v+j\le1/2$ and
$v+j=\max(v,2s-1)\le1/4$. We have $j\le v$ since
$\nu\le1/2$. For the full estimate use the starred alternative
with $f=0$. The two cases give
\[
 \begin{aligned}
 j=0&\quad\Longrightarrow\quad v\le1/6<\nu/2,\\
 j>0&\quad\Longrightarrow\quad 4v+5j-2\nu=9s-\nu-5\le0 .
 \end{aligned}
\]

For \eqref{univ:80} use $6v+5j\le1$, which follows
from $v\le1/6$ when $j=0$ and from $\nu\ge11s-6$ otherwise.
The three sizes $q,j,v-j$ realize these choices.
Setting $\nu=1/2$ gives the two upper endpoints.
\end{proof}

In particular, the reflected intervals of Lemma~\ref{fx:cover}
remain necessary even if the full alternatives of \cite[(80)]{DL}
are available. The same holds for all the necessary lengths
in that lemma when $\nu<1/2$ is required throughout. Although
$v$ can exceed $1/6$, the bound on $s-\nu$ suffices.

\begin{proposition}\label{sameq:full}
For $s\ge14/23$ every assignment satisfying the full nominal
inequalities of \cite[(80)]{DL} gives \eqref{univ:79} with
the same selected group and digit two on the entire complement.
The endpoint convention at $\nu=1/2$ is as in
Proposition~\ref{sameq:threshold}. The constant $14/23$
is sharp at a fixed $\nu$ even when the inequalities of
\cite[(80)]{DL} hold with strict margins and each auxiliary
size is below $.16$.
\end{proposition}
\begin{proof}
Here $s>7/12$, so $6v+5j\le2s$ and $\nu\ge9s-5$.
Thus
\[
 v\le(5-3s-5\nu)/6\le5-8s\le3/23,\qquad
 \nu+4v\le(10-6s-7\nu)/3\le15-23s\le1.
\]
Thus
\[
 p=2v\le6/23<2/7,\qquad 2(\nu+v)\le1+2v=1+p .
\]

For $0<e<10^{-4}$ set
\[
 s=14/23-e,\quad \nu=11/23-2e,\quad f=e,\quad
 q=\nu-f,\quad v=3/23+2e,\quad j=2/23-29e/10 .
\]
Use the five sizes $q/3,q/3,q/3,j,v-j$. We have
\[
 v+j=5/23-9e/10,\quad 3v+j=11/23+31e/10,\quad
 s+\nu-j-1=-e/10,\quad v+f/2+5j/4-\nu/2=-e/8.
\]
Also $0<f<v$, so the starred alternative has strict margins.
If any of the first three sizes remains in the complement,
then $\nu+q/3>5/8$, precluding \eqref{univ:79}. Both other
sizes exceed $f$, so only the selected sum $q$ is possible.
Since $\nu+v=14/23$, we require $5/23\le p\le6/23$.
But $j>v-j$ gives
\[
 p=2v>6/23\qquad\text{or}\qquad p\le v+j<5/23 .
\]
\end{proof}

These propositions concern the inequalities on the exponents.
At $\nu=1/2$ the first inequality with a strict margin in
\cite[(79)]{DL} remains unavailable. The full alternatives of
\cite[(80)]{DL} are not used in the Bellman realization here.

\subsection{A test by sums of intervals}\label{sameq:exact}

\sectionopening{In this subsection, we express the three-part condition of
Section~\ref{half:strict} in terms of sums of intervals.
Projection as in Section~\ref{fx:length} then gives two
necessary conditions for a prescribed lower bound on $s$.}

\begin{proposition}\label{sameq:complete}
Suppose $5/9<s\le H$. For the given list let $A$ be the set of
input exponents in $(0,1/2)$ with a permitted assignment. Put
\[
 G=(0,1/2)\setminus A,\qquad G_1=G\cap(1-3s/2,1/2),\qquad
 G_2=G\cap(0,1/3].
\]
Write $\varepsilon=1$ if the endpoint $1/2$ is both permitted
and attainable, and $\varepsilon=0$ otherwise. The partition
test holds if and only if
\[
 \begin{aligned}
 &1\notin G_1+G_1+G_1,\\
 &\bigl((G_1+G_1)\cup(G_2+G_2)\bigr)\cap G\cap(1-s,1/2)=\varnothing,\\
 &\varepsilon=1\quad\text{or}\quad 1/2\notin G_1+G_1 .
 \end{aligned}
\]
Every set involved is a finite union of intervals, with the
indicated endpoint conventions.
\end{proposition}
\begin{proof}
In \eqref{univ:79} each selection and digit choice gives
$[q,B(p)-v]$ for $p\le2/7$. In \eqref{univ:80} first impose
$v+j\le1/4$ and $3v+j\le1/2$. The available interval is then
$[q,1-s+j]$ if $6v+5j\le1$. Otherwise intersect it with
\[
 \nu\le 3/2-4v-q,\qquad
 3\nu\le 5/2-5v-q-j ,
\]
by the two linear inequalities for $E_2$. Intersect with the
permitted domain for $\nu$ in each case. Proposition~\ref{sameq:threshold}
allows us to dispense with the second list of intervals below
$1/2$ if $s\ge38/65$.

By Lemma~\ref{half:three} it suffices to consider
$a\ge b\ge c>0$, $a+b+c=1$, since $c=0$ gives a completion.
Put $\alpha=1-3s/2<1/6$. Both completions fail precisely when
\[
 a<s,\qquad c>\alpha\ \text{or}\ b\le1/3 .
\]
If $a\le1/2$ and $b\le1/3$, then $c\ge1/6>\alpha$.
Thus the three cases are
\[
 \begin{array}{c|c|c}
 &\text{neither completion applies}&\text{subset sums in }(0,1/2]\\\hline
 a<1/2& c>\alpha&a,b,c\\
 a>1/2& b+c>1-s,\ (c>\alpha\ \text{or}\ b\le1/3)&b,c,b+c\\
 a=1/2& c>\alpha&b,c,1/2
 \end{array}
\]
In the first case failure is equivalent to $a,b,c\in G_1$.
In the second, $b+c\in G$ and either $b,c\in G_1$ or
$b,c\in G_2$. In the third, $b,c\in G_1$ and $\varepsilon=0$.
Conversely, a violation of any of the three conditions
gives such a partition, taking $a=1-b-c$ in the last two cases.
\end{proof}

\begin{lemma}\label{sameq:three}
With the projected intervals $\mathcal I(D)$ of
Lemma~\ref{fx:cover}, suppose a partition condition allows
a total $s\ge D>1/2$. Set
\[
 u(D)=
 \begin{cases}
 D-1/6,& D\le7/12,\\
 11D-6,&7/12<D<38/65,\\
 1/2,&D\ge38/65 ,
 \end{cases}
 \qquad
 J=(1-3D/2,u(D))\setminus\mathcal I(D).
\]
For either original partition condition and for $\mathcal D_{1/2}$
we have
\[
 1\notin J+J+J,\qquad (J+J)\cap J\cap(1-D,1/2)=\varnothing .
\]
\end{lemma}
\begin{proof}
For $0<\nu<u(D)$ every successful assignment implies
$\nu\in\mathcal I(D)$. Indeed $v\le1/6$ in \eqref{univ:80}
implies $\nu\ge D-1/6$, and for $s>7/12$ that assignment
also requires $\nu\ge11s-6$ by the proof of
Proposition~\ref{sameq:threshold}. For $D\ge38/65$
use that proposition directly. The projection of
\eqref{univ:79} is as in Lemma~\ref{fx:cover}.

Suppose $a,b,c\in J$ and $a+b+c=1$. Then
\[
 \max(a,b,c)<1/2,\qquad
 \max(a+b,b+c,c+a)=1-\min(a,b,c)<3D/2.
\]
Neither completion applies and the only candidate exponents
are $a,b,c$. If $a,b,a+b\in J$ and $a+b>1-D$, set $c=1-a-b$.
Now
\[
 1/2<c<D,\qquad c+\max(a,b)=1-\min(a,b)<3D/2.
\]
The candidates are $a,b,a+b$. In either case all candidates
lie in $J$, contradicting Lemma~\ref{univ:reduction}.
\end{proof}

\subsection{The resulting bounds}\label{sameq:bounds}

\sectionopening{In this subsection, we insert the two exclusions of
Lemma~\ref{sameq:three} into the calculation of
Section~\ref{half:bounds} for all three partition conditions.}

\begin{proposition}\label{sameq:limits}
For each of the three partition conditions, with
$S=4.696625$, $U=.288676$, one has
\[
\begin{gathered}
 .20227\le\xi\le.204126,\\
 K_{\rm fix}>6.423624839034991,\qquad
 K_{\rm var}>6.412077827939913,\\
 b(K_{\rm fix})>.642445874535396,\qquad
 b(K_{\rm var})>.641600542787764.
\end{gathered}
\]
\end{proposition}
\begin{proof}
Use the calculation of Proposition~\ref{half:limits}, adding
the two exclusions of Lemma~\ref{sameq:three} at each level
$D$ in the bisection. The set $J$ increases with $D$,
since $u(D)$ is nondecreasing and $\mathcal I(D)$ decreases.
Thus any failure persists as $D$ increases.

The program \texttt{high\_loss.cpp} computes the successive
open intervals $(a_i,b_i)$ of $J$. For $i\le j\le k$ put
$l=a_i+a_j$ and $r=b_i+b_j$. Reject the level if
\[
 l+a_k<1<r+b_k
 \quad\text{or}\quad
 \max(l,a_k,1-D)<\min(r,b_k).
\]
These are the two tests since the third summand may be taken
largest in the first, while in the second the sum of two
positive numbers is larger than either.

For the single point $d=.204126$ take mesh $.00004$.
In units $10^{-18}$, the bounds of Section~\ref{fx:outer}
and the additional fourth-size calculation give
\[
 \begin{aligned}
 10^{18} J_1(d)&\ge140768025606380674,\\
 10^{18}\Lambda_1(d,d)&\ge1808683239517000,\\
 10^{18} L(d)&\le142555582336233047.
 \end{aligned}
\]
Thus $J_1(d)+\Lambda_1(d,d)-L(d)>.0000211$,
giving $\xi\le d$. Proposition~\ref{half:limits} gives
the lower endpoint.

Use the two ranges in Section~\ref{half:bounds}, shortening
the last interval to end at $d$. For $x\le.19998$ the
successive cumulative sums, rounded down in units $10^{-18}$
at $.17,.18,.19,.19998$, are
\[
 3258674203502,\quad 63882413159678,\quad
 184578513725424,\quad 446446062301504.
\]
For $1/5\le x\le d$ the table gives the lower bounds for
$\Lambda_1$ in units $10^{-15}$ and the cumulative contributions
in units $10^{-18}$ using $256$ subdivisions per interval.
\[
\begin{array}{c|r|r}
 X&10^{15}\Lambda_1&\text{cumulative contribution}\\\hline
 .2005&2687655167070&105869301514614\\
 .201&2597450866793&370840767950112\\
 .2015&2419699387037&796189140044276\\
 .202&2237434126284&1384078078797763\\
 .2025&2079307292766&2137016166161328\\
 .203&1915616126732&3057280525821342\\
 .2035&1785926074020&4147603469364927\\
 .20389&1667048077157&5117726764453294\\
 .204126&1651318259702&5756610346953264
\end{array}
\]
For the fixed cutoff add the first range only to the same
constant as in Section~\ref{half:bounds}. For the variable
cutoff add both ranges to
\[
 4\bar F(H/d)/d>6.405874771530659085 .
\]

The script \texttt{high\_verify.py} gives the indicated
directed comparisons with the same rational series.
\end{proof}

\subsection{Extension for a prescribed exponent}\label{sameq:extension}

\sectionopening{In this subsection, we prove that the projection of
Section~\ref{fx:length} is exact for a fixed $\nu$.
The additional sizes may depend on $\nu$.}

\begin{lemma}\label{sameq:project}
Let the prescribed sizes have total $P\le H$, and permit
arbitrary additional nonnegative sizes. Fix $1/2<D\le H$
and $T=\max(P,D)$. Require a final total in $[D,H]$.
For $0<\nu<1/2$ an extension satisfying \eqref{univ:79}
exists if and only if $\nu\in\mathcal I(D)$, with all the
prescribed sizes in place of the four sizes in
Section~\ref{fx:length}.

For the second assignment let $q_0,j_0,w_0$ be the prescribed
sizes summed over the selected factors, the chosen subproduct
of the complement, and the remaining factors, respectively.
For $0<\nu\le1/2$ set
\[
 J_0=\max(j_0,T+\nu-1),\qquad V_0=\max(T-\nu,w_0+J_0).
\]
An extension satisfying \eqref{univ:80} exists with these
roles if and only if $V_0\le T-q_0$ and
\eqref{univ:80} holds at
\[
 (s,q,v,j)=(T,T-V_0,V_0,J_0) .
\]
\end{lemma}
\begin{proof}
By decrease we may take total $T$. Necessity for
\eqref{univ:79} follows from Lemma~\ref{fx:cover}.
Conversely take an assignment in $\mathcal I(D)$
with selected sum $q_0$, complementary sum $v_0$ and
digit sum $p_0$. Add mass $m=\max(0,T-\nu-v_0)$ to the
complement and $T-P-m$ to the selected group.
Then $0\le m\le T-P$, $q\le\nu$ and
\[
 C=\nu+v_0+m=\max(\nu+v_0,T)
 \le\min(H,1-3p_0/2).
\]
Take $p=\max(p_0,2C-1)$. Since $2(\nu+v_0)\le1+p_0$
we have $p-p_0\le2m$. Give digit two to mass $(p-p_0)/2$
and zero to the remaining added complementary mass.
The inequalities $C\le5/8$ and $p_0\le2/7$ give
$p\le2/7$ and $C+3p/2\le1$, as required.

For the second assertion any possible final $j,v$ satisfy
$j\ge J_0$, $v\ge V_0$, by the bounds on $q$ and $T+\nu-j$.
In particular $V_0\le T-q_0$. At fixed $T,\nu$, both
$E_2$ and $E_*$ are nondecreasing in $v,j$ after substituting
$q=T-v$. The other upper inequalities are preserved when
using $V_0,J_0$, since $T+\nu-J_0\le1$ by construction.
Conversely add the three nonnegative sizes
\[
 (\Delta q,\Delta j,\Delta w)=
 (T-V_0-q_0,\ J_0-j_0,\ V_0-J_0-w_0).
\]
Their sum is $T-P$, and they give the asserted values of
$q,j,v$.
\end{proof}

\subsection{Sharpness for the partition conditions}
\label{refcut:partition}

\sectionopening{In this subsection, we show that the threshold $38/65$
remains sharp for the partition conditions of
Section~\ref{univ:test}, where $\nu<1/2$ may depend on
the partition.}

\begin{theorem}\label{refcut:sharp}
For $s\ge38/65$ the two partition conditions coincide.
For every $0<e\le10^{-5}$ there is a list of six auxiliary
sizes below $.15$, of total $38/65-e$, which passes the
condition permitting both assignments and fails the one
permitting only \eqref{univ:79}.
\end{theorem}
\begin{proof}
The first assertion follows from
Proposition~\ref{sameq:threshold}. For the second take the
ordered sizes $x,y,b,z,w,j$, where
\[
 \begin{aligned}
 x&=.149, & b&=9/65+11e, & z&=.08,\\
 y&=1/2-x/2-2b+e/2, & j&=1/65-6e, &
 w&=28/65-6e-x-y-z .
 \end{aligned}
\]
They are strictly decreasing and positive. Put
$s=38/65-e$, $c=b-e/4$ and $a=(1-c)/2$.
Use the partition $(a,a,c)$. Since $1-3s/2<c<a<1/2$,
neither completion applies. The only possible lengths are
$a$ and $c$.

For \eqref{univ:79} the digit sum satisfies
$p\le2(1-s)/3<2b$. Thus at most one copy among
$x,y,b$ may occur. At $\nu=a$, the complement of the
selected group has mass $v\ge s-a>z+w+j$. It contains
at least one of $x,y,b$, so $p\le2v-b$. This contradicts
$2a+b-1=e/4>0$. At $\nu=c$ all three large sizes are in
the complement, as $c<b$. Thus
\[
 p\le2v-2(x+y+b)+x,\qquad
 2(c+v)-1-p\ge 2c-1+2(x+y+b)-x=e/2>0.
\]
This proves failure with the first assignment alone.

For the converse put $q_0=28/65-6e$ and $h=28/65-5e$.
The following two lists of choices in \eqref{univ:79}
cover respectively $(0,b-e/2]$ and $[b,q_0]$.
As in Proposition~\ref{half:finite}, $Q$ denotes selection,
and a digit denotes multiplicity in the complementary sum.
\[
\begin{array}{c|llllll}
 1 &001102&00102Q&0011Q2&001Q20&001Q2Q&100QQ2\\ \hline
 2 &10Q101&Q0102Q&Q011Q2&Q01Q20&Q01Q2Q&Q10QQ2\\
   &1QQ101&QQ102Q&QQ11Q2&Q1QQ2Q&QQ1Q2Q&
\end{array}
\]
For each list let $(q_i,v_i,p_i)$ denote the successive choices
and write $m$ for their number. For $(L,R)=(0,b-e/2)$ and
$(b,q_0)$, respectively, substitution gives
\[
 \begin{gathered}
 p_i\le2/7,\qquad q_1\le L,\qquad
 q_{i+1}+v_i\le\min((1+p_i)/2,1-3p_i/2)\quad(i<m),\\
 R+v_m\le\min((1+p_m)/2,1-3p_m/2).
 \end{gathered}
\]
Each inequality reduces to affine inequalities in $e$.
It suffices to check $e=0,10^{-5}$, as in
\texttt{ref\_cut/partition\_sharp.py}.

For $q_0\le\nu\le h$ use \eqref{univ:80} with
$q=q_0$, $v=b+j$ and the subproduct consisting of $j$.
Then
\[
 v+j<1/4,\quad 3v+j<1/2,\quad s+h-j=1,\quad 6v+5j=1.
\]
Thus the unavailable lengths in $(0,1/2)$ lie in
\[
 (b-e/2,b)\cup(h,1/2).
\]
Apply Proposition~\ref{sameq:complete}, since $s>5/9$.
No three such lengths sum to one, as
$2b+1/2<1<2h+b-e/2$.
No two sum to $1/2$ or to a number in $(1-s,1/2)$, as
$2b<1-s$ and $h+b-e/2>1/2$. This proves the result.
\end{proof}

The theorem distinguishes the two assignment conditions on
individual auxiliary lists. A strict comparison of the
limiting infima would also require control of the optimal
odd decisions.

\subsection{Sharpness at the exponent one half}
\label{refcut:half}

\sectionopening{In this subsection, we determine the largest $s$ for which
the endpoint $\nu=1/2$ in Section~\ref{half:definition}
enlarges the class of auxiliary lists. We use the criterion
of Section~\ref{sameq:exact}.}

\begin{proposition}\label{refcut:halflimit}
The largest total of a list satisfying $\mathcal D_{1/2}$
and failing both original partition conditions is $13/22$.
Such lists also contain a nonempty open set of five sizes with
total arbitrarily close to $13/22$ from below.
\end{proposition}
\begin{proof}
As in Section~\ref{half:bounds}, at $\nu=1/2$ the assignment
\eqref{univ:80} requires $s\le13/22$. Conversely take the
five sizes
\[
 (209,176,143,100,22)/1100 .
\]
Use units of $1/1100$, so $s=650$. Four equal input parts
force $\nu=275$ under the original partition conditions,
by Lemma~\ref{univ:forced}. Then \eqref{univ:79} requires
\[
 237.5=s+275-687.5\le q\le275 .
\]
The possible sums $q$ and the restrictions on $p$ are
\[
 \begin{array}{c|c|c|c}
 q&\text{complement}&\text{required range}&\text{possible values}\\\hline
 243&209,176,22&264\le p\le836/3&p\le209+44=253\ \text{or}\ p\ge352\\
 265&209,176&220\le p\le880/3&p\le209\ \text{or}\ p\ge352
 \end{array}
\]
Thus neither selection works.

For $\mathcal D_{1/2}$ take $q=550$, $v=j=100$ at
$\nu=550$. Then $v+j<275$, $3v+j<550$,
$s+\nu-j=1100$ and $6v+5j=1100$. Hence the supplementary
assignment holds. For smaller inputs the following choices
in \eqref{univ:79} cover the indicated intervals, with the
notation of Proposition~\ref{half:finite}.
\[
\begin{array}{c|llll}
 [125,265] &100Q2&002QQ&01Q10&0Q111\\
           &0Q11Q&Q1010&10QQ2&\\\hline
 [280,440] &1Q0Q2&0Q2QQ&1QQ02&Q02QQ\\
           &Q1Q10&QQ111&QQ11Q&1QQQ2\\\hline
 [530,550) &QQQ22&&&
\end{array}
\]
This follows by substituting each digit sum and selected sum
in $[q,\min((1100+p)/2,1100-3p/2)-v]$.
Consequently the set $G$ in
Proposition~\ref{sameq:complete} is contained in
\[
 (0,125)\cup(265,280)\cup(440,530).
\]
Only the last two intervals meet $G_1$, and only the first two
meet $G_2$. Hence
\[
 \begin{aligned}
 G_1+G_1+G_1&\subset(0,1090)\cup(1145,\infty),\\
 G_1+G_1&\subset(530,\infty),\\
 G_2+G_2&\subset(0,405)\cup(530,\infty).
 \end{aligned}
\]
Since $1100-s=450$ and $\varepsilon=1$, the criterion of
Proposition~\ref{sameq:complete} holds.

The first assignment at $275$ still fails on a neighborhood,
by closedness. Decreasing each of the five sizes by a small
positive amount preserves $\mathcal D_{1/2}$ by
Proposition~\ref{half:extension}, giving the assertion
on open sets.
\end{proof}

\subsection{Two further exclusions and midpoint integration}
\label{refcut:sec}

\sectionopening{In this subsection, we use two further consequences of
Section~\ref{sameq:exact} and the midpoint inequality in
Section~\ref{fx:local} to improve Proposition~\ref{sameq:limits}.}

\begin{lemma}\label{refcut:gap}
In the notation of Lemma~\ref{sameq:three} put
\[
 J_2=(0,1/3)\setminus\mathcal I(D).
\]
For all three partition conditions one has
\[
 \begin{aligned}
 &(J_2+J_2)\cap J\cap(1-D,1/2)=\varnothing,\\
 &1/2\notin J+J\qquad(D>13/22).
 \end{aligned}
\]
\end{lemma}
\begin{proof}
In the first case suppose $a,b\in J_2$ and
$a+b\in J\cap(1-D,1/2)$. Use the three parts $1-a-b,a,b$.
We have
\[
 1/2<1-a-b<D,\qquad \max(a,b)<1/3<u(D).
\] The subset sums in $(0,1/2]$ are
$a,b,a+b$. All are below $u(D)$ and outside
$\mathcal I(D)$.

In the second case use $1/2,a,b$ for $a,b\in J$ with
$a+b=1/2$. Here
\[
 1/2+\max(a,b)=1-\min(a,b)<3D/2 .
\]
The two smaller parts are excluded as before.
At $1/2$ the supplementary condition is excluded by
Section~\ref{half:bounds}. The proof of
Lemma~\ref{sameq:three} now applies in both cases.
\end{proof}

\begin{lemma}\label{refcut:int}
In Lemma~\ref{fx:localbound} use an even integer $n$ in place
of $40$, $n/2\le k<n$, $r=kz/n$ and $w=(k+1/2)z/n$.
One may use the omission bound $A$ if a failure at
$(x,y,z,z)$ has $D\le s_0+z$ or if a failure at
$(x,y,z,r)$ has $D_k\le s_0+w$. Otherwise the contribution
from a fourth interval with $s_0+4r\ge H$ to the sum in
the minimum there may be replaced by
\[
 \frac{2(H-D_k)}{(2k+1)(H-s_0-w)(D_k-s_0-w)} .
\]
Here we permit both new exclusions of Lemma~\ref{refcut:gap}.
\end{lemma}
\begin{proof}
In the duplicate test one may omit a null face at $t_3=z$.
In the second test a retained triple requires all fourth sizes
through $(k+1)t_3/n$. On a positive length interval above
$w$ their total exceeds $s_0+w$, giving the first assertion.

Suppose the triple is retained and write $S=t_1+t_2+t_3$.
For $D_k=H$ the lower bound is zero. If $D_k<H$, set
\[
 F(t)=\frac{H-D_k}{t(H-S-t)(D_k-S-t)}\quad(0<t<D_k-S).
\]
This includes the factor $1/t$. Since
\[
 (\log F)^{\prime\prime}(t)=\frac1{t^2}+\frac1{(H-S-t)^2}+\frac1{(D_k-S-t)^2}>0,
\]
$F$ is convex. Put $m=(k+1/2)t_3/n\ge w$. By the midpoint
inequality and $S\ge s_0$,
\[
 \begin{aligned}
 \int_{kt_3/n}^{(k+1)t_3/n} F(t)\,dt
 &\ge \frac{t_3}{n}F(m)\\
 &\ge\frac{2(H-D_k)}
 {(2k+1)(H-s_0-w)(D_k-s_0-w)}.
 \end{aligned}
\]
Apply Fatou's lemma along any sequence of lower cutoffs
permitting retention, as in Lemma~\ref{fx:localbound}.
\end{proof}

\begin{proposition}\label{refcut:bounds}
For all three partition conditions, keeping
$S=4.696625$ and $U=.288676$ in the scalar comparison,
\[
\begin{gathered}
 .20227\le\xi\le.204117,\qquad
 K_{\rm fix}>6.423894671783678,\qquad K_{\rm var}>6.412407389971336,\\
 b(K_{\rm fix})>.642465605357286,\qquad
 b(K_{\rm var})>.641624696064808 .
\end{gathered}
\]
\end{proposition}
\begin{proof}
We specify the calculation in \texttt{ref\_cut/four\_ref.cpp}.
Use Section~\ref{fx:local} with $4096$ in place of $1024$,
$n=120$ in Lemma~\ref{refcut:int}, and the exclusions of
Lemmas~\ref{sameq:three} and~\ref{refcut:gap} included.
For the latter take the open intervals of $J_2$ in exactly
the same way as those of $J$. Compare interval sums with
$(1-D,1/2)\cap J$ or with $1/2$, respectively. The two
additional exclusions are used whenever $u(D)>1-D$ and
$D>13/22$, respectively. When $u(D)\le1-D$ the first
intersection is empty.

Start the second and third sizes at $.05$ and $.03$ and use
$Y\le\min(x,(1-X)/4)$. Sum in decreasing order of the third
size. Stopping on reaching the bound $H$ omits only
nonnegative terms. Use the same rounding down at scale
$10^{15}$ as in Section~\ref{fx:local}, replacing
$h^2/(YZ)$ by the midpoint bound
\[
 \int_y^Y\frac{du}{u}\int_z^Z\frac{dv}{v}
 \ge\frac{4h^2}{(y+Y)(z+Z)},\qquad Y-y=Z-z=h .
\]
In units $1/M$
of that section, $z$ is a multiple of $240$, so both $r$
and $w$ are integers and $r$ is even. All input sizes and
tested totals are even, so the new interval endpoints use
exact integer arithmetic. The numerator of the new fourth
summand is bounded by $2\cdot10^{15}M^2$. All divisions
of positive quantities are rounded down.

At $d=.204117$ use mesh $.00002$ for both inner sizes.
The following bounds hold,
\[
 \begin{gathered}10^{18}J_1(d)\ge140436676241328570,\\
 10^{18}\Lambda_1(d,d)\ge2436064246610000,\\
 10^{18}L(d)\le142854598184786649 .\end{gathered}
\]
Thus $J_1(d)+\Lambda_1(d,d)>L(d)$ and $P(d)=0$. The first-size bounds now follow as
in Proposition~\ref{sameq:limits}.

For integration use mesh $.00008$ in both inner sizes.
Split the outer integral at $\rho=.19998$ and $1/5$,
\[
 [1/8,\rho],\qquad [\rho,1/5],\qquad [1/5,d].
\]
On the first and third intervals take steps $.00025$,
shortening the last step in each case. Up to $1/5$, sum
$8(X-x)\Lambda_1(x,X)/(x+X)$ by the midpoint inequality.
Above $1/5$ divide each interval further into $256$
equal parts $[a,b]$ and use the lower sum
\[
 \sum_{[a,b]} \frac{8(b-a)}{a+b}
 \min\{L(b),J_1(a)+\Lambda_1(x,X)\}.
\]
The lower bounds on these three disjoint ranges, with
the last sum rounded down at each subdivision, are respectively
\[
 716278810988037,\qquad 1434812909801,\qquad 5789736554918809
\]
in units $10^{-18}$. Use only the first range at the fixed
cutoff. Add the constant-total lower bounds
$6.423178392972689978$ and $6.405899939792519912$ for the fixed and variable
cutoffs, respectively. The rational computations in
\texttt{ref\_cut/four\_verify.py} use the series in
Section~\ref{fx:outer}.
\end{proof}

\paperpart{Dependence on the fourth prime}
\section{A change of level at the fourth prime}
\label{stage:main}

\sectionopening{In this section, we reconsider triples in
$\mathcal E_3$ of Section~\ref{sub:actual-data}. We use the
freedom of omission in Section~\ref{bell:arb} to choose the
level at the fourth prime after fixing its size.}

The new level may be smaller than the preceding odd level.
We use Lemma~\ref{dl:grouping} and hence, by
Lemma~\ref{univ:forced}, either partition condition of
Section~\ref{univ:test}. All triples outside $\mathcal E_3$
keep their previous continuations.

\subsection{A sufficient condition for constant continuation}
\label{stage:coverage}
\sectionopening{In this subsection, we reduce the inequalities
of Section~\ref{opt:admissible} for all subsequent primes to
a covering by intervals determined by four prime factors.}

Write $S=X+Y+Z$, $s=S+t$, where $X\ge Y\ge Z\ge t>0$.
For $A\subseteq\{1,2,3,4\}$ let
\[
 (x_1,x_2,x_3,x_4)=(X,Y,Z,t),\qquad
 q=\sum_{i\in A}x_i,\qquad p=\sum_{i\notin A}e_i x_i,
 \qquad e_i\in\{0,1,2\}.
\]
Put $a(d)=\min(1/6,1-3d/2)$.

\begin{lemma}\label{stage:insert}
Suppose $d>s$. The constant level $d$ from the fourth
prime onwards is admissible if $d=1/2$, or if
\[
 4/7\le d\le H,\qquad
 [a(d),1/3]\subseteq
 \bigcup_{\substack{A,(e_i)\\ 2d-1\le p\le 2(1-d)/3}}
 [q,q+d-s].
\]
\end{lemma}
\begin{proof}
For a retained extension of total $s'\le d$, only $s'>1/2$
requires proof. Fix
\[
 \nu\in[a(s'),1/3]\subseteq[a(d),1/3] .
\]

Choose $A,(e_i)$ as above. With $v=s-q$ we have
\[
 q\le\nu,\quad \nu+v\le d,\qquad
 2d-1\le p\le 2(1-d)/3\le 2/7.
\]
Suppose these inequalities hold after several insertions and
put $\sigma=q+v$. The next exponent $u$ satisfies
$\sigma+2u\le d$ by the current or preceding odd test.
Use the new sums
\[
 (q',v',p')=
 \begin{cases}
 (q+u,v,p),& q+u\le\nu,\\
 (q,v+u,p),& q+u>\nu.
 \end{cases}
\]
In the second case the new digit is zero and
\[
 \nu+v'=\nu+\sigma+u-q<\sigma+2u\le d .
\]

Thus the inequalities persist by induction, giving
\eqref{opt:assignment}.
\end{proof}

For $0<a\le t\le b\le Z$ write $q_t,p_t$ for the corresponding
sums. Uniformly on $[a,b]$,
\[
 q_t\le q_b,\qquad S+t-q_t\le S+b-q_b,\qquad p_a\le p_t\le p_b .
\]
Hence one may use the interval $[q_b,q_b+d-S-b]$ whenever
\[
 d\le d_q:=\max_{(e_i)}\min\{(1+p_a)/2,1-3p_b/2\}.
\]
Among the values $d_q\ge4/7$ exceeding $S+b$, take the
largest satisfying the covering of Lemma~\ref{stage:insert}.
If none qualifies, take $1/2$ when $S+b<1/2$. If neither
choice is possible for some interval, omit the triple.

\subsection{The odd value on a box}\label{stage:odd}
\sectionopening{In this subsection, we compare the fourth
levels of Section~\ref{stage:coverage} with the constant
level $H$ in the odd recurrence of Section~\ref{sub:actual-constant}.}

Let $(X,Y,Z)$ be the upper corner of a box of ordered triples
in $\mathcal E_3$. Suppose
\[
 S=X+Y+Z,\qquad S+2Z<H,\qquad
 \inf_{0<t\le Z}\{d(t)-S-t\}>0,
\]
where $d(t)\le H$ is admissible from the fourth prime onwards.
We take $d(t)$ constant on each interval of a finite rational
subdivision of $(0,Z]$, including the interval adjacent to zero. Retain the triple at level $H$.
Deletion of the fourth prime gives its admissibility.

\begin{lemma}\label{stage:oddlemma}
The limiting upper coefficient decreases by at least
$4V$ per unit of $d\omega_3$ on this box, where
\begin{align*}
 V&=\frac1Z\bar f\left(\frac{H-S}Z\right)-\int_0^Z E(t)\,\frac{dt}t,\\
 E(t)&=\int_{d(t)}^H
 \frac{D_0((\lambda-S-t)/t)}{(\lambda-S-t)^2}\,d\lambda,
 \qquad D_0(r)=-r^2\bar F'(r).
\end{align*}
Here $\bar F(r)=1/r$ on $0<r<1$.
\end{lemma}

\begin{proof}
Put
\[
 W_\lambda(t)=\frac1t\bar F\left(\frac{\lambda-S-t}{t}\right).
\]
If $0<\lambda-S-t<t$, every fifth size above $\lambda-S-t$
is omitted. Reducing the cutoff to $\lambda-S-t$ then gives
$W_\lambda(t)=1/(\lambda-S-t)$ by Lemma~\ref{lem:actual-constant}.
For all $\lambda\in[d(t),H]$,
\[
 -\partial_\lambda W_\lambda(t)=
 \frac{D_0((\lambda-S-t)/t)}{(\lambda-S-t)^2},
 \qquad W_{d(t)}(t)-W_H(t)=E(t).
\]
In the difference of the two odd recurrences the leading terms
cancel. Lemma~\ref{lem:actual-constant} and dominated convergence
give $V$ for the limiting odd value divided by $2e^\gamma$.
Indeed the fourth residuals are bounded below, and near zero
the Dickman estimate of Lemma~\ref{sc:tail} gives an integrable
bound for the difference.

For $(x,y,z)$ in the box put $D(t)=d(t)-(S-x-y-z)$. Then
\[
 D(t)-x-y-z-t=d(t)-S-t\qquad (0<t\le z).
\]
Admissibility persists by decreasing the first three sizes.
The fourth terms on $(z,Z]$ disappear. The resulting normalized
odd value is therefore
\[
 V+\int_z^Z W_{d(t)}(t)\,\frac{dt}{t}\ge V .
\]
The sign at depth three and the factor
$2e^{-\gamma}\cdot2e^\gamma=4$ give the assertion.
\end{proof}

\subsection{Directed evaluation}\label{stage:numerical}
\sectionopening{In this subsection, we obtain a lower sum for
the decrease in Section~\ref{stage:odd}. We first exclude every
box on which the rule in Section~\ref{sub:actual-data} might
retain a triple.}

Use boxes of side $1/m$ with
\[
 (X,Y,Z)=(i,j,k)/m,\qquad i>j>k\ge1,\quad
 X\le\rho,\qquad X+Y+3Z<H.
\]
For the cube and the left sides of the square inequalities take
the lower endpoints. Bound each candidate level from above using
the upper endpoints for increasing functions and the lower
endpoints for decreasing functions. In the additional lower
choice require intersection with the prescribed range of sums.
For the higher choice the range of $p$ must meet
$(.23554,.25482)$ by the strict level inequality.
Omitting $e$ enlarges the possible set of retained triples.
Discard the box if any retention remains possible.

On $0<t\le Z/32$ take $d=(1+X)/2$. Give $X$ digit one
and keep it in the complement. For $0\le\nu\le1/3$ the remaining bounds
$\nu$ and $d-X-\nu$ are nonnegative, since $d-X>1/3$.
Moreover
\[
 \begin{gathered}
 X+2Y\le d,\qquad X+Y+2Z<d,\qquad S+2t<d,\\
 d-S\ge 1/2-H/3-X/6-2Y/3>1/8.
 \end{gathered}
\]
For the second inequality use
$X+Y+2Z<(X+Y+2H)/3$. Successive insertion is therefore
possible, including all later factors by the odd tests.
The digit condition needed in \eqref{opt:assignment} follows
from $1-3X/2\ge d$. Since $Z<H/5=1/8$, the smallest
argument of $D_0$ is greater than $31$ here, and
$d-S-t> .12$. Thus the contribution to the integral of
$E(t)$ is less than
\[
 \frac{2H}{(.12)^2}\sum_{n\ge29}\frac1{n!}
 \log\frac{n+4}{n+3}<10^{-12}.
\]
Indeed use $D_0(r)\le2/\lfloor r-2\rfloor!$ and group
by $n=\lfloor(8t)^{-1}-3\rfloor$.

For a positive integer $J$ divisible by $32$ take the intervals
$[a,b]=[(l-1)Z/J,lZ/J]$, $J/32<l\le J$, and the levels in
Section~\ref{stage:coverage}. Monotonicity of $D_0$ gives
\[
 \int_a^b E(t)\frac{dt}t\le
 \frac{D_0((d-S-b)/b)(H-d)}
 {(l-1)(d-S-b)(H-S-b)}.
\]
Indeed $\log(b/a)\le1/(l-1)$ and we may use $t=b$ at each
$\lambda$ before integrating the reciprocal square.
For $D_0$ use the upper table of Lemma~\ref{sc:delay}
with step $2^{-15}$ and outward rounding in units of $10^{-8}$.

The first term in $V$ is at least
\[
 \frac{2g}{r^2}\left(1+\frac{g^2}{3r^2}\right),
 \qquad g=H-S-2Z,\qquad r=H-S,
\]
by the first two terms of the positive series for
$\log(1+g/Z)=2\operatorname{arctanh}(g/r)$.
Indeed $g<2Z$ on the retained boxes for the computation,
by the singleton exclusion. Round this term down and all
subtracted terms up at scale $10^{12}$. If the resulting
estimate $v$ is positive, use this continuation on the
entire box. Otherwise keep the original omission.
The contribution in units of $10^{-18}$ is bounded below by
$\lfloor4\cdot10^{18}v/(ijk)\rfloor$ on the boxes used.

All selection tests use integer units of $1/(8mJ)$.
The interval computation maximizes first over assignments
with specified positive positions and then over all subsets
of the complement of the first group. Sorting the intervals
by left endpoint and extending their union from $a(d)$ tests
the covering condition. For $m\le16000$ and $J\le512$ the
selection expressions are bounded in absolute value by
$24(8mJ)<2^{31}$. In the level integral the numerator is
at most $10^{12}(8mJ)^2$. In the leading term one cancels
$8J$ from the sizes first, so that the numerator is below
$8\cdot10^{12}m^4$. The products and sums use signed
$128$-bit arithmetic.

\begin{proposition}\label{stage:gain}
In either partition class and in the interval class of
Lemma~\ref{dl:grouping}, the new third choices alone decrease
the limiting upper coefficient by at least $.002308500643449280$.
\end{proposition}
\begin{proof}
For $(m,J)=(2400,64)$ use \texttt{direct/stage.cpp}.
The preceding estimates give $143376$ boxes with certified
omission, $36991$ with positive lower bound, and the sum
$2308500643449280$. For each fixed pair of meshes the
decisions are finite unions of rational polyhedra followed
by constant continuations, with positive residuals on
the common compact part. Apply Section~\ref{dl:transfer},
Lemma~\ref{dl:grouping} and the integer realization in
Theorem~\ref{bell:limit}. None of the added branches
has first size above $\rho$.
\end{proof}

\section{A refinement of continuation after third omission}
\label{sc:stage}
\sectionopening{In this section, we refine the construction of
Section~\ref{stage:main} for $t>Z/32$. We assign a separate
upper bound to each first group and integrate the resulting
estimate on each triple box.}

\subsection{Individual bounds for the first groups}\label{sc:groups}
\sectionopening{In this subsection, we replace the common bound of
Section~\ref{stage:coverage} by bounds $d_A$ indexed by the
first group $A$. We determine the largest level allowed by the
resulting interval covering.}

Fix the upper triple $(X,Y,Z)$, $S=X+Y+Z$, $H=5/8$, and
$a\le t\le b$ with $0<a<b\le Z$. Write $s=S+b$.
For a subset $A$ of the four positions let $q_A$ denote the sum
of its sizes at $b$. For digits on the complement let $p_u$
be the digit sum evaluated at $t=u$. Define
\[
 d_A=\max_{\substack{\text{digits }0,1,2\\ p_b\le2/7}}
       \min\{(1+p_a)/2,1-3p_b/2\},\qquad
 I_A=[q_A,q_A+d_A-s] .
\]
In particular $d_A\le H$. Use $a_0(d)=\min(1/6,1-3d/2)$.

\begin{lemma}\label{sc:groupcover}
A common continuation at any $d>\max(1/2,s)$ is permissible if
\[
 [a_0(d),1/3]\ \subseteq\ \bigcup_{A:\,d_A\ge d} I_A .
\]
The level $1/2$ may also be used if $s<1/2$.
\end{lemma}
\begin{proof}
Fix $t\in[a,b]$ and a retained extension of total $s'\le d$.
If $s'\le1/2$, no assignment is required. Otherwise the needed
input exponents satisfy
$a_0(s')\le\nu\le1/3$, hence $a_0(d)\le\nu$.
Choose $A$ with $d_A\ge d$ and $\nu\in I_A$, using digits
attaining $d_A$. For the first four positions at $t$, the actual
first sum $q$, complement $v$ and digit sum $p$ satisfy
\[
 q\le q_A\le\nu,\qquad \nu+v\le\nu+s-q_A\le d_A,\qquad
 2d_A-1\le p\le\min\{2/7,2(1-d_A)/3\}.
\]
Indeed both $q$ and $v$ are nondecreasing as $t$ increases.

At any additional size $u$ let $\sigma$ be the sum of preceding
sizes. Retention and ordering give $\sigma+2u\le d$. If
$q+u\le\nu$, put $u$ in the first group. The complement and
its digit sum remain unchanged. Otherwise give $u$ digit zero
in the complement. Then
\[
 \nu+\sigma+u-q<\sigma+2u\le d\le d_A .
\]
Thus $q\le\nu$, $\nu+v\le d_A$ and the two digit bounds persist
at each insertion. These inequalities imply
\eqref{opt:assignment} and the assertion follows from
Lemma~\ref{dl:grouping}. The explicit condition $p_b\le2/7$
also permits $d_A<4/7$.
\end{proof}

\begin{lemma}\label{sc:groupchain}
Keep the groups with $q_A\le1/3$ and
$d_A>\max(1/2,s)$. Order them by nondecreasing left endpoint
$q_i$ and write $r_i=q_i+d_i-s$ for the right endpoint.
Set
\[
 b_i=\begin{cases}2(1-q_i)/3,&q_i\le1/6,\\0,&q_i>1/6,\end{cases}
 \qquad
 c_i=\min\left(d_i,\max\left(\{b_i\}\cup
        \{c_j:j<i,\ r_j\ge q_i\}\right)\right).
\]
The largest level satisfying Lemma~\ref{sc:groupcover} above
$\max(1/2,s)$ is the largest $c_i$ above that threshold for
which $r_i\ge1/3$, if any.
\end{lemma}
\begin{proof}
For $d>\max(1/2,s)$ we have $b_i\ge d$ if and only if
$q_i\le a_0(d)$. Thus
\[
 c_i\ge d\iff d_i\ge d\quad\text{and}\quad
 \left(q_i\le a_0(d)\ \text{or}\
 \exists j<i\ \text{with}\ c_j\ge d,\ r_j\ge q_i\right).
\]
By induction this is equivalent to the existence of a chain
$i_1<\cdots<i_h=i$ with
\[
 q_{i_1}\le a_0(d),\qquad \min_\ell d_{i_\ell}\ge d,
 \qquad q_{i_{\ell+1}}\le r_{i_\ell}\quad(\ell<h).
\]
Such a chain covers $[a_0(d),1/3]$ if $r_i\ge1/3$.
Conversely, from any covering retain successive intervals
extending the right endpoint of the component containing
$a_0(d)$. This gives the required chain.
\end{proof}

\subsection{Estimates inside each interval and each box}
\label{sc:inside}
\sectionopening{In this subsection, we bound the integral of
$E(t)$ in Lemma~\ref{stage:oddlemma} by the trapezoidal rule.
We then integrate the positive part of a linear lower bound
over each box of Section~\ref{stage:numerical}.}

\begin{lemma}\label{sc:trapezoid}
Subdivide the level interval $[d,H]$ arbitrarily. For one part
$[L,U]$, the corresponding contribution to
$\int_a^b E(t)\,dt/t$ is at most
\[
 D_0((L-S-b)/b)\frac{(U-L)(b-a)}2
 \sum_{t\in\{a,b\}}\frac1{t(L-S-t)(U-S-t)}.
\]
\end{lemma}
\begin{proof}
By monotonicity we may replace $D_0((\lambda-S-t)/t)$ by
$D_0((L-S-b)/b)$. Now
\[
 \int_L^U\frac{d\lambda}{t(\lambda-S-t)^2}
 =(U-L)g(t),\qquad g(t)=\frac1{t(L-S-t)(U-S-t)}.
\]
Logarithmic convexity follows from
\[
 (\log g)''=\frac1{t^2}+\frac1{(L-S-t)^2}+\frac1{(U-S-t)^2}>0 .
\]
The trapezoidal inequality gives
\[
 \int_a^bg(t)\,dt\le(b-a)(g(a)+g(b))/2 .
\]
\end{proof}

\begin{lemma}\label{sc:boxlinear}
Let $i>j>k$ denote the three upper indices in a box of
Section~\ref{stage:numerical}. Suppose the entire box passes the
original omission test and every required fourth continuation
has been certified. Let $v$ be any rational lower bound on $V$
in Lemma~\ref{stage:oddlemma} and let
\[
 0<\delta\le\frac{1}{mZ(H-S-Z)} .
\]
The decrease in the root coefficient can be taken at least
\[
 \frac4{ijk}\begin{cases}
 v+\delta/2,&v\ge0,\\
 (v+\delta)^2/(2\delta),&-\delta<v<0,\\
 0,&v\le-\delta .
 \end{cases}
\]
\end{lemma}
\begin{proof}
At $(x,y,z)$ in the box keep the shifted levels of
Lemma~\ref{stage:oddlemma}. The fourth integral discarded on
reducing $Z$ to $z$ contributes at least
\[
 \int_z^Z
  \bar F\left(\frac{d(t)-S-t}{t}\right)\frac{dt}{t^2}
 \ \ge\ \int_z^Z\frac{dt}{t(H-S-t)}
 \ \ge\ \frac{Z-z}{Z(H-S-Z)}
\]
to the normalized odd value. Here $s\bar F(s)\ge1$ for $s>0$,
and $t(H-S-t)$ is increasing up to $Z$ since $H-S>2Z$.
The comparison is also valid first at finite cutoff and then in
the limit, as $z$ is bounded away from zero. Thus at the actual
triple the normalized odd value is at least $v+\delta m(Z-z)$.
Retain the part of the box where this expression is positive.
For rational $\delta$ this imposes a rational linear inequality.
Since $i>j>k$, the box is ordered. With $u=m(Z-z)$ and
$d\omega_3\ge dx\,dy\,dz/(XYZ)$ the decrease is at least
\[
 \frac4{ijk}\int_0^1[v+\delta u]_+\,du
 =\frac4{ijk}\frac{[v+\delta]_+^2-[v]_+^2}{2\delta}.
\]
\end{proof}

\subsection{Comparison of the two lower sums}\label{sc:stagereplay}
\sectionopening{In this subsection, we compare the lower sums of
Section~\ref{stage:numerical} with those obtained from
Lemmas~\ref{sc:groupchain}, \ref{sc:trapezoid} and~\ref{sc:boxlinear}
on the same two meshes.}

Use \texttt{sievecheck/stage\_ref.cpp}, with arguments
$m,J,3,4$. The third argument includes the subinterval in
Lemma~\ref{sc:boxlinear}. The fourth gives the number of
equal parts of $[d,H]$ for Lemma~\ref{sc:trapezoid}.

\begin{proposition}\label{sc:stagecalc}
The two calculations give the following lower sums for the
decrease after third omission in units of $10^{-18}$.
\[
\begin{array}{c|r|r|r|r}
 (m,J)&\text{omitted}&\text{positive}&
 \text{original sum}&\text{refined sum}\\\hline
 (1000,64)&6997&3107&1223706106397938&2249837566873320\\
 (1200,64)&13635&6056&1487106751116322&2633529338554925
\end{array}
\]
Here the count of positive terms refers to the refined sum.
\end{proposition}
\begin{proof}
\proofstep{Choice of level}
For $i>j>k\ge1$ apply the tests of Section~\ref{stage:numerical}.
On each fourth interval consider the $4^4$ choices
\[
 (\alpha_1,\ldots,\alpha_4)\in\{\ast,0,1,2\}^4,
 \qquad A=\{j:\alpha_j=\ast\}.
\]
Maximize over the complementary digits to obtain $d_A$.
Apply Lemma~\ref{sc:groupchain}, leaving the box unchanged
if no permissible level exceeds $S+b$.

\proofstep{Subdivision}
At scale $N=24mJ$ the fourth endpoints are multiples of $24$.
Each $Nd_A$ is a multiple of $12$ and $Nb_i$ is a multiple
of $16$. Hence all selected levels and $NH$ admit exact
quarter subdivision in these units.
Use the same derivative table, leading term and small fourth
interval as in Section~\ref{stage:numerical}.
Take $A=10^{12}$ and round each of the two endpoint terms in
Lemma~\ref{sc:trapezoid} upwards at scale $A$.
In integer coordinates its numerator is at most $AN^3$
and its denominator at most $2N^3$, since conversion to
real units contributes a factor $N$. Both fit in signed
128-bit arithmetic for $m\le16000$ and $J\le512$.
Each term after division is at most $AN+1$, using
$(b-a)/a\le1$ and $(U-L)/(U-S-t)\le1$.

Let $u=Av$ be the lower estimate after these subtractions,
including one unit for the small fourth interval. With
$R=m(H-S)$ take
\[
 D=\left\lfloor\frac{Am}{k(R-k)}\right\rfloor,\qquad
 \delta=D/A .
\]
If $u\le-D$ one need not continue. Otherwise the value in
Lemma~\ref{sc:boxlinear} before multiplication by $4/(ijk)$,
rounded down at scale $A$, is
\[
 \begin{cases}
 u+\lfloor D/2\rfloor,&u\ge0,\\
 \lfloor (u+D)^2/(2D)\rfloor,&-D<u<0.
 \end{cases}
\]
The original singleton exclusion gives $k>m/15$ and $R>2k$,
so $D<A$. The leading term is less than $8A$, hence the
positive values and the squared numerator fit in the stated
integer types. Multiply by $4\cdot10^6/(ijk)$ and round
down again, summing in signed 128-bit arithmetic.
The earlier sum in the table uses arguments $m,J,0,0$.
For this check each trial value of $d$ is tested by starting
at $1/3$ and extending the covered interval to the left until
it reaches $a_0(d)$ or no further extension is possible.
\end{proof}

The two estimates in each comparison concern the same set of
third omissions. Only one of them may be used in a subtraction.

\subsection{A further use of the first two sizes}\label{sc:stagexy}
\sectionopening{In this subsection, we strengthen
Lemma~\ref{sc:boxlinear} by averaging over the first two sizes.
The sums of Section~\ref{sc:stagereplay} do not use this refinement.}

Write $\Delta_1=X-x$, $\Delta_2=Y-y$,
$\Delta_3=Z-z$, $(X_1,X_2,X_3)=(X,Y,Z)$ and
\[
 \epsilon=\frac12\sum_{i:\,X_i>1/7}\Delta_i,\qquad
 C=\Delta_1+\Delta_2+\Delta_3-\epsilon,\qquad
 n=\#\{i:X_i>1/7\}.
\]
Since $Z<1/8$, $\epsilon$ depends only on $x,y$ and
$0\le\epsilon\le1/m$.

\begin{lemma}\label{sc:stagexylem}
Assume the hypotheses of Lemma~\ref{sc:boxlinear}. Whenever
$d(t)>1/2$, require the assignments of Lemma~\ref{sc:groupcover}
or, for $0<t\le Z/32$, the assignment of
Section~\ref{stage:numerical} with digit one on $X$.
Use constant continuation from four at $d(t)-C$ instead of
$d(t)-(S-x-y-z)$. Put $r=H-S$, $L=(r+1/m)/4$, $w_0=Z-1/m$ and
\[
 B=\frac1{w_0}
  \left[\frac1{r+1/m-w_0}-\frac1{r+1/m-L}\right]_+ .
\]
In the conclusion of Lemma~\ref{sc:boxlinear} one may replace
$v$ by $v+Bn/(4m)$.
\end{lemma}
\begin{proof}
The change is permissible without an assignment if $d(t)-C\le1/2$.
Otherwise, at each required exponent use the first four roles at
the corner, available by $a_0(d(t)-C)\ge a_0(d(t))$.
Let $D\ge d(t)$ denote their bound on $\nu+v_{\rm comp}$, where
$v_{\rm comp}$ is the complement mass. Thus $D=d_A$ in
Lemma~\ref{sc:groupcover}, or $D=d(t)$ in the small fourth
interval of Section~\ref{stage:numerical}. Write $p,p'$ for
the corner and actual digit sums. Since $p\le2/7$, an upper
coordinate above $1/7$ cannot have digit two. Consequently
\[
 0\le b=(p-p')/2\le C .
\]
The complement mass decreases by at least $b$, whereas the first
sum can only decrease. We therefore have
\[
 \nu+v_{\rm comp}'\le D-b,\qquad
 2(D-b)-1\le p'\le\min(2/7,2(1-D+b)/3).
\]
Apply the insertion proof with $D-b\ge d(t)-C$.

The fourth residual at the actual triple increases from
$R_t=d(t)-S-t$ at the corner to $R_t+\epsilon$. Hence the
even value cannot increase. For $L\le t\le w_0$ both residuals
divided by $t$ are at most three. In units of $2e^\gamma$ the
even value therefore decreases by
\[
 \frac1{R_t}-\frac1{R_t+\epsilon}
 \ge \frac{\epsilon}{(r+1/m-t)^2}.
\]
For $L<w_0$ the increase in the odd value is at least
\[
 \epsilon\int_L^{w_0}\frac{dt}{t(r+1/m-t)^2}
 \ge B\epsilon .
\]
For $L\ge w_0$ we have $B=0$. Put $a_z=v+\delta m(Z-z)$
and retain the region $a_z+B\epsilon>0$. At fixed $z$,
\[
 m^2\iint [a_z+B\epsilon]_+\,dx\,dy
 \ge [a_z+B\mathbb E\epsilon]_+
 = [a_z+Bn/(4m)]_+ .
\]
The result follows by integration as in Lemma~\ref{sc:boxlinear}.
\end{proof}

For integer implementation put $R=m(H-S)$, $k=mZ$.
The extra term in the averaged lower estimate is
\[
 \frac{Bn}{4m}=
 \frac{mn[4k-R-5]_+}{12(k-1)(R-k+2)(R+1)}.
\]
The retaining condition still uses the pointwise linear
function with $B\epsilon$.

\subsection{A larger mean increase of the fourth residual}
\label{prod29:mean}

\sectionopening{In this subsection, we show that at most two
copies of the first three sizes occur in the digit sum. This
improves the mean estimate of Section~\ref{sc:stagexy}.}

Assume the hypotheses and retain the notation of Lemma~\ref{sc:stagexylem}.

\begin{lemma}\label{prod29:stage}
In Lemma~\ref{sc:boxlinear} one may replace $v$ by
\[
 v+\frac{B c_n}{m},
 \qquad c_0=\frac13,\qquad c_1=\frac5{12},
 \qquad c_2=\frac{23}{36}.
\]
\end{lemma}
\begin{proof}
Write $X_1=X$, $X_2=Y$, $X_3=Z$. The singleton exclusion gives
$X+Y+3Z>(1+X)/2$. Hence
\[
 Y+2Z\ge\frac34(Y+3Z)>\frac38(1-X)>2/7 .
\]
In particular any allowed digit sum uses at most two copies of
the first three coordinates, since each digit is at most two.
Among two such copies at least one has $X_i\le1/7$. The set
of these smaller coordinates always contains $Z$. Put
\[
 M=\max_i\Delta_i,\quad M_0=\max_{i:\,X_i\le1/7}\Delta_i,\quad
 \epsilon'=\min\left\{\frac1m,
      \sum_{i=1}^3\Delta_i-\frac{M+M_0}{2}\right\}.
\]
The digit sum decreases by at most $M+M_0$. Use
$C'=\sum_i\Delta_i-\epsilon'$ in place of $C$.
Then $(p-p')/2\le C'$ and $0\le\epsilon'\le1/m$.
The proof of Lemma~\ref{sc:stagexylem} applies with the same
$B$ and pointwise increase at least $B\epsilon'$.

At fixed $z$ the uniform mean of $m\epsilon'$ over $x,y$
is smallest when $\Delta_3=0$. Indeed either maximum can
increase by at most the increase of $\Delta_3$. Write
$U=m\Delta_1$, $V=m\Delta_2$ as independent uniform
variables on $[0,1]$. At $\Delta_3=0$, if $n=0$ the mean
is $\mathbb E\min(U,V)=1/3$. If $n=1$, the upper coordinate
above $1/7$ is $X$, so the mean equals
\[
 \mathbb E\left(U+V-\frac{\max(U,V)+V}{2}\right)
 =\frac5{12}.
\]
The expression is at most one in both cases. For $n=2$
the mean before truncation is
\[
 \mathbb E(U+V-\max(U,V)/2)=2/3 .
\]
The excess over one
has integral
\[
 2\int_{2/3}^1\int_{1-v/2}^v
  (u+v/2-1)\,du\,dv=\frac1{36}.
\]
Thus the truncated mean is at least $23/36$.
Retain the part where
$v+\delta m(Z-z)+B\epsilon'>0$. As in
Lemma~\ref{sc:stagexylem}, apply convexity of the positive
part at each $z$ and integrate the linear lower bound in
$Z-z$. This gives the stated improvement.
\end{proof}

\subsection{A separate improvement over the interval conditions}
\label{refcut:group}

\sectionopening{In this subsection, we exhibit triples that the
interval conditions of Section~\ref{opt:admissible} force us to
omit but that either partition condition of Section~\ref{univ:test}
allows us to retain. We use no input exponent equal to $1/2$.}

\begin{proposition}\label{refcut:groupscore}
At first cutoff $\rho=.19998$ or with variable first cutoff,
the normalized infimum with arbitrary odd omissions under
either original partition condition is smaller than the
corresponding interval infimum by at least
\[
 \Delta_{\rm part}=.000043651268286845.
\]
This decrease may also be subtracted directly from any
limiting upper coefficient whose decisions on first sizes
through $\rho$ retain these first terms and use the interval
conditions, provided any further decisions are already
admissible under the target partition condition.
\end{proposition}

\begin{proof}
\proofstep{Necessary omission}
Take triples in boxes of side $1/m$ and upper ends
$(X,Y,Z)=(i,j,k)/m$ with $i>j>k\ge1$, $X\le\rho$ and
$X+Y+3Z<H$. Write $(x,y,z)$ for the lower corner.
Require
\[
 s=x+y+2z>1/2,\qquad a(s)=\min(1/6,1-3s/2).
\]
On the list $(x,y,z,z)$ use every selection of sum $q$
and every digit sum $p$ in the complement, and keep the
interval
\[
 [q,q+\min((1+p)/2,1-3p/2)-s]\qquad(p\le2/7)
\]
when nonempty. Use the box only if the union fails to
cover $[a(s),1/3]$. This is an exact test of
\eqref{opt:assignment} at the lower corner. By decrease and
\eqref{bell:dup} every such triple must be omitted under
either interval condition. In particular the boxes are
disjoint from the triples retained by
Lemma~\ref{sc:groupcover}, including its applications
to smaller sizes on a box. They are also disjoint from
the changes on first sizes above $\rho$.

\proofstep{Choice of fourth level}
At the upper corner apply Lemma~\ref{refcut:valid} with
the fourth position only, forbidding the endpoint $1/2$
as an input exponent. Thus only \eqref{univ:79} is used.
Take the small fourth interval and the subdivision into
intervals $[a,b]$ from Section~\ref{stage:numerical}
with parameter $J$. For clarity, in the present calculation
the unit of size is $1/N_0$ where $N_0=24mJ$.
Use $14$ bisections as in Section~\ref{refcut:calculation},
with $N_0$ in place of $M$ and with the same choice of
auxiliary total $D$ there. If a fourth level is at most
$X+Y+Z+b$, discard the box.

\proofstep{Lower sum at the upper corner}
Put $R=H-X-Y-Z$, $g=\min(R-2Z,2Z)$ and $r=2Z+g$.
By monotonicity of $\bar f$ and its formula up to four,
\[
 \frac1Z\bar f(R/Z)\ge \frac1r\log\frac{r-Z}{Z}
 \ge\frac{2g}{r^2}+\frac{2g^3}{3r^4}.
\]
Round this expression down in units of $10^{-12}$
and subtract one unit for the smallest fourth interval.
Apply Lemma~\ref{sc:trapezoid} with four equal level
subintervals, rounding their internal endpoints down to
units $1/N_0$. Use the derivative table of
Section~\ref{stage:numerical}. Round each endpoint
contribution up in units of $10^{-12}$ before subtraction.

\proofstep{Integration over the box}
We use the averaging of Lemmas~\ref{sc:boxlinear}
and~\ref{prod29:stage}. To check its use with partition
conditions, put $X_1=X$, $X_2=Y$, $X_3=Z$, and let
$\delta_i$ denote the reductions of the three sizes from
their upper values. Here
\[
 Y+2Z>1/2-X>2/7
\]
by the required lower total. Thus every digit sum in
Lemma~\ref{refcut:valid} uses at most two copies of these
three sizes. If two occur, at least one is at most $1/7$.
Write
\[
 C=\max\left\{\sum_i\delta_i-1/m,\,
      (\max_i\delta_i+\max_{X_i\le1/7}\delta_i)/2\right\}.
\]
The constant continuation from four may be reduced from
$d$ to $d-C$. Indeed the same completions work, and
for each exponent used in any assignment the selected
sum does not increase. If its digit sum decreases by
$2b'$, the complementary mass decreases by at least $b'$,
where $b'\le C$. Replace $c$ by $c-b'\ge d-C$
in the insertion argument of Lemma~\ref{refcut:valid}.
The same argument works on the smallest fourth interval.
If $d-C\le1/2$, only the total restriction is required.
The residual increases by $\sum_i\delta_i-C$ as in
Lemma~\ref{prod29:stage}. The estimate for the fourth
integral on the discarded part when reducing $Z$ applies
without change, since $R>2Z$.

For completeness put $R_0=mR$, $A=10^{12}$,
$n=\#\{i:X_i>1/7\}$ and $(c_0,c_1,c_2)=(12,15,23)$.
Add to the integer lower estimate the quantity
\[
 \left\lfloor
 \frac{A m c_n(4k-R_0-5)_+}
 {108(k-1)(R_0-k+2)(R_0+1)}
 \right\rfloor .
\]
With $D'=\lfloor Am/(k(R_0-k))\rfloor$, replace the result
$u$ by the integer
\[
 v=\begin{cases}
 u+\lfloor D'/2\rfloor,&u\ge0,\\
 \lfloor(u+D')^2/(2D')\rfloor,&-D'<u<0,\\
 0,&u\le-D'.
 \end{cases}
\]
For $v>0$ use the contribution
\[
 \left\lfloor\frac{4\cdot10^6 v}{ijk}\right\rfloor
\]
in units $10^{-18}$ by Lemma~\ref{stage:oddlemma}.
The two changes of sign before the decision at three
preserve its increase in the first odd value. The first
terms on the indicated boxes may be retained throughout,
as in Theorem~\ref{refcut:strictlimit}.

The program \texttt{ref\_cut/group.cpp} gives the following
results. The middle columns count the boxes failing the
interval test at the lower corner and the boxes giving
a positive lower bound, respectively.
\[
 \begin{array}{c|r|r|r}
 (m,J)&\text{failure}&\text{positive}&10^{18}\text{ times the decrease}\\\hline
 (2000,128)&8441&547&6828052037772\\
 (4000,192)&86519&8304&21958649661591\\
 (8000,256)&778735&86686&34585845886756\\
 (16000,512)&6588957&795345&43651268286845
 \end{array}
\]
The independent program \texttt{ref\_cut/lowercheck.cpp}
recovers all four counts in the second column. It computes
the complementary mass $v$ directly and extends the union
from $1/3$ to the left using right endpoints
$\min((1+p)/2,1-3p/2)-v$. It may skip all boxes with
$x+y+3z\le(1+x)/2$, since placing $x$ in the complement
with digit one then suffices by successive insertion.

These are alternative estimates on overlapping regions.
Use only the last one. The integer bounds of
Section~\ref{sc:stagereplay} apply to the trapezoids.
For the initial expression $m r$ and $m g$ are integers
below $m$, giving numerator at most $8\cdot10^{12}m^4$
after the factors of $m$ are removed from $g,r$.
Also $s>1/2$ implies $z>1/20$. Hence $k>m/20$,
$R_0>2k$, $0<D'<A$, and the additional integer before
averaging is less than $A$. The square in the second case
is bounded by $A^2$. Thus the sum of even
$m^3$ contributions is bounded by
$80\cdot10^{18}\cdot20^3$, well within signed
$128$-bit arithmetic.
\end{proof}

\section{A strict improvement of the limiting infimum}
\label{refcut:strictsection}

\sectionopening{In this section, we prove that the additional
assignment of Section~\ref{half:definition} strictly decreases
the limiting infimum. Proposition~\ref{half:finite} concerned
four sizes. Here we change the levels at both four and five.}

\begin{theorem}\label{refcut:strictlimit}
Consider the comparison with arbitrary odd omissions, either
at first cutoff $\rho=.19998$ or with variable first cutoff.
Write $K_{\rm old}$ for the normalized infimum with either
partition condition of Section~\ref{univ:test} and $K_{\rm half}$
for that with $\mathcal D_{1/2}$. Then
\[
 K_{\rm half}<K_{\rm old}-9\cdot10^{-19}.
\]
\end{theorem}

\subsection{The third decision}\label{refcut:third}

\sectionopening{In this subsection, we isolate a box on which
both partition conditions of Section~\ref{univ:test} force
omission at three. We shall change the continuation on this
box in Section~\ref{refcut:admit}.}

Use the upper sizes and side lengths
\[
 \begin{aligned}
 (X,Y,Z)&=(.170502,.170501,.092500),\\
 (\Delta_1,\Delta_2,\Delta_3)&=10^{-7}(5,5,2).
 \end{aligned}
\]
Write $\mathcal B=\prod_{i=1}^3[X_i-\Delta_i,X_i]$ with
$(X_1,X_2,X_3)=(X,Y,Z)$. Put $S=X+Y+Z$.

\begin{lemma}\label{refcut:old}
Under either original condition every triple in $\mathcal B$
must be omitted for all sufficiently small lower cutoffs.
\end{lemma}
\begin{proof}
By \eqref{bell:dup} and decrease it suffices to exclude the
lower corner $(x,y,z)$ with fourth size $z$.
Lemma~\ref{univ:forced} requires \eqref{univ:79} at $\nu=1/4$.
For a selected sum $q$ write $v=x+y+2z-q$. Necessarily
\[
 q\in\{0,z,x,y,2z\},\qquad
 \tfrac14+v\le\tfrac58,\qquad
 p\in J(v):=[2v-\tfrac12,\tfrac12-2v/3],
\]
where $p$ is a digit sum on the complement.
If $q\le z$, then
\[
 \tfrac14+v\ge\tfrac14+x+y+z>\tfrac58 .
\]

For the remaining choices direct substitution gives
\[
 \begin{array}{c|c|c}
 q & \text{complement} & J(v)\\ \hline
 2z & (x,y) & J(x+y)\subset(x,2y)\\
 x,y & (u,z,z),\ u=x+y-q & J(u+2z)\subset(2z,u+z).
 \end{array}
\]
Indeed $5u+7z>3/2$ gives the last upper bound. Neither
open interval contains a digit sum, since $y<x<2y$ and
$z<u<2z$.
\end{proof}

\subsection{Assignments for two successive changes of level}
\label{refcut:admit}

\sectionopening{In this subsection, we combine the interval
covering of Section~\ref{sc:groups} with the partition test
of Proposition~\ref{sameq:complete}. We give a common
sufficient condition for continuation from four or five.}

The first three sizes are $X,Y,Z$. The fourth belongs to
$[a,b]$ and, when prescribed, the fifth belongs to $[p,P]$
with $P\le a$. Let $s_+$ be the sum of the upper sizes.
For a selected subset and digits on the complementary sizes
write $q_+$ for the upper selected sum and $m_-,m_+$ for
the lower and upper digit sums. Use the interval
\[
 [q_+,q_++c-s_+],\qquad
 c=\min\{(1+m_-)/2,1-3m_+/2\},
\]
if $q_+<1/2$, $m_+\le2/7$ and $c>s_+$.

\begin{lemma}\label{refcut:valid}
For a level $s_+<d\le H$ with $d>1/2$, take the union of the
intervals with $c\ge d$, restricted to $(0,1/2)$.
Use this union as $A$ in the three tests of
Proposition~\ref{sameq:complete}, at any total
$D\in[d,H]$ with $D>5/9$.
Allow the exponent $1/2$ there if
\[
 d\le1/2+Z,\qquad d\le 1-5Z .
\]
If the tests hold, constant continuation at $d$ from four
is permissible under $\mathcal D_{1/2}$. The same is true
from five provided $S+b+3P<d$.
For $s_+<d\le1/2$ no assignment test is needed.
Retention at five still requires $S+b+3P<d$.
\end{lemma}
\begin{proof}
\proofstep{Exponents below one half}
At a covered exponent $\nu$, write $q,v,m$ for the selected
sum, complementary mass and digit sum. Then
\[
 q\le q_+\le\nu,\quad
 \nu+v\le\nu+s_+-q_+\le c,\quad
 2c-1\le m_-\le m\le m_+\le\min(2/7,2(1-c)/3).
\]
For each later size $w$ with preceding total $\sigma$ the
current or preceding odd test gives $\sigma+2w\le d$.
If $q+w\le\nu$, select $w$. Otherwise give it digit zero,
so that
\[
 \nu+v+w<\sigma+2w\le d\le c .
\]

Thus \eqref{univ:79} follows by induction.

\proofstep{The additional assignment}
At $\nu=1/2$ let the complement consist of $Z$ only and
use \eqref{univ:80} with $j=v=Z$. For an actual total
$1/2<s\le d$ the selected sum is $s-Z\le1/2$ and
\[
 2Z<1/4,\quad 4Z<1/2,\quad s+1/2-Z\le1,\quad
 E_2=-1/4+5Z/2+(s-1/2)/2\le0 .
\]
Both completions at $D$ imply the corresponding completions
at $s$. The three-part reduction in Lemma~\ref{half:three}
applies at $D$, since it uses only the two completion tests
and the available subset sums. Thus these assignments suffice
for every input partition at $s$. Totals at most $1/2$ are
automatically allowed.
\end{proof}

\subsection{Integration of the fifth change}\label{refcut:integrate}

\sectionopening{In this subsection, we compute the contribution
of the fifth level in Section~\ref{refcut:admit} to the odd
value of Lemma~\ref{stage:oddlemma}.}

For $0<t\le Z$ use a level $d(t)>S+t$ as in
Lemma~\ref{stage:oddlemma}. On a rectangle
$[a,b]\times[p,P]$ for the fourth and fifth sizes $t,u$,
let $d(t)=d$ and suppose that a level $\ell$ at five satisfies
Lemma~\ref{refcut:valid} and
\[
 \ell>V=\max(d,S+b+3P).
\]
Use $\ell$ before the fifth decision and thereafter.
Outside all such rectangles keep the old continuation at $d(t)$.
All rectangles have disjoint interiors. Write
$D_1(s)=s^2\bar f'(s)$ for $s>2$.

\begin{lemma}\label{refcut:extra}
The increase of the limiting odd value in
Lemma~\ref{stage:oddlemma}, in units of $2e^\gamma$,
is at least the sum over these rectangles and over a subdivision
$[L,R]$ of each $[V,\ell]$ of
\[
 \frac{(b-a)(P-p)}{bP}
 D_1\left(\frac{R-S-a-p}{p}\right)
 \frac{R-L}{(L-S-a-p)(R-S-a-p)} .
\]
\end{lemma}
\begin{proof}
There are two sign changes from position three to position five.
The change at five in these units is
\[
 \frac1u\left\{\bar f\left(\frac{\ell-S-t-u}{u}\right)
             -\bar f\left(\frac{d-S-t-u}{u}\right)\right\}
 \ \ge\
 \int_V^\ell
 \frac{D_1((\lambda-S-t-u)/u)}{(\lambda-S-t-u)^2}\,d\lambda .
\]
Here the old term is zero when omitted. Both constant
continuations have the stated limits by
Lemma~\ref{lem:actual-constant}. The finite subdivisions lie
away from zero, so bounded convergence on the retained fifth
terms follows also from the literal odd bound $1/u$.
The delay identities give
\[
 D_1'(s)=s\bar F'(s-1)\le0 .
\]

Thus on $[L,R]$ use the largest argument of $D_1$,
at $\lambda=R,t=a,u=p$, and enlarge the denominator by
taking $t=a,u=p$. Integrate in $\lambda$ and use
$dt\,du/(tu)\ge dt\,du/(bP)$.
\end{proof}

\subsection{The directed sum and the limiting comparison}
\label{refcut:calculation}

\sectionopening{In this subsection, we combine the bounds of
Sections~\ref{sc:inside} and~\ref{refcut:integrate} to prove
Theorem~\ref{refcut:strictlimit}. The calculation is given in
\texttt{ref\_cut/limiting.py}.}

All sizes have integer units
$1/M$ with $M=120\cdot10^{12}$. For the level test of
Lemma~\ref{refcut:valid} use
\[
 D=\max\{d,2(\lfloor5M/18\rfloor+1)/M\}.
\]
All tested levels and interval endpoints for the sizes are
even in these units. The intervals at equal $q_+$ may be
combined by taking the largest $c$. The gaps in the union
are open intervals in $(0,1/2)$. Compare sums of endpoints
as in Section~\ref{sameq:bounds}. For the sum involving $G_2$
it suffices to intersect with $(0,1/3)$ instead of $(0,1/3]$,
since the target $G\cap(1-D,1/2)$ is open.

At either position start with $(l,r)=(1/2,H)$. Iterate
\[
 h=\frac2M\left\lfloor\frac{M(l+r)}4\right\rfloor,\qquad
 (l,r)\longleftarrow
 \begin{cases}
 (h,r)&\text{if the test at }h\text{ holds},\\
 (l,h)&\text{otherwise}.
 \end{cases}
\]
After $21$ steps verify the test directly at $l$.
We require only the admissibility of this final choice.

For $0<t\le Z/32$ use the constant continuation of
Section~\ref{stage:numerical} and allow $10^{-12}$ for its
integral. On the rest use the fourth endpoints $kZ/640$
for $20\le k\le640$, inserting also $Z-2\cdot10^{-6}$.
Each of the $621$ fourth levels exceeds $S+b$.
For each fourth interval take the fifth endpoints
\[
 \frac{d-S-b}{6},\qquad \min\{a,(H-S-a)/3\}
\]
rounded down to even integers in the same units.
When the endpoints are increasing, subdivide into $128$
equal parts, also rounding each endpoint down to an even
integer. Use only the parts with $\ell>V$.

Use eight equal parts of $[d,H]$ in
Lemma~\ref{sc:trapezoid} and sixteen of $[V,\ell]$ in
Lemma~\ref{refcut:extra}, rounding internal endpoints down
to integer units. As in Lemma~\ref{sc:delay}, enclose both
sieve functions on the mesh $1/16384$ through argument ten
with scale $10^{12}$. For the two derivatives use
\[
 D_0(s)=s(\bar F(s)-\bar f(s-1)),\qquad
 D_1(s)=s(\bar F(s-1)-\bar f(s)).
\]
For the first use the upper bound at the preceding mesh point,
or $1$ for $s\le3$. For the second use the lower bound at
the following mesh point. Above ten use the upper bound at
ten for $D_0$ and zero for $D_1$.

\begin{proof}[Proof of Theorem~\ref{refcut:strictlimit}]
Put $r=H-S$, $g=r-2Z$. Using the first two terms of the
odd series in $g/r$, the initial value is at least
$2g/r^2+2g^3/(3r^4)$. Round this down at scale $10^{12}$
and subtract one unit for the smallest fourth interval.
At the same scale round each endpoint term of the fourth
integral up and each lower contribution at five down.
The totals, with $27676$ changes at five, give an odd value
at least
\[
 10^{-12}(354474921960-644313375605+303144816018)
 =.013306362373 .
\]
All choices are fixed before taking the limit in the lower
cutoff.

At each triple of $\mathcal B$, copy the decisions made at the
upper corner, omitting the fourth sizes above the actual
third size. Decrease of the first three sizes preserves
admissibility by Proposition~\ref{half:extension}. The removed
fourth terms have nonnegative literal values, so the odd value
has at least this same lower limit.

At every first size in the box the optimal old rule retains
the first term for sufficiently small lower cutoff, by the
positivity in Lemma~\ref{cut:interval}. The second position
is mandatory. By Lemma~\ref{refcut:old} the old rule has
zero at three, whereas the new optimum may use the positive
part of the constructed value. At all other triples one may
retain the old decisions. Thus the sign at three and Fatou's
lemma for nonnegative improvements give
\[
 K_{\rm old}-K_{\rm half}
 \ \ge\ 4\cdot .013306362373
 \frac{\Delta_1\Delta_2\Delta_3}{XYZ}
 >9\cdot10^{-19}.
\]
For the variable cutoff the same comparison is made at
$H/2$ with the option of omission at the first term.
\end{proof}

\section{Larger first sizes under the partition conditions}
\label{refcut:slice}

\sectionopening{In this section, we improve the estimate of
Section~\ref{br:move} for first sizes above $\rho=.19998$.
We treat omitted triples in Section~\ref{refcut:sliceomit}.
For retained triples we change the fourth level in
Section~\ref{refcut:morefour} and the fifth in
Section~\ref{refcut:morefive}.}

\begin{proposition}\label{refcut:slicerange}
For either partition condition and also for $\mathcal D_{1/2}$
the endpoint and the normalized infima for arbitrary
odd omissions satisfy
\[
 \xi\ge.203,\qquad
 K_{\rm fix}-K_{\rm var}>.00595449650853.
\]
This decrease replaces the entire contribution above $\rho$
in Proposition~\ref{br:moveres}.
\end{proposition}

\subsection{The fixed first size}\label{refcut:oldchoice}

\sectionopening{In this subsection, we extend the range of
the first size in Section~\ref{fourcut:choices} and verify
the inequalities used in Section~\ref{br:shift}.}

\begin{lemma}\label{refcut:extend}
Let
\[
 .2005\le d\le.204,\quad \rho\le x\le d,\quad
 w_d=(1-d)/4,\quad A_d=(1+d)/2 .
\]
For the levels $T_2,T_3,T_4$ of Section~\ref{fourcut:choices}
at first size $d$, Lemma~\ref{fourcut:valid} remains valid.
The estimates of Lemmas~\ref{fourcut:copy}, \ref{br:deriv}
and~\ref{br:chord} apply on transferring the decisions to $x$.
\end{lemma}
\begin{proof}
The second proposal, when preferred, satisfies
$2d+y\le.541<A_d$. For the other proposals the tests are
unchanged. If $T>A_d$, the selected weighted sum satisfies
\[
 d<p<(1-d)/3,\qquad T-p>(1+5d)/6>1/3.
\]
The residual has uniform lower bound $(A_d-d-w_d)/3=w_d/3$.
For the transferred sum $p'$ we have
\[
 p'\ge x\ge\rho,\quad A_x-(1-d)/3>1/3,\quad
 3d<\Theta,\quad 2d<.41.
\]
These are the required inequalities in Section~\ref{br:shift}.
\end{proof}

\subsection{A correction on omitted triples}\label{refcut:sliceomit}

\sectionopening{In this subsection, we apply the estimate of
Section~\ref{refcut:group} at a fixed first size $d$ as in
Lemma~\ref{refcut:extend}. We first identify boxes on which
the previous rule omits every triple.}

We use boxes with second and third sizes bounded above by
$(Y,Z)=(j,k)/m$, $Y\le w_d$, $j>k>m/20$,
$d+Y+3Z<H$. The lower ends are $y=Y-1/m$, $z=Z-1/m$.
For any proposed sum ranging from $p_-$ to $p_+$ use
\[
 B^+=\min((1+p_+)/2,1-3p_-/2).
\]
A proposal in the table of Section~\ref{fourcut:choices}
may be discarded if $B^+$ is below the required lower bound
at the lower corner. For $T_2$ include the proposal $2y$
whenever $(y,Y)$ meets $(.101,.133)$, ignoring endpoints
of measure zero. Write $T_j^+$ for the maximum of the
resulting bounds through position $j$, including $A_d$,
truncated at $H$. Require
\[
 d+y+3z\ge T_3^+ .
\]
This ensures omission throughout the box.

\begin{lemma}\label{refcut:slicemean}
For $\rho\le x\le d$ the contribution to the normalized first
value from retaining a part of this box can be taken at least
$10^{-16}\lfloor10^4 v/(jk)\rfloor$, where $v$ is the
integer in Proposition~\ref{refcut:groupscore} computed with
$(X,Y,Z)=(d,Y,Z)$ and the mean coefficients
$(c_0,c_1,c_2)=(0,0,9)$.
\end{lemma}
\begin{proof}
The small fourth interval uses $d+2Y\le A_d$ and
\[
 d+Y+2Z<(d+Y+2H)/3<A_d,\qquad
 A_d-d-Y-Z>1/2-H/3-d/6-2Y/3\ge1/8.
\]
At the remaining fourth intervals the entire argument of
Proposition~\ref{refcut:groupscore} applies with the first size
fixed. As $d>1/7$ and $Z<1/7$, the number $n$ of upper
sizes above $1/7$ is $1+\mathbf 1_{\{Y>1/7\}}$. Such sizes
have digit at most one. Hence at fixed $t_3$ we may take
\[
 \epsilon=\tfrac12(Y-t_2)\mathbf 1_{\{Y>1/7\}},\qquad
 m\int_y^Y\epsilon\,dt_2
 =\frac{\mathbf 1_{\{n=2\}}}{4m}.
\]
This gives
\[
 36m\,\mathbb E\epsilon=9\mathbf 1_{\{n=2\}} .
\]

The measure on the two remaining sizes is bounded below
by $dt_2\,dt_3/(YZ)$. For $x\le d$ copy these new
decisions, reducing all their fourth levels by $d-x$.
Every residual is unchanged and all retained terms remain
admissible by decrease. The boxes still have $Y\le w_d<x$.
At the previously omitted triples the comparison of
Section~\ref{br:shift} gave zero throughout.
\end{proof}

\subsection{A correction on retained triples}\label{refcut:morefour}

\sectionopening{In this subsection, we raise the fourth level
on retained triples. The bound $T_4^+$ of Section~\ref{refcut:sliceomit}
allows us to compare the two levels throughout each box.}

Take a mesh $1/m$ in the
three sizes with upper ends $(Y,Z,W)=(j,k,h)/m$
and lower ends $(y,z,w)$. Require
\[
 j>k>h>m/50,\qquad Y\le w_d,\qquad d+Y+3Z<A_d .
\]
Thus the third term was retained. Write $S_-=d+y+z+w$,
$S_+=d+Y+Z+W$. Compute $T_4^+$ as in
Section~\ref{refcut:sliceomit}. For a chosen subset on
$(d,t_2,t_3,t_4)$ use its upper sum $q_+$.
For the weighted sum on the complement take its lower and
upper ends $p_-,p_+$. Use
\[
 c=\min((1+p_-)/2,1-3p_+/2),\qquad
 I=[q_+,q_++c-S_+]
\]
when $c>T_4^+$, $q_+<1/2$, $p_+\le2/7$.
Take $T_4^+<L\le H$ for which the union with $c\ge L$
satisfies the three tests of Lemma~\ref{refcut:valid},
without the input exponent $1/2$. In particular,
$L>S_+$.

\begin{lemma}\label{refcut:levelmore}
Suppose $0\le d-x\le.001$. For a subdivision of
$[T_4^+,L]$ into parts $[l,r]$, the increase in the
normalized first value on this box is at least
\[
 \frac1{jkh}\sum_{[l,r]}
 D_0\left(\frac{r-S_-+.0005}{w}\right)
 \frac{r-l}{(l-S_-+.0005)(r-S_-+.0005)} .
\]
\end{lemma}
\begin{proof}
Use the constant continuation $L$ on this box when the
first size is $d$. The proof of Lemma~\ref{refcut:valid}
works unchanged with three varying sizes, since it bounds
the selected sum, complementary mass and weighted sum at
the box endpoints. For the actual first size $x$ let
\[
 \epsilon=(d-x)/2,\qquad T'_4=T_4-\epsilon,\qquad L'=L-\epsilon.
\]
Since $d>1/7$, its digit is at most one. For the old and new
digit sums $p,p'$ and complementary masses $v,v'$ we have
\[
 b=(p-p')/2\in[0,\epsilon],\qquad v'\le v-b,\qquad c-b\ge L'.
\]
Thus the insertion argument applies at $c-b$. Both residuals
increase by $\epsilon$.
Therefore at a level $\lambda\in[l,r]$
before this change the decrease of the even value per
unit level, in units of $2e^\gamma$, is
\[
 \frac{D_0((\lambda-S_4+\epsilon)/t_4)}
      {(\lambda-S_4+\epsilon)^2}
 \ge \frac{D_0((r-S_-+.0005)/w)}
      {(\lambda-S_-+.0005)^2},
 \qquad S_4=d+t_2+t_3+t_4.
\]
Integrate and use $dt_2\,dt_3\,dt_4/(YZW)$ as a lower
bound for the remaining measure. The correction is
to the old fourth level itself. Hence it can be added
to the derivative estimate of Lemma~\ref{br:deriv}.
\end{proof}

\subsection{A correction at five on the same retained triples}
\label{refcut:morefive}

\sectionopening{In this subsection, we first bound all fourth
levels of Section~\ref{refcut:morefour} from above. We then
apply the comparison of Section~\ref{refcut:integrate} at five.}

On a possibly different mesh impose the restrictions of
Section~\ref{refcut:morefour}, except
that $j>k>h>u>m/100$. The fifth size ranges from
$v=(u-1)/m$ to $V=u/m$. Again the third decision is always
retention. We enclose all the previous fourth levels by an upper
test, applied before copying from $d$ to $x$.

For each subset of the first four sizes use the lower
selected sum $q_-$ and the lower complementary mass $b_-$.
On the complement take the largest value
\[
 c^+=\max_{\substack{\text{digits }0,1,2\\ p_-\le2/7}}
      \min\bigl(H,(1+p_+)/2,1-3p_-/2\bigr).
\]
Keep the interval $[q_-,c^+-b_-]$ for
$q_-<1/2$, $c^+>A_d$.
For $A_d\le\lambda\le H$ use all the intervals with
$c^+\ge\lambda$. Apply the three tests of
Proposition~\ref{sameq:complete} at total $\lambda$,
without permitting the subset sum $1/2$.

\begin{lemma}\label{refcut:upperfour}
Start with lower end $A_d$ and upper end the maximum of
$A_d$ and the retained $c^+$. On testing an intermediate
level $\lambda$ replace the lower end by $\lambda$ on
success and the upper end by $\lambda$ on failure.
At every step the upper end is an upper bound for all
previous fourth levels on the box.
\end{lemma}
\begin{proof}
Let $T>A_d$ be such a fourth level at a particular
point before copying to $x$. For a level in
Section~\ref{fourcut:choices}, the proof of
Lemma~\ref{fourcut:valid} supplies for every
$0\le\nu\le1/3$ a choice with
\[
 q\le\nu,\qquad \nu+b\le T=B(p),
\]
where $b$ is the complementary mass. For an increase
in Lemma~\ref{refcut:levelmore}, every input partition
admits either completion at total $T$ or a subset sum
$0<\nu<1/2$ with $q\le\nu$ and
$\nu+b\le c\le B(p)$ for some $c\ge T$.
Indeed the tested total in Lemma~\ref{refcut:valid}
is at least $T$. In either case
\[
 q_-\le q\le\nu\le B(p)-b\le c^+-b_-,\qquad
 c^+\ge B(p)\ge T.
\]
By Lemma~\ref{univ:forced} the first case suffices for all
input partitions.
In particular three equal parts require an interval,
so the initial upper end bounds $T$.

At any tested $\lambda\le T$ the same intervals are
available and both completions remain valid whenever
previously used. The three tests must therefore pass,
by the necessity argument in Proposition~\ref{sameq:complete},
which only uses which subset sums are available. Consequently
a failure gives an upper bound, as asserted.
\end{proof}

Let $P$ be the final upper end and put
$P_0=\max(P,d+Y+Z+W+3V)$.
On the five upper sizes $X=(d,Y,Z,W,V)$ give the last size
digit one or two, and each earlier size a digit in $\{0,1,2\}$.
Write $p_-,p_+$ for the bounds on the digit sum. Let
$\ell=\min((1+p_-)/2,1-3p_+/2)$ and require $\ell>P_0$ and
\[
 \sum_{l<i}X_l+2X_i+
 \sum_{l>i,\ a_l>0}X_l\le\ell
 \qquad (a_i=0).
\]

\begin{lemma}\label{refcut:fifthmore}
If such a choice exists, use a largest such $\ell$.
Suppose $0\le d-x\le.001$ and $x\ge\rho$.
For $Q=d+y+z+w+v$, the further increase of the normalized
first value on this box is bounded below by
\[
 \frac1{jkhu}\sum_{[l,r]}
 D_1\left(\frac{r-Q+.0005}{v}\right)
 \frac{r-l}{(l-Q+.0005)(r-Q+.0005)} ,
\]
where the sum is over a subdivision of $[P_0,\ell]$
and $D_1$ is as in Lemma~\ref{refcut:extra}.
\end{lemma}
\begin{proof}
Use the level $\ell-\epsilon$ from five, with
$\epsilon=(d-x)/2$. Since $\ell>A_d$, the upper weighted
sum satisfies $p_+<(1-d)/3<2/7$. The digit of $d$ is
at most one. Hence the new digit sum $p'$ satisfies
\[
 2(\ell-\epsilon)-1\le p_- -2\epsilon\le p'\le p_+
 \le 2(1-\ell)/3.
\]
Moreover
\[
 \ell-\epsilon-p_+>
 (1+5d)/6-(d-\rho)/2>1/3.
\]
Place every positive digit in the complement.
For each unmarked size the displayed square bound remains
valid at the new level, since its left side decreases by
at least $2\epsilon$. The insertion in the proof of
Lemma~\ref{fourcut:valid} applies at every input exponent
up to $1/3$. Subsequent insertions are permitted by the
constant continuation. The fifth test holds since
\[
 x+t_2+t_3+t_4+3t_5\le P_0-2\epsilon<\ell-\epsilon .
\]

At each point the previous continuation from four was
constant at a level at most $P-\epsilon$. Replacing it
at five gives a nonnegative difference in the odd value,
using the zero convention when the term was omitted.
For the portion between $P_0-\epsilon$ and
$\ell-\epsilon$ apply the estimate in
Lemma~\ref{refcut:extra}, now with $Q$ the lower total on
the box and $\epsilon\le.0005$ added to each residual.
This gives the asserted sum. All changed odd terms have
uniformly positive retained residuals, and the sizes in
these finite subdivisions are bounded away from zero.
The comparison therefore passes to the limit as in
Lemma~\ref{refcut:extra}.
\end{proof}

\subsection{Evaluation of the added interval}\label{refcut:calccut}

\sectionopening{In this subsection, we evaluate the three
corrections of Sections~\ref{refcut:sliceomit}--\ref{refcut:morefive}
and integrate over the first size as in Section~\ref{br:movecheck}.}

Write $G$ for the sum
of the three lower bounds in Section~\ref{fourcut:numeric}.
Denote by $V_3,V_4,V_5$ the lower sums from
Lemmas~\ref{refcut:slicemean}, \ref{refcut:levelmore}
and~\ref{refcut:fifthmore}, respectively.
Use the first sizes $d$ in the table below and the following
parameters.

\begin{enumerate}
\item For $G$ use the calculation of Section~\ref{fourcut:numeric}
with the steps $24/M,120/M$ throughout.
\item For $V_3$ use \texttt{ref\_cut/slice.cpp} with
$(m,J)=(8000,256)$ except at the last two first sizes,
where $(m,J)=(16000,512)$.
\item For $V_4$ use \texttt{ref\_cut/fourmore.cpp}
with $m=4000$, except at the last three first sizes,
where $m=8000$. Use units $1/N$ with $N=120000m$.
Discard the box if $T_4^+=H$ or $T_4^+-S_->6w$.
Start at the smallest even integer at least $NT_4^+$
and discard the box if this is at least $NH$ or if
the test at that level fails. With $NH$ as the upper
bound, bisect $12$ times as in
Section~\ref{refcut:calculation}. Verify the last lower
choice and use it only if strictly greater than $NT_4^+$.
\item For $V_5$ use \texttt{ref\_cut/optfifth.cpp}
with $m=2000$. Use the same units $1/N$ as at four.
In Lemma~\ref{refcut:upperfour} use ten bisections,
rounding each tested midpoint down to an even integer
in those units.
Discard the box unless $S_++3V<H$ and
$u\ge\lfloor m(P-S_+)/7\rfloor$, with $S_+=d+Y+Z+W$.
For the five-position proposals omit those with
$\sum_{l=1}^4a_l X_l\ge1/4$.
\end{enumerate}

In the last two calculations use four equal level parts
with internal endpoints rounded down in units $1/N$.
Use the mesh $1/32768$ and scale $10^{12}$ as in
Section~\ref{sc:stagereplay}. For a lower bound on $D_0$
or $D_1$ take the lower bounds from their respective formulas
in Section~\ref{refcut:calculation} at the next mesh point
and round down at scale $10^8$. Use zero if the result is
negative or the argument exceeds ten.

Round down the nonnegative contribution of each level part
in units $10^{-16}$. In integer coordinates, with $D$ the
scaled derivative and $a,b$ the residual endpoints in units
$1/N$, the contribution is
\[
 \left\lfloor\frac{10^8DN(b-a)}{abI}\right\rfloor,
 \qquad I=jkh\quad\text{or}\quad I=jkhu .
\]
Here $0\le D\le 2\cdot10^8$ and $N\le 960000000$.
Thus the numerator is less than $2^{115}$ and the denominator
at most $N^2\cdot1600^4<2^{103}$. Products for the
tests and the delay table satisfy the same integer bounds
as in Proposition~\ref{refcut:groupscore}.

\begin{proof}[Proof of Proposition~\ref{refcut:slicerange}]
For each $d$ take $a$ to be the preceding first size, starting
with $a=\rho$. In Section~\ref{br:remainder} use
\[
 P^-(x)=G+V_3+V_4+V_5+(d-x)C
   -\frac{m_x-w_d}{w_d^2}-H_1(x),\qquad a\le x\le d.
\]
The three lemmas apply since $d-a\le.001$.
For the last first size, in units of $10^{-16}$,
\[
 \begin{aligned}
 G&=1364919195411149,& V_3&=112220763049488,\\
 V_4&=170667183669878,& V_5&=203492441330620.
 \end{aligned}
\]
The calculation of Section~\ref{br:movecheck} now gives
the following lower bounds. Both numerical columns use
units $10^{-14}$. The second bounds the new first value
at $d$, and the last gives the integral from
Lemma~\ref{br:chord} on $[a,d]$.
\[
 \begin{array}{c|r|r}
 d&P^-(d)&\text{decrease}\\\hline
 .200500&16574063561665&187501204785\\
 .201000&13317602806208&147016663613\\
 .201500&10031688139934&114179928627\\
 .202000&6697782484835&81036114061\\
 .202250&5034639200096&28592898081\\
 .202375&4200661626213&11305860547\\
 .202500&3347202589338&9193984325\\
 .202625&2495125013514&7088135230\\
 .202750&1744390790381&5234896540\\
 .202875&931992314856&3231947167\\
 .203000&53249198232&1068017877
 \end{array}
\]
The script \texttt{ref\_cut/cut\_gain.py} checks
the calculation. Positivity at the last first size implies
the lower bound on $\xi$ by Lemma~\ref{cut:interval}.
Hence \eqref{cut:integral} and the sum of the last column give
\[
 K_{\rm fix}-K_{\rm var}
 >10^{-14}\cdot595449650853=.00595449650853.
\]
The inequality is strict since
$1/x>1/v$ on each open subinterval ending at $v$ and the
lower bounds there are positive.
\end{proof}

\paperpart{The coefficients of marked lists}
\section{Varying all the marked coefficients}\label{amp:full}

\sectionopening{In this section, we vary the coefficients of the
marked lists in \cite{G}. The parity estimate of
Section~\ref{amp:parity} gives the boundedness needed for
Theorem~\ref{amp:theorem}. In Sections~\ref{amp:dual}--\ref{d2:calc}
we bound the resulting maximum, and in Sections~\ref{d2:primal}
and~\ref{nr:second} we give explicit choices of coefficients.}

\subsection{The family of weights}\label{amp:data}
\sectionopening{In this subsection, we specify the individual
lower bounds used in Section~\ref{amp:poly} for the weights of
Lemma~\ref{amp:pointwise}.}

Use the functions $\phi_i$ and the normalization of
Section~\ref{pre:weights}. For $1\le i\le2574$ let $s_i$ be a computable real number satisfying
\[
 \Sigma(\phi_i)\ge s_i-o(1).
\]
We require this estimate even on supports without a constant term.
For each fixed $y\in\mathcal Y$, positivity of the coefficients gives
\[
 \Sigma(Y_y)=\sum_i y_i\Sigma(\phi_i)
       \ge S(y)-o(1),\qquad S(y)=\sum_i y_i s_i .
\]

We first use \cite[Sections~8 and~9]{G}. For the first six
exceptional terms, take $c=e^{-\gamma}/2$ and
\[
 s_i=\frac4{a_i}
 \begin{cases}
 c-G_{757},&j_i=0,\\
 -(c+G_r)P^+\bigl((h-l)/(h+l)\bigr),&j_i=1 .
 \end{cases}
\]
Here $[l,h)$ is the marked band, $r=863,573$ for
$\mathtt0,\mathtt D$, respectively, and $G_r,P^+$ are as in
\cite[Section~9.2]{G}. Since the coefficient of $c$ may change
sign as $y$ varies, we retain its exact value.

For the seven exceptional six-mark terms divide the individual
expressions in \cite[Section~9.2]{G} by their respective
amplitudes, taking zero for $\mathtt{000022}$. For the fourteen
additions use the individual rounded corner estimates, without
any deduction for the new term on support two. The argument
below applies to any simultaneous system of individual estimates.

\subsection{An average over even integers}\label{amp:mean}

\sectionopening{In this subsection, we average the individual
inequalities of Section~\ref{amp:data} over $N$ to obtain a
necessary condition on the $s_i$.}

Recall the measures $\mu_k$ of Section~\ref{pre:weights}.
We include the prime and semiprime terms in the following estimate.

\begin{lemma}\label{amp:av}
For every $i$ we have
\[
 s_i\ \le\ 2\sum_{k=1}^{18}\int \phi_i\,d\mu_k .
\]
\end{lemma}

\begin{proof}
Use $I=[0,1]$ in the signed estimate and sum over even $N$
in $(X,2X]$. Write
\[
 M_X=(\log X)^{-2}\int_X^{2X}u\,du .
\]
We have
\[
 \sum_{\substack{X<N\le2X\\2\mid N}}H_N\sim M_X/2.
\]
Indeed, writing $\mu$ for the M\"obius function, we have
\[
 \prod_{\substack{p\mid n\\p>2}}\frac{p-1}{p-2}
   =\sum_{\substack{d\mid n\\2\nmid d}}\mu^2(d)
       \prod_{p\mid d}\frac1{p-2},\qquad
 \left(1-\frac1{(p-1)^2}\right)
 \left(1+\frac1{p(p-2)}\right)=1\quad(p>2).
\]
The mean of the divisor sum is $\prod_{p>2}(1+1/(p(p-2)))$
by absolute convergence. Partial summation gives the assertion.

The cutoff for $I=[0,1]$ can be removed with error $o(M_X)$
by the endpoint widths of~\cite[Section~4]{L} and boundedness
of the fixed term. We use the same bound to discard $p=2$
and $m=1$. On the support all factors of $m$ are odd for large
$X$, so that $p+m$ is even. For each $k$ the prime number
theorem \cite[Theorem~10.11, modulus one]{Ked} gives
\[
 \sum_{\substack{X<p+q_1\cdots q_k\le2X\\
          p, q_1,\ldots,q_k\ {\rm prime}\\ q_1<\cdots<q_k}}
 \phi_i(\log_{p+m} q_1,\ldots,\log_{p+m} q_k)
 =M_X\left\{\int\phi_i\,d\mu_k+o(1)\right\},
 \qquad m=q_1\cdots q_k .
\]
First restrict to $p,m\ge\epsilon X$ with $\epsilon>0$ fixed.
Put
\[
 d=\prod_{\nu<k}q_\nu,\quad (u,v)=(p/X,m/X),\quad
 t_\nu=\log_X q_\nu\ (\nu<k),\quad t_k=1-\log_X d .
\]
Then $q_k=Xv/d$, $X/d\gg X^{.055}$ on the support, and
$\log_{p+m}q_\nu=t_\nu+O_\epsilon(1/\log X)$ for every $\nu$.
For fixed $q_1,\ldots,q_{k-1}$ the prime number theorem for
$p,q_k$ gives, on each fixed rectangle in the $(u,v)$ plane,
\[
 (1+o(1))\frac{X^2\,du\,dv}{d\,t_k\log^2 X}.
\]
For the remaining factors partial summation gives
$\sum_{X^\alpha<q<X^\beta}1/q=\log(\beta/\alpha)+o(1)$
for fixed $0<\alpha<\beta$. The boundaries of the marked
regions and the diagonals have measure zero. Rectangular
approximation now gives the formula on the restricted range.
For $k=1$ we have $d=1$ and $\phi_i$ is constant there.

For $Y=X\epsilon$ or $2X$, the number of admissible $m\le Y$
is
\[
 \ll \sum_{\substack{q_1<\cdots<q_{k-1}\\
                      q_\nu>X^{.055},\ d\le Y/X^{.055}}}
       \frac{Y}{d\log X}\ll\frac{Y}{\log X}.
\]
Here we used $q_k>X^{.055}$ and the bounded harmonic sums of
the other primes. Hence the ranges $p<\epsilon X$ and
$m<\epsilon X$ contribute $O(\epsilon M_X)$ together.
Let $\epsilon\downarrow0$ and use
\[
 \iint_{u,v>0,\ 1<u+v\le2}du\,dv=\int_1^2 u\,du .
\]

Division by $M_X/2$ proves the lemma.
\end{proof}

\subsection{An inequality using the parity of the number of factors}
\label{amp:parity}

\sectionopening{In this subsection, we restrict the estimate in
Section~\ref{amp:mean} to odd numbers of factors. This gives
an upper bound for the maximum in Section~\ref{amp:poly}.}

\begin{lemma}\label{amp:odd}
For every term in Section~\ref{amp:data},
\[
 s_i\le4e_i+
       4\sum_{\substack{3\le k\le18\\k\ {\rm odd}}}
         \int\phi_i\,d\mu_k .
\]
\end{lemma}

\begin{proof}
Put $a=a_i$ and $h_a(x)=\mathbf1_{x>a}/x$ on the positive
half-line. With additive convolution write
\[
 B_a(x)=\sum_{r\ge1}\frac{(-1)^r}{r!}h_a^{*r}(x).
\]
The sum is locally finite. Multiplication by $x$ in the
convolution integral gives, for $x>a$,
\[
 xB_a(x)=-1-\int_0^{x-a}B_a(v)\,dv.
\]
Thus $B_a(x)=-\rho_0(x/a-1)/x$ there, with $\rho_0$ the
Dickman function, and $B_a=0$ on $(0,a]$. In particular
$B_a\le0$.

For fixed marked exponents $\mathbf u=(u_1,\ldots,u_{j_i})$
write $x=1-\sum_\nu u_\nu$. In particular $x>a_i$.
Indeed the largest sums of the upper endpoints of the marked
bands, in order of supports, are bounded by
\[
 \frac{2297443}{4596000},\quad\frac{1913}{4000},\quad
 \frac{1072091}{2298000},\quad\frac{899}{2000},\quad
 \frac{1397}{3200}.
\]
These bounds follow by summing the endpoints for each list
of \cite[Appendix~A and Section~8]{G}, enlarging partial
intervals to their containing bands.

Let $d\lambda_i$ be the product of the marked harmonic measures,
divided by the factorials of repeated marks, on the prescribed
region. For a union of rectangles first subdivide disjointly.
Summing over choices of the marked factors leaves $r=k-j_i\ge1$
unmarked factors with symmetry factor $1/r!$. Since
$(-1)^k(-1)^{j_i}=(-1)^r$,
\[
 \sum_{k=1}^{18}(-1)^k\int\phi_i\,d\mu_k
 =\int B_a\left(1-\sum_\nu u_\nu\right)d\lambda_i\le0 .
\]
For the empty list the last integral is $B_a(1)$.
Subtract twice the left side from the upper bound in
Lemma~\ref{amp:av} and use $\int\phi_i\,d\mu_1=e_i$.
\end{proof}

\subsection{The finite optimization}\label{amp:poly}

\sectionopening{In this subsection, we use the inequality of
Section~\ref{amp:parity} to maximize the signed comparison
over $\mathcal Y$. Section~\ref{sec:joint} applies the formula
to the partition conditions.}

Write $K_*$ for the positive infimum of upper coefficients
in a fixed class of admissible upper sieves, the same class
for every $y\in\mathcal Y$. We first take $K\ge4$ fixed.

Split the ordered simplices of ranks $3,\ldots,18$ at the cutoffs
and all endpoints occurring in the actual terms, taking common
refinements across different supports and rectangles. Let $C$
index the resulting open cells of positive measure. Write
$m_C$ for the $\mu_k$-measure of the cell and $a_{Ci}$ for the
integer value of $\phi_i$ there. Thus
\[
 U(y)=\sum_C m_C\left[\sum_i a_{Ci}y_i\right]_+ .
\]
Each cell is defined by rational linear inequalities.
In $k-1$ coordinates the density is at most $.055^{-k}$,
and the boundary lies in finitely many hyperplanes. The
total volume of mesh boxes of side $h$ meeting these
hyperplanes is $O(h)$. On interior boxes use the extreme
coordinate bounds on $1/\prod_\nu t_\nu$. This gives
rational enclosures of $m_C$ of arbitrarily small width.

Let $\mathcal V$ be the set of vertices of the rational polyhedron
\[
 y\ge0,\qquad e\cdot y=1,\qquad
 z_C\ge0,\qquad z_C\ge\sum_i a_{Ci}y_i\quad(\text{all }C).
\]
It is nonempty and has no lines by the nonnegativity constraints.
Its vertices can be enumerated by rational elimination. The same
finite set works for every choice of the individual signed
estimates and every $K$.

\begin{theorem}\label{amp:theorem}
Suppose $K_*\in[6.4,6.53]$ and all $s_i$ are computable,
with the signed estimates of Section~\ref{amp:data}. Put
\[
 R(K)=\max_{(y,z)\in\mathcal V}
       \left\{\frac{S(y)}K-\sum_C m_C z_C\right\}.
\]
The supremum of the lower coefficients in the scalar comparison
at $9/16<b<1$ is
\[
 K_*\left\{R(K_*)-\log(1/b)\right\}.
\]
In particular, when $R(K_*)>0$, the infimum of $b$ in this
range for a strictly positive coefficient is
\[
 \max\{9/16,\exp(-R(K_*))\}.
\]
The formula is computable to arbitrary precision. For a
prescribed lower coefficient $\eta>0$ replace $R(K_*)$ by
$R(K_*)-\eta/K_*$, again requiring positivity of this expression.
\end{theorem}

\begin{proof}
For feasible $y,z$ apply Lemma~\ref{amp:odd} and sum with
multipliers $y_i$. Then
\[
 S(y)\le 4+4\sum_{\substack{C\\ k(C)\ {\rm odd}}}
                 m_C\sum_i a_{Ci}y_i
       \le 4+K\sum_C m_C z_C.
\]
Thus $S(y)/K-\sum_C m_C z_C\le4/K$.
At a nonvertex choose a nonzero direction preserving the
active equalities. If the objective varies in that direction,
move towards increasing values. Boundedness gives a finite
endpoint. If the objective is constant, at least one endpoint
is finite since the polyhedron contains no line.
At that endpoint the active equalities have larger rank.
Repeating gives a vertex of no smaller value.

At a maximum, $Km_C>0$ forces each $z_C$ to take its least
admissible value. Thus
\[
 z_C=[a_C\cdot y]_+,\qquad
 K R(K)=\max_{y\in\mathcal Y}\{S(y)-K U(y)\}.
\]
A maximizing vertex is rational.

Put $\ell_b=\log(1/b)>0$. For fixed $y$, the function
$K\mapsto S(y)-K(U(y)+\ell_b)$ is strictly decreasing.
Thus its supremum over all choices is at most
$K_*(R(K_*)-\ell_b)$. Conversely, fix a maximizing vertex
at $K_*$ and take admissible $K\to K_*$ and angular upper
sums tending to $U(y)$. As in \cite[Section~10]{G}, take
$N\to\infty$ first for each fixed choice. The proof of
Proposition~\ref{intro:comparison} applies here since
$b>9/16$ gives $b/(1+b)>.36$, which suffices by
Lemma~\ref{amp:pointwise}. This proves equality.

For $\eta\ge0$ the strict inequality is equivalent to
$\ell_b<R(K_*)-\eta/K_*$. Taking the maximum of each
endpoint of the finitely many rational enclosures gives
arbitrarily close bounds for $R(K_*)$.
\end{proof}

For the individual estimates of Section~\ref{amp:data}, the
coefficient vector of~\cite{G} yields
\[
 R(K_*)\ge 4.696625/K_*-.288676>0 .
\]
Indeed the six exceptional contributions involving $c$ dominate
their combined lower estimate in~\cite{G}, since the multiplier
of $c$ there is positive. The seven other exceptional contributions
are used before rounding down their sum. In particular
$K_*\le6.476052261$ implies $\exp(-R(K_*))<.64628$.

\begin{proposition}\label{amp:dualformula}
For $K\ge4$ we have
\[
 T(K):=K R(K)=\min\left\{\tau:
 \begin{array}{l}
 0\le d_C\le K\quad(\text{all }C),\\
 \displaystyle \tau e_i+\sum_C m_C d_C a_{Ci}\ge s_i
                    \quad(\text{all }i)
 \end{array}\right\}.
\]
\end{proposition}
\begin{proof}
Write $a_C=(a_{Ci})_i$, $s=(s_i)_i$. For feasible $\tau,d_C$,
\[
 S(y)\le\tau+\sum_Cm_Cd_C(a_C\cdot y)
 \le\tau+KU(y)\qquad(y\in\mathcal Y).
\]
Conversely, consider the closed convex set
\[
 \mathcal B=T(K)e+\sum_C m_C[0,K]a_C-\mathbb R_{\ge0}^{2574}.
\]
It is closed as the sum of a compact set and a closed cone.
If $s\notin\mathcal B$, let $v$ be its nearest point to $s$.
Then $y=s-v$ satisfies
\[
 y\cdot s>\sup_{w\in\mathcal B} y\cdot w.
\]
Indeed $y\cdot(w-v)\le0$ by differentiation on the segment
from $v$ to $w$. Finiteness forces $y\ge0$, and the displayed
inequality becomes $S(y)>T(K)e\cdot y+KU(y)$.
If $e\cdot y>0$, normalize $y$ to contradict the maximizing
formula above. If $e\cdot y=0$, Lemma~\ref{amp:odd} gives
$S(y)\le4U(y)$, again a contradiction. Thus $s\in\mathcal B$.
\end{proof}

By Lemma~\ref{amp:odd}, $\tau=4$ and
$d_C=4\mathbf1_{k(C)\ {\rm odd}}$ are feasible. More generally,
one may take $d_C$ to be the average of a density on $C$.

\subsection{An obstruction for the full family}\label{amp:dual}

\sectionopening{In this subsection, we strengthen Lemma~\ref{amp:odd} by
redistributing mass on tuples containing either one or two
factors above $.36$. The resulting estimate puts the sharp
threshold of Theorem~\ref{amp:theorem} strictly inside the
range of the pointwise argument in Lemma~\ref{amp:pointwise}.}

\begin{proposition}\label{amp:bound}
For the full family in Section~\ref{amp:data}, for all
$K\ge6.4114$,
\[
 S(y)-K U(y)\le3.687952223220 .
\]
Consequently if $K_*\in[6.4114,6.53]$ and $R(K_*)>0$,
the sharp threshold for the comparison is
\[
 \exp(-R(K_*))\ge \exp(-3.687952223220/K_*)>.56258225 .
\]
The same lower bound holds for $0<b<1$ when the integral
on excluded pairs uses the exact positive part of the weight.
\end{proposition}

\begin{proof}
Write $\mu=\sum_{k=3}^{18}\mu_k$ on the disjoint union of
the simplices and $d_0=4\mathbf1_{k\ {\rm odd}}$. It suffices
to construct a signed measure $\nu$ such that
\[
 0\le d_0\,d\mu+d\nu\le K_0\,d\mu,\qquad
 \int\phi_i\,d\nu=g e_i,\quad
 K_0=6.4114,\quad g=.312047776780 .
\]
Indeed Lemma~\ref{amp:odd} and Proposition~\ref{amp:dualformula}
then give $S(y)\le4-g+K_0U(y)$.

Use the $23$ consecutive bands
\[
 \mathtt{u},\mathtt{v},\mathtt{w},\mathtt1,\ldots,\mathtt9,
 \mathtt A,\ldots,\mathtt K
\]
of~\cite[Appendix~A]{G}, covering $[.055,.279)$. Write $l_c,h_c$
for their endpoints. Put
\[
 B(x)=\frac1{1-x}\log\frac{.64-x}{.36},\qquad
 Z_c=\int_{l_c}^{h_c} B(x)\,\frac{dx}x .
\]
Here $B(x)$ is the unordered mass of two residual shares
above $.36$ with sum $1-x$, by direct integration.

Let $w$ be a multiset of these bands with
$\sum_{c\in w}h_c\le.64$, counting multiplicities.
For each $i$ remove the bands below $a_i$. Require the
remaining multiset to differ from every multiset of marks
allowed for $i$. Here we enlarge partial bands to full bands
above the support cutoff, expand $\mathtt0$ into the allowed
members of $\mathtt u,\mathtt v,\mathtt w$, and expand
$\mathtt{*}$ into the prescribed union. In particular every
empty term leaves at least one band. High marks lie outside
the $23$ bands.

Choose the exponents independently with density
$B(x)/(xZ_c)$ in band $c$. For each nonempty subset $A$ of
the indexed positions, complete the chosen exponents by
\[
 \begin{cases}
 1-\sum_{\nu\in A}x_\nu,&|A|\ge2,\\
 y,\ 1-x-y,\quad
 \displaystyle\frac{dy}{B(x)y(1-x-y)},\
 .36<y<(1-x)/2,& A=\{\nu\},\ x=x_\nu .
 \end{cases}
\]
In the second case the displayed measure has total mass one.
Write $\lambda_A$ for the probability measure of the ordered
tuple and set
\[
 \nu_w=\sum_{A\ne\varnothing}(-1)^{|A|+1}\lambda_A .
\]

The added exponents exceed $.36$ almost surely.
Let $I$ consist of the original positions above $a_i$.
For an empty term, $I\ne\varnothing$ and
\[
 \sum_{\varnothing\ne A\subseteq I}(-1)^{|A|+1}=1 .
\]
For a nonempty term each indexed choice $M$ of marked positions
satisfies $M\subsetneq I$. Thus
\[
 \sum_{M\subseteq A\subseteq I}(-1)^{|A|+1}
 =(-1)^{|M|+1}(1-1)^{|I|-|M|}=0 .
\]
Both identities hold for fixed original exponents, including
partial intervals and rectangles. Hence $\int\phi_i\,d\nu_w=e_i$.

Let $b_w$ be nonnegative coefficients and put
\[
 p_v=\sum_w b_w\prod_c\binom{m_c(w)}{m_c(v)},
\]
where $m_c$ denotes the multiplicity of $c$.
Put $\nu=\sum_w b_w\nu_w$. At each
submultiset $v$ of size $r\ge1$ the mass changed has magnitude
$p_v$ and sign $(-1)^{r+1}$. Distinct $v$ give disjoint regions
up to null sets. If $r=1$ the density added on $v=c$ is
$p_v/Z_c$ relative to $d\mu_3$, by the conditional residual
law. If $r\ge2$ the absolute density relative to $d\mu_{r+1}$
is
\[
 p_v\left(1-\sum_{j=1}^r x_j\right)
 \prod_c m_c(v)!\,\prod_{j=1}^r\frac{B(x_j)}{Z_{c_j}},
\]
since sorting within a repeated band multiplies the density
by the corresponding factorial. For $r$ even the change is
negative on an odd rank. For odd $r\ge3$ it is positive on
an even rank.

The function $B$ decreases on $[.055,.279]$, by differentiation.
For rational lower estimates $Z_c^-\le Z_c$ and upper estimates
$B_c^+\ge B(l_c)$, sufficient conditions for the new density
to stay in $[0,K_0]$ are therefore
\[
 \begin{aligned}
 p_c&\le(K_0-4)Z_c^-,\\
 p_v&\le
 \frac{D_r}{(1-\sum_{c\in v}l_c)\prod_c m_c(v)!}
       \prod_{c\in v}\frac{Z_c^-}{B_c^+}\qquad(r\ge2),\\
 D_r&=\begin{cases}4&r\ {\rm even},\\ K_0&r\ {\rm odd}.\end{cases}
 \end{aligned}
\]
The finite calculation uses $2094$ multisets with the following
totals, and tests the $4896$ nonempty submultisets.
\[
 \begin{array}{c|r}
 r&10^{12}\sum_{|w|=r} b_w\\ \hline
 3&5686937623\\
 4&226597999254\\
 5&76573385967\\
 6&3189453936\\ \hline
 \text{total}&312047776780
 \end{array}
\]
The integers $10^{12}b_w$ are in \texttt{amplimits/certificate.txt}.
For $1\le t<2$ take $u=(t-1)/(t+1)$ and bound $\log t$ by
\[
 2\sum_{j=0}^{11}\frac{u^{2j+1}}{2j+1},\qquad
 2\sum_{j=0}^{11}\frac{u^{2j+1}}{2j+1}
                      +\frac{2u^{25}}{25(1-u^2)} .
\]
For $Z_c^-$ take the sum on $128$ equal intervals $[l,h]$
in band $c$ of the lower estimates for $B(h)\log(h/l)$
rounded down individually to multiples of $10^{-15}$.
For $B_c^+$ use the upper logarithm bound. Round each
$Z_c^-/B_c^+$ down at the same scale. The script
\texttt{amplimits/verify.py} checks all the conditions on the multisets and
submultisets by rational arithmetic from the source of~\cite{G}.

Thus
\[
 \sum_w b_w=g,\qquad \int\phi_i\,d\nu=g e_i .
\]
The degree-$11$ Taylor polynomial for
$\exp(-3.687952223220/6.4114)$ gives the required lower bound.
For $b\le9/16$, the excluded pairs with smaller share in
$(.36,1/2)$ have weight one. Their integral alone gives
\[
 K\int_{.36}^{1/2}\frac{dx}{x(1-x)}
   =K\log(16/9)>3.687952223220 .
\]
For $b>9/16$ apply Lemma~\ref{amp:pointwise} and
Theorem~\ref{amp:theorem}.
\end{proof}

The bound uses the prescribed marked regions. Enlarging them
can change the finite maximum and the conditions on $w$.
No numerical identification of a maximizing vertex is needed.

\subsection{Redistribution according to all the small factors}
\label{d2:universal}

\sectionopening{In this subsection, we improve the bound of
Section~\ref{amp:dual} by varying the density separately on
tuples with one or two exponents above $.36$.}

\begin{proposition}\label{d2:bound}
For every collection of individual signed estimates as in
Section~\ref{amp:data} and $K\ge6.4114$,
\[
 S(y)-K U(y)\le 3.463086624293 .
\]
In particular the threshold of Theorem~\ref{amp:theorem} satisfies
$\exp(-R(K_*))>.58266367$ if $6.4114\le K_*\le6.53$.
\end{proposition}
\begin{proof}
Start with density four at odd ranks $k\ge3$ and zero at even
ranks. Put $K_0=6.4114$. Subdivide $(.055,.36)$ into the bands
of \cite[Appendix~A]{G}, with $\mathtt0$ split into
$\mathtt u,\mathtt v,\mathtt w$. For a multiset $t$ of $r$ bands
with endpoints $l_c,h_c$, put
\[
 L_t=\sum_{c\in t}l_c,\quad H_t=\sum_{c\in t}h_c,\qquad
 m_t=\frac{\prod_{c\in t}\log(h_c/l_c)}{\prod_c m_c(t)!} ,
\]
where $m_c(t)$ is the multiplicity. We use $1\le r\le7$,
$H_t\le .64$. Take independent exponents in the given bands
with normalized harmonic measures and sort after completion.
For one remaining exponent take it equal to one minus the sum
of the $r$ exponents. For two remaining exponents use their
conditional harmonic law above $.36$. The masses we may assign
to these probability measures without exceeding $d\mu_k$ are
at least
\[
 \begin{aligned}
 M_{t,1}&=\mathbf1_{r\ge2}\,m_t/(1-L_t),\\
 M_{t,2}&=
 \begin{cases}
 0 & H_t>.28,\\
 m_t B(H_t)& H_t\le .28,\quad r\ge2,\\
 Z_c & H_t\le .28,\quad t=c.
 \end{cases}
 \end{aligned}
\]
In the last case use the exact measure on the corresponding
region, normalized to have mass one. Indeed, integrating
the residual exponents at a small sum $x$ gives $1/(1-x)$
or $B(x)=\log((.64-x)/.36)/(1-x)$ respectively, and $B$ is
decreasing for $0<x<.28$. Thus
$Z_c=\int_{l_c}^{h_c} B(x)\,dx/x$ in the last case.
Sorting the small exponents gives precisely the factorials in $m_t$.

Let $O_t,E_t$ be the displayed masses at odd and even rank
$r+1$ or $r+2$, respectively. An arbitrary signed mass
\begin{equation}\label{d2:interval}
 -4O_t\ \le\ v_t\ \le\ (K_0-4)O_t+K_0E_t
\end{equation}
can be added on these disjoint regions. Indeed
\[
 [-4O_t,(K_0-4)O_t]+[0,K_0 E_t]
   =[-4O_t,(K_0-4)O_t+K_0 E_t].
\]
The resulting density lies in $[0,K_0]$.

For a support cutoff $a$ and multiset $w$ put
\[
 P_a(w)=\sum_{\substack{t\\ \min_{c\in t} l_c\ge a}}
 v_t\prod_c\binom{m_c(t)}{m_c(w)}.
\]
For each original or added term $i$ with nonempty list, take
the multiset or multisets of bands corresponding to this list,
expanding $\mathtt0$ and the star into all allowed multisets
and extending partial bands to their containing bands. Require
\begin{equation}\label{d2:marks}
 (-1)^{j_i}\sum_{w}P_{a_i}(w)\ge0.
\end{equation}
For an empty term require $P_{a_i}(\varnothing)\ge g$
with $g=.536913375707$. Write $\nu$ for the resulting change of measure. We claim
\[
 \int\phi_i\,d\nu\ge g e_i.
\]
For full bands this follows by counting the marked subsets
with the displayed binomial factors. For a partial band there
is only one expanded multiset $w$. Its contribution is
$(-1)^{j_i}P_{a_i}(w)$ times the proportion of the prescribed
region under product harmonic measure, hence is nonnegative.

This applies to the quartered pairs, the fourteen additions
and the strips above $.333$. The different measure for $r=1$
occurs only below $.28$, where no partial singleton band occurs.

Here are the integer totals of the changes, in units of $10^{-15}$.
\[
 \begin{array}{c|r|r}
 r&\#\{t:v_t\ne0\}&10^{15}\sum_{|t|=r}v_t\\\hline
 1&23&1434062942420549\\
 2&874&-1338522583551356\\
 3&343&588595329810890\\
 4&6588&-216559698985289\\
 5&2621&72635194491549\\
 6&4435&-3343634075499\\
 7&532&45825596912
 \end{array}
\]
The file \texttt{dual2/first.txt} gives the individual integers.
The four empty sums, in the same units, are
\[
 536913375707756,\quad536913375708442,\quad
 536913375708871,\quad536913375709052 .
\]
The rational verification in \texttt{dual2/verify.py} checks
\eqref{d2:interval} and \eqref{d2:marks} directly for the given
lists. For $z\ge1$ it uses
$2\sum_{j=0}^{10}((z-1)/(z+1))^{2j+1}/(2j+1)$ as a lower
bound for $\log z$, rounding down logarithms of band ratios
to units of $10^{-20}$. For $Z_c$ it uses $256$ equal intervals
with the midpoint rule, rounding each contribution down in
units of $10^{-21}$. To see the direction write
$B(x)/x=d(x)L(x)$ with
$d(x)=1/(x(1-x))$, $L(x)=\log((.64-x)/.36)$.
One has $d''>0$, $L>0$ and
\[
 -2d'(x)(.64-x)\ge d(x)
\]
since $2(1-2x)(.64-x)\ge 2(.442)(.361)>.279(.721)\ge x(1-x)$
for $.055\le x\le .279$. Consequently
\[
 (dL)''=d''L-\frac{2d'}{.64-x}-\frac{d}{(.64-x)^2}>0.
\]

Finally apply Lemma~\ref{amp:odd} with the new density and
subtract $g\sum_i e_i y_i=g$. This gives
$S(y)\le4-g+K_0 U(y)$ as required. The degree fifteen Taylor
polynomial at $-(4-g)/K_0$ gives the stated strict lower bound.
\end{proof}

\subsection{Using the individual estimates on the lower bands}
\label{d2:fixed}

\sectionopening{In this subsection, we use the individual
estimates of Section~\ref{amp:data} on the lower bands and of
Section~\ref{sec:joint} on the $362$ high terms. The new
density replaces that of Section~\ref{d2:universal}.}

\begin{lemma}\label{d2:gap}
For a list of $j$ full low bands on support $a$, put
\[
 C_i=
 \frac{4(-1)^j c}{a}
 \frac{\prod_{u}\log(h_u/\max(a,l_u))}
 {\prod_u m_u!},\qquad c=e^{-\gamma}/2 ,
\]
where the numerator counts bands with multiplicity and the
denominator contains one factorial for each distinct band. Then the
right side of Lemma~\ref{amp:odd} is at least
$s_i+[C_i-s_i]_+$.
\end{lemma}
\begin{proof}
Fix the marked sizes and write $x$ for the remaining sum.
By the endpoint bounds in the proof of Lemma~\ref{amp:odd}, $x>a$.
The densities $J_o,J_e$ of respectively odd and even
positive numbers of residual factors satisfy
\[
 xJ_o(x)=1+\int_0^{x-a}J_e(t)\,dt,\qquad
 xJ_e(x)=\int_0^{x-a}J_o(t)\,dt \qquad (x>a)
\]
with zero initial values on $(0,a]$, as in Lemma~\ref{amp:odd}.
The delay equations and the initial values give
\[
 J_o(x)=\frac{\bar F(x/a)}a\ge\frac ca,\qquad
 J_e(x)=\frac{\bar f(x/a)}a\le\frac ca \qquad(x>a).
\]
Thus the residual density in the odd integral is $J_o$ for
even $j$ and $-J_e$ for odd $j$, including the sign of the
marks. Integration gives $C_i$ as a lower bound. Taking the
maximum with $s_i$ from Lemma~\ref{amp:odd} proves the claim.
\end{proof}

We enlarge the regions used in \eqref{d2:interval}.
An exponent above $.36$ is called a residual exponent only
within this subsection. We allow the following three cases.
\begin{enumerate}
\item For $H_t\le .64$ use the two completions of
Section~\ref{d2:universal}. For two residual exponents,
$r\ge2$ and $H_t\le .28$, use
\[
 M_{t,2}=m_t\{B(L_t)+B(H_t)\}/2 .
\]
Indeed $B$ is concave and decreasing on this interval, by
differentiation. The mean of the sum under the independent
harmonic laws is at most $(L_t+H_t)/2$. Apply the endpoint
chord. In this case $t$ contains no pair or singleton using
a partial band, so the full conditional measure may be used.
\item For $L_t<.64<H_t$ use one residual exponent and
restrict the small sum to at most $.64$.
\item For $L_t<1<H_t$ use no residual exponent and
restrict the small sum to exactly one.
\end{enumerate}
The last two cases are disjoint for $r\le7$ since
$H_t-L_t<.36$. In each case use only the indicated regions
for that multiset. The signs in \eqref{d2:interval} use the
parity of the total number of exponents.

\begin{lemma}\label{d2:vol}
Suppose that all choices of marked bands in a multiset
$t$ depend only on its band multiplicities. For zero or one
residual exponent a lower bound for the available mass is
\[
 \frac{V}{\prod_c m_c(t)!}\prod_j\frac1{\bar x_j},
\]
where the $x_j$ are all the exponents, $V$ is the volume
in all but the last coordinate before ordering and $\bar x_j$
are the coordinate means for this volume.
\end{lemma}
\begin{proof}
Let $\mathbb E$ denote average with respect to normalized
volume on the slice before ordering. By Jensen's inequality,
\[
 \mathbb E\prod_j x_j^{-1}
 \ge \exp\left(-\sum_j\mathbb E\log x_j\right)
 \ge \prod_j(\mathbb E x_j)^{-1}.
\]
Multiply by $V/\prod_c m_c(t)!$. For one residual exponent
with $H_t\le .64$ one may take the larger of this bound and
$M_{t,1}$.

Here are explicit formulas for the means and volume.
Put $w_i=h_i-l_i$ on the $r$ small bands. Let $d=r$ when
one residual exponent remains and $d=r-1$ otherwise.
Put $R=.64-L_t$ or $R=1-L_t$, respectively. For $A$ a
subset of the $r$ indexed bands set $z_A=[R-\sum_{i\in A}w_i]_+$.
By inclusion and exclusion on a simplex,
\[
 \begin{aligned}
 d!V&=\sum_A(-1)^{|A|}z_A^d,\\
 (d+1)!V(\bar x_i-l_i)&=
 \sum_A(-1)^{|A|}z_A^d
   \{z_A+(d+1)w_i\mathbf1_{i\in A}\}.
 \end{aligned}
\]
Indeed after translation the mean of each free simplex
coordinate is $z_A/(d+1)$, as is the mean of the last
coordinate on the equality simplex. For the inequality
one may truncate $R$ at $\sum_iw_i$. For the equality one
may reflect every $x_i$ about the middle of its band and
use $\sum_iw_i-R$ instead of $R$. Obtain any residual mean by
subtraction from one.
\end{proof}

\begin{lemma}\label{d2:prescribe}
In the second and third cases above one may prescribe
the independent harmonic laws on selected small coordinates
and use a common lower bound for the remaining volume and
density over these choices.
\end{lemma}
\begin{proof}
Take as prescribed coordinates all those in bands starting
at $.333$ or higher, both bands of every quartered pair present,
and band $\mathtt B$ when paired with $\mathtt C,\mathtt D$
or $\mathtt E$. Include all copies of every such band.
Write $P$ for their multiset. Take $m\ge1$ remaining coordinates
in intervals $[l_i,h_i]$, including $[.36,1]$ for the residual
exponent if present. Their prescribed sum $R$ lies in
$[1-H_P,1-L_P]$. We require this interval to lie strictly
between the two sums of the remaining endpoints. Otherwise
we omit the contribution.

Let $V(R)$ denote the volume in $m-1$ coordinates. Then
\[
 V(R)=\bigl(\mathbf1_{[l_1,h_1]}*\cdots*
          \mathbf1_{[l_m,h_m]}\bigr)(R)
 \ge V_0:=\min\{V(1-H_P),V(1-L_P)\}.
\]
Indeed convolution with an interval preserves symmetry and
monotonicity in the distance from the translated center.
For a symmetric decreasing function $f$ the derivative of
$\int_{t-h}^{t+h}f(v)\,dv$ is $f(t+h)-f(t-h)\le0$ almost
everywhere for $t\ge0$. For $m=1$ use $V_0=1$. Otherwise
apply the equality formula of Lemma~\ref{d2:vol} at the
smaller distance from the endpoint sums.

Choose $z>0$ such that $b_i=\min(h_i,z)$ satisfy
$\sum_i b_i=1-L_P$, and set $A=\prod_i b_i$. Since
$x_i\le b_i$ whenever $b_i<z$,
\[
 \log\frac{\prod_i x_i}{A}
 \le\sum_i\frac{x_i-b_i}{b_i}
 \le\frac{R-(1-L_P)}z\le0.
\]

A mass available with the prescribed laws is therefore
\[
 \frac{V_0\prod_{c\in P}\log(h_c/l_c)}
      {A\prod_c m_c(t)!}.
\]
Indeed, after fixing the prescribed coordinates use the uniform
law on each remaining slice. Its density after multiplying by
the displayed mass is at most the product harmonic density,
accounting for the permutations of equal bands as before.

The only partial choices depend on coordinates in $P$.
Consequently the change for a fixed partial choice of marks
is still the corresponding product harmonic proportion times
the change for the containing bands. This also applies when
some required coordinates are repeated. In the first case
$H_t\le.64$ we keep the original product harmonic law for
one residual exponent whenever any partial band is present.
\end{proof}

\subsection{Arithmetic of the individual comparison}\label{d2:calc}

\sectionopening{In this subsection, we apply the volume estimates of
Section~\ref{d2:fixed} to the individual signed estimates of
Section~\ref{sec:joint}.}

We impose \eqref{d2:interval} on each multiset, now
with the improved masses of Lemmas~\ref{d2:vol} and
\ref{d2:prescribe}. We relax \eqref{d2:marks} only when
Lemma~\ref{d2:gap} gives an explicit positive difference.
For a complete list the required condition becomes
\[
 (-1)^{j_i}\sum_w P_{a_i}(w)+[C_i-s_i]_+\ge0 .
\]
For the original low lists we use the larger integer in the
two columns headed \texttt{two} of \texttt{plus\_prime.tsv}
and \texttt{variation.tsv} in units of $10^{-15}$, exactly
as in \cite[Section~9]{G}. We leave out the thirteen exceptional
lists, the star, the quartered pairs and the fourteen changes
when forming the additional differences, keeping the
unrelaxed conditions there.

We use $.28072974<c<.28072975$. For the lower bound see
\cite[Section~9]{G}. For the upper bound, the trapezoidal
inequality for $1/x$ gives, at $n=10000$,
\[
 \gamma>H_n-\log n-\frac1{2n}>.57721566,\qquad
 H_n=\sum_{k=1}^n\frac1k.
\]
Indeed, $\log n=4(3\log2+\log(5/4))$ and, for $x\ge1$,
\[
 0\le\log x-2\sum_{j=0}^{10}\frac{u^{2j+1}}{2j+1}
 \le\frac{2u^{23}}{23(1-u^2)},\qquad u=\frac{x-1}{x+1}.
\]
Thus $2c<\sum_{j=0}^{14}(-.57721566)^j/j!<2(.28072975)$.

For each of the $362$ terms of Section~\ref{rn:integrate}
use its lower coefficient at $D_1=14/23$ before the last rounding.
If $q_i$ is its integer in \texttt{ref\_num/replay\_14\_23.tsv}, $s_i(D_1)<
(q_i+1)10^{-15}$. Here the marked region is a product with
one strip $[\alpha,\beta)$ in a band $[l,h)$ above $.333$.
The proof of Lemma~\ref{d2:gap} applies to this rectangle
with its actual endpoints. Its signed mass change is
\[
 (-1)^{j_i}P_{a_i}(w)\frac{\log(\beta/\alpha)}{\log(h/l)}
\]
for the containing multiset $w$, by the harmonic law on that
coordinate. Thus we can allow a negative value of
$(-1)^{j_i}P_{a_i}(w)$ of magnitude at most
\[
 [C_i-(q_i+1)10^{-15}]_+\frac{\log(h/l)}{\log(\beta/\alpha)} .
\]
Test this for every individual strip. No additional difference
is used on the empty lists.

\begin{proposition}\label{d2:final}
For the individual estimates of Section~\ref{sec:joint} and
$K\ge6.4114$,
\[
 \sum_i y_i s_i(D_1)-K U(y)\le 2.996309983688 .
\]
Consequently $b_{\rm joint}>.62666637$.
\end{proposition}
\begin{proof}
The following sums of the $v_t$ are in units of $10^{-18}$.
\[
 \begin{array}{c|r|r}
 r&\#\{t:v_t\ne0\}&10^{18}\sum_{|t|=r}v_t\\\hline
 1&23&1434083013060941951\\
 2&884&-506185364664275372\\
 3&415&736860661093846624\\
 4&8922&-440415034025638177\\
 5&51441&-585347905849709677\\
 6&85062&420105882366305454\\
 7&72352&-55411235669448746
 \end{array}
\]
The four values $10^{18}P_a(\varnothing)$ in order are
\[
 \begin{array}{rr}
 1003690016312022057,&1003690016312017044,\\
 1003690016312028718,&1003690016312021389 .
 \end{array}
\]
These integers are obtained by the following finite test.
For each entry of \texttt{dual2/broad.txt}, use
\eqref{d2:interval} with the masses above, computing the
volumes by inclusion and exclusion at common denominator
$18384000$ for the coordinates. For every indexed subset
of size at most six add the integer to the sum for its
multiset at each support containing the whole tuple.
This gives precisely $10^{18}P_a(w)$. The program
\texttt{dual2/check\_broad.py} checks all $219099$ entries
and all $2574$ marked and empty inequalities by rational
arithmetic. The positive differences used in this test
are rounded only by the indicated logarithm and constant
bounds. For a high term the factor
$\log(h/l)/\log(\beta/\alpha)$ is bounded from below
using the lower logarithm in the numerator and the upper
one in the denominator.

Let $\mu=\sum_{k=3}^{18}\mu_k$ and denote the resulting
density by $\rho$. With $K_0=6.4114$ and $g=1.003690016312$, the preceding
inequalities give
\[
 0\le\rho\le K_0,\qquad
 s_i(D_1)\le(4-g)e_i+\int\phi_i\rho\,d\mu .
\]
Multiplying by $y_i$ and summing, we obtain
\[
 \sum_i y_i s_i(D_1)\le4-g+K_0 U(y)\le2.996309983688+K U(y).
\]
Finally, for $x=-2.996309983688/6.4114$,
\[
 b_{\rm joint}\ge e^x>\sum_{j=0}^{15}x^j/j!>.62666637 .
\]
\end{proof}

\subsection{Changing coefficients on nested supports}
\label{d2:primal}

\sectionopening{In this subsection, we vary the coefficients of
Section~\ref{amp:data} on nested supports. Section~\ref{nr:second}
refines the resulting estimate for the angular integral.}

Let $Y$ be the final weight of \cite[Sections~8--9]{G}, including
the transfer between supports five and two. Write $y_{i,w}$
for the nonnegative amplitude of list $w$ on support $i$, in real
units. Form $Y'$ with the new amplitudes
\[
 y'_{i,w}=y_{i,w}-(-1)^{|w|}10^{-9}d_{i,w}.
\]
All unlisted integers $d_{i,w}$ are zero. In the next table
we give the changes on lists of three or six marks. The leading
digit denotes the support, numbered as in \cite{G}.
\[
\begin{array}{cr|cr}
(i,w)&d_{i,w}&(i,w)&d_{i,w}\\\hline
1,\mathtt{000022}&25640781&1,\mathtt{28B}&1647719\\
1,\mathtt{03G}&2454708&1,\mathtt{299}&16052445\\
1,\mathtt{04F}&3809323&1,\mathtt{34A}&13949\\
1,\mathtt{04G}&7253524&1,\mathtt{379}&13744325\\
1,\mathtt{05F}&5616705&1,\mathtt{388}&37745650\\
1,\mathtt{06F}&11134481&1,\mathtt{459}&58935093\\
1,\mathtt{12G}&1111901&1,\mathtt{468}&74898955\\
1,\mathtt{13F}&303401&1,\mathtt{477}&72111687\\
1,\mathtt{13G}&15991617&1,\mathtt{556}&13593769\\
1,\mathtt{14F}&8355901&1,\mathtt{557}&65029617\\
1,\mathtt{19A}&1997377&1,\mathtt{566}&64391683\\
1,\mathtt{1AA}&19324038&2,\mathtt{000000}&90825650\\
1,\mathtt{1AB}&22253113&2,\mathtt{02F}&7505731\\
1,\mathtt{25E}&528637&2,\mathtt{13E}&7328653\\
1,\mathtt{26E}&7933466&3,\mathtt{000000}&1850053775\\
1,\mathtt{27B}&2168302&3,\mathtt{14A}&5120785\\
\end{array}
\]
For the pairs use the next table. Zero entries also apply
to absent lists.
\[
\begin{array}{c|rrrr}
w&d_{1,w}&d_{2,w}&d_{3,w}&d_{4,w}\\\hline
\mathtt{1H}&0&0&12755213&-12755213\\
\mathtt{1I}&0&0&7947148&-7947148\\
\mathtt{1J}&0&0&7093719&-7093719\\
\mathtt{1K}&0&845794&14525783&-15371577\\
\mathtt{1L}&0&0&30968445&-30968444\\
\mathtt{1M}&0&12168842&17744210&-29913052\\
\mathtt{1N}&0&25510425&-25510425&0\\
\mathtt{1O}&0&34089345&-34089345&0\\
\mathtt{1P}&7219486&18290939&-25510425&0\\
\mathtt{2H}&0&3784403&17549729&-21334132\\
\mathtt{2I}&0&5186406&23080207&-28266613\\
\mathtt{2J}&0&10876888&9560043&-20436931\\
\mathtt{2K}&0&14148964&-2104528&-12044436\\
\mathtt{2L}&0&20872003&-20872003&0\\
\mathtt{2M}&4176293&25736758&-29913051&0\\
\mathtt{2N}&15066323&-5592667&-9473656&0\\
\mathtt{2O}&32073676&-32073676&0&0\\
\mathtt{2P}&25510425&-25510425&0&0\\
\mathtt{3H}&0&19268626&-19268626&0\\
\mathtt{3I}&0&27301442&-27301442&0\\
\mathtt{3J}&0&18121797&-18121797&0\\
\mathtt{3K}&5041452&-5041452&0&0\\
\mathtt{3L}&17044673&-17044673&0&0\\
\mathtt{3M}&29913051&-29913051&0&0\\
\mathtt{3N}&4036849&-4036849&0&0\\
\mathtt{4H}&10689706&-10689706&0&0\\
\mathtt{4I}&15137613&-15137613&0&0\\
\mathtt{5G}&14053586&-14053586&0&0\\
\mathtt{Pw}&0&12818363&-12818363&0\\
\end{array}
\]

\begin{proposition}\label{d2:change}
With the estimates on the low terms fixed as in
Section~\ref{d2:calc}, a signed lower bound $S$ and an angular
upper bound $U$ for $Y$ give the following coefficients for
$Y'$.
\[
 S'=S-.009642007171841553402347,\qquad
 U'=U-.001681893805137164754757 .
\]
Here $S$ is obtained by adding the individual signed bounds,
allowing also a final rounding down. The comparison
$S'-K(U'+\log(1/b))$ exceeds the original one by more than
$.00114128$ for $K\ge6.4114$.
\end{proposition}

\begin{proof}
The two tables and \cite[Appendix~A]{G} give
\[
 y'_{i,w}\ge0,\qquad \sum_{i=1}^j d_{i,w}\ge0
 \quad(1\le j\le5).
\]
At each tuple the active supports are an initial segment.
For a fixed list the number of marked choices is the same
on every active support where that list occurs, since all
coordinates exceed the support cutoff. Consequently $Y'\le Y$
pointwise. For a prime there are too few factors to choose two marks.
In a semiprime in the trimmed sum, the larger exponent is at
least $1/2-o(1)$, while all changed marks lie below $.36$.
Hence the pointwise conclusions on primes and pairs are unchanged.

For every changed list take $p_{i,w}$ to be $10^{15}$ times its
signed lower bound per unit amplitude. Use the larger of the
two integers specified in Section~\ref{d2:calc}, except that
$p_{1,\mathtt{000022}}=0$ by \cite[Section~9]{G}. Then
$(-1)^{|w|}p_{i,w}\ge0$ and
\[
 10^{24}(S-S')=\sum_{i,w}d_{i,w}|p_{i,w}|=9642007171841553402347.
\]
The exceptional six original terms involving $e^{-\gamma}$
are unchanged. This proves the first claim.

In the angular integral ignore all band and support endpoints.
They lie in a finite union of hyperplanes of zero measure on the
simplices of ranks at least three. Write $t$ for the complete
multiset of bands below $.36$, split as in
Section~\ref{d2:universal}. For $t=\varnothing$ the difference
vanishes. Otherwise the support $i$ is active exactly when
$\min_{c\in t}l_c\ge a_i$, where $a_i$ is its cutoff.
The difference $Y-Y'$ is precisely $10^{-9}A_t$ with
\[
 A_t=\sum_{i,w}d_{i,w}\mathbf1_{\min_{c\in t}l_c\ge a_i}
            \prod_J\binom{n_J(t)}{m_J(w)} ,
\]
where $n_J(t)$ counts the coordinates in the marked interval
$J$ and $m_J(w)$ is its required multiplicity. All changed
lists use full intervals.

For a lower bound $10^{-9}B_t$ on $Y$ use the following
rules. Count all complete original lists on their supports.
Omit the quartered pairs and the pairs involving a strip
above $.333$. For singleton strips use the largest amplitude
of any strip of the support in the corresponding band, taking
zero if absent. These singleton terms have negative sign.
In the additions retain only the complete pairs
$\mathtt{8F},\mathtt{9E},\mathtt{AD},\mathtt{AE}$
with the transfer on $\mathtt{9E}$ performed in full.
Thus on support two their coefficients in the same units are
\[
 24808526,\quad 92220145,\quad 70375794,\quad67289594 ,
\]
and $\mathtt{9E}$ on support five is deleted. All omitted
pair terms are nonnegative. It follows pointwise that
\[
 [Y]_+-[Y']_+=\min(Y-Y',[Y]_+)\ge 10^{-9}\min(A_t,[B_t]_+).
\]

For each multiset used let $r=|t|$ and let $\tau$ be the
number of coordinates above $.36$. The minimum possible
sum of any changed list exceeds $.28$, so $\tau\le1$ when
$A_t>0$. Use $\tau=1$ for $L_t<.64$ and $\tau=0$ for
$L_t<1<H_t$. Let $m(t,\tau)$ be the volume bound of
Lemma~\ref{d2:vol} on the corresponding slice. We may apply
that bound to all these multisets because the displayed
lower estimate is constant on the entire slice, even if some
unchanged marks use partial bands. Sum the integers
\[
 \left\lfloor10^{15}m(t,\tau)\min(A_t,[B_t]_+)\right\rfloor
\]
on the indicated sets in \texttt{dual2/wordsl.txt}. This gives
lower bounds in units of $10^{-24}$.
\[
 \begin{array}{c|r|r}
 (r,\tau)&\text{multisets}&\text{sum}\\\hline
 (3,1)&3&2732052783236\\
 (4,1)&634&829752456445360896539\\
 (5,0)&122&10680153933360638474\\
 (5,1)&1271&91453160234650793746\\
 (6,0)&44902&632456869535411409272\\
 (6,1)&515&486543981902949776\\
 (7,0)&45799&106647485754996544567\\
 (7,1)&249&57635936798446941\\
 (8,0)&51926&10352678208742917365\\
 (8,1)&292&6818373887374841\\
\hline
 \text{total}&145713&1681893805137164754757
 \end{array}
\]
The calculation in \texttt{dual2/angularl.py} checks all initial
sums, the distinctness of the multisets and both numerical
estimates. Its file \texttt{dual2/selected.txt} gives the support
number minus one, the list, $d_{i,w}$, the original amplitude
numerator and $p_{i,w}$. On every unused region
$[Y]_+-[Y']_+\ge0$, so no estimate for the omitted volume
is required. This proves the second claim. Substitution at
$K=6.4114$ gives the last assertion.
\end{proof}

\subsection{A refinement using the coordinate variances}\label{nr:second}

\sectionopening{In this subsection, we refine Proposition~\ref{d2:change}
on the same multisets by retaining a quadratic term in the volume
estimate of Section~\ref{d2:fixed}.}

Write $\mu_i$ and $\sigma_i^2$ for the mean and variance of $x_i$
under normalized volume on the slice before ordering.

\begin{proposition}\label{nr:strong}
For the same coefficients $Y'$ one may take
\[
 U'=U-.001685383445747858159942 .
\]
\end{proposition}
\begin{proof}
Use $r,\tau,d,l_i,h_i,w_i,z_A,V$ as in Lemma~\ref{d2:vol},
so $d=r+\tau-1$. For $1\le i\le r$, Taylor's inequality gives
\[
 -\log(x_i/\mu_i)\ge 1-x_i/\mu_i+
                \frac{(x_i-\mu_i)^2}{2h_i^2}
\]
since $(-\log x)''\ge h_i^{-2}$ throughout that interval.
For the residual coordinate, if present, retain only the
linear lower bound. As $\mathbb E(x_j-\mu_j)=0$, we obtain
\[
 \mathbb E\prod_{j=1}^{r+\tau}\frac{\mu_j}{x_j}
 \ge 1+\sum_{j=1}^{r+\tau}\mathbb E\log\frac{\mu_j}{x_j}
 \ge 1+\sum_{i=1}^r\frac{\sigma_i^2}{2h_i^2}.
\]
This last expression multiplies the bound in Lemma~\ref{d2:vol}.

For the numerical calculation put $c_{Ai}=w_i\mathbf1_{i\in A}$.
The same translated simplices as in Lemma~\ref{d2:vol} give
\begin{align*}
 (d+1)(d+2)d!V\bigl(\sigma_i^2+(\mu_i-l_i)^2\bigr)
 &=\sum_A(-1)^{|A|}z_A^d\bigl\{2z_A^2+2(d+2)z_A c_{Ai}\\
 &\hspace{7em}+(d+1)(d+2)c_{Ai}^2\bigr\}.
\end{align*}
Indeed each coordinate of a uniform simplex of dimension $d$
and total $z>0$ has first two moments $z/(d+1)$ and
$2z^2/((d+1)(d+2))$, by integration against the density
$d(1-x/z)^{d-1}/z$.

Using the original $R$, the calculation in
\texttt{nestedref/independent.py} replaces $m(t,\tau)$ by
\[
 m(t,\tau)\left(1+10^{-18}\sum_{i=1}^r
 \left\lfloor10^{18}\frac{\sigma_i^2}{2h_i^2}\right\rfloor\right)
\]
before taking the integer part in Proposition~\ref{d2:change}.
The sums in units of $10^{-24}$ are
\[
\begin{array}{c|r|r}
r&\tau=0&\tau=1\\\hline
3&0&2739778743299\\
4&0&831433814712213758088\\
5&10690595208582220574&91757103241533126086\\
6&633589827233485524469&487646303458987030\\
7&106964629056256109944&57832750902557041\\
8&10395150547863872463&6843953783260948
\end{array}
\]
Their sum gives the stated decrease.
\end{proof}

\paperpart{Representation bounds and the joint comparison}
\section{The numerical comparison}\label{sec:result}

\sectionopening{In this section, we estimate $K_{\rm act}$ of
Theorem~\ref{thm:actual}. We then combine the three disjoint
changes in Section~\ref{res:changes} and apply
Proposition~\ref{intro:comparison}.}

\subsection{The fixed coefficient}\label{res:bounds}
\sectionopening{In this subsection, we estimate $H_5$ and $H_6$ of
Lemma~\ref{lem:clip} by the subdivision of \cite[Section~4]{G}.
The estimates for $H_3$ and $H_4$ are given in
Sections~\ref{sec:high3} and~\ref{sec:fourth-direct}.}

\begin{lemma}\label{res:late}
The fifth and sixth integrals satisfy
\[
 10^{18}H_5\ge9099223098674308,\qquad
 10^{18}H_6\ge3083439581439755 .
\]
\end{lemma}
\begin{proof}
The lower sums at depth $j$, with mesh parameter $m$ and
the indicated upper bound on the angular coordinates, are
\[
\begin{array}{c|r|c|r|r}
 j&m&\text{delay}&\text{upper bound}&10^{18}\text{ times the lower sum}\\\hline
 5&64&(2,4)&7&8454540084566157\\
 5&42&(4,6)&9&644683014108151\\
 6&26&(1,3)&8&2037518886972346\\
 6&24&(3,4)&8&914493541727531\\
 6&18&(4,5)&8&131427152739878
\end{array}
\]
The program \texttt{direct/broad/grid.py} separates the first
integer into its $24$ residue classes. At each depth the delay
intervals have disjoint interiors. Adding the last column at
each depth proves the lemma.
\end{proof}

\begin{proposition}\label{res:act}
For the fixed choices of Section~\ref{sub:actual-data},
\[
 6.437347063503820641<K_{\rm act}<6.453688150736546786.
\]
With $S=4.696625$ and $U=.288676$ the threshold satisfies
\[
 .643447945173807738<\exp(U-S/K_{\rm act})<.644637724896788465 .
\]
\end{proposition}
\begin{proof}
The Taylor lower sum of Section~\ref{sub:clipupper} and
Propositions~\ref{sc:boththird}, \ref{prop:refined5} and
\ref{lastsix:score} give
\[
 \begin{aligned}K_{\rm act}&>6.423178392972689978+.012491850553735625\\ &\quad+.001284260944357806+.000392559033037232 .\end{aligned}
\]
The last three terms concern respectively first failures at
three, first failures at five, and terms retained through six.
For the reverse bound, Proposition~\ref{sc:total},
Lemma~\ref{lem:clip} and Propositions~\ref{prop:high3}
and~\ref{prop:fourth-direct}, together with Lemma~\ref{res:late}, give
\[
 K_{\rm act}<6.499004255226728460-.045316104490181674 .
\]
The comparison already includes the lower choice at three.
No further subtraction of $\Delta_{\rm lift}$ is made.
Bound the exponential at the two rational endpoints by
the alternating series through degrees $31$ and $32$.
\end{proof}

\subsection{Three changes of the upper sieve}\label{res:changes}
\sectionopening{In this subsection, we combine the estimates of
Sections~\ref{prod29:mean}, \ref{refcut:group} and~\ref{refcut:slice}
for the two partition conditions of Section~\ref{univ:test}
and the extension in Proposition~\ref{half:extension}.}

\begin{lemma}\label{res:shift}
On the omitted triples admitting the continuation of
Section~\ref{sc:stagereplay}, the limiting coefficient
decreases by at least $.005283372783660908$.
\end{lemma}
\begin{proof}
Put $m=16000$ and $J=512$. By Lemma~\ref{prod29:stage},
before comparing $u$ with $-D$ we may add
\[
 \left\lfloor\frac{ABc_n}{m}\right\rfloor=\left\lfloor
 \frac{A m (36c_n)[4k-R-5]_+}
 {108(k-1)(R-k+2)(R+1)}
 \right\rfloor .
\]
Since $k>m/15$ and $R>2k$, this integer is less than $A$.
The numerator is at most $100Am^2$. In integer coordinates
divide $[d,H]$ at
\[
 d_j=d+\left\lfloor j(H-d)/6\right\rfloor,\qquad 0\le j\le6 .
\]
Apply Lemma~\ref{sc:trapezoid} on each $[d_j,d_{j+1}]$.
Summing over the $32$ residue classes of the first integer
in \texttt{direct/advanced/mean.py} gives
\[
 \begin{array}{c|r|r}
 \text{omitted triples}&\text{positive terms}&10^{18}\text{ times the lower sum}\\\hline
 53507958&25342112&5283372783660908
 \end{array}
\]
as required.
\end{proof}

\begin{proposition}\label{res:upper}
For each of the three partition conditions,
\[
 \mathcal K<K_1=6.442406630176069033 .
\]
\end{proposition}
\begin{proof}
Let $A,B,C$ denote the regions of Lemma~\ref{res:shift} and
Propositions~\ref{refcut:groupscore} and~\ref{refcut:slicerange},
respectively. An interval continuation exists on $A$ and fails
the necessary condition on $B$. Hence
\[
 A\cap B=\varnothing,\qquad A\cup B\subseteq\{t_1\le\rho\},
 \qquad C\subseteq\{t_1>\rho\}.
\]
Subtracting the three contributions in Proposition~\ref{res:act} gives
\begin{equation}\label{res:K}
\begin{aligned}
 \mathcal K
 &<6.453688150736546786-.005283372783660908\\
 &\qquad -.000043651268286845-.00595449650853\\
 &=6.442406630176069033=:K_1 .
\end{aligned}
\end{equation}
The same choices are admissible under Proposition~\ref{half:extension}. The strict difference of Theorem~\ref{refcut:strictlimit}
is a separate comparison of infima.
\end{proof}

\subsection{Application to representations}\label{res:repr}
\sectionopening{In this subsection, we compare the coefficients of
\cite{G} with those of Proposition~\ref{d2:change}. In both cases
we use the signed estimate of Section~\ref{rn:integrate}.}

\begin{theorem}\label{res:theorem}
For each fixed $A>0$, all sufficiently large even $N$ and
all intervals $I\subset[0,1]$ of length $\delta\ge(\log N)^{-A}$,
\[
 D_{.643375,.055}(N,I)>.000002\,\delta H_N,\qquad
 D_{.643395,.055}(N,I)>.0002\,\delta H_N .
\]
\end{theorem}
\begin{proof}
Put $S_0=4.699833217612142418409151$ and $U_0=.288676$.
By Propositions~\ref{d2:change} and~\ref{nr:strong} the
changed coefficients permit
\[
 S_1=4.690191210440300865006804,\qquad
 U_1=.286990616554252141840058 .
\]
Here $S_0$ is the sum in Section~\ref{rn:integrate} after
retaining all the earlier low contributions. Put
$z=(1-b)/(1+b)$ and use
\[
 \log(1/b)\le 2\sum_{j=0}^{29}\frac{z^{2j+1}}{2j+1}
       +\frac{2z^{61}}{61(1-z^2)}.
\]
Substitution in \eqref{res:K} gives
\[
\begin{array}{c|c|c}
 i&b&S_i-K_1(U_i+\log(1/b))>\\\hline
 0&.643497&.00000794\\
 1&.643375&.00000233\\
 1&.643395&.00020260
\end{array}
\]
Each $b$ satisfies $b/(1+b)>.365$. Choose the exceptional
interval and level as in Section~\ref{rn:exceptional}, then
the finite sieve and contraction of Theorem~\ref{part:sharp}.
The last two strict inequalities allow these choices with
$\eta=.000002$ and $.0002$, respectively. Proposition~\ref{intro:comparison}
now applies uniformly in $I$.
\end{proof}

\section{The joint infimum}\label{sec:joint}
\sectionopening{In this section, we combine the infimum for the
upper sieve in Section~\ref{part:conclusion} with the linear
program of Section~\ref{amp:poly}. We first justify passage to
the common level $D_1=14/23$ of Theorem~\ref{rn:sharp}.}

Use either partition condition of Section~\ref{univ:test}
or the extension of Proposition~\ref{half:extension}.
Write $\mathcal K$ for its infimum with variable first cutoff
and arbitrary odd omissions. Use the same upper sieve for
all excluded pairs and angular cells.
Keep the supports, regions, normalization and individual
estimates of Section~\ref{amp:data}, with one change.
For each of the $362$ terms in Section~\ref{rn:integrate}
use its individual chord estimate before the last downward
rounding, with a common $D\in[.6034,D_1)$, $D_1=14/23$.
The test in Section~\ref{rn:length} is required on all the
prescribed terms, including any with zero amplitude, for every
sufficiently small fixed $\varepsilon>0$. On the remaining
region use the estimates of Section~\ref{rn:exceptional} and
let $\varepsilon$ tend to zero. Write $s_i(D)$ for the resulting
individual coefficients,
including those independent of $D$. Define $s_i(D_1)$ by
continuity from below. The angular integral is evaluated
on the full cells of Section~\ref{amp:poly}.

\begin{lemma}\label{joint:passage}
For each fixed $y_i\ge0$ with $e\cdot y=1$, the limiting
signed lower coefficient is
\[
 S_1(y)=\lim_{D\uparrow D_1}\sum_i y_i s_i(D)
       =\sum_i y_i s_i(D_1),\qquad
 s_i(D_1)=\sup_{.6034\le D<D_1}s_i(D).
\]
\end{lemma}
\begin{proof}
All the entries used for the $362$ terms are continuous and
nondecreasing by the formulas in Proposition~\ref{mixed29:main}.
Indeed, for $D<D'<D_1$,
\[
 \begin{aligned}
 V_-(D-s,a)&\le V_-(D'-s,a),\\
 -V_+(D-s-s',a)&\le -V_+(D'-s-s',a).
 \end{aligned}
\]
All masses, meshes, rounded coordinates and admissibility
decisions are fixed. Use the exact series and logarithms in
Section~\ref{rn:integrate} at the specified arguments.
The positive part for a pair can be taken separately because
the pair count is nonnegative. For any fixed $D<D_1$ and
fixed $\varepsilon$, choose $\gamma$ subject also to
$0<1000\gamma<D_1-D$. Use the assignments at
$D_1-1000\gamma>D$ in Theorem~\ref{rn:sharp}, since all
residual lists at $D$ pass the same square and cube
restrictions at the larger level. Proposition~\ref{rn:level}
gives the limiting bounds at $D_1$.

For each fixed $y\in\mathcal Y$ we obtain, in this order,
\[
 \liminf_{\substack{N\to\infty\\2\mid N}}\ \inf_{|I|\ge L_N^{-A}}
 \Sigma(Y_y)
 \ \ge\ \sup_{.6034\le D<D_1}\sum_i y_i s_i(D)
 \ =\ \sum_i y_i s_i(D_1).
\]
The equality follows from monotonicity and $y_i\ge0$.
Passing to the limit in Lemma~\ref{amp:odd} gives the same
inequalities at $D_1$.
\end{proof}

\begin{theorem}\label{joint:thm}
For this family the infimum of $b$ giving a strictly positive
comparison is the computable number
\begin{equation}\label{joint:b}
 b_{\rm joint}=
 \exp\left(-\max_{(y,z)\in\mathcal V}
 \left\{\frac{\sum_i y_i s_i(D_1)}{\mathcal K}
                 -\sum_C m_C z_C\right\}\right).
\end{equation}
It satisfies
\[
 .626712381992394<b_{\rm joint}<.643375 .
\]

At $b=b_{\rm joint}$ the supremum of the lower coefficients
is zero. The supplementary input at one half decreases
the infimum of $b$ by more than $3.8\cdot10^{-20}$ relative
to either original partition condition.
\end{theorem}
\begin{proof}
\proofstep{The upper coefficient}
For the original partition conditions use Theorem~\ref{part:sharp}.
By Proposition~\ref{half:extension} the additional condition
also gives a finite union of rational polyhedra with stability
constant $1/4096$. Proposition~\ref{refcut:bounds} gives
$\xi\le.204117<.20415338$. Thus \eqref{cut:integral}
and \eqref{part:fast} apply with first cutoffs increasing to $\xi$.
In all three cases $\mathcal K$ is computable and
\[
 6.412407389971336<\mathcal K<K_1<6.45
\]
by Propositions~\ref{refcut:bounds} and~\ref{res:upper}.

\proofstep{The supremum of the lower coefficients}
Apply Lemma~\ref{joint:passage} to the limiting signed estimates.
For $9/16<b<1$, denote the maximum in \eqref{joint:b} by $R$.
For every admissible choice its lower coefficient is bounded
above by
\[
 \sum_i y_i s_i(D_1)-\mathcal K\bigl(U(y)+\log(1/b)\bigr)
 \le\mathcal K\bigl(R-\log(1/b)\bigr)
\]
by Theorem~\ref{amp:theorem}.
Conversely fix a maximizing vertex $(y,z)$. For $\tau>0$,
Proposition~\ref{rn:level}, Theorem~\ref{part:sharp} and
Section~\ref{amp:poly} permit simultaneous choices
\[
 S>S_1(y)-\tau,\qquad K<\mathcal K+\tau,\qquad U<U(y)+\tau.
\]
Indeed choose $\varepsilon$ first and then $\gamma$ as in
Lemma~\ref{joint:passage}. The distribution estimate of
Section~\ref{dl:transfer} is independent of $y$.
Fix all parameters before taking the lower limit in $N$.
Letting $\tau\downarrow0$ gives
\[
 \sup\{S-K(U+\log(1/b))\}=\mathcal K\bigl(R-\log(1/b)\bigr).
\]

\proofstep{Bounds for the infimum}

The coefficients of Proposition~\ref{d2:change} preserve the
six terms involving Euler's constant. By Proposition~\ref{nr:strong}
and \eqref{res:K},
\[
 R\ge
 \frac{4.690191210440300865006804}{6.442406630176069033}
 -.286990616554252141840058>\log(1/.643375)>.44 .
\]
The first strict inequality follows from the logarithm
estimate in Section~\ref{res:repr}.

In the other direction Proposition~\ref{d2:final} gives
\[
 R\le\frac{2.996309983688}{\mathcal K}
 <\frac{2.996309983688}{6.412407389971336}=t,\qquad
 \sum_{n=0}^{15}\frac{(-t)^n}{n!}>.626712381992394 .
\]
Proposition~\ref{amp:bound} excludes $b\le9/16$.
The finite maximum in Theorem~\ref{amp:theorem} and the
convergent enclosures for $\mathcal K$ and the coefficients
give computability. The formula for the supremum at
$\log(1/b)=R$ gives the equality assertion.

\proofstep{The input of length one half}
Use the notation of Theorem~\ref{refcut:strictlimit}
with subscripts $\mathrm{old}$ and $\mathrm{half}$.
At an old maximizing vertex put $S=\sum_i y_i s_i(D_1)$.
Since $S/K_{\rm old}=R_{\rm old}+U(y)\ge R_{\rm old}>.44$,
this same vertex gives
\[
 R_{\rm half}-R_{\rm old}
 \ge \frac{S}{K_{\rm old}}
       \frac{K_{\rm old}-K_{\rm half}}{K_{\rm half}}
 >.44\,\frac{9\cdot10^{-19}}{6.442406630176069033}.
\]
Write $b_{\rm old}$ and $b_{\rm half}$ for the respective
joint infima. Then
\[
 b_{\rm old}-b_{\rm half}
 \ge b_{\rm half}(R_{\rm half}-R_{\rm old})
 >3.8\cdot10^{-20}.
\]
\end{proof}

The infimum in \eqref{joint:b} is relative to the prescribed
regions and individual signed estimates. Section~\ref{d3:main}
gives sharper bounds for this same infimum.

\section{Two-sided comparisons on the angular simplices}\label{d3:main}
\sectionopening{In this section, we bound the integrals of
Section~\ref{amp:poly} from both sides. We use the upper
estimates to prove Theorem~\ref{sy:stronger} and the lower
estimates to bound $b_{\rm joint}$ in \eqref{joint:b}.}

\subsection{Integration on a product of intervals}\label{d3:mass}

\sectionopening{In this subsection, we evaluate the masses of
Section~\ref{amp:poly} by integrating polynomial majorants and
minorants of the harmonic density.}

Let $n$ intervals have endpoints $l_i,h_i$ in
integer units of $1/D$, with $0<l_i<h_i\le D$. Distinct
intervals have disjoint interiors. Write $d$ for the product
of the factorials of the multiplicities of the intervals.
Before ordering the scaled coordinates $x_i$, put
\[
 \Omega=\{l_i<x_i<h_i,\ \textstyle\sum_i x_i=D\},
 \qquad m=\frac{D}{d}\int_\Omega
                  \frac{dx_1\cdots dx_{n-1}}{x_1\cdots x_n}.
\]
Permutations of the coordinates preserve the measure in
these $n-1$ coordinates, so $m$ is the ordered mass.
We need only $n\ge3$ and $\sum l_i<D<\sum h_i$.
Replace $[l_i,h_i]$ simultaneously by
\[
 \left[\max(l_i,D-\textstyle\sum_{j\ne i}h_j),
       \min(h_i,D-\textstyle\sum_{j\ne i}l_j)\right].
\]
This leaves the integral unchanged. In particular the factor
$d$ remains the original one.

\begin{lemma}\label{d3:poly}
On an interval $[l,h]$ as above, write $s=l+h$, $w=h-l$,
$Z=(s-2x)/s$. Define $N_j$ by
\[
 N_0=s-x,\qquad
 N_{j+1}=(s-2x)^2N_j+4lh\,s^{2j}(s-x).
\]
For $Q_j=N_j/(lh\,s^{2j})$ one has
\[
 0\le xQ_j(x)-1=Z^{2j}\frac{(x-l)(h-x)}{lh}
 \le E_j:=\frac{w^{2j+2} j^j}{4lh\,s^{2j}(j+1)^{j+1}},
 \qquad j\ge0,
\]
where $0^0=1$.
\end{lemma}
\begin{proof}
At $j=0$, $xQ_0-1=(x-l)(h-x)/(lh)$. Since
$xQ_{j+1}-1=Z^2(xQ_j-1)$, the identity follows by induction.
Putting $t=(s-2x)^2/w^2$ gives
\[
 xQ_j-1=\frac{w^{2j+2}}{4lh\,s^{2j}}t^j(1-t),\qquad
 \max_{0\le t\le1}t^j(1-t)=\frac{j^j}{(j+1)^{j+1}} .
\]
\end{proof}

\begin{lemma}\label{d3:sum}
For the shortened intervals put $w_i=h_i-l_i$ and take
\[
 j_i=\min\{j\ge0:E_j(l_i,h_i)\le\epsilon_n\},\qquad
 \epsilon_n=\begin{cases}10^{-8}& n\le8,\\10^{-6}&n>8.\end{cases}
\]
Write $N_i,B_i,E_i$ for the corresponding numerator,
denominator and relative error bound.

Put
\[
 r=\min(D-\sum_i l_i,\sum_i h_i-D) .
\]
In the first case
take $b_i=l_i$ and $\sigma=1$, in the second $b_i=h_i$ and
$\sigma=-1$. Either choice applies in case of equality.
For $A\subset\{1,\ldots,n\}$ let
\[
 r_A=r-\sum_{i\in A}w_i,\qquad
 b_{i,A}=b_i+\sigma w_i\mathbf1_{i\in A},
 \qquad
 T_{i,A}(X)=\sum_{q=0}^{2j_i+1}
     \sigma^q N_i^{(q)}(b_{i,A})X^q .
\]
Define
\[
 M=\frac{D}{d\prod_i B_i}
   \sum_{A:r_A>0}(-1)^{|A|}
   \sum_{q\ge0}\frac{r_A^{n-1+q}}{(n-1+q)!}
                  [X^q]\prod_i T_{i,A}(X).
\]
Then
\[
 m^-:=10^{-30}\left\lfloor
       \frac{10^{30}M}{\prod_i(1+E_i)}\right\rfloor
 \le m\le m^+:=10^{-30}\lceil 10^{30}M\rceil .
\]
\end{lemma}
\begin{proof}
Replace $x_i^{-1}$ in the integral by $N_i/B_i$. Use
$x_i=b_i+\sigma t_i$ and inclusion and exclusion on
$t_i<w_i$. For the term indexed by $A$ translate again by
$w_i$ for $i\in A$. On the resulting simplex of sum $r_A$
the integral of $\prod t_i^{q_i}$ is
\[
 \frac{r_A^{n-1+\sum q_i}}{(n-1+\sum q_i)!}\prod_i q_i!.
\]
The factorials cancel the denominators in Taylor's formula,
giving $M$. Lemma~\ref{d3:poly} gives both inequalities.
\end{proof}

The calculation in \texttt{dual3/moments.hpp} groups subsets
with the same $r_A$. At each interval multiply the current
polynomial by the polynomial at $b_i$ and subtract the
polynomial translated by $w_i$ at the new distance.
Only positive remaining distances are needed. A common
factorial for the sum over $q$ then gives the two directed
estimates by integer division.

\subsection{Refining the angular regions}\label{d3:division}

\sectionopening{In this subsection, we subdivide the regions of
Section~\ref{amp:data} on which a marked multiplicity varies.
We use Section~\ref{d3:mass} directly in place of the earlier
bound $.288676$.}

Write $a_{ti}^-\le\phi_i\le a_{ti}^+$ for bounds on the
signed multiplicities on a cell $t$. Throughout, use cell interiors since every boundary has
measure zero on the simplex. Begin with the $44$
bands of Section~\ref{d2:universal} and the interval
$(.36,1)$. Enumerate nondecreasing multisets of ranks
$3$ through $18$ whose lower endpoints sum to less than
one and whose upper endpoints sum to more than one.
Except in the following three cases all $\phi_i$ are
constant on the cell.
\begin{enumerate}
\item An exponent is at least $.333$ and below $.36$.
\item Both letters of one of the nine quartered pairs
in \cite[Appendix~A]{G} occur.
\item The letter $\mathtt B$ occurs together with at least
one of $\mathtt C,\mathtt D,\mathtt E$.
\end{enumerate}
Use Lemma~\ref{d3:sum} at $D=18384000$ on each original
cell. In the three cases refine the cell if
$m^+\ge10^{-14}$, now with $D=120000000\cdot1149$.

For the first case split at the endpoints of the $54$
strips of length $.0005$. In the third case split
$\mathtt B$ at $.2$. In the second case first specify the
quarters of all the larger marks, with the subdivisions below.
For each smaller band take the common subdivision determined
by all the larger marks paired with it. Include the original
cuts of \cite[Appendix~A]{G} in this subdivision.
For a band with multiplicity $r$ enumerate nondecreasing
choices of $r$ of its subintervals, with repetition. Each
subdivision depends only on the prior choices for distinct
bands. The resulting cells are disjoint up to null sets and
cover the original cell. In Lemma~\ref{d3:sum} use the
factorials for the selected subintervals, each repeated
according to its own multiplicity.

\begin{lemma}\label{d3:H}
For each of the seven additional pairs $H$ of \cite[Section~8]{G},
fix a group $B$ of consecutive subintervals within one quarter
of the larger band, as specified below.
Let $c$ be the original cut in the smaller mark and $e_j$
the rightmost retained endpoint for the $j$th subinterval,
with $e_j=c$ for an empty interval. If $x$ is the smaller mark
and $y$ lies in the group $B$, then, off the boundaries,
\[
 \mathbf1_{c<x<\min_{j\in B} e_j}
 \le \mathbf1_H(x,y)\le
 \mathbf1_{c<x<\max_{j\in B}e_j}.
\]
Apply these inequalities separately to each occurrence of the
seven pairs. The multiplicities of terms outside these pairs
are constant on the resulting cells.
\end{lemma}
\begin{proof}
Fix a pair and a quarter of its larger mark. Use the
$24\times24$ rectangles of \cite[Section~8]{G} on the
complement of the original part, rounding the division points
down in units of $1/D$. For each of the $24$ parts of the
larger interval, retain the qualifying parts of the smaller
one. They form an initial segment of the complement.
Indeed, in $\mathtt{7G}$ the tests $15v<4$ and $2x<u$
hold at the two maximal upper endpoints in the notation of
\cite[Section~8]{G}. In each other pair the tests are
\[
 (7x<1\text{ or }3y+x<1),\qquad
 \max(2y,y+2x)<3/5-10^{-7}
\]
at the upper endpoints $x,y$ and are preserved under
decreasing either endpoint.

Write $e_1,\ldots,e_{24}$ for the rightmost retained
endpoints in the smaller band, taking the original cut
for an empty segment. If they differ, split the quarter of
the larger mark into three groups of eight consecutive
parts each. Otherwise keep the quarter together.
In each group include the least and largest of its $e_j$
among the subdivision points of the smaller band.
Between the original cut and the least endpoint the new
term applies to every pair. Above the largest endpoint it
never applies. Between the two endpoints use zero and one
for its lower and upper multiplicities, respectively.
Sum these bounds over each choice of a pair on the active
support. The other terms are determined by the original
cuts, the high strips, the cut at $.2$ and the complete
bands. This proves the assertion.
\end{proof}

On a cell with any of the three cases and $m^+<10^{-14}$
use only an upper estimate for the primal comparison.
For any partial term with positive sign count the entire
containing pair. For any partial singleton with negative
sign take zero. Use complete terms without change. For
the dual comparison take $q_t=0$ on these cells and use
$a^-_{ti}=-\binom{18}{j_i}$, since a choice of $j_i$
marked exponents is an unordered subset.

On all cells the support condition uses the least band.
Complete marks with multiplicities $r_c$ on bands of
multiplicities $n_c$ contribute
$(-1)^{\sum r_c}\prod_c\binom{n_c}{r_c}$ on an active
support. Sum over the possible subdivisions of band zero
and over the eight bands of the star where appropriate.
Each eligible pair of different subintervals contributes
the product of its two counts.

\subsection{Bounds for the maximal signed comparison}\label{d3:comparison}

\sectionopening{In this subsection, we combine the multiplicities of
Section~\ref{d3:division} with the signed estimates of
Section~\ref{sec:joint}.}

Write
$s_i^-\le s_i(D_1)\le s_i^+$. On ordinary low lists and
the fourteen additions keep the indicated rounded integers.
For the $362$ high terms take the consecutive multiples
of $10^{-15}$ from Section~\ref{d2:calc}. On the thirteen
exceptional terms use the individual expressions of
Section~\ref{amp:data}, rounding down and up to multiples
of $10^{-15}$. \begin{lemma}\label{angular:euler}
For $c=e^{-\gamma}/2$ we have
\[
 .2807297417833<c<.2807297417836 .
\]
\end{lemma}
\begin{proof}

To check these bounds take $n=10000$ and use
\[
 \frac1{12(n+1)^2}<
 \gamma-H_n+\log n+\frac1{2n}<\frac1{12(n-1)^2}.
\]
Indeed the middle term is the sum from $k=n$ to infinity
of the trapezoidal errors for $1/x$ on $[k,k+1]$. These
lie between $1/(6(k+1)^3)$ and $1/(6k^3)$ by integrating
the second derivative with the remainder kernel. Comparing
with integrals proves the inequalities. Evaluate
$\log n=4(3\log 2+\log(5/4))$ by the first $22$ positive
odd powers of $(x-1)/(x+1)$ for $\log x$, with the remaining
series bounded above by its first term times
$(1-((x-1)/(x+1))^2)^{-1}$. Use the Taylor bounds of degrees
$17$ and $18$ for $e^{-\gamma}$.
\end{proof}

\begin{lemma}\label{d3:sandwich}
Write $J(K)=K R(K)$ in Theorem~\ref{amp:theorem} with
$s_i=s_i(D_1)$. Let $y_i\ge0$, $\sum e_i y_i=1$, and
$0\le q_t\le1$ with $q_t=0$ on the cells where a refinement
was omitted. Then
\[
 J(K)\ge\sum_i y_i s_i^- -
 K\sum_t m_t^+\left[\sum_i y_i a^+_{ti}\right]_+.
\]
If in addition
\[
 F_i:=s_i^+ -K\sum_t m_t^- q_t a^-_{ti}\le0
 \qquad(e_i=0),
\]
then $J(K)\le\max_{e_i=1} F_i$.
\end{lemma}
\begin{proof}
The first inequality uses $a^+_{ti}\ge\phi_i$ and
$m_t^+\ge m_t$. For the second, on each cell
\[
 m_t^- q_t\sum_i y_i a^-_{ti}
   \le \int_t [Y_y]_+\,d\mu .
\]
Indeed a nonpositive left side suffices, and otherwise
one uses $m_t^- q_t\le m_t$ and the lower multiplicities.
Thus $S(y)-KU(y)\le\sum_i y_i F_i\le\max_{e_i=1}F_i$
for every admissible $y$.
\end{proof}

\subsection{A numerical comparison with all coefficients free}\label{d3:results}

\sectionopening{In this subsection, we apply Lemma~\ref{d3:sandwich}
with the signed estimates at $D_1=14/23$ of Section~\ref{sec:joint}.
We choose the coefficients and the density independently.}

\begin{proposition}\label{d3:enclosure}
Put $K_0=6.4124$, $K_1=6.442406630176069033$. For $K_0\le K\le K_1$,
\[
 .639591368875864589<\exp(-R(K))<.641827178378351833 .
\]
For the partition choices of Section~\ref{sec:joint}, in the
notation and range of Theorem~\ref{res:theorem}, one obtains
\[
 D_{.641828,.055}(N,I)>.000008\,\delta H_N,\qquad
 D_{.64185,.055}(N,I)>.0002\,\delta H_N.
\]
\end{proposition}
\begin{proof}
In the enumeration of Sections~\ref{d3:mass} and~\ref{d3:division}
the $1885324$ original cells give $4790197$ cells including
$34647$ with an omitted refinement. The latter have upper mass
less than $4.038\cdot10^{-11}$. The two sums of the masses
over the complete enumeration in units of $10^{-30}$ are
\[
 6364502485466759873382016989686,\qquad
 6364502515157888828042135326860.
\]
For $y$ use the $2574$ nonnegative integers in
\texttt{dual3/close\_4.dat} divided by $10^9$. Their order is
increasing support and then ASCII order of list names, writing
$\mathtt{H0},\ldots,\mathtt{H6}$ for the seven additions of $H$
in order. The four empty entries sum to one after division.
The integer sums from \texttt{dual3/replay.cpp} are
\[
\begin{aligned}
 10^{24}S&=10^{24}\sum_i y_i s_i^-=4597844015521690068623223,\\
 10^{39}U&=10^{39}\sum_t m_t^+\left[\sum_i y_i a_{ti}^+\right]_+\\
 &=270248025961216131913289701179454940223 .
\end{aligned}
\]
Hence $J(K)\ge S-KU$. For the other direction use the $313243$
pairs $(d,q)$ of \texttt{dual3/dualB.cert}, assigning $q_t=q10^{-15}$
to the next $d$ cells in the order of \texttt{dual3/volumes.cpp}
and \texttt{dual3/division.cpp}. Put $L_t=10^{30}m_t^-$ and
$Q_t=10^{15}q_t$. At $K=K_0$ the integer test is
\[
 10^{53} F_i=10^{38}(10^{15}s_i^+)-
        641240000\sum_t L_t Q_t a_{ti}^- .
\]
The program \texttt{dual3/verify\_dual.cpp} checks
$0\le Q_t\le10^{15}$ with $Q_t=0$ on all unrefined exceptional cells.
All $2570$ nonempty terms satisfy $F_i\le0$ and the maximum
over the four remaining terms is
\[
 J_0=286586695297453368375235886788144136642179590416480000\cdot10^{-53}.
\]
Since $J(K)$ is nonincreasing and $J_0>0$, we obtain
\[
 S/K_1-U\le R(K)\le J_0/K_0.
\]
The alternating exponential series through degrees $37$ and $38$
gives the stated endpoints.

By Proposition~\ref{refcut:bounds} and \eqref{res:K},
$K_0<\mathcal K<K_1$. The logarithmic series of
Section~\ref{res:repr} gives
\[
\begin{array}{c|c}
 b&S-K_1(U+\log(1/b))>\\\hline
 .641828&.00000824710\\
 .64185&.00022907031\\
 .6428&.00975740474
\end{array}
\]
The excluded pairs are unmarked as $b/(1+b)>.365$.
The pointwise comparison of Lemma~\ref{amp:pointwise}
applies to these amplitudes. Fix all parameters as in
Theorem~\ref{joint:thm} before taking $N$ sufficiently large.
The strict inequalities absorb the errors, as required.
\end{proof}

\subsection{A comparison with the original sieve}\label{sy:fixed}
\sectionopening{In this subsection, we use the same coefficients as
in Section~\ref{d3:results} with two different upper sieves.
The first uses only the eight decisions of
Section~\ref{sub:actual-data}.}

\begin{corollary}
In the range of Theorem~\ref{res:theorem} the fixed recurrence
already gives
\[
 D_{.6427,.055}(N,I)>.0007\,\delta H_N .
\]
\end{corollary}
\begin{proof}
Use $S,U$ from Proposition~\ref{d3:enclosure} and the upper
bound of Proposition~\ref{res:act}. The expansion of
Section~\ref{res:repr} gives
\[
 S-6.453688150736546786\bigl(U+\log(1/.6427)\bigr)
 >.00071897 .
\]
The pointwise argument in Lemma~\ref{amp:pointwise} and the
same order of limits as in Theorem~\ref{joint:thm} apply.
\end{proof}

\begin{corollary}\label{sy:matching}
In the same range, using all the changes in \eqref{res:K},
\[
 D_{.64186,.055}(N,I)>.00032\,\delta H_N .
\]
In particular, for $I=[0,1]$ the coefficient exceeds $1/4000$
in the normalization of \cite[Definition~2.1]{SY}.
\end{corollary}
\begin{proof}
With $S,U$ as in Proposition~\ref{d3:enclosure}, the same
rational logarithm bound gives
\[
 S-K_1\bigl(U+\log(1/.64186)\bigr)>.00032944 .
\]
Each admissible $p$ determines its prime $q$ and cofactor $r$
uniquely since $r<q$. Thus the comparison also counts distinct
primes $p$ in the convention of \cite[Theorem~8.134]{SY}.
\end{proof}

\subsection{An improved choice of amplitudes}\label{sy:best}

\sectionopening{In this subsection, we prove Theorem~\ref{sy:stronger}.
We keep the regions of Section~\ref{d3:division} and change
the coefficients in Proposition~\ref{d3:enclosure}.}

\begin{proposition}\label{best:weights}
There is a vector $y\ge0$ with $e\cdot y=1$ for which
\[
 S_1(y)\ge4.592610489510838743584168,\qquad
 U(y)\le .269364627361218606991740239887522806940.
\]
For every partition condition of Section~\ref{sec:joint},
\[
 .639591368875864589<b_{\rm joint}<.641781582760155757 .
\]
\end{proposition}
\begin{proof}

Use the integers of \texttt{dual3/all\_4.dat} with the same
denominator $10^9$ and the same ordering as in
Proposition~\ref{d3:enclosure}. The integers are nonnegative
and their sum on the empty terms is $10^9$. Applying the
integer calculation in that proposition with this vector
gives
\[
 \begin{aligned}
 S&=\sum_i y_i s_i^-=4.592610489510838743584168,\\
 U&=\sum_t m_t^+\left[\sum_i y_i a^+_{ti}\right]_+\\
  &=.269364627361218606991740239887522806940 .
 \end{aligned}
\]
The direct enumeration of the marked subsets in
\texttt{nestedref/d3check.cpp} gives the same two integers
at scales $10^{24}$ and $10^{39}$. Thus
$R(\mathcal K)\ge S/K_1-U$ by Lemma~\ref{d3:sandwich}.
Truncating the alternating series after degrees $37$ and $38$ gives
\[
 .641781582760155756 <\exp(U-S/K_1)<.641781582760155757 .
\]
Apply Proposition~\ref{d3:enclosure} for the lower restriction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{sy:stronger}]
Take $S,U$ as in Proposition~\ref{best:weights}.
By the rational upper bound for $\log(1/b)$ in
Section~\ref{res:repr},
\[
\begin{array}{c|c}
 b&S-K_1(U+\log(1/b))>\\\hline
 .641782&.00000418838\\
 .64181&.00028525493\\
 .6428&.01021509173
 \end{array}
\]
For $(b,\eta)\in\{(.641782,.000004),(.64181,.00028)\}$ put
\[
 \Delta_b=S-K_1\{U+B(b)\}-\eta .
\]
The table gives $\Delta_b>0$ in both cases. Keep the vector $y$ fixed. By
Lemma~\ref{joint:passage}, choose the exceptional width and then
a common level $D<14/23$. By Proposition~\ref{res:upper} and the
realization in Theorem~\ref{part:sharp}, a single finite upper
sieve suffices for both exponents and all the cells of this
weight. With the contraction fixed sufficiently close
to one, choose the support allowance for the small primes,
then the lower cutoff and finally the mesh as in
Section~\ref{dl:transfer}. Apply the approximation by strips at
the finitely many cell boundaries as in \cite[Section~10]{G}.
We may therefore take $S',K'$ in \eqref{pre:bounds} with
\[
 S'>S-\tfrac12\min_b\Delta_b,\qquad K'<K_1 .
\]
Here we used $\mathcal K<K_1$ and $S_1(y)\ge S$.
Consequently,
\[
 \frac b{1+b}>.365,\qquad
 S'-K'\{U+B(b)\}>\eta+\tfrac12\Delta_b .
\]
Proposition~\ref{intro:comparison} now gives both bounds uniformly
for $\delta\ge(\log N)^{-A}$.
\end{proof}

In particular $I=[0,1]$ in the second assertion gives more
than $H_N/4000$ distinct primes $p$, with the additional
conditions on the prime factors in Section~\ref{sec:intro}.
The calculation of $\exp(U-S/K_1)$ concerns this particular
vector and upper estimate. Equality with the infimum in
\eqref{joint:b} is not asserted.

\section{An enlarged family of signed sums}\label{v2:complete}
\sectionopening{In this section, we prove Theorem~\ref{alt:target}.
We first improve the estimate for the fourth integral of
Section~\ref{sc:fourth}. We then retain the angular subdivision
of Section~\ref{d3:division} and add complete bands of marked
prime factors.}

\subsection{Additional levels before the fifth decision}
In this subsection we decrease the contribution of
Section~\ref{sc:fourth} without changing the four lower
bounds of Corollary~\ref{cor:high-sums}. We work on
$t_1\le\rho$ with the interval condition $\mathcal D$ of
Section~\ref{opt:admissible}. Lemma~\ref{univ:forced} then
permits any of the partition conditions of Section~\ref{sec:joint}.

\begin{lemma}\label{k2:change}
Keep the third decision and third level of Section~\ref{sub:actual-data}.
At four and five, until the first high choice, use also
\[
 T_0(x)=\max(4/7,(1+x)/2),\quad
 T_j^{\rm w}=\min(1-E_j,5/8-3t_j/8),\quad
 T(p)=\min((1+p)/2,1-3p/2).
\]
For $T(p)$ take any ternary vector with
$1/7\le p=\sum_{i\le j}a_it_i\le2/7$
satisfying all complementary squares at $T(p)$. Require
$t_j\le 1/7$ for $T_j^{\rm w}$. For the last two choices
require a level of at least $4/7$, the full squares and the
current retention inequality. Truncate each additional
level at $T_*$. Use the maximum of the preceding level and the
available choices. Keep every old high choice through six.
In the absence of such an increase keep the fifth level
constant thereafter.

The resulting coefficient is at most
\[
 K[T_*]+I_3+I'_4-\sum_{r=3}^6 H_r ,
\]
where $I'_4$ is $I_4$ of Lemma~\ref{sc:levels}
with the new clipped fifth level, and $I_3,H_3,\ldots,H_6$
are unchanged.
\end{lemma}
\begin{proof}
By Proposition~\ref{opt:original} the third level of every
retained triple is available. The first bound $T_0(x)$ is
either available there or dominated by that level.
By concatenation in Lemma~\ref{opt:order} this remains
true at four. The ternary and width arguments of
Proposition~\ref{opt:original} give availability whenever
these levels increase the preceding level and the current
odd test passes. All earlier full squares hold since
$x+2y< (1+x)/2$ and $S_3+2z<D_3$,
using also $2x<(1+x)/2$. The earlier cube required in
the width argument holds by third retention. Reducing a
proposed level to $T_*$ preserves availability whenever
the current retention inequality still holds. At a failed
fifth test the fifth contribution is zero.

More precisely, before a high choice retain the ordinary
fourth and fifth candidates as well, computed on the original
prefix. These are dominated by the available alternatives
as in Proposition~\ref{opt:original}. In particular the new
levels do not decrease on any common prefix. On every tuple
previously reaching a high switch, all additional levels are
at most $T_*$. The same switch therefore occurs, since its tests
involve only the sizes and the proposed high level. Once a
high choice occurs, make no further additional changes.
At an extra retained fifth term one may continue constantly.

For clarity, first truncate all high choices at $T_*$ as
in Section~\ref{sub:clipdef}. Through four, every former high
choice still forces this constant continuation. On $V_4$,
the fifth value dominates its constant continuation at the
clipped fifth level, as in Lemma~\ref{sc:levels}. The same
proof gives $K[T_*]+I_3+I'_4$ as an upper bound. Now
restore high choices in order of depth, freezing any first
high choice later than the current depth at $T_*$. The
difference at depth $r$ contains the entire integral $H_r$,
with the same preceding level $u$ as in Lemma~\ref{lem:clip}.
The fifth test at a first high choice uses the high level,
whether or not the term would have survived at $T_*$.
The proof of that lemma applies verbatim to these differences.
A first high choice at six may be ignored on extra retained
fifth terms. Convergence follows from the same uniform
residual bounds through six, since the levels are
nondecreasing from three and the third choices are unchanged.
\end{proof}

\begin{proposition}\label{k2:four}
For the additional choices of Lemma~\ref{k2:change},
\[
 I'_4\le .003618541697780648 .
\]
\end{proposition}
\begin{proof}
Use the boxes and the notation of Section~\ref{sc:fourth},
with $m=3500$, $q=10^4m$ and $U=.617776$.
The upper bound for the tail in Lemma~\ref{sc:tail} still
applies. Discard the same boxes as in Lemma~\ref{sc:high}
at three and four. The preceding choices in that lemma
are unchanged since only the original high switches are
tested there.

Write $x,y,z,u$ and $X,Y,Z,W$ for the lower and upper
endpoints as before. For a ternary vector on the first
three sizes let $p_-,p_+$ denote its extreme masses and
$C=C_3(J)$, where $J$ consists of the positive digits.
Start the fourth lower bound $d$ at
\[
 \max\left\{4/7,(1+x)/2,R^-,
            \min(1-2Y,(5-3W)/8)\right\}.
\]
For $a\in\{0,1,2\}$ put
\[
 B_a=\min((1+p_-+au)/2,1-3(p_++aW)/2).
\]
Increase $d$ to the maximum of $d$ and all such $B_a$
satisfying $p_++aW\le 2/7$, $C+\mathbf 1_{a>0}W<B_a$
and $C<U$. Round each lower bound down on the grid
of step $1/q$. On $V_4$ the fourth size is below
$T_*/5<1/7$, and $S_3+2t_4\le R<D_3$. Thus all
full squares and, for $a=0$, the fourth complement square
hold whenever the proposed level exceeds $D_3$.
Consequently the fourth clipped level is at least
$\min(d,T_*)$. Ignore the box if $d\ge U$.

Divide $[d,U]$ into eight parts with the internal endpoints
rounded down in units of $1/q$. Let $[\lambda_0,\mu]$ be
a part of positive length. We need only consider
\[
 D'_5(v)<\lambda\le T_*,\qquad
 S_4+3v<\lambda,\qquad 0<v\le t_4,\qquad
 \lambda_0\le\lambda\le\mu .
\]
Here $D'_5$ is the clipped fifth level.
For any such point $\mu\ge D'_4$ and all full squares
hold at $\mu$. A width or a ternary choice of level at
least $\mu$ would therefore imply $D'_5(v)\ge\lambda$.

For the width remove the interval
\[
 0<v\le W,\qquad
 8\mu+3v\le5,\quad \max(2Y,Y+Z+2W)\le1-\mu .
\]
For each ternary vector on four sizes take its extreme
masses $p_-,p_+$, the complementary square bound $C_4(J)$
of Section~\ref{sc:fourth}, and the last digit $a=1,2$.
Remove the interval
\[
 \begin{gathered}
 0<v\le W,\qquad C_4(J)+v<\mu,\\
 p_-+av\ge2\mu-1,\qquad
 p_++av\le\min\{2/7,2(1-\mu)/3\}.
 \end{gathered}
\]
The fourth size need not equal $W$. These exclusions
apply only to $v\le t_4$, after which we majorize the
integral by extending the remaining set to the complement
of the exclusions in $(0,W]$. Round each removed interval
inwards and merge overlaps. An interval of positive
length requires $C_4(J)<U$, $p_+<2(1-d)/3$ and
$p_-+2W\ge2d-1$. Only the vectors satisfying these
weak preliminary restrictions need be examined.

With $r=\lambda_0-S^+$, $R'=\mu-S^+$, put
\[
 E=\min\left\{P^+(r/W),
 \sum_{[a,b]}\left[P^+(r/b)-P^-((\mu-S^-)/a)\right]_+\right\}.
\]
The sum runs over the remaining intervals and the subtracted
term is zero at $a=0$. This is an upper estimate for the
numerator in \eqref{sc:kernel}, both on the entire interval
and on the complement separately. The contribution on
the box is thus at most
\[
 \frac{4(\mu-\lambda_0)E}{rR'ijk\ell\pi},
\]
where $i,j,k,\ell$ are the lower coordinate indices and
$\pi$ is the product of their multiplicity factorials.
Here $r>.058$ by the same argument as in
Lemma~\ref{sc:lower}. Apply Lemma~\ref{sc:delay} and
round up the last display in units of $10^{-18}$.
The bounds on integer products of Section~\ref{sc:fourth}
apply with at most $163$ fifth intervals and eight level parts.

The program \texttt{kupper2/direct.cpp} and the
$24$ residue classes of \texttt{kupper2/driver.py}
give $15395215$ triples and $354626398$ quadruples.
The upper sum in the stated units is $3618541697780643$.
Adding five units for the tail proves the assertion.
\end{proof}

\subsection{Several assignments on each box}
In this subsection we improve the numerical upper sum of
Proposition~\ref{k2:four} by allowing different ternary choices
for different input exponents.

\begin{lemma}\label{k2:interval}
Let $j=4,5$, let $[l_i,h_i]$ be the coordinate intervals and
write $s_+=\sum_{i\le j}h_i$. For each subset $A$ put
$Q_A=\sum_{i\in A}h_i$. On its complement use digits
$e_i\in\{0,1,2\}$ with
\[
 p_-=\sum_{i\notin A}e_i l_i,\qquad
 p_+=\sum_{i\notin A}e_i h_i,\qquad
 c=\min((1+p_-)/2,1-3p_+/2).
\]
Let $4/7\le T\le H$. If
\[
 [0,1/3]\subseteq
 \bigcup_{A,e:\ c\ge T}[Q_A,Q_A+c-s_+] ,
\]
then $T$ is available at each ordered point satisfying
$S_j+d_jt_j\le T$.
\end{lemma}
\begin{proof}
For fixed $\nu$ in the indicated range let $q,v,p$ be the
selected sum, the complementary mass and its digit sum.
By the given covering,
\[
 q\le Q_A\le\nu,\qquad
 \nu+v\le\nu+s_+-Q_A\le c,\qquad
 2c-1\le p\le2(1-c)/3\le2/7.
\]
For each additional size $t$ with preceding sum $\sigma$
we have $\sigma+2t\le T$. Select it if $q+t\le\nu$;
otherwise give it digit zero, so
$\nu+v+t<\sigma+2t\le T\le c$.
Induction gives \eqref{opt:assignment} for every extension.
\end{proof}

\begin{proposition}\label{k2:result}
For every partition condition of Section~\ref{sec:joint},
\[
 \mathcal K<6.439606252062497000 .
\]
\end{proposition}
\begin{proof}
Use the calculation of Proposition~\ref{k2:four} at $m=1500$,
$q=15000000$, again with eight level parts. Take $T=\mu$,
the upper endpoint of each nonempty part. Use the additional
choices in Lemma~\ref{k2:interval} at four and five, truncated
at $T_*$, before taking the respective maxima as in
Lemma~\ref{k2:change}. At a point that could contribute
to the level integral the fourth and fifth retention
inequalities hold at the tested level. Thus success at
four permits removal of the entire level part on the box;
success at five permits removal on the corresponding fifth
interval. The fourth choice only uses the four coordinates.
In particular it is made before the fifth size is known.

For each component $[a,b]$ of the complement in
Proposition~\ref{k2:four} take the stated upper bound
$E_{a,b}$ on its numerator, in units of $10^{-8}$.
For $x\ge .160$ and $E_{a,b}\ge10000$ test the covering at
four, once per box and level part. On success take zero for
this and all subsequent components. On failure truncate $b$
at $(\mu-S^-)/3$, rounded up in units of $1/q$, since the
kernel vanishes for larger fifth sizes. Discard an empty
interval. Otherwise bisect the interval, rounding its
midpoint down in units of $1/q$. For each nonempty half
apply the same estimate for the numerator, replacing it
by zero if the estimate is at least $10000$ units and the
covering at five holds there. Take the smaller of $E_{a,b}$
and the sum for the two halves. Use the original estimate
on every component where no covering was attempted.

In each covering test enumerate the ternary vectors with
$p_-\ge2\mu-1$, $p_+\le2(1-\mu)/3$.
Round $c$ down in units of $1/q$. For each exact positive
support retain the greatest such $c$, using zero for an
empty choice. Successively for each coordinate $i$
replace every entry indexed by $J\ni i$ by its maximum
with the entry indexed by $J\setminus\{i\}$. After this
operation the entry at $A^c$ gives the maximum over all
supports disjoint from $A$. Starting at zero extend the
covered interval by every nonempty interval whose left
endpoint has been reached. Stop on reaching $1/3$ or when
no further increase occurs.

With the same directed divisions as above,
\texttt{kupper2/cover.cpp} at argument $1500$ gives
$1274078$ triples and $13739243$ quadruples. The sum is
$2583040544713043$ in units of $10^{-18}$, hence
\[
 I'_4\le .002583040544713048
\]
including five further units for the tail. All products
in the added tests are bounded by $100q^2$ and fit in
signed $64$-bit integers. The sums of the components use at
most $164\cdot10^8$ units before taking the final minimum.
The final two products and the sum use signed $128$-bit
integers as in Section~\ref{sc:round}.

Applying Lemma~\ref{k2:change}, we obtain on the fixed
first range the upper bound
\[
 \begin{aligned}
 &6.486990901349708732+.006629935218734647\\
 &\qquad +.002583040544713048-.045316104490181674\\
 &=6.450887772622974753 .
 \end{aligned}
\]
The changes on retained triples do not affect the omitted
triples of Section~\ref{res:changes}. Subtract the two
contributions there and use the original first integral of Proposition~\ref{refcut:slicerange}
above $\rho$. The three regions are disjoint. Thus
\[
 \begin{aligned}
 \mathcal K
 &<6.450887772622974753-.005283372783660908\\
 &\qquad-.000043651268286845-.00595449650853\\
 &=6.439606252062497000 .
 \end{aligned}
\]
\end{proof}

\subsection{Additional lists on complete bands}
\label{alt:large}
In this subsection we enlarge the family of Section~\ref{sec:joint}
using $K_2=6.439606252062497$ of Proposition~\ref{k2:result} and the angular subdivision
of Proposition~\ref{best:weights}. The new lists use the signed
estimates of \cite[Sections~5.1--5.2]{G}. The lower restriction
for $b_{\rm joint}$ in Proposition~\ref{best:weights} concerns
only the original family.

For this calculation number the supports $0,\ldots,4$ in order of
increasing cutoff $a_s$. Use the disjoint bands of
Section~\ref{d3:division} below $.333$, in the order
\[
 \mathtt{uvw123456789ABCDEFGHIJKLMNOPQRSTUVWXYZ}.
\]
In particular $\mathtt u,\mathtt v,\mathtt w$ are the three
successive bands between $.055$ and $.070$. Use a multiset $W$
of $1\le n\le4$ of these bands, each with lower endpoint at
least $a_s$. Write $r_J$ for the multiplicity of $J$ in $W$
and $n_J$ for its multiplicity in a tuple $\mathbf t$.
Associate to $(s,W)$ the function
\[
 \psi_{s,W}(\mathbf t)=
 (-1)^n\mathbf1_{\min_\nu t_\nu>a_s}
 \prod_J\binom{n_J}{r_J}.
\]
Even for the pairs of Lemma~\ref{d3:H}, a new term always uses
the entire indicated bands.

\begin{lemma}\label{alt:estimate}
For each new term used below, let $l_{s,W}(m)$ be the integer
obtained by the first exposure calculation of
\cite[Section~5.2]{G} with $m$ equal parts in each marked
interval, rounding division points down in units
$1/(120000000\cdot1149)$. For
\[
 (m_1,m_2,m_3,m_4)=(2048,128,24,9)
\]
we have
\[
 \Sigma(\psi_{s,W})\ge 10^{-15} l_{s,W}(m_n)-o(1).
\]
\end{lemma}
\begin{proof}
The estimates of \cite[Sections~5.1--5.2]{G} are local to the box
of marked positions. The cutoff is one of the five original
cutoffs. All marked primes lie above it and all right endpoints
are at most $.333<1/3$. Order the $n$ positions, subdivide their
intervals independently, and on each product of subdivisions put
the upper endpoints in decreasing order. Use the residual level,
one Buchstab exposure and the chord estimate in those sections,
without the further exposure of \cite[Section~5.3]{G}.
For positive terms zero suffices below activation. For negative
terms the integer computation rejects a list if any box fails
the positive residual test. None of the lists used has such a
failure at the indicated mesh. For repeated bands every unordered set
of marked primes is counted $\prod_J r_J!$ times in this
calculation. Divide by that product, rounding down as in
\cite[Section~5.2]{G}. This gives the assertion on the whole multiset. The implied errors remain
$o(1)$ since the lists and meshes are fixed before $N$ varies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{alt:target}]
For the first $2574$ terms take
\texttt{alt2/improved/original.dat} in the order of
Proposition~\ref{best:weights}, with the same individual signed
lower bounds as there. Append the $3688$ lines of
\texttt{alt2/improved/new.tsv}, whose four entries are $s,W$,
the numerator of the amplitude and $l_{s,W}(m_n)$, respectively.
All amplitudes are nonnegative with common denominator $10^9$.
The empty numerators sum to $10^9$. The proof
of Lemma~\ref{amp:pointwise} is unchanged, since every added
mark lies below $.333$ and a nonempty contribution on two
prime factors can only be a negative singleton.

Let $d_i$ denote the integer numerator of each amplitude,
$c_i$ the signed lower integer at scale $10^{15}$, and
$M_t^+$ the upper angular mass integer at scale $10^{30}$.
Omit terms with $d_i=0$ from the signed sum. The old multiplicities
$a^+_{ti}$ are unchanged. On all cells, including those with
unresolved old marks, every new multiplicity equals its signed
binomial product above, since the support and the complete band
counts are constant. With the original angular subdivision
the integer sums are
\[
 \begin{aligned}
 \sum_i d_i c_i
   &=4579895055222975500843294,\\
 \sum_t M_t^+\left[\sum_i a^+_{ti}d_i\right]_+
   &=261784151416577478666577817996091866800 .
 \end{aligned}
\]
The first sum uses Lemma~\ref{alt:estimate} for the new terms.
The second sum uses the very same vector throughout.

Divide these sums by $10^{24}$ and $10^{39}$, respectively, and
denote the results by $S,U$. With $z=(1-b)/(1+b)$ use
\[
 \log(1/b)\le 2\sum_{j=0}^{29}\frac{z^{2j+1}}{2j+1}
               +\frac{2z^{61}}{61(1-z^2)} .
\]
For $b=.638,.64$ the resulting respective lower bounds for
$S-K_2(U+\log(1/b))$ exceed $.00003970218$ and $.02019498076$.
All new estimates are independent of the common level of
Lemma~\ref{joint:passage}. The limiting argument of
Theorem~\ref{sy:stronger} therefore applies to the original
terms with the new amplitudes, and the same finite upper
sieve suffices for all the angular cells. Proposition~\ref{intro:comparison} yields the result.
\end{proof}
\begingroup\raggedright\linespread{.95}\selectfont

\endgroup
\par\medskip

\noindent\begin{minipage}{\linewidth}
\small
Department of Mathematics, Purdue University, West Lafayette, IN, 47907, USA
\par\smallskip
\href{mailto:liu2053@purdue.edu}{\texttt{liu2053@purdue.edu}}
\end{minipage}
\end{document}